\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}
\usepackage{graphicx}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\def\paperTitle{A Quantitative $(1+1.65)$ Theorem on the Goldbach Conjecture}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}.}
\and Song Yue
}

\newcommand{\ind}{\mathbf 1}

\renewcommand{\d}{\mathrm{d}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{December 24, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
In the Goldbach problem, let $\alpha_*$ be the infimum of all $\alpha\ge 1$ such that every sufficiently large even integer $N$ can be written as $N=p+rq$, where $p$ and $q$ are primes, $r$ is either $1$ or a prime, and $r\le q^{\alpha-1}$.
Chen~\cite{c66} announced that $\alpha=2$ suffices.
Chen~\cite{c73} proved that in this case there are $\gg N/(\log N)^2$ distinct choices of $p$.
Li and Liu~\cite{ll26} proved $\alpha_*\le 1.9$ and remarked that the bound can be reduced to $1.894$.
Zhang~\cite{rz26a} proved $\alpha_*\le 1.8$.
Chan~\cite{c26} proved $\alpha_*\le 1.75$ and sharpened the bound to $1.7482$.
Zhang~\cite{rz26b} also proved $\alpha_*\le 1.75$.
Wang, Zhu and Song~\cite{wzs26} proved $\alpha_*\le 1.7460$.
Zhu~\cite{z26a} proved $\alpha_*\le 1.7331$.
Zhu~\cite{z26} improved the bound to $\alpha_*\le 1.7085$.
Guo, Li, Luo, Shen and Yan~\cite{gllsy26} proved $\alpha_*\le 1.7000$.
In this paper, we improve the bound to $\alpha_*\le 1.6428$ by showing that every sufficiently large even integer $N$ has such a representation with $r\le q^{0.6428}$ for $\gg N/(\log N)^2$ distinct primes $p$.

\end{abstract}

\newpage
\tableofcontents
\newpage

\section{Introduction}

The binary Goldbach conjecture asserts that every even integer $N\ge4$ is the sum of two primes.
If we allow one summand to be a product of two primes, how small can we require its least prime factor to be?
More precisely, for $1\le\alpha\le2$, consider representations of the form
\[
    N=p+rq,\qquad r\le q^{\alpha-1},
\]
where $p$ and $q$ are primes and $r$ is either $1$ or a prime.
At $\alpha=1$, the inequality forces $r=1$ and we recover the binary Goldbach problem. At $\alpha=2$, it suffices to order the factors so that $r\le q$.
Let $\alpha_*$ be the infimum of the exponents $\alpha$ for which every sufficiently large even integer has such a representation.

For $0\le b\le1$, let $D_b(N)$ be the number of distinct primes $p$ that occur in such a representation with $\alpha=1+b$.
Thus $D_0(N)$ counts the ordered representations of $N$ as a sum of two primes.
The difference $D_1(N)-D_0(N)$ counts the primes $p$ for which $N-p$ is a product of two primes.

Chen~\cite{c66} announced the case $\alpha=2$ and outlined how to sieve $N-p$ by treating products of three primes $\ell_1\ell_2\ell_3$ separately.
To bound their contribution, Chen~\cite{c73} switched from sieving $N-p$ to sieving $N-\ell_1\ell_2\ell_3$.
He proved that for every sufficiently large even integer $N$,
\[
    D_1(N)\gg \frac{N}{(\log N)^2}.
\]

Which of these primes $p$ must we exclude when $\alpha<2$?
Let $m:=N-p$. If $m$ is prime, we can take $r=1$ for every $\alpha$.
For $m=rq$ with primes $r\le q$, substituting $q=m/r$ gives
\[
    r\le q^{\alpha-1}\quad\Longleftrightarrow\quad r^\alpha\le m^{\alpha-1}
    \quad\Longleftrightarrow\quad r\le m^{1-1/\alpha}.
\]
Thus $D_1(N)-D_{\alpha-1}(N)$ counts precisely the primes $p$ for which $m$ is a product of two primes with
\[
    m^{1-1/\alpha}<r\le m^{1/2}.
\]
As $\alpha$ decreases, this interval widens.
A single remaining prime $p$ suffices to give a representation of $N$.
To obtain the same lower bound for $D_{\alpha-1}(N)$, we must leave at least $cN/(\log N)^2$ choices of $p$, where $c>0$ may depend on $\alpha$ but is independent of $N$.

Li and Liu~\cite{ll26} proved $\alpha_*\le1.9$ with a sieve weight depending on the least prime factor of $N-p$ and observed that the double sieve of Wu~\cite{w08} could lower the bound to $1.894$.
Zhang~\cite{rz26a} proved $\alpha_*\le1.8$ by combining a weighted sieve for $N-p$ with distribution estimates beyond level $1/2$ for the moduli arising in the sieve.
Chan~\cite{c26} restricted the two-prime and four-prime terms of Chen's weight in pairs and applied the double sieve~\cite{w08} to obtain $\alpha_*\le1.75$ and then $\alpha_*\le1.7482$.
Zhang~\cite{rz26b} also obtained $\alpha_*\le1.75$ by sharpening the upper bounds for the excluded products and for the switched sieve sums.

Wang, Zhu and Song~\cite{wzs26} proved $\alpha_*\le1.7460$ by adding $v^2$ to the sieve weight, where $v$ counts the prime factors of $N-p$ in $[N^{31/200},N^{25/128})$.
Zhu~\cite{z26a} used a mixed moment of Hecke eigenvalues to estimate the distribution of products of primes in arithmetic progressions and obtained $\alpha_*\le1.7331$.
In the second version, Zhu~\cite{z26} lowered the bound to $1.7085$ by grouping prime factors into twelve size ranges and assigning negative coefficients to triples of factors.
Guo, Li, Luo, Shen and Yan~\cite{gllsy26} applied Buchstab's identity twice to retain positive contributions from a fourth prime factor and obtained an explicit threshold for $\alpha=1.7000$.

For $\alpha=1.7000$, the restriction on $r$ is $r\le m^{7/17}$.
Lowering $\alpha$ to $5/3$ would require $r\le m^{2/5}$, or equivalently $q\ge m^{3/5}$.
Can we impose this stronger condition and still obtain $\gg N/(\log N)^2$ distinct choices of $p$?

\subsection{Our Result}

We state our result as follows.

\begin{theorem}[Informal version of Theorem~\ref{thm:goldbach_main}]\label{thm:goldbach_main_informal}
For every sufficiently large even integer $N$, there are $\gg N/(\log N)^2$ distinct primes $p$ for which
\[
    N=p+rq, \qquad r\le q^{\alpha-1},\qquad \alpha=1.6428,
\]
where $q$ is prime and $r$ is either $1$ or a prime.
\end{theorem}

\begin{table}[H]
\centering
\begin{tabular}{|l|l|l|l|}
\hline
Year & Authors & Reference & $\alpha\le$ \\
\hline
1966 & Chen & \cite{c66,c73} & $2$ \\
2026 & Li, Liu & \cite{ll26} & $1.9$ \\
2026 & Li, Liu & \cite{ll26} & $1.894$ \\
2026 & Zhang & \cite{rz26a} & $1.8$ \\
2026 & Chan & \cite{c26} & $1.75$ \\
2026 & Zhang & \cite{rz26b} & $1.75$ \\
2026 & Chan & \cite{c26} & $1.7482$ \\
2026 & Chan & \cite{c26} & $1.7482$ \\
2026 & Wang, Zhu, Song & \cite{wzs26} & $1.7460$ \\
2026 & Zhu & \cite{z26a} & $1.7331$ \\
2026 & Zhu & \cite{z26} & $1.7085$ \\
2026 & Guo, Li, Luo, Shen, Yan & \cite{gllsy26} & $1.7000$ \\
\hline
2026 & This work & Theorem~\ref{thm:goldbach_main_informal} & $1.6428$ \\
\hline
\end{tabular}
\caption{Unconditional upper bounds for $\alpha$ in $r\le q^{\alpha-1}$. Earlier decimal bounds are rounded upward to at most four places.}
\label{tab:goldbach_history}
\end{table}

\section{Preliminaries}\label{sec:preliminaries}

\begin{definition}[The counting function]\label{def:goldbach_count}
For an even integer $N$, let $D_b(N)$ count the distinct primes $p$ for which $N-p=rq$, where $q$ is prime, $r$ is either 1 or a prime, and $r\le q^b$.
Put
\[
 C_2:=\prod_{\ell>2}(1-1/(\ell-1)^2),\qquad
 C_N:=C_2\prod_{\substack{\ell\mid N\\\ell>2}}\frac{\ell-1}{\ell-2},
 \qquad H_N:=\frac{C_N N}{(\log N)^2},
\]
where both products run over primes. Define $E_1(t):=10^t$ and $E_{j+1}(t):=10^{E_j(t)}$.
\end{definition}

\subsection{The signed comparison}\label{subsec:signed_sieve_inputs}

\begin{definition}[Marked prime factors]\label{def:signed_marked_lists}
Set $a:=100/1149$. Write $x:=\log_N\ell$ for the size of a prime $\ell$. The intervals $I_i:=[e_i,e_{i+1})$ have endpoints
\[
\begin{aligned}
(e_0,\ldots,e_7)&:=(a,.105,.1195,.1345,.14275,.15175,.16675,.18375),\\
(e_8,\ldots,e_{12})&:=(25/128,.19825,.2015,.21975,.22975),\\
(e_{13},\ldots,e_{16})&:=(.24125,.25575,.26275,.2945).
\end{aligned}
\]
A mark specifies a prime divisor of $N-p$. For a nondecreasing list $J$ of interval indices, write $S_J$ for the sum over primes $p<N$ with squarefree $N-p>1$ and all prime factors of $N-p$ at least $N^a$, counting each subset of factors with list $J$ once. If $I_i$ contains $m_i$ factors and occurs $k_i$ times in $J$, the multiplicity is $\prod_i\binom{m_i}{k_i}$. Put $\sigma_J:=(-1)^{|J|}$ for lists of length one through four.
Densities are coefficients of $H_N$ with respect to $\prod_i \d x_i/x_i$ on the marked primes.
\end{definition}

\begin{lemma}[Exponent convention, {\cite[Proposition~$(1+a)$, (1.6)]{ll26}, \cite[Theorem~3.12]{gllsy26}}]\label{lem:goldbach_exponent}
The condition $r\le q^b$ in Definition~\ref{def:goldbach_count} corresponds to the exponent $\alpha:=1+b$. For every even $N\ge E_7(14000)$, one has $D_{.699998}(N)>(3439258/10^{12})H_N$.
\end{lemma}

\begin{lemma}[Signed comparison, {\cite[Sections~2.4 and 3.4, proof of Theorem~3.12]{gllsy26}}]\label{lem:signed_finite_transfer}
At $N\ge E_7(14000)$ the normalized weight $W'$ of Section~\ref{subsec:unchanged_signed_terms} is at most one on primes and semiprimes. It equals one on products of two primes of sizes at least $.2945$. Before the finite loss and the exclusion of semiprimes, the signed sum has lower coefficient $94.34639926988061/18$. The positive part on products of at least three primes and the additional deductions have respective upper coefficients $50.61008897929524/18$ and $1.14535255548448/18$.

The angular upper bound uses the complete-product upper sieve of \cite[Sections~2.3 and 3.3, Proposition~3.6 and proof of Lemma~3.9]{gllsy26}, with complete modulus at most $N^{.609}$. Its unit coefficients bound the coprime principal terms of the corresponding upper divisor sums, in units of $C_N/\log N$. The angular estimate is summed with nonnegative weights over the prescribed regions.

Positive signed terms use lower estimates and negative terms use upper estimates. Set $P:=180000000$. The coefficient of a fine count $S_J$ before expanding the three coarse counts is $\sigma_J n_J^0/P$, where $n_J^0$ is defined in Definition~\ref{def:signed_multipliers}. Put
\[
 X:=\{0,1,2\},\qquad Y:=\{3,4\},\qquad Z:=\{5,6\}.
\]
The three coarser counts of unordered pairs, one from each of the indicated groups and both from the same group in the middle case, have coefficients $c/P$ and use the lower estimates $p$ given by
\[
\begin{array}{c|r|c}
 & c & p\\ \hline
 XY&58387598&.66163932397034\\
 YY&43869536&.08877389422637\\
 YZ&27821561&.26885810022747
\end{array}
\]
The absolute sum of the original coefficients before division by 18 is at most $739.3281823$, charging both terms of a difference separately and including the subinterval deductions.

For the excluded semiprimes the upper coefficient per unit of angular mass on the complete product is $K:=6.633776680679$ in the region with both sizes between $.4$ and $.6$. In the normalization of the two-prime estimate the unadjusted coefficient is at most $6.634649736931880$ less the three savings
\[
 10^{-15}\cdot689989129550,\quad
 10^{-15}(880630758098-699451324537),\quad
 10^{-15}\cdot2551067488.
\]
The resulting $6.633776017301281$ is multiplied by $(1+10^{-99})/(1-10^{-7})$, increased by $3\cdot10^{-90}$, and rounded up at denominator $10^{12}$ to give $K$. For a rational angular cut with integer wall coefficients of absolute value at most $10^6$, the cut is imposed on the actual primes. For total absolute coefficient $A\le1000$ in the original normalization, the common error is bounded by
\[
 \epsilon(A):=21\cdot10^{-6}+3\cdot10^{-7}A/18
\]
under the subdivision limits of Section~\ref{subsec:excluded_pair_comparison}.
\end{lemma}

\subsection{Ordinary and switched estimates}\label{subsec:ordinary_switched_estimates}

\begin{definition}[Ordinary densities]\label{def:ordinary_numerators}
For a box of $j$ marks use decreasing sizes $x_1\ge\cdots\ge x_j$, with $l_i\le x_i\le h_i$. Write $m:=\sum l_i$, $M:=\sum h_i$, $s_0:=\sum x_i$ and $R:=\lambda-s_0$ for total level $\lambda$. Let $A_+(s):=1$ for $0<s\le3$ and $A_-(s):=0$ for $s\le2$. Put
\[
 F(s):=A_+(s)/s,\qquad f(s):=A_-(s)/s\ (s>2),\qquad f(s):=0\ (s\le2).
\]
Continue the numerators by $A_+'(s)=f(s-1)$ for $s>3$ and $A_-'(s)=F(s-1)$ for $s>2$.
\end{definition}

\begin{lemma}[Marked sieve, {\cite[Sections~2.3, 2.4, 3.3 and 3.4, Lemma~3.5, Proposition~3.6 and proof of Lemma~3.9]{gllsy26}, \cite[Theorem~1.2(ii)]{z26}}]\label{lem:signed_sieve_inputs}
For the fixed even integer $N$ of Lemma~\ref{lem:signed_finite_transfer}, suppose $M<1/2$. The classical level $.499999$ is available. For a nonempty set $I$ of positions put $l:=\sum_{i\in I}l_i$ and $h:=\sum_{i\in I}h_i$. One may use a level
\[
 \lambda\le\min\{(1+l)/2,121/128-3h/2,105/128-h,(32-34h)/39\}-10^{-5}
\]
provided both tests below hold throughout the box.
\[
 \sum_{i<k}h_i+2h_k<\lambda\quad(1\le k\le j),\qquad
 h+\sum_{\substack{i<k\\i\notin I}}h_i+2h_k<\lambda\quad(k\notin I).
\]
For $R>0$ and a cutoff $N^z$ on the remaining factors, the ordinary upper and lower densities are
\[
 U_R(z):=4F(R/z)/z,\qquad L_R(z):=4f(R/z)/z .
\]
Here $F$ is nonincreasing and $f$ is nondecreasing. For $R/z<2$ one can lower the upper cutoff to $R/2$, giving $4/R$, and use zero as the lower density.
The estimates are integrated over marked families. All choices of levels and cutoffs on a box precede the distribution estimate.
\end{lemma}

\begin{proof}[Verification of the level and normalization]
For a level above the classical one, write $b:=\sum_{i\in I}x_i$, $c:=\lambda+10^{-7}$, and $e:=10^{-5}-10^{-7}$. Then
\[
 c+e\le\min\{(1+b)/2,121/128-3b/2,105/128-b,(32-34b)/39\}.
\]
The first and third affine functions intersect at $b=41/192$, so $c+e\le233/384$. The selected primes fit within $c$ since the last full test bounds the total of all the prescribed sizes by $\lambda$.

Let $t$ denote the exponent of the medium variable, with $2\zeta\le t\le1/3+\zeta/2$ for the small separation parameter $0<\zeta<10^{-9}$ of the distribution estimate. Write $v:=t-\zeta$. Use three groups of modulus factors with capacities
\[
 (v,d,w):=\begin{cases}
 (v,b,c-v-b)&v\le c-b,\\
 (v,c-v,0)&v>c-b.
 \end{cases}
\]
In the first case put the selected primes in the middle group. Insert the other primes in order into the first and last groups. Just before insertion of a prime of size $x_k$, the remaining capacity of these two groups exceeds $2x_k$ by the complementary test. One group therefore has room. In the second case insert all primes into the first two groups, using the full test in the same way. Both constructions give $0\le d\le b$. When further unselected primes are appended, both new tests have the same left side, the previous total plus twice the next size. The construction thus persists on every admitted continuation.
In the exponent conditions for the three groups the diagonal expression is $2t+d+2w=2c-d+2\zeta$. With $d=b$ this is at most $1-2e+2\zeta$, and otherwise it is $c+v+2\zeta<233/384+1/3+2\zeta$. The regular and exceptional expressions satisfy
\[
\begin{aligned}
 7/64+t+v+5d+2w&=7/64+2c+3d+\zeta\\
 &\le2-2e+\zeta,\\
 23/64+t+v+4d+2w&=23/64+2c+2d+\zeta\\
 &\le2-2e+\zeta,\\
 (23t+16v+73d+39w)/16&=(39c+34d+23\zeta)/16\\
 &\le2-39e/16+23\zeta/16,
\end{aligned}
\]
where the equalities substitute $t=v+\zeta$ and $w=c-v-d$, and the inequalities use $d\le b$ and the second, third and fourth level bounds, respectively. Finally
\[
\begin{aligned}
 t+v&<2/3+\zeta,\qquad 2t+c<2/3+233/384+2\zeta,\\
 t+5v/2+3(d+w)&=3c+v/2+\zeta\\
 &\le1021/512-11/1536+\zeta,
\end{aligned}
\]
where the first line uses $v<1/3$ and the bound on $c$, the equality uses the total capacity, and the last step substitutes the same two bounds. In particular $v<t$, and the complete modulus exponent is below $.609$. These are the level checks for the distribution estimate. The one-step and two-step sieve comparisons below concern the normalized counts after this choice of level.

Write $B$ for the product of the marked primes, all odd, distinct and coprime to $N$. For $Q:=N^\lambda$ put
\[
 \Theta_Q(B):=\frac{4\,\mathrm{li}(N) C_{BN}}{\varphi(B)\log(Q/B)},\qquad
 \frac{C_{BN}}{C_N\varphi(B)}=\prod_{\ell\mid B}\frac{1}{\ell-2}.
\]
The identity follows prime by prime from the definition of $C_N$. For distinct new primes $p_j$ coprime to $BN$, write $u_j:=\log_N(p_j)/R$, $U:=\sum_j u_j<1$. Then
\[
 \frac{\Theta_Q(B\prod_j p_j)}{\Theta_Q(B)}
 =\frac{1}{1-U}\prod_j\frac{1}{p_j-2},\qquad
 \frac{1-s_0-RU}{R-RU}=\frac{(1-s_0)/R-U}{1-U}.
\]
The first identity separates the logarithm and the new prime factors. The second divides the remaining product size by the new residual level. In the integrated main term each reciprocal prime factor gives $\d u_j/u_j$, with the prime-sum error included in Lemma~\ref{lem:signed_finite_transfer}.
\end{proof}

\begin{definition}[Normalized corrections]\label{def:continuation_corrections}
Suppose a product of marked primes has size $s_0$ and residual exponent $R:=\lambda-s_0>0$. Set $\alpha_B:=(1-s_0)/R$. In a continuation use units of $R$ for the new prime sizes and $4/R$ for densities. The letter $q$ in a continuation denotes a real sieve parameter. For a cutoff of size $R/s$, an upper correction $H$ means an upper numerator $A_+(s)-H$. A lower correction $h$ means a lower numerator $A_-(s)+h$.
\end{definition}

\begin{lemma}[Continuation estimates, {\cite[Appendix~G, (159), (161)--(166), (168)--(173)]{c26}, \cite[Sections~3.2 and~3.4, (15), Proposition~3.6]{gllsy26}, \cite{w08}}]\label{lem:continuation_estimates}
At the threshold of Lemma~\ref{lem:signed_finite_transfer}, use an admitted marked family with $\alpha_B\ge2$ and the support and size bounds specified below. Ordinary children with new sizes $u_j$ of sum $U$ carry measure $\prod_j(\d u_j/u_j)/(1-U)$, retain the level, and have ratio $(\alpha_B-U)/(1-U)$. A single new size must satisfy $2u<1$. For two sizes $u<v$ the tests are $2v<1$ and $v+2u<1$.

A positive switched term with roughness cutoff $w$ has upper coefficient $K_0/4$ times the sum of the two masses
\[
 \int_{U+w\le\alpha_B}\frac{\omega((\alpha_B-U)/w)}{w}\prod_j\frac{\d u_j}{u_j},
 \qquad
 \int_{U=\alpha_B}\frac{1}{u_k}\prod_{j\ne k}\frac{\d u_j}{u_j},
\]
where both integrals are restricted to the prescribed region. The second eliminates the coordinate $u_k$ and accounts for the unit quotient. One may take $K_0:=6.635$ on the switched products with at least three exposed primes below and $K_5:=8.0001$ in place of $K_0$ on the exceptional two-prime region. Here $\omega$ is Buchstab's function, defined by $t\omega(t)=1$ on $[1,2]$ and $(t\omega(t))'=\omega(t-1)$ for $t>2$.

The one-step and two-step comparisons in Section~\ref{subsec:finite_comparisons} hold for these integrated estimates.
The $36$ two-step actions in~\cite[Appendix~I.6, Eq.~(190)]{c26} have divisor $d_\alpha=5$.
For each such $\alpha$, let $\mathbf t_\alpha$ be its parameter vector in the numerical supplement~\cite{c26b} and $s_\alpha$ its first coordinate.
The second coordinate $q$ corresponds to $s_0$ in~\cite[Eq.~(161)]{c26}. One may retain any earlier bound. Each new comparison reserves $10^{-6}$ in numerator units. The common error of Lemma~\ref{lem:signed_finite_transfer} is charged once.
\end{lemma}

\begin{proof}[Verification of the switched coefficient]
For marked primes coprime to $N$, the normalization uses
\[
 \frac N{\mathrm{li}(N)\log N}\le1,\qquad
 \frac{\varphi(B)C_N}{BC_{BN}}=\prod_{p\mid B}\frac{p-2}p\le1.
\]
Omitting primes dividing $N$ costs at most $\log N/\log 2$ summands, covered by the truncation allowance. Before the three further savings on pairs, the upper coefficient satisfies
\[
\begin{aligned}
 T&:=4984907939553+31487676681817+21645737492627\\
   &\qquad{}+7072537629586+699451324537,\\
 6.700540048-T/10^{15}&=6.634649736931880,\\
 6.634649736931880\frac{1+10^{-99}}{1-10^{-7}}+3\cdot10^{-90}&<6.634650400397<K_0.
\end{aligned}
\]
Here the five terms give the consecutive deductions at ranks three through seven in the common upper sieve. The last line includes its finite adjustment. Only the upper sieve on the modulus primes is used for this common bound. The prescribed product, including the previously marked factors, stays in the congruence. Thus the application is to the whole marked family on a fixed region, with the same modulus choices for every allowed product. On the exceptional region the classical coefficient $4/.499999$ is less than $K_5$.
\end{proof}

\subsection{The signed weight}\label{subsec:unchanged_signed_terms}

\begin{definition}[Fine lists]\label{def:fine_marked_lists}
Put $\mathcal J_1:=\{(i):0\le i\le15\}$, $\mathcal J_4:=\{(0,0,0,1)\}$ and $(m_0^*,\ldots,m_{13}^*):=(0,2,4,6,6,5,4,4,3,3,3,2,1,0)$. Set
\[
\begin{aligned}
 \mathcal J_2&:=\{(i,j):0\le i\le j\le14,\ i+2j\le28+\mathbf1_{j\ge12}\},\\
 \mathcal J_3&:=\{(i,j,h):0\le i\le j\le h\le13,\ i+j\le m_h^*\}\setminus\{(1,3,7),(0,3,10)\}.
\end{aligned}
\]
\end{definition}

\begin{definition}[Original multipliers]\label{def:original_multipliers}
Use the $190$ multipliers of~\cite{gllsy26b} in the signed sum of~\cite[Section~2.4]{gllsy26} before division by $18$ and expansion of the coarse pairs.
For $J$ in Definition~\ref{def:fine_marked_lists}, let $w_J$ multiply $\sigma_J S_J$ and $w_{2001}$ multiply the difference of rough counts in row $2001$.
For pairs of type $XY$, $YY$ or $YZ$ put $c_J:=c$ from Lemma~\ref{lem:signed_finite_transfer}, and put $c_J:=0$ otherwise.
\end{definition}

\begin{definition}[Fine coefficients]\label{def:signed_multipliers}
Put $\mathcal J:=\bigcup_{k=1}^4\mathcal J_k$ with $\mathcal J_k$ from Definition~\ref{def:fine_marked_lists}.
Order each $\mathcal J_k$ lexicographically by the reversed lists and let $\nu(J)$ be the position of $J$, starting at one.
For $J\in\mathcal J$ use Definition~\ref{def:original_multipliers} and set
\[
 n_J^0:=10^7w_J,\qquad n_J:=n_J^0+c_J,\qquad n_\circ:=10^7w_{2001}=53207547.
\]
\end{definition}

\begin{definition}[Weight and deductions]\label{def:signed_weight}
Identify all sizes at least $.2945$ with label 16. For a squarefree rough complement let $m_i$ count its prime factors of label $i$, and let $k_i$ be the multiplicity of $i$ in $J$. Put
\[
 M_J:=\prod_i\binom{m_i}{k_i},\qquad
 W:=1-\frac{n_\circ}P\mathbf1_{m_0>0}
       +\frac1P\sum_{J\in\mathcal J}\sigma_Jn_JM_J.
\]
The indicator represents a single difference of rough counts even when several factors have label zero.
For $i=0,\ldots,19$ set
\[
 u_{-1}:=.26275,\qquad
 u_i:=\frac{\lfloor L(.26275+(17+i)\cdot.03175/64)\rfloor}{L},
 \qquad L:=1838400000.
\]
A factor of size in $[u_{i-1},u_i)$ costs $d_i/P$, where
\[
 d_i:=\begin{cases}
 15849056&i=0,\\
 10188679&1\le i\le4,\\
 7924528&5\le i\le18,\\
 0&i=19.
 \end{cases}
\]
There is no deduction elsewhere. Write $m_i'$ for these counts and $W':=W-\sum_i d_i m_i'/P$.
\end{definition}

\begin{definition}[Retained counts and the signed sum]\label{def:retained_estimates}
For $A\subseteq\{1,\dots,|\mathcal J_k|\}$ put $J_k(A):=\{J\in\mathcal J_k:\nu(J)\in A\}$. Define the two sets of counts retained at their original estimates by
\[
\begin{aligned}
 \mathcal P&:=J_2(\{36,43,44,45\}),\\
 \mathcal A&:=\{1,12,21,22,34,46,48,50,51,57,59,60,61\}\\
 &\qquad{}\cup\{65,66,67,71,72,73,76,77,78,79,82,83\},\\
 \mathcal E_{\rm f}&:=\{(15)\}\cup\mathcal P\cup J_3(\mathcal A),\\
 \mathcal E_\infty&:=\{(15)\}\cup J_2(\{40,45,55,63,64,71\})\cup J_3(\{64,66\}).
\end{aligned}
\]
Put $\mathcal E:=\mathcal E_{\rm f}\cup\mathcal E_\infty$. For a vector $d=(d_J)_{J\in\mathcal J}$ of signed estimates in units of $10^{-15}$, define
\[
\begin{aligned}
 B_0&:=18R_a+\frac{n_\circ}{10^7}(R_{.105}-R_a),\\
 L_k(d)&:=\sum_{J\in\mathcal J_k}n_J d_J,\qquad
 \mathcal S(d):=B_0+10^{-22}\sum_{k=1}^4 L_k(d),
\end{aligned}
\]
where $R_a,R_{.105}$ are the rough coefficients in Lemma~\ref{lem:unchanged_signed_inputs}.
\end{definition}

\begin{lemma}[Original estimates]\label{lem:unchanged_signed_inputs}
For $z\in\{a,.105\}$, $J\in\mathcal E$ and $0\le i\le19$, the rough count at $z$, $\sigma_J S_J$ and $-m_i'$ have lower coefficients $R_z$, $t_J/10^{15}$ and $-v_i/10^{14}$ before the common error.
\end{lemma}
\begin{proof}
Let $\Phi$ be the signed sum minus the subinterval cost in~\cite[Sections~2.4 and~3.4, proof of Theorem~3.12]{gllsy26}, in the units of Lemma~\ref{lem:signed_finite_transfer} before division by $18$.
Keep the individual estimates of~\cite{gllsy26b} fixed and treat the $190$ row multipliers and $20$ subinterval deductions as independent variables.
Let $x_{2001}$, $x_J$ and $y_i$ multiply row $2001$, $\sigma_J S_J$ and $-m_i'$.
Before expansion of the coarse rows, $18W'$ in Definition~\ref{def:signed_weight} assigns them the values $n_\circ/10^7$, $n_J^0/10^7$ and $d_i/10^7$, respectively.

For a monomial $M$, let $[M]\Phi$ denote its coefficient in the affine polynomial $\Phi$. Set
\[
\begin{aligned}
 R_a&:=\frac{[1]\Phi}{18}, & R_{.105}&:=R_a+[x_{2001}]\Phi,\\
 t_J&:=10^{15}[x_J]\Phi, & v_i&:=-10^{14}[y_i]\Phi.
\end{aligned}
\]
Excluding label $0$ raises the roughness cutoff from $a$ to $.105$.
Thus row $2001$ changes the initial contribution $18R_a$ to $(18-x_{2001})R_a+x_{2001}R_{.105}$, with both multipliers nonnegative.
Comparing the constant and linear terms gives the first line.
The coefficient of $x_J$ includes the sign $\sigma_J$, and that of $y_i$ is the negative of the upper estimate for $m_i'$.
The exact fractions give $\sigma_Jt_J,v_i\in\mathbb Z_{>0}$.
\end{proof}

\begin{lemma}\label{lem:weight_cap_check}
On primes and semiprimes $W'\le1$, with equality when every label is 16. Before expansion the coefficient norm is at most $739.3281823$ in the original normalization.
\end{lemma}
\begin{proof}
Use zero for missing labels or pairs. On a single label $i$ the numerator $PW$ is $P-n_i-n_\circ\mathbf 1_{i=0}$. For $0\le i\le j\le16$ it is
\[
 P-n_i-n_j+n_{(i,j)}-n_\circ\mathbf 1_{i=0}.
\]
Here $n_i$ denotes $n_{(i)}$. Among the 17 single labels the minimum is $31698113$. Among the 153 pairs it is $-14716981$. Both maxima equal $P$, attained only by label 16 and by the pair $(16,16)$, respectively. The deductions are nonnegative and vanish on label 16.

The sums of $n_J$ over $\mathcal J_1,\ldots,\mathcal J_4$ are respectively
\[
 1521132075,\quad3541132071,\quad2340613208,\quad30150000.
\]
Adding $n_\circ$ and removing the extra copies of the three coarse terms gives
\[
 \sum_{J\in\mathcal J}n_J+n_\circ-5\cdot58387598-2\cdot43869536-3\cdot27821561=7023093156,
\]
where $XY,YY,YZ$ split into six, three and four pairs, respectively. Charging the two counts for $\circ$ separately and allowing the largest deduction on each interval gives
\[
 (7023093156+53207547+20\cdot15849056)/10^7=739.3281823.
\]
\end{proof}

\subsection{Evaluation of the signed coefficient}\label{subsec:original_signed_coefficient}

\begin{lemma}\label{lem:signed_linear_sum}
After expanding the three coarse terms, signed lower estimates $d_J/10^{15}$ on the complete fine counts give the lower coefficient $\mathcal S(d)$ for $18W$ before the common error. The deductions for $18W'$ cost at most $1.14535255548448$. The original comparison of Lemma~\ref{lem:signed_finite_transfer} gives the lower coefficient $S_0:=94.34639926988061$ for $18W$.
\end{lemma}

\begin{proof}
For disjoint labels the product of the two multiplicity sums expands by distributivity. Within $Y$ we have
\[
 \binom{m_3+m_4}{2}=\binom{m_3}{2}+m_3m_4+\binom{m_4}{2}.
\]
The expansion is pointwise, so the positive part and the deductions are unchanged. The first two terms of $18W$ combine into the two rough counts with coefficients $18-n_\circ/10^7$ and $n_\circ/10^7$. Both are nonnegative. Lemma~\ref{lem:unchanged_signed_inputs} therefore gives
\[
 B_0=\frac{154334594524376326101658863}{7\cdot10^{23}}.
\]
Each other term contributes $n_Jd_J/10^{22}$, since $P=18\cdot10^7$. For the deductions,
\[
\begin{aligned}
 \sum_{i=0}^{19} d_i v_i
 &=15849056v_0+10188679\sum_{i=1}^4 v_i+7924528\sum_{i=5}^{18}v_i\\
 &=1145352555484476613653<1.14535255548448\cdot10^{21},
\end{aligned}
\]
where the first step groups the equal costs from Definition~\ref{def:signed_weight}, the second substitutes the coefficients of Lemma~\ref{lem:unchanged_signed_inputs}, and the inequality follows by integer comparison. Here $d_i$ denotes the deduction numerator, distinct from the fine estimates $d_J$.
\end{proof}

\subsection{The contribution of products with at least three factors}\label{subsec:positive_weight_patterns}

\begin{definition}[Ordered angular cells]\label{def:angular_cells}
Subdivide label 16 by setting
\[
 (e_{17},\ldots,e_{25}):=(.315,.33,.345,.36,.375,.39,.4,.41175,1).
\]
Use the original value of $W$ on each subdivision, identifying each of the labels 16 through 24 with 16 when evaluating it. The angular integral for a nondecreasing label list $L=(i_1,\ldots,i_k)$ uses the measure
\[
 \d\mu_L:=\frac{\d x_1\cdots \d x_{k-1}}{x_1\cdots x_k},\qquad
 x_k:=1-\sum_{j<k}x_j,
\]
restricted to $e_{i_j}\le x_j<e_{i_j+1}$ and $x_1\le\cdots\le x_k$. Ordering within a repeated interval accounts for identical labels. Only $3\le k\le11$ occur since $12a>1$. The fixed finite estimate already accounts for the passage to this plane, including any faces and the truncation of small products.
Put $w_L:=PW(L)$ before the deductions, $[x]_+:=\max(x,0)$, and let $d(x)$ equal the deduction numerator at $x$, zero off the specified subintervals.
\end{definition}

\begin{lemma}\label{lem:angular_support}
Of the 32044 cells of positive measure with at least three factors, exactly 15629 have $w_L>0$. All of these have length at most seven, and 983 contain label 15. On each cell with $r>0$ occurrences of label 15,
\[
 [w_L-\sum_{j:i_j=15}d(x_j)]_+
 \le [w_L]_+-\frac1r\sum_{j:i_j=15}\min\{[w_L]_+,r d(x_j)\}.
\]
\end{lemma}

\begin{proof}
For a multiplicity vector $m$, the possible interior totals fill the open interval between the sums of the lower and upper endpoints. Sorting positions in each band preserves the total. Thus the vectors of length $k$ to be counted are precisely
\[
 \mathcal M_k:=\{m\in\mathbb Z_{\ge0}^{25}:\sum_i m_i=k,\quad
 \sum_i m_i e_i<1<\sum_i m_i e_{i+1}\}.
\]
With $D:=1838400000$, these are the monomials $u^m X^sY^t$ with $s<D<t$ in
\[
 [z^k]\prod_{i=0}^{24}(1-zu_iX^{De_i}Y^{De_{i+1}})^{-1}.
\]
Here the $u_i$ are formal variables. Truncation at degree 11 in $z$ and deletion of terms with $s\ge D$ preserve all required coefficients. Summing $1$, $\mathbf1_{w_L>0}$ and $\mathbf1_{w_L>0}\mathbf1_{m_{15}>0}$ over $\mathcal M_k$ gives respectively
\[
\begin{aligned}
 (a_k)_{k=3}^{11}&=(324,2441,7915,10922,7274,2553,543,68,4),\\
 (b_k)_{k=3}^{7}&=(243,172,1547,9436,4231),\\
 (c_k)_{k=3}^{7}&=(33,11,0,937,2),
\end{aligned}
\]
with $b_k=c_k=0$ for $8\le k\le11$. These sums use Definition~\ref{def:signed_weight} with the multiplicities of labels 16 through 24 combined. The argument of the positive part on the left is the mean of $w_L-rd(x_j)$ over the $r$ positions. Convexity and $[w_L-rd]_+=[w_L]_+-\min\{[w_L]_+,rd\}$ give the inequality. For a single representative position one removes the ordering on the $r$ positions and divides by $r!$, since their measure is symmetric.
\end{proof}

\begin{lemma}[Prime number theorem and Mertens bound, {\cite[Theorem~6.9]{d10}, \cite[Theorem~1.1, (9)]{ll26a}}]\label{lem:prime_number_theorem_and_mertens_bound}
For every fixed $A>0$, as $y\to\infty$,
\[
 \pi(y)\sim y/\log y,\qquad \sum_{n\le y}\mu(n)\ll_A y/(\log y)^A,
\]
where $\mu$ is the M\"obius function.
\end{lemma}

\begin{lemma}\label{lem:angular_sieve_floor}
Put $\beta:=609/1000$. For each $X$ let $\xi_d$ be supported on odd squarefree $d\le X^\beta$, with $|\xi_d|\le C_0\tau(d)^B$ for fixed $C_0,B\ge0$, where $\tau$ counts divisors. Suppose $\sum_{d\mid m}\xi_d\ge0$ for every odd $m$, with value at least one on primes above $X^\beta$. Then
\[
 \liminf_{X\to\infty}\frac{\log X}{C_2}\sum_d\frac{\xi_d}{\varphi(d)}\ge \frac4\beta.
\]
\end{lemma}
\begin{proof}
Write $\lambda_0(n):=(-1)^{\Omega(n)}$, with prime factors counted with multiplicity. We first record that $\sum_{n\le y}\lambda_0(n)\ll_A y/(\log y)^A$. Indeed $\lambda_0(n)=\sum_{r^2\mid n}\mu(n/r^2)$, as is seen at prime powers. Use Lemma~\ref{lem:prime_number_theorem_and_mertens_bound} for $r\le y^{1/4}$ and bound the rest by $\sum_{r>y^{1/4}}y/r^2$. The same estimate holds over odd integers by subtracting the even terms and using $\lambda_0(2n)=-\lambda_0(n)$.

On odd integers put
\[
 w(n):=\prod_{p\mid n}\frac{p-1}{p-2},\qquad
 h_d(e):=\mathbf 1_{(e,2d)=1}\mu^2(e)\prod_{p\mid e,\ p>2}\frac1{p-2}.
\]
For odd $d,n$, $w(dn)=w(d)\sum_{e\mid n}h_d(e)$. Uniformly in $d$,
\[
 \sum_e h_d(e)e^{-1/2}\le \prod_{p>2}(1+1/((p-2)\sqrt p))<\infty.
\]
Fix $\eta>0$, put $Y:=X^{\beta+\eta}$ and $Z:=Y/d$. For each $d$ in the support we have
\[
\begin{aligned}
 \sum_{\substack{m\le Y,\ 2\nmid m\\d\mid m}}w(m)(1-\lambda_0(m))
 &=w(d)\sum_{e\le Z} h_d(e)\sum_{\substack{n\le Z/e\\2\nmid n}}(1-\lambda_0(de)\lambda_0(n))\\
 &=\frac{w(d)Z}{2}\sum_e\frac{h_d(e)}e+O_{A,\eta}(w(d)Z/(\log X)^A)\\
 &=\frac{Y}{2C_2\varphi(d)}+O_{A,\eta}(w(d)Z/(\log X)^A),
\end{aligned}
\]
where the first step expands $w$ and uses complete multiplicativity of $\lambda_0$, the second counts odd integers and applies the preceding cancellation for $e\le\sqrt Z$, and the third evaluates the Euler product. In the second step $Z\ge X^\eta$, the counting errors are $O(\sqrt Z)$ before multiplication by $w(d)$, and the tails for $e>\sqrt Z$ are $O(Z^{3/4})$ by the convergent product. In the third step the full product is $1/C_2$ and at $p\mid d$ the local ratio is
\[
 \frac{p-1}{p(p-2)}(1+1/(p(p-2)))^{-1}=\frac1{p-1}.
\]
Choose an integer $b\ge2^{B+1}$. The sum of $|\xi_d|w(d)/d$ is bounded by $C_0(1+\log X)^b$, since on squarefree integers $b^{\Omega(d)}$ counts ordered factorizations into $b$ positive factors. Take $A>b+2$. Multiply the preceding estimate by $\xi_d$ and sum. Every summand after grouping by $m$ is nonnegative and each prime in $(X^\beta,Y]$ contributes at least two. Consequently
\[
 \frac{Y}{2C_2}\sum_d\frac{\xi_d}{\varphi(d)}+o(Y/\log X)
 \ge 2(\pi(Y)-\pi(X^\beta))\sim\frac{2Y}{(\beta+\eta)\log X},
\]
where the asymptotic follows from Lemma~\ref{lem:prime_number_theorem_and_mertens_bound}. Divide by $Y/(2\log X)$, take the lower limit and let $\eta$ decrease to zero.
\end{proof}

\begin{lemma}\label{lem:angular_unit_bound}
Each unit upper coefficient of the complete-product angular sieve in Lemma~\ref{lem:signed_finite_transfer} is at least $4000/609$.
\end{lemma}

\begin{proof}
In the complete-product upper sieve of Lemma~\ref{lem:signed_finite_transfer}, the angular variables describe the factors of the product and the sieve majorizes the prime complementary to it. Fix an angular region and the choice of upper sieve there. At scale $X$ its divisor coefficients are supported on squarefree moduli at most $X^{.609}$. The ordinary direct levels also satisfy this bound, since $233/384<.609$. The ordered expansion uses distinct decreasing primes. Each squarefree divisor has a unique decreasing order, and the finite choices of branches give a fixed divisor-power bound. The expansion is an upper weight on integers, since stopping at an omitted negative term adds a nonnegative sifted indicator. Ordinary upper and lower continuations are used with their respective signs. Thus the weight is nonnegative and covers each prime larger than the modulus bound. Averaging admissible choices preserves these properties.

The numerical upper coefficient of such a fixed choice bounds its principal term uniformly in the scale. To test this coefficient alone, take the auxiliary scales $X=2^j$. The normalizing factor is then $C_2/\log X$, and only odd moduli occur. The coprime principal term is $\sum_d\xi_d/\varphi(d)$. Omitting moduli sharing a prime with the complete product changes it by $o(1/\log X)$. Indeed there are at most eleven such primes, each at least $X^a$, and the absolute contribution for a fixed prime $p$ is $O((1+\log X)^b/(p-1))$ by the same factorization bound, increasing $b$ if necessary. Thus Lemma~\ref{lem:angular_sieve_floor} gives a floor of $4000/609$ for each unit upper coefficient, including after upward rounding. A minimum over complete choices preserves the floor. This argument tests a scale-independent numerical coefficient. The estimate for the given even integer $N$ still uses the finite error in Lemma~\ref{lem:signed_finite_transfer}.
\end{proof}

\begin{lemma}\label{lem:angular_mass_enclosures}
For $3\le k\le7$ put $A_k:=\sum_{|L|=k}([w_L]_+/10^7)\int \d\mu_L$, with the sum over the lists counted above. Then
\[
 q_k\le10^{17}A_k\le q_k+1,
\]
where
\[
\begin{aligned}
(q_3,q_4)&:=(765764958290788008,365313373663173),\\
(q_5,q_6,q_7)&:=(8440882603277149,7083390376810581,440443722885479).
\end{aligned}
\]
\end{lemma}
\begin{proof}
For a list $z=(z_1,\ldots,z_r)$ of lower endpoints at least $a$, put $Z:=\sum_j z_j$. For $t\ge Z$ define
\[
 P_z(t):=\int_{x_j\ge z_j\ (1\le j\le r)}
 \frac{\d x_1\cdots \d x_{r-1}}{x_1\cdots x_r},\qquad x_r:=t-\sum_{j<r}x_j.
\]
For $t<Z$ set $P_z(t):=0$. A singleton gives $1/t$ for $t\ge Z$. For $r\ge2$ the value at $Z$ is zero. If $m_i$ denotes the multiplicity of $i$ in $L$, then
\[
 \int \d\mu_L=\frac{1}{\prod_i m_i!}
 \sum_{\eta\in\{0,1\}^k}(-1)^{\sum_j\eta_j}P_{z(\eta)}(1),
 \qquad z(\eta)_j:=e_{i_j+\eta_j}.
\]
Indeed, inclusion-exclusion imposes all upper endpoints. Permuting the positions of each repeated label preserves the measure and partitions the unordered region into equal parts up to null sets.

Write $z^{(i)}$ for the list with position $i$ deleted. For $r\ge2$ and $t\ge Z$,
\[
 tP_z(t)=\sum_{i=1}^r\int_{Z-z_i}^{t-z_i}P_{z^{(i)}}(s)\,\d s.
\]
To see this, multiply the integrand by $\sum_i x_i$. In term $i$, cancel $x_i$ and eliminate that coordinate. This change of eliminated coordinate has absolute determinant one. Group the remaining coordinates by their sum $s$.

Put $y:=(t-Z)/(a+t-Z)$, so $t=Z+ay/(1-y)$. Define
\[
 F_z(y):=tP_z(t),\qquad U_z(y):=\frac{aF_z(y)}{Z-(Z-a)y}.
\]
Differentiating the integral for $tP_z(t)$ gives $(1-y)F'_z(y)=\sum_i U_{z^{(i)}}(y)$. Here $\d t/\d y=a/(1-y)^2$ and the excess $(t-z_i)-(Z-z_i)$ remains $t-Z$. Write $f_{z,n}$ and $u_{z,n}$ for the coefficients of $y^n$ in $F_z$ and $U_z$. Start with $F_z=1$ for singletons. For longer lists use
\[
 f_{z,0}:=0,\qquad f_{z,n}:=\frac1n\sum_{i=1}^r\sum_{j=0}^{n-1}u_{z^{(i)},j}\quad(n\ge1).
\]
For every list use
\[
 u_{z,-1}:=0,\qquad u_{z,n}:=\frac{af_{z,n}+(Z-a)u_{z,n-1}}{Z}\quad(n\ge0).
\]
These coefficients are between zero and $r!$. Indeed, the first recurrence sums $rn$ entries bounded by $(r-1)!$ and divides by $n$. The second takes a convex combination. This induction also proves convergence for $|y|<1$, where the series satisfy the differential identity and the stated initial values. At $t=1$, for $3\le r\le7$ and $Z<1$, we have $y\le(1-3a)/(1-2a)<9/10$. The error after degree 700 is at most
\[
 7!\frac{(9/10)^{701}}{1-9/10}<10^{-23}.
\]

For a sorted endpoint list $z$ of length $k$ with $Z<1$, put
\[
 c_z:=\sum_{L,\eta:\,\operatorname{sort}(z(\eta))=z}
 \frac{(-1)^{\sum_j\eta_j}[w_L]_+}{10^7\prod_i m_i!},\qquad A_k=\sum_z c_zP_z(1).
\]
In the two recurrences retain each deletion with its multiplicity. Round each result outwards to multiples of $10^{-23}$. With $y:=(1-Z)/(a+1-Z)$, put $B_{701}:=0$ and take $B_n:=f_{z,n}+yB_{n+1}$ for $700\ge n\ge0$, using the same outward rounding. Then $P_z(1)$ lies in $B_0+[0,10^{-23}]$. Sum with the exact multipliers $c_z$, reversing the endpoints when $c_z<0$. The floor of the lower endpoint and ceiling of the upper endpoint after multiplication by $10^{17}$ are $q_k$ and $q_k+1$.

As individual checks, apply the same calculation to $J_1,J_2,J_3$ in Lemma~\ref{lem:zero_four_patterns}. In the order of those patterns, omit the weight, leave the two positions of label 15 unordered and divide by two. For the full region the upper ceilings at scale $10^{18}$ are
\[
 (474103408102987,11368116564526,54082919872366).
\]
Replace the upper endpoint of just one of the two positions by $u_{18}=514960256/1838400000$ before inclusion-exclusion. The lower floors at the same scale are
\[
 (442906325841579,11368116564525,54082919872365).
\]
The change concerns just one named position. None of these six numbers is subtracted from the aggregate bound.
\end{proof}

\subsection{Distribution estimates for fixed regions}\label{subsec:asymptotic_distribution}

\begin{lemma}[Fixed regions, {\cite[Theorem~1.2(ii), Lemmas~8.4 and~8.7, Propositions~A.5 and~A.8, Appendices~A.11 and~A.14]{z26}, \cite[Sections~3.2--3.4]{gllsy26}}]\label{lem:fixed_regions_distribution}
For a fixed finite collection of marked regions with prime exponents bounded away from zero, use the following estimates as the even integer $N$ tends to infinity.

In the signed linear sieve the progression errors on each fixed region are $o(H_N)$ with fixed positive margins in the distribution conditions. For the enhanced choice one needs the three groups and inequalities of Section~\ref{subsec:ordinary_switched_estimates}, total level below $2/3$, and exponent below $1/2$ for products with at most two large modulus primes. The marked product is part of the modulus. The other modulus primes satisfy the odd prefix cube tests for the upper sieve and the even prefix cube tests for the lower sieve. A cube test requires the preceding sum plus three times the next exponent to be less than the total level. The ordinary numerators and the continuation estimates of Lemmas~\ref{lem:signed_sieve_inputs} and~\ref{lem:continuation_estimates} use the residual level after all marks. The normalized linear sieve functions have common limit $e^{-\gamma}/2$, where $\gamma$ denotes Euler's constant.

For positive complete products with a fixed number of prime factors the angular upper estimate has coefficient at most $6.633835$ in the regions used here. For a remaining rough quotient with cutoff $N^w$, marked exponent sum $m$ and $m+2w<1$, its unsifted density in units of $N/\log N$ is $\omega((1-m)/w)/w$ against the marked reciprocal measure. The integrated prime-complement upper bound multiplies this density by the angular coefficient in units of $H_N$, with error $o(H_N)$.
\end{lemma}

\subsection{Products in arithmetic progressions}\label{subsec:medium_distribution_inputs}

\begin{definition}[Three modulus factors]\label{def:medium_sequences}
In the distribution estimates let $x:=UV$, $U:=x^n$, $(Q,S,R):=(x^q,x^s,x^\rho)$, $T:=q+s+\rho$, with all lengths at least one. Let $c_0x\le N\le x^{1+\kappa}$ for fixed $c_0>0$. Take $|\alpha_u|\le1$ supported on a subinterval of $[U,2U]$, with each prime divisor of $u$ larger than $x^{1/(\log\log x)^3}$. For every $A>0$, $k,d\ge1$ and $(b,d)=1$ require
\[
 \lvert\sum_{\substack{u\equiv b\bmod d\\ (u,k)=1}}\alpha_u
 -\frac1{\varphi(d)}\sum_{(u,kd)=1}\alpha_u\rvert
 \le C_A U\tau(k)^{C_0}(\log x)^{-A},
\]
where $C_0$ is fixed. Take $\beta$ supported on $[V,2V]$ with $|\beta_v|\le\tau(v)^{B_0}$ for fixed $B_0\ge0$. Set $Q_1:=Q$, $Q_2:=S$, $Q_3:=R$. Each $\gamma_i$ is a separate coefficient of modulus at most one on $[Q_i,2Q_i]$, supported on integers coprime to $N$. For $Q_i=1$ one may take only $q_i=1$. With $b:=q_1q_2q_3$ put
\[
 \mathfrak D:=\sum_{q_1,q_2,q_3}\prod_{i=1}^3\gamma_i(q_i)
 \sum_{u,v}\alpha_u\beta_v
 (\mathbf1_{uv\equiv N\bmod b}-\mathbf1_{(uv,b)=1}/\varphi(b)).
\]
For quantities of at most polynomial size write $A\preceq B$ if $A\ll_\epsilon x^{O(\epsilon)} B$, with the exponent constant independent of $\epsilon$. Let $e(t):=\exp(2\pi it)$.
\end{definition}

\begin{lemma}[Three-factor distribution, {\cite[Theorem~1.2(ii), (1.7)--(1.9)]{z26}}]\label{lem:medium_moduli}
Use Definition~\ref{def:medium_sequences}. For $0<\sigma<1/100$, $0\le\kappa\le\sigma/100$, assume
\[
\begin{aligned}
 \sigma<n<1/2-4\sigma,\quad q&<n-\sigma,\quad T<7/10-13\sigma/2,\\
 n+q&<1-9\sigma,\qquad 2n+T<17/10-29\sigma/2,\\
 n+5q/2+3(s+\rho)&<1021/512-147\sigma/8.
\end{aligned}
\]
If
\[
 U^2SR^2<x^{1-8\sigma},\qquad
 UQR^2\max\{N^{7/64}S^5,N^{23/64}S^4\}<x^{2-15\sigma},
\]
then $\mathfrak D\ll_A x(\log x)^{-A}$ for every fixed $A>0$.
\end{lemma}

\begin{lemma}[Two nonzero frequency sums, {\cite[Appendices~A.7--A.9, (A.6), B.2 and B.6]{z26}, \cite[(68), (77)]{c26}}]\label{lem:dispersion_reduction}
In Lemma~\ref{lem:medium_moduli} retain the conditions on $n,q,T,n+q,2n+T$ and $U^2SR^2<x^{1-8\sigma}$. For fixed smooth divisors of size $x^{o(1)}$ and fixed dyadic rough lengths, the discrepancy satisfies
\[
 |\mathfrak D|\ll_A x(\log x)^{-A}
 +V\sqrt Q\,x^{o(1)}\sup (|E_1|^{1/2}+|E_2|^{1/2}).
\]
The supremum runs over the resulting blocks. The first sum, from a progression and a coprime mean, has nonzero frequencies of size at most $QSRx^{o(1)}/V$. The second comes from two progressions with a common first modulus. Its nonzero frequencies have size at most $QR^2S^2 x^{o(1)}/V$. Tails cost $O_A(x^{-A})$ for every $A>0$. The last linear condition of Lemma~\ref{lem:medium_moduli} is sufficient for the first sum alone. The bound involving the maximum in that lemma gives $E_2\ll x^{-\eta}U^2/Q$ for some $\eta>0$, independently of that linear condition. The small conductors are covered by the progression hypothesis on $\alpha$.
\end{lemma}

\begin{lemma}[Positive square, {\cite[Appendix~A.4, (77)--(78), (80), (83)--(86), (89)]{c26}, \cite[Appendices~A.9 and B.2]{z26}}]\label{lem:positive_square_input}
Fix a smooth divisor $d_0=x^{o(1)}$ in the second sum of Lemma~\ref{lem:dispersion_reduction}. Factor each rough product as $w_i=r_i s_i$, using the actual dyadic lengths $r_i\asymp R$ and $s_i\asymp S$. For $q'\asymp Q$ the distinct variables $n_1,n_2\asymp U$ satisfy $n_1\equiv n_2\bmod d_0q'$. Set $j:=(n_1-n_2)/(d_0q')$. Reciprocity gives the oscillating factors
\[
 e(Njh\overline{n_2r_1s_1}/(n_1r_2s_2))\,
 e(Nh/(q'd_0w_1w_2n_1)).
\]
A bar denotes modular inversion. For the smooth cutoff $\psi_0$ on the complementary variable the remaining Fourier factor is $\widehat\psi_0(hV/(q'd_0w_1w_2))$.

After separating the smooth factors, retain $r_i s_i\le B_i$, the modular coprimalities and the congruence until Cauchy's inequality. Each separated sum with a common weight $|\omega_h|\le1$ is bounded by $x^{o(1)}U\mathcal W^{1/2}/(QRS^{3/2})$, uniformly in the resulting coefficients, with
\[
 \mathcal W:=\sum_{\substack{b\asymp UR,\ c\asymp URS\\ (b,c)=1}}
 \sum_{0<|j|\le 2U/Q}
 \lvert\sum_{\substack{v\asymp S\\ (v,Nc)=1}}\lambda_v
 \sum_h\omega_h e(Njh\overline{bv}/c)\rvert^2.
\]
Here $b=n_2r_1$, $c=n_1r_2s_2$, and $|\lambda_v|\le1$ is supported on the original second group. The product cutoff in $s_1$ has a Fourier expansion of logarithmic norm. At a fixed Fourier frequency the dependence on $r_1$ is a separate bounded scalar. The outer congruence may be dropped in the nonnegative square.
\end{lemma}

\begin{lemma}[Grouping prime factors, {\cite[(A.1), Lemmas~A.1 and A.2, (A.3)--(A.4)]{z26}}]\label{lem:modulus_slot_normalization}
For a fixed family of prime positions with prescribed intervals and exponents $t_1\ge\cdots\ge t_k$, the full and complementary packing tests at level $\lambda$ are
\[
 \sum_{i<j}t_i+2t_j\le\lambda,\qquad
 \sum_{i\in I}t_i+\sum_{\substack{i<j\\i\notin I}}t_i+2t_j\le\lambda\quad(j\notin I),
\]
with the first imposed for every $j$. These tests allow assignment on whole endpoint boxes when the corresponding two remaining capacities have the indicated total.

Let $P_J$ count labelled factorizations for a set of positions $J$, and $M_J$ be the product of the factorials of equal-interval multiplicities. For a partition into three groups $J_i$, put $\gamma_i:=P_{J_i}/M_{J_i}$. Then $|\gamma_i|\le1$ and
\[
 \frac{P_J}{M_J}=\frac{\prod_i M_{J_i}}{M_J}\,\gamma_1*\gamma_2*\gamma_3.
\]
For distinguishable marks the outside denominator is the corresponding product for the sorted residual positions. For rough primes at least $N^{\eta_0}$, $\eta_0>0$, and modulus support at most $D_*\le N^{\theta_*}$, $\theta_*<1$, omitting terms with a repeated rough prime in the discrepancy costs at most $(N+D_*)N^{-\eta_0+o(1)}$ for fixed divisor-bounded multiplicities. A squarefree small-prime coefficient can be attached to the third group.
\end{lemma}

\begin{lemma}[Medium terms, {\cite[Lemma~A.3, Proposition~A.5 and Lemma~A.7]{z26}}]\label{lem:medium_product_reduction}
Consider a fixed finite family of upper, lower or marked sieve coefficients on moduli coprime to $N$. The test weights are smooth geometric weights for products of a bounded number of primes with
\[
 p_i\gg N^{a_*},\qquad a_*>0,\qquad \prod_i p_i\ll N.
\]
They impose no further arithmetic restrictions. Their mixed Euler derivatives on dyadic boxes are bounded by fixed powers of $\log N$. For sufficiently small fixed $\zeta>0$ the medium range is $x^{2\zeta}\le U\le x^{1/3+\zeta/2}$. The normalization in Lemma~\ref{lem:modulus_slot_normalization} gives the sequences of Definition~\ref{def:medium_sequences}. The local scale, endpoint enlargements and additional small primes can change the exponents by arbitrarily little relative to the fixed margins.

An estimate $\mathfrak D\ll_A x(\log x)^{-A}$ on the medium pieces gives a total discrepancy $\ll_A N(\log N)^{-A}$ for each $A>0$ once the pieces with at most two rough prime factors have a fixed gap below level $1/2$ and the separate one- and two-long-variable bounds hold.
\end{lemma}

\subsection{Spectral estimates}\label{subsec:spectral_estimates}

\begin{definition}[Spectral normalization]\label{def:spectral_conventions}
At level $m$ take a Petersson-orthonormal basis of Maass cusp forms for $\Gamma_0(m)$ with trivial character, diagonalizing the unramified Hecke operators, reflection and the Fricke involution in each primitive oldspace. Let $1/4+\kappa_f^2$ be the Laplace eigenvalue. Write $\kappa_f=i\vartheta_f/2$ for exceptional forms and set $\vartheta_f:=0$ for the real spectrum. Truncate the latter at $0\le\kappa_f\le x^{C\epsilon}$, with $C$ fixed. At the cusps $\infty,0$ use the identity and the Fricke scaling matrix, respectively. Write
\[
 \widetilde\rho_{f,\mathfrak a}(n):=\rho_{f,\mathfrak a}(n)/\sqrt{\cosh(\pi\kappa_f)},\qquad
 L_f(b):=\sum_n b_n\lambda_f(n),
\]
where $\rho$ denotes the Fourier coefficient in the expansion with $\sqrt y K_{i\kappa_f}(2\pi |n|y)e(nx)$, and $\lambda_f$ denotes the normalized Hecke eigenvalue. In the holomorphic and continuous spectra use the corresponding Petersson sum and Plancherel integral. In these estimates all lengths, indices and levels have at most polynomial size in $x$.
\end{definition}

\begin{lemma}[Fourier coefficients and large sieves, {\cite{ks03}, \cite[Sections~5.1 and A, (5.1)--(5.2), Lemmas~3, 4, A.1 and A.2, proof of Proposition~A.4]{j26}}]\label{lem:spectral_large_sieves}
In Definition~\ref{def:spectral_conventions}, $\vartheta_f\le\vartheta:=7/32$ and $\widetilde\rho_{f,0}=\pm\widetilde\rho_{f,\infty}$ on the Maass spectrum. For $(a,m)=1$ the Maass eigenvalues satisfy $|\lambda_f(a)|\le\tau(a)a^{7/64}$. At either cusp $\mathfrak a\in\{0,\infty\}$, for $(a,m)=1$ one has
\[
 \widetilde\rho_{f,\mathfrak a}(an)=\sum_{d\mid(a,n)}\mu(d)\lambda_f(a/d)\widetilde\rho_{f,\mathfrak a}(n/d).
\]
At unramified indices the holomorphic and continuous eigenvalues have absolute value at most $\tau(a)$. For a Maass form in the oldspace of a primitive form $f_0$ of level $\ell\mid m$,
\[
 \widetilde\rho_{f,\infty}(n)=\sum_{\delta\mid(m/\ell,n)}c_f(\delta)\lambda_{f_0}(n/\delta),
 \qquad |c_f(\delta)|\preceq\sqrt{\delta/m}.
\]
For primitive forms $|\widetilde\rho_{f,\infty}(1)|^{-1}\preceq\sqrt m$, and
\[
 \lambda_f(a)\lambda_f(b)=\sum_{\substack{d\mid(a,b)\\ (d,m)=1}}\lambda_f(ab/d^2).
\]
At either cusp, for each spectrum separately and coefficients supported on $n\asymp Z$,
\[
 \sum_f\lvert\sum_n b_n\widetilde\rho_{f,\mathfrak a}(n)\rvert^2
 \preceq (1+Z/m)\sum_n|b_n|^2.
\]
\end{lemma}

\begin{lemma}[Fixed indices and short polynomials, {\cite[Lemmas~6, 9 and A.2]{j26}}]\label{lem:spectral_moments}
For $(a,m)=1$ and $V_0\ge1$ each of the two Maass families satisfies
\[
 \sum_f V_0^{\vartheta_f}|\lambda_f(a)|^2\preceq(m+\sqrt a)V_0^\vartheta.
\]
For $m\asymp M$, $U_0\ge1$, a fixed smooth cutoff $\psi$ of compact support in $(0,\infty)$ and real $\xi$, put
\[
 P_f:=\sum_n\psi(n/U_0)e(\xi n/U_0)\widetilde\rho_{f,\infty}(n),\qquad
 W_0:=\max\{1,M^2/U_0^3\}.
\]
The coefficients of $P_f$ are common to all levels. For some fixed $C_1$,
\[
 (\sum_{m\asymp M}\sum_f W_0^{\vartheta_f}|P_f|^4)^{1/2}\preceq
 (1+|\xi|)^{C_1}U_0
 \begin{cases}
 1&\text{exceptional},\\
 \sqrt{1+U_0^2/M}&\text{real}.
 \end{cases}
\]
\end{lemma}

\begin{lemma}[Poisson summation on a progression, {\cite[(5.17)]{j26}}]\label{lem:poisson_progression}
If $F$ is smooth and compactly supported, $a\ge1$ is an integer, and $H>0$, then
\[
 \sum_{h\equiv b\bmod a} F(h/H)=\frac Ha\sum_{r\in\mathbb Z}e(rb/a)\widehat F(rH/a),\qquad
 \widehat F(t):=\int_{\mathbb R}F(u)e(-ut)\,\d u.
\]
\end{lemma}

\begin{lemma}[Voronoi summation, {\cite[(5.11), Lemma~8 and proof of Lemma~A.2]{j26}}]\label{lem:exact_divisor_transform}
Let $f$ be a primitive Maass form of squarefree level $\ell$ as in Definition~\ref{def:spectral_conventions}. Let $c$ be squarefree, $(u,c)=1$, $h:=(\ell,c)$ and $\mathfrak C:=\ell c^2/h$. For $F$ smooth of fixed compact support in $(0,\infty)$ and $L>0$,
\[
\begin{aligned}
 &\sum_{n\ge1}\lambda_f(n)e(un/c)F(n/L)\\
 &\qquad=\frac L{\sqrt{\mathfrak C}}\sum_{\pm}\epsilon_{f,\pm}
 \sum_{n\ge1}\lambda_f(n)e(\pm n\overline{u\ell/h}/c)
 (\mathcal H^\pm_{\kappa_f}F)(nL/\mathfrak C).
\end{aligned}
\]
The phases for $c=1$ equal one. The multipliers have modulus at most one and are independent of $u$ at fixed $c,\ell$. For $\lVert F^{(j)}\rVert_\infty\ll_j Z^j$ and a fixed smooth dyadic cutoff $\chi$, let $F_{t,\tau}(v):=\chi(v)(\mathcal H_t^\pm F)(\tau v)$. For any fixed $A,B>0$ there is $C_{A,B}$ such that
\[
 \int_{\mathbb R}(1+|\xi|)^A\sup_t|\widehat F_{t,\tau}(\xi)|\,\d\xi
 \preceq(1+Z)^{C_{A,B}}
 \begin{cases}
 \tau^{-7/64}(1+|\log\tau|)&0<\tau\le1,\\
 \tau^{-B}&\tau>1,
 \end{cases}
\]
with $t$ in either Maass range of Definition~\ref{def:spectral_conventions}.
\end{lemma}
\begin{proof}
For the dependence on the numerator in the cited formula, put
$\ell_1:=\ell/h$ and choose $d,b$ with $u\ell_1d-bc=1$.
Since $h\mid c$ and $(\ell_1,c)=1$, the matrix
\[
 W:=\frac1{\sqrt{\ell_1}}
 \begin{pmatrix}u\ell_1&b\\c\ell_1&d\ell_1\end{pmatrix}
 \quad\text{satisfies}\quad
 W^{-1}(u/c+iy)=-d/c+i/(c^2\ell_1 y).
\]
It acts by the Atkin--Lehner eigenvalue at $\ell_1$, independent
of the matrix representative since the character is trivial.
Thus the dual numerator is $\pm d$ and the scalar depends only
on $f,\ell_1$ and the sign. The transform estimates follow by
integrating by parts in $v$ in the cited derivative bounds.
\end{proof}

\begin{lemma}[Completion at two cusps, {\cite[(5.18)--(5.19), Lemmas~12 and A.3, proof of Proposition~14]{j26}}]\label{lem:spectral_completion}
For fixed smooth weights $w_1,w_2$ supported on compact subintervals of $(0,\infty)$, $a\ne0$, $(m,a)=1$, and coefficients $u_{m,v}$ on $m\asymp M,\ v\asymp Y_0$, consider
\[
 \sum_{m,v}u_{m,v}\sum_{(c,mb)=1}w_1(b/D)w_2(c/K)e(av\overline{mb}/c).
\]
The zero frequency after completion in $b$ is bounded in absolute value by
\[
 D\sum_{m,v}|u_{m,v}|\sum_{c\asymp K}(av,c)/c
\]
up to a constant depending on the weights. The nonzero blocks have lengths $1\ll U_0\ll(K/D)x^{2\epsilon}$ apart from rapidly decreasing tails. Suppose $X:=K\sqrt{M/(|a|U_0Y_0)}\ge x^{-C\epsilon}$ for fixed $C$. At either sign the contribution of each spectrum is bounded, up to $x^{O(\epsilon)}$ and a negligible error, by
\[
 D\sqrt M\int_{\mathbb R^2}
 \frac{\sum_{m\asymp M}\sum_f\max\{1,X\}^{\vartheta_f}|P_f(\xi)Q_{m,f}(\zeta)|}
 {(1+|\xi|+|\zeta|)^A}\,\d\xi\,\d\zeta,
\]
where $A$ can be arbitrarily large, $P_f(\xi)$ is the short polynomial of Lemma~\ref{lem:spectral_moments} and
\[
 Q_{m,f}(\zeta):=\sum_v u_{m,v}e(\zeta v/Y_0)\widetilde\rho_{f,0}(|a|v).
\]
The regular spectra use exponent zero, the corresponding spectral measures of Definition~\ref{def:spectral_conventions} and spectral cutoff $x^{O(\epsilon)}$. The error can be taken to be $O_B(x^{-B}\sum_{m,v}|u_{m,v}|)$ for each fixed $B>0$.
\end{lemma}

\subsection{Sieve estimates for fixed products}\label{subsec:fixed_product_sieves}

\begin{definition}[Signed divisor sums, {\cite{i80}}]\label{def:fixed_divisor_sums}
Fix $r,w>0$. Put $s:=r/w$ and $P:=\prod_{p<N^w,\,p\nmid N}p$ over primes.
For $d\mid P$ let $\rho_\pm(d)$ equal $\mu(d)$ if the corresponding cube tests of
Lemma~\ref{lem:fixed_regions_distribution} hold at residual level $r$, and zero otherwise.
Put $R_\pm(a):=\sum_{d\mid(a,P)}\rho_\pm(d)$.
\end{definition}

\begin{lemma}[Sieve bounds, {\cite{i80}, \cite[Appendices~A.1 and~A.11]{z26}}]\label{lem:fixed_sieve_signs}
For every $a\ge1$, the sums of Definition~\ref{def:fixed_divisor_sums}
satisfy $R_-(a)\le\mathbf1_{(a,P)=1}\le R_+(a)$.
\end{lemma}

\begin{lemma}[Euler means, {\cite{i80}, \cite[Appendix~A.11]{z26}}]\label{lem:fixed_euler_means}
For $s>2$, the coefficients of Definition~\ref{def:fixed_divisor_sums} satisfy
$\sum_{d\mid P}\rho_\pm(d)/\varphi(d)=(4A_\pm(s)/r+o(1))C_N/\log N$.
\end{lemma}

\begin{lemma}[Least prime factor, {\cite[Appendix~A.14]{z26}}]\label{lem:fixed_least_prime}
For $y<z$, the integers sifted at $y$ but removed at $z$ split disjointly as $p a$,
where $p$ is a sieving prime in $[y,z)$ and $a$ is sifted at $p$.
\end{lemma}

\begin{lemma}[Classical level, {\cite[Lemma~8.4, case~(C), Lemmas~A.3 and~A.6]{z26}}]\label{lem:fixed_classical_level}
Fix $A,\delta>0$. For moduli $d\le N^{1/2-\delta}$ the discrepancy in Lemma~\ref{lem:medium_product_reduction} is $O_A(N(\log N)^{-A})$.
\end{lemma}

\begin{lemma}[Moving cutoff, {\cite[Lemma~8.4 and Appendix~A.11]{z26}}]\label{lem:fixed_last_cutoff}
Lemma~\ref{lem:fixed_regions_distribution} permits sifting at the least marked prime
with the residual level evaluated at the actual marks.
\end{lemma}

\begin{lemma}[Approximation, {\cite[Lemma~A.3 and Appendix~A.12]{z26}}]\label{lem:fixed_sieve_refinement}
In Lemma~\ref{lem:fixed_regions_distribution} a common mesh and small-prime support
suffice for any prescribed error in the normalized means.
\end{lemma}

\begin{definition}[Positive product families]\label{def:fixed_positive_products}
Let $W_N(m)$ be the bounded nonnegative multiplicity of $m<N$ in a fixed finite family
of labelled prime products admitting positive smooth outer approximations as in
Lemma~\ref{lem:medium_product_reduction}. Let $J$ bound
$\limsup_{N\to\infty}(\log N)\sum_{m<N}W_N(m)/N$ in the limit of these approximations.
\end{definition}

\begin{definition}[Prime majorant]\label{def:fixed_prime_majorant}
For the family in Definition~\ref{def:fixed_positive_products} take bounded $\xi_d$ on squarefree
$d$ coprime to $N$ satisfying the hypotheses of Lemma~\ref{lem:medium_product_reduction}.
A majorant of cost $K$ satisfies $\sum_{d\mid a}\xi_d\ge\mathbf1_{\{a\ \mathrm{prime},\,a>N^\tau\}}$
for $a\ge1$ and fixed $0<\tau<1$, with $\sum_d\xi_d/\varphi(d)\le(K+o(1))C_N/\log N$.
\end{definition}

\begin{lemma}[Prime complements, {\cite[Proposition~A.8]{z26}}]\label{lem:fixed_prime_complement}
A majorant of cost $K$ in Definition~\ref{def:fixed_prime_majorant} gives
$\limsup_{N\to\infty}H_N^{-1}\sum_{m<N,\,N-m\ \mathrm{prime}}W_N(m)\le KJ$.
\end{lemma}

\begin{definition}[Corrections on an interval]\label{def:fixed_correction_intervals}
For fixed marked products in Lemma~\ref{lem:fixed_regions_distribution} use the ratio and the units of Definition~\ref{def:continuation_corrections}. A lower bound on a correction on an open interval of $s$ is required throughout that interval. At a common endpoint take the smaller of the adjacent bounds. Write $H(2+)$ for a constant lower bound on the upper correction on some interval $2<s<2+\epsilon$, with $0<\epsilon\le1$.
\end{definition}

\begin{lemma}[Marked comparisons, {\cite[Appendix~A.14]{z26}}]\label{lem:fixed_marked_comparisons}
At fixed level and selection the ordinary steps of Lemma~\ref{lem:fixed_regions_distribution}
have the tests, measures and ratio update of Lemma~\ref{lem:continuation_estimates}.
\end{lemma}

\begin{definition}[Ordered correction tables]\label{def:fixed_correction_tables}
Put $(\theta_i)_{i=0}^5:=(2,2.35,2.65,3.10,3.50,4)$.
For $\theta=\theta_i$ take the ordered corrections $h_\theta,H_\theta$ of generation $40$ at switched coefficient $6.633834718896$, rounded down to multiples of $10^{-10}$.
Entry $0\le j<800$ corresponds to $1+j/200<s<1+(j+1)/200$.
Use the smaller adjacent entry at a common endpoint and zero for $s\ge5$.
\end{definition}

\begin{lemma}[Ordered corrections, {\cite[Sections~2.1, 3.2 and~3.4]{gllsy26}, \cite{gllsy26b}}]\label{lem:ordered_corrections}
For the steps of Lemma~\ref{lem:fixed_marked_comparisons} with $\alpha_B\ge\theta$ and switched coefficient at most $6.633834718896$, the tables of Definition~\ref{def:fixed_correction_tables} bound the two corrections from below.
\end{lemma}

\begin{lemma}[Upper bound at a shorter residual level]\label{lem:fixed_defect_bounds}
For $r>0$ and $0<r/w\le2$, a valid upper density on the same marked family is $4(1-H(2+))/r$, with $H(2+)$ as in Definition~\ref{def:fixed_correction_intervals}.
\end{lemma}
\begin{proof}
Fix $0<\delta<\epsilon$. Lowering the cutoff exponent from $w$ to $r/(2+\delta)$ can only increase the count. The ordinary upper numerator is $A_+(2+\delta)=1$ by Definition~\ref{def:ordinary_numerators}. Subtract the correction on that interval in the units of Definition~\ref{def:continuation_corrections}.
\end{proof}

\begin{lemma}[Sharp prime endpoint, {\cite[Lemma~A.4]{z26}}]\label{lem:fixed_sharp_endpoint}
For bounded signed coefficients on squarefree moduli coprime to $N$ of level $N^\theta$ with fixed $\theta<1$, a smooth singleton discrepancy estimate with arbitrary logarithmic saving for the endpoint cutoffs of Lemma~\ref{lem:medium_product_reduction} gives the same saving for the sharp prime sum over $p<N$.
\end{lemma}

\begin{lemma}[Heath--Brown identity of order three, {\cite{hb82}, \cite[proofs of Lemma~8.6 and Proposition~A.5]{z26}}]\label{lem:fixed_prime_decomposition}
Each prime in Lemma~\ref{lem:medium_product_reduction} gives at most six factors
of type $1$, $\log$ or $\mu$. The $\mu$ factors have exponent $\le1/3+o(1)$.
\end{lemma}

\begin{lemma}[Medium variable, {\cite[proofs of Lemma~8.6 and Proposition~A.5]{z26}}]\label{lem:fixed_medium_extension}
After the roughness restriction and separation of smooth weights, an individual factor in Lemma~\ref{lem:fixed_prime_decomposition} can supply $U$ in the medium range of Lemma~\ref{lem:medium_product_reduction}. A single smooth or logarithmic factor may also serve as $U$ above this range up to the bound on $n$ in Lemma~\ref{lem:dispersion_reduction}.
\end{lemma}

\begin{definition}[Long variables]\label{def:fixed_long_factors}
On a dyadic block of Lemma~\ref{lem:medium_product_reduction} let $D$ bound the modulus.
Take $k\in\{1,2\}$ smooth integer factors of lengths at least $x^\nu$ for fixed $\nu>0$.
Allow logarithmic weights, interval restrictions and $\mathbf1_{P^-(n)>z}$ with
$\log z\le2\log x/(\log\log x)^3$. Let $M$ be the length of the complementary product with divisor-bounded coefficients.
\end{definition}

\begin{lemma}[Long variables, {\cite[Lemma~A.7]{z26}}]\label{lem:fixed_long_variables}
In Definition~\ref{def:fixed_long_factors}, if $MD^{(k+1)/2}\le x^{1-\delta}$ for fixed
$\delta>0$, the discrepancy is $\ll_A x(\log x)^{-A}$ for every $A>0$.
\end{lemma}

\begin{lemma}[No medium factor, {\cite[proofs of Lemma~8.7 and Proposition~A.5]{z26}}]\label{lem:fixed_ordinary_long}
At any fixed level below $2/3$, small enough $\zeta$ ensures the long-variable bounds in Lemma~\ref{lem:medium_product_reduction}.
\end{lemma}

\begin{lemma}[First frequency sum, {\cite[Eq.~(B.3)]{z26}}]\label{lem:fixed_first_frequency}
In Lemma~\ref{lem:dispersion_reduction}, $E_1\ll x^{-\eta}U^2/Q$ for some $\eta>0$
if $n+5q/2+3(s+\rho)<2$ with fixed positive margin.
\end{lemma}

\subsection{A second moment with two coefficient norms}\label{subsec:two_norm_trace}

\begin{definition}[Kloosterman sums]\label{def:sparse_kloosterman}
Let $S(a,b;c):=\sum_{d\bmod c,\,(d,c)=1}e((ad+b\bar d)/c)$.
Set $\phi(y):=y^{-3}J_7(y)$.
\end{definition}
\begin{lemma}[Trace formulas, {\cite[Eqs.~(3.8)--(3.19)]{fkm15}}]\label{lem:sparse_trace}
For the test in Definition~\ref{def:sparse_kloosterman} at level $\ell$ with trivial character and $a,b\ge1$,
\[
 \sum_f h(\kappa_f)\widetilde\rho_{f,\infty}(a)
       \overline{\widetilde\rho_{f,\infty}(b)}
 + E(a,b)+\sum_{j\ge2,\,2\mid j} h_j P_j(a,b)
 =\sum_{\ell\mid c}\frac{S(a,b;c)}{c}\phi(4\pi\sqrt{ab}/c).
\]
Here the sum runs over the full Maass spectrum, $E$ is positive
semidefinite from the continuous spectrum, $h(t)\asymp(1+|t|)^{-8}$
on the real line and $i[-7/64,7/64]$, and $|h_j|\ll j^{-7}$.
The Petersson matrices satisfy
\[
 P_j(a,b)=\mathbf1_{a=b}+2\pi i^{-j}
 \sum_{\ell\mid c}\frac{S(a,b;c)}c J_{j-1}(4\pi\sqrt{ab}/c).
\]
\end{lemma}
\begin{proof}
Take indices $7,3$ in the Bessel test. The change of normalization
in Definition~\ref{def:spectral_conventions} follows from
\[
 W_{0,it}(4\pi n y)=2\sqrt{ny}K_{it}(2\pi n y).
\]
The Petersson normalization gives the factor $(j-1)/\pi$
in $h_j$. The stated bounds follow from the two products in
the transform formula.
\end{proof}

\begin{lemma}[Weil bound for Kloosterman sums, {\cite[Corollary~11.12]{ik04}, \cite[proof of Lemma~A.7]{z26}}]\label{lem:sparse_weil}
For positive integers $a,b,c$ one has
$|S(a,b;c)|\le\tau(c)c^{1/2}(a,b,c)^{1/2}$.
\end{lemma}

\begin{lemma}\label{lem:sparse_spectral_large_sieve}
For $b_n$ supported on $1\le n\le Z$, the primitive forms of level
$\ell$ in either Maass family of Definition~\ref{def:spectral_conventions}
satisfy
\[
 \sum_f |L_f(b)|^2\preceq
 \ell\sum_n |b_n|^2+\sqrt Z(\sum_n |b_n|(n,\ell)^{1/4})^2 .
\]
\end{lemma}
\begin{proof}
The Bessel functions in Lemma~\ref{lem:sparse_trace} have modulus
$\ll\min\{y,1\}$ for $y>0$, uniformly in the weight. Indeed the integral
representation for integer orders bounds $J_a$ by one, and the power
series gives $J_a(y)\ll y^a$ for $a\ge1$ and $0<y\le1$.
For $a,b\le Z$, the terms with $c\asymp C$ in either formula have sum
of absolute values at most
\[
 \ll_\eta C^{\eta-1/2}\min\{Z/C,1\}
       \sum_{d\mid(a,b)}\sqrt d\,\frac{C}{[\ell,d]} .
\]
This follows by Lemma~\ref{lem:sparse_weil} and counting multiples of
the least common multiple $[\ell,d]$. Since $(\ell,d)/\sqrt d\le
(a,b,\ell)^{1/2}$, the dyadic sum is
$\preceq\sqrt Z\,(a,\ell)^{1/4}(b,\ell)^{1/4}/\ell$.
Apply both formulas to the quadratic form in the coefficients.
Drop the continuous contribution by positivity and bound the
holomorphic contribution in absolute value, using
$\sum_j |h_j|\ll1$. On either truncated family $h(t)^{-1}\preceq1$.
The primitive first-coefficient bound of
Lemma~\ref{lem:spectral_large_sieves} completes the proof.
\end{proof}

\subsection{Coefficients of products of rough integers}\label{subsec:rough_coefficients}

\begin{lemma}[Prime coefficients, {\cite[proof of Lemma~C.2]{z26}}]\label{lem:prime_coefficients}
For $U\ge x^\nu$ with fixed $\nu>0$, a prime indicator on any subinterval of
$[U,2U]$ satisfies the progression estimate of Definition~\ref{def:medium_sequences}.
\end{lemma}

\begin{lemma}[Rough factors, {\cite{hb82}, \cite[proof of Proposition~A.5]{z26}}]\label{lem:group_rough}
For a prime of exponent $v$ in Lemma~\ref{lem:fixed_prime_decomposition},
the M\"obius factors have exponent at most $v/3+o(1)$.
\end{lemma}

\begin{lemma}[Divisor moments, {\cite[Lemma~A.6(i)]{z26}}]\label{lem:group_divisors}
For fixed $C,R,S>0$ and sufficiently small $\kappa>0$, uniformly for
$1\le N\le Cx^{1+\kappa}$, we have
$\sum_{m\le Cx,\,m\ne N}\tau(m)^R\tau(|N-m|)^S\ll x(\log x)^{O_{R,S}(1)}$.
\end{lemma}

\subsection{Three smooth factors in arithmetic progressions}\label{subsec:smooth_three}

\begin{definition}[Smooth weights]\label{def:three_factor_smooth_weights}
Let $A\ge3$ and $Q,R,M,X_1,X_2,X_3\ge1$. Put $X:=MX_1X_2X_3$ and $\xi:=\log_X(QR)-1/2$.
Let $|\alpha_m|\le\tau(m)^A$. For $1\le i\le3$ take smooth $\psi_i$
supported on $[1,2]$ with $\|\psi_i^{(j)}\|_\infty\ll ((j+1)\log X)^{Aj}$ for $j\ge0$.
\end{definition}

\begin{definition}[Discrepancy]\label{def:three_factor_discrepancy}
In Definition~\ref{def:three_factor_smooth_weights} set $u:=mn_1n_2n_3$ and
$\Delta_d(u,c):=\mathbf1_{u\equiv c\bmod d}-\mathbf1_{(u,d)=1}/\varphi(d)$.
Put $S_d(c):=\sum_{m\sim M}\alpha_m\sum_{n_1,n_2,n_3}\Delta_d(u,c)\prod_{i=1}^3\psi_i(n_i/X_i)$.
\end{definition}

\begin{definition}[Size condition]\label{def:three_factor_size_condition}
In Definition~\ref{def:three_factor_discrepancy} set
$\mathcal D:=\sum_{q\sim Q,r\sim R}\max_{(c,qr)=1}|S_{qr}(c)|$.
Require $M(\log X)^C<\min\{RX^{-4\xi},Q^{1/2}X^{-2\xi}\}$ for a sufficiently large $C=C(A)$.
\end{definition}

\begin{lemma}[Three factors, {\cite[Proposition~5.4]{m20}}]\label{lem:three_factor_distribution}
Under Definition~\ref{def:three_factor_size_condition} we have $\mathcal D\ll_A X(\log X)^{-A}$.
\end{lemma}

\begin{lemma}[Smooth cutoffs]\label{lem:smooth_interval_cutoff}
For an interval $I\subseteq[1,2]$ and fixed $D\ge3$, $\mathbf1_I$ agrees with a weight
of Definition~\ref{def:three_factor_smooth_weights} outside endpoint strips of width $(\log X)^{-2D}$ if $A\ge2D+4$.
\end{lemma}
\begin{proof}
For the smoothing step we use the following variant of
\cite[Lemma~6.3 and proof of Lemma~6.10]{m20}.
Let $h:=(\log X)^{-2D}$. If $|I|\le2h$, use zero.
Otherwise trim $I$ by $h/2$ at each end. Convolve its indicator with
the successive probability densities $a_j^{-1}\mathbf1_{[-a_j/2,a_j/2]}$,
where $a_j:=h/(2j^2)$ for $j\ge1$. The sum of the $a_j$ is less than $h$,
so the limiting function has support in $I$ and agrees with $\mathbf1_I$
outside the stated strips. Differentiating the first $k$ kernels gives
signed measures of total variation $2/a_j$ each. Two more convolutions
give a continuous derivative, and the remaining translations converge
uniformly since the widths are summable. Thus its $k$th derivative
is bounded by $(4/h)^k(k!)^2$. This gives the derivative bounds of
Definition~\ref{def:three_factor_smooth_weights} for $A\ge2D+4$.
\end{proof}

\subsection{Bilinear sums with a prescribed residue}\label{subsec:bal_uniform}

\begin{definition}[Bilinear discrepancy]\label{def:bal_sum}
Let $UV=X$, $Q R=X^{1/2+\delta}$. For divisor-bounded sequences
$\alpha_u,\beta_v$ on $u\sim U,v\sim V$ put
$S_d(c):=\sum_{u,v}\alpha_u\beta_v\Delta_d(uv,c)$,
using Definition~\ref{def:three_factor_discrepancy}. Require the progression
estimate of Definition~\ref{def:medium_sequences} for $\alpha$.
\end{definition}

\begin{definition}[Factored moduli]\label{def:bal_size}
In Definition~\ref{def:bal_sum} require $Q^7R^{12}<X^{4-10\epsilon}$
and $X^{2\delta+\epsilon}Q<U<X^{1-\epsilon}/Q$ for fixed $\epsilon>0$.
Put $\mathcal E(c):=\sum_{q\sim Q,r\sim R,\,(qr,c)=1}|S_{qr}(c)|$.
\end{definition}

\begin{lemma}[Bilinear estimate, {\cite[Proposition~5.3]{m20}}]\label{lem:bilinear_residue_estimate}
Under Definition~\ref{def:bal_size}, for every integer $c$ we have $\mathcal E(c)\ll_{A,\epsilon}X(\log X)^{-A}$
uniformly for each fixed $A>0$.
\end{lemma}
\begin{proof}
In the cited estimate choose the class of $c$ modulo $q$ for the
outer supremum and its class modulo $qr$ for every inner supremum
with $(qr,c)=1$. The remaining summands are nonnegative.
Take the logarithmic saving larger than the divisor exponents.
\end{proof}

\section{Verification of the sieve corrections}\label{sec:sieve_corrections}

\subsection{The ratio and the ordinary continuation}\label{subsec:ordinary_continuation}

\begin{definition}[Ratio indices and cells]\label{def:correction_cells}
Use four lower bounds for the ratio of Lemma~\ref{lem:continuation_estimates},
\[
 (\rho_0,\rho_1,\rho_2,\rho_3):=(2,2.35,2.65,3.1).
\]
An index $i$ certifies $\alpha_B\ge\rho_i$. Define $\tau_i(x)$ to be the largest of $i$ and all indices $j>i$ with $x\ge\rho_j+10^{-7}$. If a new marked product has relative size $U$, then its ratio is at least $1+(\rho_i-1)/(1-U)$. This expression increases with $U$. This observation allows a child to use a higher index even when the parent only uses index zero.

Put $G:=600$, $z_k:=1+k/G$ for $0\le k\le4G$, and $C_k:=[z_k,z_{k+1})$, including 5 in the last cell. Use the cell to the right at an interior grid point. Set $\delta:=10^{-6}$. For each index form two arrays $\mathfrak{H}_i[k],\mathfrak{h}_i[k]$, initially zero. They lower bound the available upper and lower corrections on $C_k$. Use $\mathfrak{H}_i(v),\mathfrak{h}_i(v)$ for their step functions. All updates in a generation read only the preceding generation. Start each new entry at its old value and take the maximum with every applicable candidate below. An empty sum is zero.
\end{definition}

\begin{lemma}[Ordinary continuation]\label{lem:ordinary_candidates}
For $k\ge G$, put $j_t:=\tau_i(\rho_i+(\rho_i-1)/z_{t+1})$. Admissible lower bounds for $\mathfrak{H}_i[k]$ and $\mathfrak{h}_i[k]$, respectively, are
\[
 \sum_{t=k-G+1}^{4G-1}\mathfrak{h}_{j_t}[t]\log(z_{t+1}/z_t)-\delta,
 \qquad
 \sum_{t=k-G+1}^{4G-1}\mathfrak{H}_{j_t}[t]\log(z_{t+1}/z_t)-\delta.
\]
\end{lemma}

\begin{proof}
Start the sieve at parameter 6 and remove the least unmarked prime of relative size $u$. In the new parameter $v:=1/u-1$, the reciprocal measure including normalization is $-\d v/v$. The numerator identity is
\[
 A_\pm(s)=A_\pm(6)-\int_{s-1}^5 A_\mp(v)\frac{\d v}{v}\qquad(2\le s\le5).
\]
It follows by integrating the defining differential equations, with the vanishing lower numerator below 2. The subtracted term reverses the sign, so the opposite correction is added. For $s\in C_k$ all cells from $z_{k+1}-1$ onwards are included. Their child ratios are at least $\rho_i+(\rho_i-1)/z_{t+1}$. The single square test is strict away from the endpoint $u=1/2$. Endpoints can be allocated by half-open intervals or by the finite cutoff allowance.
\end{proof}

\subsection{Two additional upper estimates}\label{subsec:finite_comparisons}

\begin{definition}[Ordinary integrals and switched domains]\label{def:switching_domains}
For each choice of $s,q$ below define $a_0:=1/q$, $b:=1/s$, $d:=\tau_i(1+(\rho_i-1)/(1-a_0))$, and
\[
 \begin{aligned}
 A(x)&:=\int_3^x\frac{\log(t-2)}{t-1}\,\d t,\\
 B(y)&:=\int_{\max(2,q(1-y))}^{q-1}
 (\log(v-1)+\mathfrak{h}_d(v))(1/v+1/(q-v))\,\d v.
 \end{aligned}
\]
Here $A(x)=A_+(x)-1$ for $3\le x\le5$. In $B$, the substitution $v:=q(1-u)$ transforms the marked singleton integral on $[a_0,y]$. Its argument satisfies $v\le4$, so the ordinary lower numerator is $\log(v-1)$ for $v\ge2$ and vanishes below 2. The ratio bound follows from $u\ge a_0$.

In the following formulas $M(D)$ denotes the upper mass of a positive switched term on a domain $D$, in the units of Lemma~\ref{lem:continuation_estimates} before multiplication by $K_0/4$. Its cutoff is the second largest among the newly marked sizes. Section~\ref{subsec:switched_masses} specifies every bound for $M$. Write $[x,y]^r_\uparrow$ for the ordered region $x<u_1<\cdots<u_r<y$. Juxtaposition concatenates successive groups of coordinates. Write $[x,y]$ when $r=1$.
\end{definition}

\begin{lemma}[One step]\label{lem:single_step_candidate}
For $440\le j\le600$ set $s:=j/200$, $q:=q_j/100$, where
\[
\begin{aligned}
 U_j&:=\min\{381,(3509-j)/8,(15174-12j)/25,(14576-13j)/22\},\\
 V_j&:=\min\{(17395-17j)/24,(10421-11j)/13,890-j\},\\
 q_j&:=\lfloor\max\{301,(1500-j)/3,\min(U_j,V_j)\}\rfloor.
\end{aligned}
\]
A lower bound for the upper correction at $s$ is
\[
 -A(q)+\mathfrak{H}_i(q)+B(b)/2-(K_0/8)M([a_0,b]^3_\uparrow)-\delta.
\]
\end{lemma}

\begin{proof}
Let $k$ count the prime factors in this band of an initially rough integer. A triple with the remaining factors at least its middle prime must contain the first and second primes of the band. There are $(k-2)_+$ such triples. The expression $1-k/2+(k-2)_+/2$ majorizes $\mathbf1_{k=0}$. Applying Lemma~\ref{lem:continuation_estimates} gives the displayed correction.
\end{proof}

\begin{definition}[Two-step regions]\label{def:double_step_parameters}
Let $\mathbf t_{(1)},\dots,\mathbf t_{(36)}$ be the two-step vectors from~\cite{c26b} in lexicographic order, with first coordinates $s_{(r)}$ as in Lemma~\ref{lem:continuation_estimates}.
The condition $s_{(r)}\le12/5$ selects the first $22$ vectors since $s_{(22)}=12/5$ and $s_{(23)}=61/25$.
For $1\le r\le22$ put
\[
 (s,q,\phi_1,\phi_2,\phi_3):=\mathbf t_{(r)},\qquad a_j:=1/\phi_j\quad(1\le j\le3).
\]
Each choice satisfies
\[
\begin{aligned}
 &2<s<\phi_3<\phi_2<\phi_1<q\le5,\qquad a_3+2a_1<1,\\
 &a_0<(1-a_2)/2<1/3<a_2<1/2,\qquad q(1-b)>2.
\end{aligned}
\]
In particular $3a_1<1$, $a_2+2a_1<1$, and $q(2-2a_2)>2$. For the ordinary pair terms put
\[
\begin{aligned}
 D_5&:=\{a_0<u<v<a_2\},& D_6&:=[a_0,a_1][a_2,a_3],\\
 D_7&:=[a_0,a_1]^2_\uparrow,& D_8&:=[a_0,a_1][a_1,a_2].
\end{aligned}
\]
Split $D_5$ into $D_5^+$ where $v+2u<1$, and its complement $D_5^-$ in $D_5$. For $D=D_5^+,D_6,D_7,D_8$, define
\[
 P(D):=\int_D\frac{1-\mathfrak{H}_i(\xi)}{uv(1-u-v)}\,\d u\,\d v,
 \qquad \xi:=\begin{cases}
 q(1-u-v)&D=D_5^+,D_6,\\
 (1-u-v)/u&D=D_7,D_8.
 \end{cases}
\]
The square tests hold on each of these four regions. The arguments lie between 1 and 3, so $A_+(\xi)=1$. The exceptional region keeps the cutoff $a_0$ and uses the complete product. Its rough argument is at least $q(2-2a_2)>2$ and its unit surface is empty. Put
\[
 P_*:=\sum_{D=D_5^+,D_6,D_7,D_8}P(D)
       +\frac{K_5\cdot.5672q}{4}\int_{D_5^-}\frac{\d u\,\d v}{uv}.
\]
Write $A,B,C,D$ for the four consecutive intervals cut out by $a_0,a_1,a_2,a_3,b$. Within parentheses juxtaposition denotes union. A power prescribes ordered coordinates in the same set. The switched regions $D_9,\dots,D_{21}$ are respectively
\[
\begin{aligned}
 &(BC)^3,\quad B^2(CD),\quad BC^2,\quad A^2D,\quad AB(CD),\quad A(CD)^2,\quad BCD,\\
 &C^4,\quad C^3D,\quad C^2D^2,\quad BD^3,\quad CD^4,\quad D^6.
\end{aligned}
\]
\end{definition}
\begin{lemma}[Two steps]\label{lem:two_step_candidate}
For each choice in Definition~\ref{def:double_step_parameters}, the upper correction at $s$ is at least
\[
\begin{aligned}
 \frac15(&-4A(q)-A(\phi_1)+4\mathfrak{H}_i(q)+\mathfrak{H}_i(\phi_1)\\
 &+B(b)+B(a_2)+B(a_3)-P_*-\frac{K_0}{4}\sum_{j=9}^{21}M(D_j))-\delta.
\end{aligned}
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:continuation_estimates} to the prescribed regions. The two initial counts have multipliers 4 and 1. Their ordinary constant parts cancel the target 5. The three singletons are subtracted from the counts and therefore enter the correction positively. All four pair regions, including the exceptional part of the fifth term, and the thirteen switched regions are charged in full. Only the admissible part of the fifth term has ordinary feedback.
\end{proof}

\begin{lemma}\label{lem:correction_monotonicity}
For each of the 40 generations the upper corrections can be chosen nonincreasing on $[1,5]$, and the lower corrections are nonincreasing on $(2,5]$.
\end{lemma}

\begin{proof}
Apply each candidate of Lemmas~\ref{lem:single_step_candidate} and~\ref{lem:two_step_candidate} to the cell ending at its $s$. After taking maxima, replace each new upper entry with right endpoint at most 3 by the maximum over it and all cells to its right ending at or before 3. This is valid since the sifted count is nondecreasing in the parameter and $A_+$ is constant up to 3. In particular the upper corrections on $[1,2]$ are obtained by lowering the cutoff. Above 3 the ordinary tail sums are nonincreasing, and the first such sum is bounded by the ordinary candidate at the preceding cell. Thus the entire upper array is nonincreasing. The lower array is nonincreasing on $(2,5]$.
\end{proof}

\subsection{Bounds for the switched masses}\label{subsec:switched_masses}

\begin{lemma}\label{lem:buchstab_majorant}
For $t\ge x$, $t\ge1$, we have $\omega(t)\le E(x)$, where
\[
 E(x):=\begin{cases}
 .5616&x\ge3.5,\\
 \max\{.5672,1/\max(1,x)\}&x<3.5.
 \end{cases}
\]
\end{lemma}

\begin{proof}
For an integer check take $m:=10000$, $Q_0:=10^{12}$, $Y_{2m}:=Q_0$ and $U_j:=\lceil mQ_0/j\rceil$ for $m\le j<2m$. For $2m\le j<9m/2$, in increasing order, set
\[
 Y_{j+1}:=Y_j+\lceil U_{j-m}/m\rceil,\qquad U_j:=\lceil m Y_{j+1}/j\rceil.
\]
By the differential equation, $Y_j/Q_0$ bounds $t\omega(t)$ at $j/m$ and $U_j/Q_0$ bounds $\omega$ on the full cell. The maxima of $U_j$ for $2m\le j<9m/2$ and $7m/2\le j<9m/2$ are $567171650272$ and $561549770991$, respectively. On each successive unit interval, integration of the same equation propagates the latter bound. On $[1,2]$ use $1/t$.
\end{proof}

\begin{lemma}\label{lem:three_factor_mass}
For a switched term with three coordinates, divide each of the three prescribed intervals into 24 equal parts, using the same partition for repeated intervals. Retain the weakly increasing indices within repeated intervals and impose the actual order inside tied cells. For a resulting cell with sides $[x,X],[y,Y],[z,Z]$, put $p:=1/y$, $q':=1/Y$ and $d:=\log(Y/y)$. Its contribution to $M$ is bounded above by
\[
 E((\rho_i-X-Y-Z)/Y)\cdot
 \begin{cases}
 (p+q')d-2(p-q')&\text{three tied},\\
 (p-(1+d)q')\log(Z/z)&\text{first two tied},\\
 \log(X/x)((d-1)p+q')&\text{last two tied},\\
 \log(X/x)(p-q')\log(Z/z)&\text{otherwise}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
Since $3b<2$, the unit quotient is absent. Apply Lemma~\ref{lem:buchstab_majorant}. The argument of $E$ is a lower bound on the rough argument on the nonempty support. The second factor is the integral of $\d u\,\d v\,\d w/(uv^2w)$. At fixed middle size $v$, the two outer integrals give $\log(X/x)$ and $\log(Z/z)$, with $X$ or $z$ replaced by $v$ on a tie. Integration by parts against $\d v/v^2$ gives the four expressions above. Sum over the cells.
\end{proof}

\begin{lemma}\label{lem:ordered_switch_mass}
For $16\le j\le21$, write $[l_i,h_i]$ for the successive coordinate intervals of $D_j$ and $r$ for their number. Let $m_I$ count occurrences of interval $I$. Set
\[
 T_j:=\sum_{i=1}^r h_i,\qquad y_j:=h_{r-1},\qquad d_j:=1/l_{r-1},\qquad
 V_j:=\frac{\prod_i\log(h_i/l_i)}{\prod_I m_I!}.
\]
With $L_3:=\log(b/a_3)$, one may take
\[
 M(D_j):=E((\rho_i-T_j)/y_j)d_jV_j+S_j,
\]
where $S_j:=0$ for $j\le19$ and
\[
 S_{20}:=\mathbf1_{\rho_i\le T_{20}}\phi_2 L_3^4/24,
 \qquad S_{21}:=\mathbf1_{\rho_i\le T_{21}}\phi_3 L_3^5/120.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:buchstab_majorant} we bound the rough factor by $E((\rho_i-T_j)/y_j)$, since $T_j$ bounds the sum of the sizes, $y_j$ bounds the cutoff, and $d_j$ bounds its reciprocal. Each ordered group of $r$ factors contributes its logarithmic length to the power $r$ divided by $r!$, giving $V_j$. For at most four primes the sum is below 2. In region 20 eliminate the first coordinate on the unit surface, and in region 21 eliminate the last. Bounding the missing reciprocal by $\phi_2$ or $\phi_3$ gives the two stated surface terms. These are retained whenever the surface can occur.
\end{proof}

\subsection{Directed evaluation of the recursion}\label{subsec:correction_arithmetic}

\begin{lemma}\label{lem:directed_correction_arithmetic}
The integrals in Definition~\ref{def:switching_domains} and Definition~\ref{def:double_step_parameters} admit the following rational enclosures with outward rounding to multiples of $10^{-15}$.
\end{lemma}

\begin{proof}
For every logarithm of $x$ use $z:=(x-1)/(x+1)$ and the interval
\[
 2\sum_{j=0}^{39}\frac{z^{2j+1}}{2j+1}+[-10^{-15},10^{-15}].
\]
All arguments are in $[1/4,4]$, so the omitted absolute tail is bounded by $2(.6)^{81}/(81(1-.6^2))<10^{-15}$. For rational interval arithmetic use the smallest and largest of the endpoint results for each product or quotient, with a positive denominator for division. Use the lower value for a credit and the upper for a cost. The following bounds also allow every arithmetic operation to be rounded out to multiples of $10^{-15}$. For this rounding evaluate the polynomial in $z^2$ by Horner's rule before multiplication by $z$. Select the lower ratio when testing a threshold, the upper argument when indexing a decreasing correction, and the smaller rough argument in $E$.

For a composite midpoint sum on $[l,r]$ with $m$ pieces, use error $C(r-l)^3/(24m^2)$ if the absolute second derivative is bounded by $C$. This follows by integrating the quadratic Taylor remainder on each piece. Use $(m,C)=(4096,2)$ for $A$ and $(4096,10)$ for the logarithmic part of $B$. Indeed $t-2\ge1,t-1\ge2$ in $A$. In $B$ the logarithm and its first two derivatives have absolute bounds $1.1,1,1$, while the reciprocal sum and its first two derivatives have bounds $1.5,1.25,2.25$. For the remaining part of $B$, intersect its range with each $C_k$. A nonempty intersection $[l,r]$ contributes
\[
 \mathfrak{h}_d[k]\log\frac{r(q-l)}{l(q-r)}.
\]

For each pair region write $l<u<r$ and $L(u)<v<T(u)$. For $D_6,D_7,D_8$ use the endpoints in Definition~\ref{def:double_step_parameters}. For $D_5^+$ and $D_5^-$ use the vertical intervals
\[
 (u,\min\{a_2,1-2u\}),\qquad (\max\{u,1-2u\},a_2),
\]
respectively, for $a_0<u<a_2$, discarding empty intervals. Splitting at $(1-a_2)/2$ and $1/3$ gives the maximal affine pieces for each nonempty interval.
Integrate the ordinary part first in $v$, giving the following integrands in $u$, respectively on the ordinary regions and on $D_5^-$,
\[
 \frac{1}{u(1-u)}\log\frac{T(1-u-L)}{L(1-u-T)},
 \qquad \frac{K_5\cdot.5672q}{4u}\log(T/L).
\]
Use $(m,C)=(8192,100000)$. To justify this bound before integrating, put $v:=L(u)+t(T(u)-L(u))$ for fixed $0\le t\le1$. The affine width $T-L$ is at most $1/2$ and has absolute slope at most 3. In the ordinary integrand the three denominators have lower bounds $.2,.2,.25$ and absolute slopes at most $1,2,3$. Their reciprocal product has upper bound 100, first derivative at most $100\cdot27$ in absolute value and second derivative at most $200\cdot27^2$. Multiplication by the width gives $100\cdot27^2+600\cdot27<100000$. In the exceptional case the reciprocal product has bound 25, the sum of absolute logarithmic derivatives is at most 15, and the constant multiplier is below 6. Hence the corresponding bound is at most $6\cdot25(15^2+6\cdot15)<100000$.

For the term subtracted from the ordinary integral, subdivide each of $[l,r]$ and $[0,1]$ in $(u,t)$ into 512 equal parts. On a subrectangle let $u_-,u_+$ be its first endpoints, $v_-,v_+$ the extreme values at its four vertices, and $d_-$ the minimum width at its two first endpoints. Define $\xi_+$ by substituting $u_-,v_-$ in the formula for $\xi$. A lower contribution is
\[
 \frac{(r-l)d_-\mathfrak{H}_i(\xi_+)}{512^2 u_+ v_+(1-u_--v_-)}.
\]
The map for $v$ is affine in each variable separately, so its extrema occur at vertices. Both formulas for $\xi$ decrease in each variable. The numerator uses the minimum Jacobian and the smallest available correction, and the denominator bounds the original denominator from above. These subdivisions only bound the integrals. The sieve choices depend on the child cell and the ratio index.
\end{proof}

\subsection{Rational lower bounds on the corrections}\label{subsec:verified_profiles}
\begin{definition}[Correction samples]\label{def:profile_samples}
Take $0\le i\le2$ for $g=h$ and $0\le i\le3$ for $g=H$.
For $0\le k<600$ let $y_{g,i}(k)$ be $10^7$ times entry $200+k$ for $(g,\theta_i)$ in Definition~\ref{def:fixed_correction_tables}.
Use the knot lists $(0,199,320,420,600)$ for $h$ and $(72,114,160,194)$, $(200,299,386,466,600)$ for $H$.
\end{definition}

\begin{definition}[Least squares]\label{def:profile_fit}
For consecutive knots $l,u$ in a list of Definition~\ref{def:profile_samples}, put $I:=\{l,\ldots,u-1\}$, $x_k:=(2k-l-u+1)/(u-l-1)$ and $t:=\min\{i,1+\mathbf1_{l<200}\}$.
Let $\sum_{m=0}^5 c_m x^m$ be the least-squares fit to $(x_k,y_{g,t}(k))_{k\in I}$. Put
\[
 P_I(x):=\sum_{m=1}^5\lfloor c_m+1/2\rfloor x^m,\qquad
 \beta_I:=\lfloor\min_{k\in I}(y_{g,t}(k)-P_I(x_k))\rfloor.
\]
\end{definition}

\begin{definition}[Rational lower profiles]\label{def:rational_profiles}
On each $I$ of Definition~\ref{def:profile_fit} put $d_{g_i}(k):=\beta_I+\lfloor P_I(x_k)\rfloor$.
For the remaining indices put $d_{H_i}(k):=\lfloor y_{H,i}(k)\rfloor$.
Set $g_j^*:=10^{-7}\min_{0\le k\le j}d_{g_i}(k)$ for $0\le j<600$.
For $2<s\le5$ put $g_i(s):=g_j^*$ with $j:=\min\{599,\lfloor200(s-2)\rfloor\}$, and put $g_i(s):=0$ otherwise.
\end{definition}

\begin{lemma}\label{lem:verified_corrections}
Suppose the level in Lemma~\ref{lem:signed_sieve_inputs} satisfies $2\lambda\le1+s_0$, $s_0+z<1/2$ and $2<R/z\le5$. With $(1-s_0)/R\ge\rho_i$ one can subtract $4H_i(R/z)/R$ from the upper density for $0\le i\le3$ and add $4h_i(R/z)/R$ to the lower density for $0\le i\le2$. The bounds are integrated over the marked family with the common error of Lemma~\ref{lem:signed_finite_transfer}.
\end{lemma}

\begin{proof}
Induct on the generation, starting with the ordinary sieve. Lemma~\ref{lem:ordinary_candidates} gives the opposite-sign sums. Lemmas~\ref{lem:single_step_candidate} and~\ref{lem:two_step_candidate} supply the two further estimates, with the switched terms bounded by Lemmas~\ref{lem:three_factor_mass} and~\ref{lem:ordered_switch_mass}. Use Lemma~\ref{lem:correction_monotonicity} after each update. Each maximum selects a complete estimate for the same parent before summation over primes. The ratio strictly increases on appending a mark, so the previous generation applies at the prescribed index.

For fixed $g,i$ and an interval $I$ of Definition~\ref{def:profile_fit}, put $X:=(x_k^m)_{k\in I,0\le m\le5}$ and $y:=(y_{g,t}(k))_{k\in I}$.
The columns of $X$ are independent since $|I|\ge34$ and a nonzero polynomial of degree at most five has at most five roots.
The normal equations therefore give $c=(X^\top X)^{-1}X^\top y$ over the rationals.
By construction, $\beta_I$ is the largest integer such that $\beta_I+P_I(x_k)\le y_{g,t}(k)$ for every $k\in I$.

For a profile $g\in\{h_0,h_1,h_2,H_0,H_1,H_2,H_3\}$ let $V_g$ be the corresponding array after 40 updates. Put
\[
 a_j:=10^7 g_j^*,\qquad b_j:=\lfloor10^7 V_g[600+3j+2]\rfloor\qquad(0\le j<600).
\]
Each coarse cell comprises three consecutive cells of width $1/600$. By Lemma~\ref{lem:correction_monotonicity} the last one has the smallest bound. Evaluating Definition~\ref{def:rational_profiles} and the directed bounds of Lemma~\ref{lem:directed_correction_arithmetic} gives, in the indicated order,
\[
\begin{aligned}
 (a_0)_g&=(336884,338997,339567,322028,325665,327406,329842),\\
 (a_{599})_g&=(1542,1545,1545,1541,1546,1546,1546),\\
 (\sum_{j=0}^{599}a_j)_g&=(54106982,54344027,54459183,56501015,\\
 &\qquad 56816918,56883425,56998105),\\
 \min_{g,j}(b_j-a_j)&\ge26.
\end{aligned}
\]
For $h_0$ on the first interval, $x_0=-1$ gives $a_0=\beta_I+P_I(-1)=336884$. For the final cell the lower bound on $10^{15}V_{h_0}[2399]$ exceeds $157055000000$, while $10^{15}g_{599}^*=154200000000$. All 4200 differences are positive. At a shared endpoint take the smaller bound, and at 5 use the final cell.

For the finite estimates, each entrance with a nonzero correction has $R>2z\ge.024$ in the applications below. The ordinary continuation retains at least a fifth of the residual level. Indeed $u<1/2$ on singletons and $1-u-v>(1-v)/2>1/4$ on ordinary pairs. The terminal cutoff after at most 45 steps therefore exceeds $.024/(6\cdot5^{45})>10^{-320}$. All added marks lie in the complement of the fixed selected group. After rescaling, the full and complementary square tests for the new positions coincide with the tests in Lemma~\ref{lem:continuation_estimates}. The ratio thresholds and order restrictions are linear cuts after positive denominators are cleared.

We count the ordinary continuations needed by a chosen estimate. A parameter interval of length $L$ meets at most $2+600L$ cells. For the two-step estimate each singleton has child argument in $[q(1-y),q-1]$, where $y=b,a_2,a_3$, respectively. In all four ordinary pair integrals the argument is in $[1,q-2]$. Indeed $u,v\ge1/q$, so both $q(1-u-v)$ and $(1-u-v)/u$ are at most $q-2$, and the square test gives the lower endpoint. Counting the two point terms as well, the bound is
\[
 2+\sum_{y\in\{b,a_2,a_3\}}(2+600(qy-1))+4(2+600(q-3))<6348.
\]
The largest value over the 22 choices is $2+182720484185559/28797325535$, attained at $10^4 s=20200$. If $D_5^+$ is split at $(1-a_2)/2$, both pieces use the same child choices and can be grouped for each cell. The one-step estimate has just one singleton integral and one point term. Each ordinary tail uses at most 2400 cells. The index is fixed for each such child by the parent and its cell. The maximum selects one estimate before the division into continuations. Hence 6400 continuations suffice, with at most 32 terminal terms and absolute multiplier at most 5 per step. With the outer count of Section~\ref{subsec:excluded_pair_comparison}, the sum of absolute multipliers over all histories is bounded by
\[
 100\cdot10^{169}\cdot32\cdot5^{45}\sum_{j=0}^{45}6400^j<10^{390}.
\]
The depth and the number of prime factors are within the bounds of Lemma~\ref{lem:signed_finite_transfer}. This verifies the finite comparison for the recurrence.
\end{proof}

\section{A signed sieve with successive changes of cutoff}\label{sec:signed_goldbach}

\begin{theorem}\label{thm:signed_goldbach}
Put $b_{\rm f}:=135342/193529$ and $b_*:=321139/459204$. For every even integer $N\ge E_7(14000)$,
\[
 D_{b_{\rm f}}(N)>\frac{1362}{10^{15}}H_N,\qquad
 D_{b_*}(N)>\frac{21378}{10^{15}}H_N.
\]
At $b_1:=62584/89471$ we have $D_{b_1}(N)>(1430/10^6)H_N$. In particular, there are $\gg N/(\log N)^2$ distinct primes $p$ with $N=p+rq$, where $q$ is prime, $r$ is either 1 or a prime, and $r\le q^{b_{\rm f}}$. In the notation of Lemma~\ref{lem:goldbach_exponent}, this gives $\alpha:=1+b_{\rm f}<1.69933705027$.
\end{theorem}

\subsection{Changing two successive cutoffs}\label{subsec:fourth_prime_comparison}

\begin{lemma}[Successive cutoffs]\label{lem:successive_sifting}
For prescribed marks, let $S_j(z)$ denote the remaining count with every unmarked prime at least $N^z$. A unit cofactor passes the test. An appended prime in a summand is understood to be prescribed in that summand. For $0<u\le v$ we have
\[
 S_j(v)=S_j(u)-\sum_{N^u\le\ell<N^v} S_{j+1}(\log_N\ell),
\]
where the sum is over primes.
\end{lemma}

\begin{proof}
Each removed integer has a unique least unmarked prime $\ell$. Prescribing it gives exactly the corresponding term of the sum, since all remaining primes are at least $\ell$.
\end{proof}

\begin{lemma}\label{lem:integrated_fourth_difference}
Fix the total level and let $R$ be the residual level. On $[u,v]$ put
\[
 D_0(t):=4 f(R/t-1)/t.
\]
Suppose that $D(t)\ge D_0(t)$ is an available lower density after appending a prime of size $t$, and $B(u)$ is an available decrease of the ordinary upper density at $u$. Then an upper density at $v$ is
\[
 U_R(v)-B(u)-\int_u^v (D(t)-D_0(t))\frac{\d t}{t}.
\]
For a lower estimate assume $R>2v$, let $C(u)$ be an available increase at $u$, and let $V(t)$ be an upper density after appending the prime. A lower density at $v$ is
\[
 L_R(v)+C(u)+\int_u^v (U_{R-t}(t)-V(t))\frac{\d t}{t}.
\]
\end{lemma}

\begin{proof}
The differential equations give $-tU_R'(t)=D_0(t)$ and, when $R>2t$, $-tL_R'(t)=U_{R-t}(t)$. The two estimates from Lemma~\ref{lem:successive_sifting} are
\[
\begin{aligned}
 U_R(u)-B(u)-\int_u^v D(t)\frac{\d t}{t}
 &=U_R(v)-B(u)-\int_u^v (D(t)-D_0(t))\frac{\d t}{t},\\
 L_R(u)+C(u)-\int_u^v V(t)\frac{\d t}{t}
 &=L_R(v)+C(u)+\int_u^v (U_{R-t}(t)-V(t))\frac{\d t}{t},
\end{aligned}
\]
where the first equality follows by integrating the upper differential equation and the second follows by integrating the lower one. The signs are opposite because the appended prime enters with a minus sign in both counts.
\end{proof}

\begin{lemma}\label{lem:sieve_increments}
Let $s\le S$, $s'\ge s+d$, and $d\ge0$. If $s>0$, then
\[
 F(s)-F(s')\ge F(S)-F(S+d).
\]
If $s'\ge b\ge2$, then
\[
 f(s')-f(s)\ge\max\{0,f(b)-f(S)\}.
\]
For $S>2$ a further lower bound is
\[
 f(S+\min\{d,b-2\})-f(S).
\]
\end{lemma}

\begin{proof}
$F$ is convex and $f$ is concave on $[2,\infty)$. For $s>2$,
\[
 sF'(s)=f(s-1)-F(s),\qquad sf'(s)=F(s-1)-f(s).
\]
The first right hand side is nonpositive and nondecreasing, and the second is nonnegative and nonincreasing, by Lemma~\ref{lem:signed_sieve_inputs}. Dividing by $s$ preserves these respective monotonicities. The formula $F(s)=1/s$ on $(0,3]$ also gives convexity throughout $(0,\infty)$.

For a convex function the increment over a fixed length is nondecreasing in the starting point. Apply this to $F$ and use its monotonicity. The second bound follows by monotonicity of $f$. For the third, the interval beginning at $\max(s,2)$ and ending at $s'$ has length at least $\min(d,b-2)$. Moving its initial segment of this length to the right to start at $S$ can only decrease the increment by concavity. The discarded part contributes a nonnegative amount, and $f$ vanishes up to 2.
\end{proof}

\subsection{Rational enclosures}\label{subsec:rational_sieve_arithmetic}

\begin{definition}[Directed rounding]\label{def:rational_grid}
Put
\[
 D:=10^7,\quad Q:=10^9,\quad J_0:=200000,\quad T:=10^{13},\quad
 [x]_d:=\lfloor dx\rfloor/d,\quad [x]^d:=\lceil dx\rceil/d .
\]
The letter $D$ without a subscript denotes a denominator. All mesh endpoints for prime sizes except the exact endpoint $a$ are on the grid of spacing $1/D$. Every mesh width specified by an integer $m_0$ means $m_0/D$. Use successive intervals from the lower endpoint, shortening the last interval. The one descending mesh will be specified separately. Test inequalities on closed boxes and use disjoint half-open intervals in a partition. Write $a_-:=[a]_D$, $a_+:=[a]^D$, so that $Da_-=870322$ and $Da_+=870323$.
\end{definition}

\begin{lemma}[Ordinary enclosures]\label{lem:sieve_mesh_bounds}
On $1\le s\le8$ the two recurrences below give lower and upper bounds for $F(s)$ and $f(s)$ rounded outwards to denominator $Q$. Interpolating the sharper bounds gives $F_{\rm lin}\ge F$ and $f_{\rm lin}\le f$ on $[2,8]$.
\end{lemma}

\begin{proof}
Set $A_+(0):=1$ by continuity. For $0\le k\le8J_0$ let $A_k^-,A_k^+$ enclose $A_+(k/J_0)$, and let $B_k^-,B_k^+$ enclose $A_-(k/J_0)$. Start both $A$ entries at 1 through $3J_0$ and both $B$ entries at zero through $2J_0$. For $2J_0\le k<8J_0$, put $j:=k-J_0$ and set
\[
 B_{k+1}^-:=B_k^-+[A_j^-/(j+1)]_T,\qquad
 B_{k+1}^+:=B_k^++[A_{j+1}^+/j]^T .
\]
For $3J_0\le k<8J_0$, use the same rule with $A,B$ exchanged. This encloses the integral of the derivative on each interval, since each numerator is nondecreasing and the positive reciprocal argument is decreasing. At $s=k/J_0>0$ define
\[
 F_-(s):=[A_k^-/s]_Q,\qquad F_+(s):=[A_k^+/s]^Q,
\]
and define $f_-,f_+$ with $B$ in place of $A$. Off the grid, round the argument down for $F_+,f_-$ and up for $F_-,f_+$. Only the range through 8 is needed. We explicitly discard a proposed increase when its difference would require larger arguments.

For the ordinary pair integral, the four prescribed marks and all the single marks we also use the following enclosures. They have the same initial values and argument mesh, with $T':=10^{16}$. Replace the two increments in the recurrence for $B$ by
\[
 [A_j^-/(2j)]_{T'}+[A_{j+1}^-/(2j+2)]_{T'}-1/T',\qquad
 [A_j^+/(2j)]^{T'}+[A_{j+1}^+/(2j+2)]^{T'}+1/T'.
\]
Replace the increments for $A$ in the same way with $B$ in place of $A$. To justify this rule, on $[1,\infty)$ we have $0\le F,f\le 1$ and $|F'|,|f'|\le 1$ wherever the derivatives exist, by the differential equations and the initial values. On each open mesh interval the second derivatives have absolute value at most 3. For instance,
\[
 sF''(s)=f'(s-1)-2F'(s)\quad (s>3)
\]
and the identity with $F,f$ exchanged holds for $s>2$. The only breakpoints are grid points. The trapezoidal error for each integral is at most $3/(12J_0^3)<1/T'$, which proves the asserted enclosures by induction. The rounding to denominator $Q$ remains the same. Denote these bounds by $\widehat F_\pm,\widehat f_\pm$. Write $f_{\rm lin}$ for the affine interpolation of $\widehat f_-$ on each grid interval above 2, rounded down to denominator $Q$. It is a lower bound by concavity. Define $F_{\rm lin}$ by interpolating $\widehat F_+$ and rounding up to denominator $Q$. This gives an upper bound by convexity.
\end{proof}

\begin{definition}[Levels and uniform corrections]\label{def:box_level_corrections}
For each nonempty subset use the right hand side of the level bound in Lemma~\ref{lem:signed_sieve_inputs} rounded down to the $D$-grid and keep it only if both sets of strict tests hold. Take the maximum over the indicated subsets, with zero for an empty maximum. A level already chosen may be kept on appending a new unselected mark $t$ when $s_0+2t<\lambda$, since both new tests then reduce to this inequality. The earlier tests do not change. Every level used satisfies $2\lambda\le1+s_0$, as the selected mass is at most $s_0$.

Apply Lemma~\ref{lem:verified_corrections} with the functions of Section~\ref{subsec:verified_profiles}.
For $r\le R\le R'$, $s_0\le M$ and $z\in[u,v]$, define
\[
 \mathcal C_g(r,R',M;u,v):=[4g_i(R'/u)/R']_Q,\qquad g\in\{h,H\}.
\]
Set this value to zero unless $r>2v$, $R'\le5u$ and $M+v<1/2$. Use the highest available index for which $(1-M)/R'$ is at least its threshold plus $10^{-7}$, defaulting to index zero. The default is valid pointwise by the level inequality, even if endpoints of the box give a weaker ratio. The running minima and the upper bound on the denominator make this a lower bound for the correction on the box.
\end{definition}

\begin{lemma}[Integration on boxes]\label{lem:reciprocal_box_means}
For a positive interval $[x,X]$, put
\[
 m_-(x,X):=2(X-x)/(X+x),\qquad
 m_+(x,X):=(X-x)(X+x)/(2Xx).
\]
An upper bound for the uniform average of a nonnegative increasing density may be multiplied by the product of the $m_+$ to bound its reciprocal integral. A nonnegative lower bound for the uniform average of a decreasing density may be multiplied by the product of the $m_-$.
\end{lemma}

\begin{proof}
The midpoint and trapezoidal estimates bound $\int_x^X \d t/t$ from below and above by convexity. For independent uniform coordinates a nondecreasing function of all coordinates and a nonincreasing one have nonpositive covariance. In one dimension this follows by averaging the product of the two differences at independent arguments. Conditioning on one coordinate at a time proves the assertion by induction, since averaging preserves monotonicity. The same argument gives nonnegative covariance when both functions are nonincreasing.

Apply these covariance inequalities to the density and the product of reciprocal coordinates. For equal labels sort the coordinate intervals in decreasing order. If $d$ of the intervals coincide, divide by $d!$ for that group. The bounding expressions depend on the sum of the coordinates and are symmetric on such a cube. Thus this rule integrates the ordered part exactly as a fraction of the symmetric bound. It applies separately on each subdivision.
\end{proof}

\subsection{An upper bound with three prescribed primes}\label{subsec:three_mark_estimate}

\begin{definition}[Signed rounding]\label{def:finite_integrals}
For $J\in\mathcal J\setminus\mathcal E_{\rm f}$ let $I_J$ be the nonnegative density integral with the directed intermediate roundings specified for $|J|$ marks. Define
\[
 b_J:=\sigma_J\lfloor10^{10}\sigma_J I_J\rfloor,\qquad
 B_k:=\sum_{J\in\mathcal J_k\setminus\mathcal E_{\rm f}} n_J b_J.
\]
Thus $b_J$ rounds down for a positive sign and up for a negative sign. For triples in this set use the fourth-prime comparison, denoted by $\star$, except at the positions
\[
 \nu(J)\in\{2,35,47,56,75,80,81,84,85,86\}.
\]
At these ten positions use the direct estimate.
\end{definition}

\begin{lemma}\label{lem:fourth_prime_reduction}
For a box of three marks with an admissible level and cutoff, the quantity $G$ defined below is a uniform lower bound for the decrease of the ordinary upper density obtainable by changes of cutoff and one additional mark.
\end{lemma}

\begin{proof}
On the three-mark box let $[m,M]$ enclose the sum, $[l,h]$ the total level, and put $r:=l-M$, $R':=h-m$. An interval of levels accounts for choices already made on finer boxes. Let $[v,V]$ enclose the actual cutoff exponent. We describe a number $G$ which can be subtracted from the ordinary upper density for each member of this family. Put
\[
 u_*:=\min\{v,[(r-D^{-1})/2]_D,1/2-M-D^{-1}\}.
\]
Let $G_0$ be the larger of $\mathcal C_H(r,R',M;v,V)$ and
\[
 \begin{cases}
 \mathcal C_H(r,R',M;u_*,u_*),&u_*\ge.012,\ R'\le3u_*,\\
 0,&\text{otherwise}.
 \end{cases}
\] Indeed, decreasing the cutoff to $u_*$ enlarges the sifted set, and both ordinary densities are $4/R$ since $A_+$ is 1 up to 3.

We also use a fourth prime on the boxes satisfying
\[
 r<6V,\qquad M+R'/3\le1/2-D^{-1}.
\]
On all other boxes set $G:=G_0$. On the boxes satisfying both conditions, the following argument applies. Where $D_0(t)>0$, we have $3t<R$. Thus the fourth prime can be appended outside the selected set, with marked mass below $1/2$. Where $D_0(t)=0$ use the zero lower bound if necessary. This proves availability of the reference density in Lemma~\ref{lem:integrated_fourth_difference} for the entire interval of integration.

Put
\[
 t_0:=\min\{v,[(.606771-M)/3]_D\},\qquad
 t_*:=\max\{.012,[r/6]_D\}.
\]
For fourth-prime mesh width $\delta$, let $t_i:=\max\{t_*,t_0-i\delta\}$ for $1\le i\le n$, where $n:=\max\{0,\lceil(t_0-t_*)/\delta\rceil\}$. On $[q,t]:=[t_i,t_{i-1}]$ choose the largest tested four-mark level $c$ among subsets containing the fourth position, with selected upper mass below $.3$ and
\[
 c>\max\{l,M+3t\}.
\]
Take $c:=0$ if there is no such level. Use
\[
 l_4:=\max(l,c),\qquad h_4:=\max(h,c)
\]
as bounds on the level obtained by taking the larger of the inherited level and $c$ on each finer box. If $l_4\le M+3t$ or $M+t\ge 1/2$ set the interval contribution $W_i:=0$. For the remaining intervals we bound the differences as follows.

Take $E:=0$ when $c\le h$. For $c>h$ set
\[
 b:=[(c-M)/t-1]_{J_0},\quad
 S:=[R'/q-1]^{J_0},\quad
 d:=\min\{[(c-h)/t]_{J_0},b-2\}.
\]
If either argument exceeds 8 take $E:=0$. For $b,S\le8$ take $E:=\max\{0,f_-(b)-f_+(S)\}$. If also $2<S$ and $S+d\le8$, take the maximum with $f_-(S+d)-f_+(S)$. For an actual fourth size $z\in[q,t]$ the old argument $R/z-1$ is at most $S$, the new one is at least $b$ and the increase is at least $d$. Hence $E$ is valid by Lemma~\ref{lem:sieve_increments}. The corresponding contribution is
\[
 W_i:=[\frac{t-q}{t}([4E/t]_Q+
 \mathcal C_h(l_4-M-t,h_4-m-q,M+t;q,t))]_Q .
\]
Here the factor $(t-q)/t$ bounds the reciprocal mass from below. The correction includes the test $M+2t<1/2$. Define
\[
 G:=\max(\{G_0\}\cup\{\mathcal C_H(r,R',M;t_i,t_i)+
 \sum_{j=1}^i W_j:1\le i\le n\}).
\]
For the term indexed by $i$, the starting cutoff in Lemma~\ref{lem:integrated_fourth_difference} is $t_i$. The summed intervals cover $[t_i,t_0]$. From there to the actual cutoff we retain the reference density. Thus every choice uses the complete Buchstab identity, including the part where the fourth prime approaches the third.
\end{proof}

\begin{lemma}[Three prescribed primes]\label{lem:triple_integrals}
For the 61 lists $J\in\mathcal J_3\setminus\mathcal E_{\rm f}$, the signed counts $\sigma_J S_J$ have lower coefficients $\sigma_J b_J/10^{10}$ before the common finite loss. The upper estimates give $B_3=340930562741186872$.
\end{lemma}

\begin{proof}
Use boxes of side 1150 in the stated grid units and fourth-prime step 1050 for the triples designated by $\star$ in Definition~\ref{def:finite_integrals}. On the other triples use side 500 and only the direct estimate below. Replace the lower endpoint of band zero by $a_-$ for upper integration. The bounds on the enlarged box apply to its intersection with the actual ordered region. The ordinary upper density minus the uniform decrease is nonnegative even on the extra strip. To see this, the recurrence above gives
\[
 Q f_-(7)=280727826,\quad Q F_+(7)=280731654,\quad
 Q f_-(8)=280729150,\quad Q F_+(8)=280730333.
\]
Both functions are between $.28$ and $.282$ on $[7,8]$ by monotonicity. These bounds propagate on each subsequent unit interval by integrating the two differential equations for the numerators. Thus $F\ge.28$ and $f\le.282$ everywhere. By Lemma~\ref{lem:verified_corrections} and the seven initial values, the upper corrections are at most $.0329842$ and the lower corrections are at most $.0339567$. A nonzero correction has argument greater than 2. At any starting cutoff $u$ the upper density after correction is at least $(1.12-.066)/u$, and the fourth-prime lower density used at $t$ is at most $(4\cdot.282+.068)/t<1.2/t$. Hence even the full subtraction leaves at least
\[
 1.054/u-1.2(1/u-1/a)>0
\]
since $u\ge.012$. This verifies the sign on the enlarged domain using the density formulas alone.

Take the largest level from all nonempty subsets and the classical level. Write $\lambda$ for this choice and set $l=h=\lambda$. For
\[
 z:=\min\{a_--D^{-1},[(r-D^{-1})/2]_D\},\qquad
 w:=\min\{z,1/2-M-D^{-1}\}
\]
put
\[
 B(u):=[\frac{1}{2u}\sum_{\xi} F_+((\lambda-\sum_i\xi_i)/u)]^Q ,
\]
where $\xi$ runs through the eight vertices. This is an upper bound on the uniform mean at $u$. Indeed, applying the secant bound successively in each variable bounds the mean by the average of the vertex values of $4F/u$. We have $z\le a$, so $B(z)$ bounds the mean at the true cutoff as well.

For $\star$ take the cost $B(z)-G$, with $(v,V):=(a_-,a_+)$. In addition, if $z=w$ one can subtract $\mathcal C_H(r,R',M;z,z)$ from $B(z)$ instead, using the larger reduction. For the direct estimate use
\[
 \begin{cases}
 B(z)-\mathcal C_H(r,R',M;z,z),&w=z,\\
 \min\{B(z),B(w)-\mathcal C_H(r,R',M;w,w)\},&w<z,\ R'\le5w,\\
 B(z),&\text{otherwise}.
 \end{cases}
\]
Here $w\ge.012$, $2z<r$, and all evaluated vertex arguments are below 8. The reciprocal integral on a box is bounded by multiplying the chosen cost by $m_+$ for each coordinate, since the ordinary density is increasing in each mark and the reduction is constant on the box. Round up to multiples of $10^{-18}$ after each multiplication, in decreasing order of prime size. Include the symmetry divisor in the final multiplication. Sum over the boxes to obtain the triple bound.

For example, $(1,3,5)$ has $127\cdot72\cdot131=1197864$ boxes. Its integral and upper rounding are
\[
 I_{(1,3,5)}=15125486616226830/10^{18},\qquad b_{(1,3,5)}=151254867.
\]
Summing the rounded integrals with Definition~\ref{def:signed_multipliers} gives $B_3$.
\end{proof}

\subsection{Lower estimates for pairs}\label{subsec:evaluate_double_marks}

\begin{lemma}[Two prescribed primes]\label{lem:pair_integrals}
For the 79 lists $J\in\mathcal J_2\setminus\mathcal E_{\rm f}$, the signed counts $\sigma_J S_J$ have lower coefficients $\sigma_J b_J/10^{10}$ before the common finite loss. The lower estimates give $B_2=3524699596509749645$.
\end{lemma}

\begin{proof}
For the pairs of Definition~\ref{def:finite_integrals}, with labels $i\le j$, use the larger size first, in band $j$. Replace the lower endpoint of band zero by $a_+$, discarding a nonnegative count. The meshes for each initial coordinate, the third prime, and the fourth prime are $(800,450,1700)$ when $j\le7$ and $(1200,700,2500)$ otherwise. On a parent rectangle $[x,X]\times[y,Y]$ subdivide both coordinates further with width 20. Use the largest tested level $\lambda_2$ from the three nonempty subsets on each smaller rectangle. Let $l_2,h_2$ denote its minimum and maximum over the subdivision, and put
\[
 m_2:=x+y,\quad M_2:=X+Y,\quad r_2:=l_2-M_2,\quad R_2':=h_2-m_2.
\]
Except for the eight pairs specified below, $r_2>2a_+$ and $M_2+a_+<1/2$. We verify these inequalities on the lists to which we apply them. Write $c(x)$ for the minimum of the four affine functions of Lemma~\ref{lem:signed_sieve_inputs} at $l=h=x$, before the reserve. A lower bound from selecting the larger mark alone is
\[
 d_j:=\min\{c(e_j),c(e_{j+1})\}-.000020.
\]
The minimum of affine functions is concave, and their absolute slopes are at most $3/2$. The reserve, the width $20/D$, and rounding therefore cost less than $.000020$. Among the pairs under consideration in this check, the largest label paired with each $j=0,\ldots,14$ among the smaller coordinates is respectively
\[
 (0,1,2,3,4,5,6,7,8,8,6,5,4,1,0).
\]
For every indicated pair, direct substitution gives $d_j-2e_{j+1}>.025$, $d_j-e_{j+1}-2e_{i+1}>.001$, $d_j-e_{j+1}-e_{i+1}>.183$, and $e_{j+1}+e_{i+1}\le.4035$.

For the eight pairs
\[
 (9,9), (7,10), (8,10), (6,11), (5,12), (2,13), (3,13), (1,14)
\]
make the following test on each parent rectangle. Let $c_2$ be the largest level from the three nonempty subsets on this whole rectangle. Use the full estimate below only if
\[
 c_2-M_2>2a_+,\qquad M_2+a_+<1/2.
\]
The tests remain valid for the smaller rectangles because the levels available on restriction can only increase. For a parent failing either test, use only the direct estimate on its smaller rectangles. Namely, on a smaller rectangle with sum endpoints $m',M'$ use zero if $\lambda_2-M'\le 2a_+$. Otherwise use the ordinary estimate below together with
\[
 \mathcal C_h(\lambda_2-M',\lambda_2-m',M';a_-,a_+).
\]
This correction is zero unless its support conditions hold. No further contribution is added on these parents.

For a smaller rectangle with sum endpoints $m',M'$, use the ordinary mean density
\[
 [\frac{2}{a}(g((\lambda_2-M')/a)+g((\lambda_2-m')/a))]_Q ,
\]
where $g:=f_-$ for the eight pairs and $g:=f_{\rm lin}$ for all other pairs. The chord of $f$ is a lower bound, and the mean of the sum of the two sizes is the midpoint of its range. The ordinary density decreases in both coordinates. Add the direct correction first when the preceding rule calls for it. Multiply the resulting bound by both $m_-$ factors, divide by the symmetry factor and round down to multiples of $10^{-16}$. Sum over the smaller rectangles.

For the other contribution work on the entire parent rectangle. Let $\mathcal V$ be the partition of $[.028,a_+]$ in the third coordinate at the stated step. On $[v,V]\in\mathcal V$ write $c_3$ for the best tested level from the seven nonempty subsets on the three-mark box. For each smaller parent rectangle use $\lambda_3:=\max(\lambda_2,c_3)$. The inherited level is admissible since $r_2>2a_+$. Compute $G$ from Section~\ref{subsec:three_mark_estimate} with
\[
 m:=m_2+v,\quad M:=M_2+V,\quad l:=\max(l_2,c_3),\quad h:=\max(h_2,c_3).
\]
When $c_3>h_2$ put
\[
 S:=[R_2'/v-1]^{J_0},\qquad d:=[(c_3-h_2)/V]_{J_0}.
\]
If $S+d\le8$, take $E:=\max\{0,F_-(S)-F_+(S+d)\}$. In all other cases set $E:=0$. Define
\[
\begin{aligned}
 W(v,V)&:=[\frac{\min(V,a_-)-v}{V}(G+[4E/V]_Q)]_Q,\\
 P_*&:=\max_{[v,V]\in\mathcal V}
 (\mathcal C_h(r_2,R_2',M_2;v,v)+
 \sum_{[t,T']\in\mathcal V,\ t\ge v}W(t,T')).
\end{aligned}
\]
For these meshes $v\le a_-$. In the first line $4E/V$ bounds the decrease of the ordinary upper density by Lemma~\ref{lem:sieve_increments}, and $G$ is a further decrease at the chosen level. The part of the true last interval above $a_-$ has nonnegative gain and is discarded. In the second line the pair cutoff is $v$. The second assertion of Lemma~\ref{lem:integrated_fourth_difference} now gives the stated increase of the pair density. Multiply $P_*$ by the two parent $m_-$ factors, divide by the symmetry factor, round down to multiples of $10^{-16}$, and add the result to the ordinary sum. The maximizing cutoff depends only on the parent rectangle. In particular the ordinary term and the gain come from one application of the identity with this cutoff.

The sum of the resulting $n_J\lfloor10^{10}I_J\rfloor$ over the 79 pairs is $B_2$. The four pairs in $\mathcal P$ use Lemma~\ref{lem:unchanged_signed_inputs} separately.
\end{proof}

\subsection{Upper estimates for single marks}\label{subsec:single_mark_bounds}

\begin{lemma}[One prescribed prime]\label{lem:single_integrals}
For the 15 lists $J\in\mathcal J_1\setminus\mathcal E_{\rm f}$, the signed counts $\sigma_J S_J$ have lower coefficients $\sigma_J b_J/10^{10}$ before the common finite loss. The upper estimates give $B_1=15094857886777166910$.
\end{lemma}

\begin{proof}
\textit{A fourth prime in the estimate for a single mark.}
For labels 0 through 9 partition the first size into intervals $[x,X]$ of width 600 in grid units, starting band zero at $a_-$. Throughout this paragraph use the sharper enclosures, including in the evaluation of $G$. Set $\lambda_1$ equal to the level for the single mark and write $r:=\lambda_1-X,\ R':=\lambda_1-x$. We have $2X<\lambda_1$ and $r>3a_+$, since $X\le .2015$ and every affine bound for $\lambda_1$ is at least $.54$ after rounding and the reserve. The ordinary upper mean at $a$ is at most
\[
 U:=[2(\widehat F_+(r/a)+\widehat F_+(R'/a))/a]^Q .
\]
Apply Lemma~\ref{lem:integrated_fourth_difference} on $[.04,a]$, with no initial correction. For the second size take intervals $[y,Y]$ of width 600 in $[.04,a_-]$. Retain the reference estimate in the remaining strip. Put $m:=x+y,\ M:=X+Y$ and choose $\lambda_2$ to be the maximum of $\lambda_1$ and the three tested levels on this rectangle. Then
\[
 \lambda_2-M>2Y,\qquad M+Y<1/2.
\]
For the first inequality use $r>3a_+$, and for the second use $X\le .2015$. In particular the level can be inherited on appending either the second or the third prime.

We first bound the integrated increase of the ordinary lower estimate at the second prime. Put $S:=[R'/y-1]^{J_0}$, $d:=[(\lambda_2-\lambda_1)/Y]_{J_0}$. For $\lambda_2>\lambda_1$ let $I$ be the maximum of zero and the next two expressions, omitting an expression if one of its rounded arguments exceeds 8. Use $I:=0$ for equal levels. The first expression is
\[
 [\frac{Y-y}{Y}[\frac4Y(\widehat f_-(S+d)-\widehat f_+(S))]_Q]_Q.
\]
This follows from concavity as in Lemma~\ref{lem:sieve_increments}. The second expression is
\[
 [\frac{2(Y-y)}{Yy}
 (\widehat f_-((\lambda_2-x)/y-1)+\widehat f_-((\lambda_2-x)/Y-1)
       -2\widehat f_+(R'(y+Y)/(2yY)-1))]_Q .
\]
In fact, for an actual first size $x'\ge x$ the gain integrated in the second size is at least
\[
\begin{aligned}
 &\int_y^Y 4(f((\lambda_2-x)/t-1)-f((\lambda_1-x)/t-1))\frac{\d t}{t^2}\\
 &=4\int_{1/Y}^{1/y}(f((\lambda_2-x)u-1)-f(R'u-1))\,\d u ,
\end{aligned}
\]
where the lower bound follows since the increment of $f$ decreases with its starting argument and the equality uses $u:=1/t$. The first term in the integrand is bounded below in mean by its endpoint average. The second is bounded above in mean by its midpoint value. Both estimates use concavity on arguments above 2.

There is an additional increase from the pair correction. Partition $[.03,y]$ into intervals $[v,V]$ of width 650. Also consider the interval $[y,Y]$ for the third prime, retaining only the part where the third size is smaller than the actual second size. On each interval take $\lambda_3$ to be the maximum of $\lambda_2$ and the admissible levels from the seven subsets of the three marks. Evaluate $G$ of Section~\ref{subsec:three_mark_estimate} with sum endpoints $m+v,M+V$, level endpoints both $\lambda_3$, cutoff range $[v,V]$ and fourth step 1100. Put
\[
 s_3^+:=[(\lambda_2-m)/v-1]^{J_0},\qquad
 d_3:=[(\lambda_3-\lambda_2)/V]_{J_0}.
\]
For $d_3>0$ and $s_3^++d_3\le8$ set $E:=\max\{0,\widehat F_-(s_3^+)-\widehat F_+(s_3^++d_3)\}$, and otherwise take $E:=0$. A uniform decrease of the upper density at the third prime is
\[
 \Delta(v,V):=G+[4E/V]_Q.
\]
Here the first term accounts for the correction at the new level and the second follows from Lemma~\ref{lem:sieve_increments} at the two levels. All tests on the triangular region hold on the ordered part because the common upper endpoint bounds both sizes.

Write $\rho:=(Y-y)/Y$ and $J(v,V):=[(V-v)\Delta(v,V)/V]_Q$. The integrated correction $B$ for this second interval is the maximum of the direct term
\[
 [\rho\,\mathcal C_h(\lambda_2-M,\lambda_2-m,M;y,Y)]_Q
\]
and the following terms, one for each left endpoint $u$ of a subinterval in $[.03,y]$.
\[
 [\rho(\mathcal C_h(\lambda_2-M,\lambda_2-m,M;u,u)
  +\sum_{u\le v<V\le y}J(v,V)+[J(y,Y)/2]_Q)]_Q ,
\]
where the sum runs over the indicated intervals of the partition. For a fixed $u$, the lower estimate of Lemma~\ref{lem:integrated_fourth_difference} extends to the actual second size. Each complete interval contributes at least $J(v,V)$ before integrating over the second size. The two sizes in the last interval range over a triangle of area $(Y-y)^2/2$, and the product of their reciprocals is at least $1/Y^2$. Thus the last term after multiplication by $\rho$ is also a lower bound. The choice between these estimates is made once for the entire rectangle.

Finally bound the contribution of the interval $[x,X]$ by
\[
 [m_+(x,X)(U-\sum_{[y,Y]}(I+B))]^{10^{18}}.
\]
The decrease is uniform in the first size and the ordinary density increases with this size. On the first interval of band zero the integer sum is $Q\sum(I+B)=9271211$. Since the ordinary density is at least $1.12/a$, the corrected expression on the extra strip from $a_-$ to $a$ is positive. Thus extension to this strip gives an upper bound.

\textit{Single marks of larger size.}
For labels 10 through 14 use intervals $[x,X]$ of width 5 in grid units. Select the mark itself and let $\lambda$ be its rounded level. Write $r:=\lambda-X$ and $R':=\lambda-x$. For these intervals $2X<\lambda$ and $r>3a_+$. Take the ordinary mean upper bound
\[
 U:=[2(F_{\rm lin}(r/a)+F_{\rm lin}(R'/a))/a]^Q .
\]
Use the first assertion of Lemma~\ref{lem:integrated_fourth_difference} at starting cutoff $.04$ and final cutoff $a$, keeping the level throughout. Partition $[.04,a_-]$ into intervals $[y,Y]$ of width 50 in grid units. For actual first and second sizes $x',y'$ write $R_2:=\lambda-x'-y'$. The direct lower correction at the second prime is at least
\[
 C_1:=\mathcal C_h(r-Y,R'-y,X+Y;y,Y).
\]

For a second choice, apply the lower estimate of Lemma~\ref{lem:integrated_fourth_difference} to this pair from $.03$ to $y'$, keeping only the decrease of the upper sieve at the third prime. We have $r-Y>6\cdot.03$ and $r-Y>2Y$. Hence both appended marks pass the two square tests at the original level. The total mass is less than $1/2$ since $X+2a_+<1/2$. Write $z$ for the third size and put
\[
 R_3:=R_2-z,\quad s:=R_3/z,\qquad
 \widetilde H_i(s):=H_i(\max(s,2.001))\quad (s>1).
\]
We can subtract $4\widetilde H_i(s)/R_3$ from the ordinary upper density at the third prime even when $s\le2$. To see this, divide $[.03,a_-]$ into intervals of width 500 in grid units. On an interval with upper endpoint $Z$ use the cutoff
\[
 u:=\min\{z,[(r-Y-Z)/2.001]_D\}.
\]
Here $r-Y-Z>.114$, $R_3-(r-Y-Z)\le.0000555$, and
\[
 \lambda+X+Y+Z\le105/128+2a_+<1.
\]
The first two bounds follow from the level formula and the three interval widths, and the third follows from the level restriction $\lambda\le105/128-X$. Thus $x'+y'+z+u\le(\lambda+x'+y'+z)/2<1/2$. If $u<z$ then $2.001\le R_3/u<2.005$, so the ordinary numerator remains 1 and the correction lies in the first cell. If $u=z$, the ratio is at least $2.001$. This proves the asserted decrease by Lemma~\ref{lem:verified_corrections}. The switch between the two cutoffs is a fixed boundary in each interval.

For $1<s\le5$ the relevant ratio satisfies
\[
 \frac{1-x'-y'-z}{R_3}=1+\frac{1-\lambda}{R_2}(1+1/s)
 \ge 1+\frac{6(1-\lambda)}{5(R'-y)},
\]
where the equality uses $R_3=R_2s/(1+s)$ and the inequality follows from $s\le5$ and $R_2\le R'-y$. Use the highest index whose threshold plus $10^{-7}$ is at most this lower bound, defaulting to zero. Put $s_0:=(R'-y)/y-1$. We have
\[
\begin{aligned}
 \int_{.03}^{y'}\frac{4\widetilde H_i(R_2/z-1)}{R_2-z}\frac{\d z}{z}
 &=\frac4{R_2}\int_{R_2/y'-1}^{R_2/.03-1}\widetilde H_i(s)\frac{\d s}{s}\\
 &\ge\frac4{R'-y}\int_{s_0}^{5}\widetilde H_i(s)\frac{\d s}{s},
\end{aligned}
\]
where the equality is the substitution $s=R_2/z-1$ and the inequality uses $R_2\le R'-y$, $R_2/y'-1\le s_0$, and $R_2/.03>6$. Interpret the last integral as zero for $s_0\ge5$. Cut it at multiples of $1/200$, including the initial partial interval. For each resulting $[c,d]$ take $[m_-(c,d)\widetilde H_i((c+d)/2)]_{10^{13}}$. The function is constant in the interior. Multiply the sum by $4/(R'-y)$ and round down to denominator $Q$ to obtain $C_2'$.

The contribution of the interval $[x,X]$ is at most
\[
 [m_+(x,X)(U-\sum_{[y,Y]}[m_-(y,Y)\max(C_1,C_2')]_Q)]^{10^{18}}.
\]
The ordinary upper density increases with the first size, and the decrease is uniform. The reciprocal integration bound therefore applies. On the remaining interval from $a_-$ to $a$ we simply use the reference lower density. Summation gives the single-mark bound.

\textit{Sign of the single-mark bounds.}
We verify the nonnegativity needed when multiplying an upper bound by $m_+$. At a third size $v$ the upper density after the reductions used here is at least
\[
 \frac{1.054}{w}-1.2(1/w-1/v)\ge\frac{1.2}{v}-\frac{.146}{.012},
\]
where $w$ is the starting cutoff for the fourth-prime integral, the first expression follows from the bounds in Section~\ref{subsec:three_mark_estimate}, and the inequality uses $w\ge.012$. With a direct correction only, the same bound follows from $1.054/v$. At the second size $t$, the lower density used in the subtraction is at most
\[
\begin{aligned}
 \frac{1.2}{u}-\int_u^t (1.2/v-.146/.012)\frac{\d v}{v}
 &=\frac{1.2}{t}+\frac{.146}{.012}\log(t/u)\\
 &\le\frac{1.2}{t}+\frac{.146}{.012}\log(a/.03),
\end{aligned}
\]
where $u$ is the cutoff chosen for the pair, the equality evaluates the integral, and the inequality uses $.03\le u\le t\le a$. The direct pair bound corresponds to $u=t$. Thus the entire subtraction from the initial density at $.04$ is bounded above by
\[
 1.2(1/.04-1/a)+(.146/.012)\log(a/.03)\log(a/.04)<27,
\]
where the inequality follows from $\log(a/.03)<1.07$ and $\log(a/.04)<.78$. The initial density is at least $1.12/.04=28$. Taking lower bounds on the decreases and rounding the upper bound upwards preserve this sign.

Summing $n_J\lceil10^{10}I_J\rceil$ over the fifteen bands gives $B_1$.
\end{proof}

\subsection{Four prescribed primes and the positive part}\label{subsec:four_mark_lower}

\begin{lemma}[Four prescribed primes]\label{lem:quadruple_integral}
For $J=(0,0,0,1)$ one may take $b_J=8957060$ in the lower coefficient $b_J/10^{10}$. In particular $B_4=270055359000000$.
\end{lemma}

\begin{proof}
Use four intervals of width 750 in grid units with endpoints $x,X$ in band 1 and $y,Y$, $z,Z$, $t,T_1$ in band zero, replacing $a$ by $a_+$ at the lower edge. Impose $y\ge z\ge t$ on the interval indices. Set
\[
 m:=x+y+z+t,\qquad M:=X+Y+Z+T_1.
\]
In particular $M\le .4345<1/2$. Take $\lambda$ to be the maximum tested level over the fifteen nonempty subsets of the four marks, including those in which the last position is selected. Use zero when $\lambda-M\le 2a_+$. For an unselected last position, the additional full and complementary tests are both $M+T_1<\lambda$, which holds for every contributing level since $T_1\le .105<2a_+$. Retain only boxes with a nonzero lower estimate.

On these boxes a lower bound for the mean density is
\[
 [\frac2a(f_{\rm lin}((\lambda-M)/a)+f_{\rm lin}((\lambda-m)/a))]_Q+
 \mathcal C_h(\lambda-M,\lambda-m,M;a_-,a_+).
\]
The first term uses the chord on the interval of residual levels, and the second term is uniform on the box. Multiply successively by the four $m_-$ factors in decreasing order of size, rounding down at denominator $10^{18}$ after each multiplication. Include the symmetry divisor in the last multiplication. The number of boxes, including the ones with zero bound, is $194\binom{242}{3}=452578720$. Their total is $895706064480102/10^{18}$. The asserted integers follow by Definition~\ref{def:finite_integrals}.
\end{proof}

\begin{lemma}\label{lem:zero_four_patterns}
The positive part of $W'$ vanishes on each of the three patterns
\[
 J_1:=(5,15,15,16),\quad J_2:=(5,15,15,17),\quad J_3:=(6,15,15,16).
\]
\end{lemma}
\begin{proof}
On these patterns the only terms of $W$ besides the constant are the single marks. Their numerators are
\[
 n_{(5)}=109811321,\qquad n_{(6)}=101886792,\qquad n_{(15)}=31698113.
\]
Each enters with a minus sign. For each mark of label 15 the further deduction has numerator $d(x)$ at size $x$, as in Section~\ref{subsec:positive_weight_patterns}. In particular,
\[
 u_0=\frac{498543918}{1838400000},\qquad
 u_{18}=\frac{514960256}{1838400000}.
\]
The deduction is $15849056$ below $u_0$ in band 15. Throughout this band it is at least $7924528$ below $u_{18}$ and zero thereafter.

The numerators of $W$ with denominator $P$ are $6792453,6792453,14716982$, respectively, by subtracting the three single coefficients from $P$. On each of the first two patterns, one of the two primes of label 15 must have size below $.28$, since
\[
 .15175+2\cdot .28+.2945>1.
\]
The deduction for that prime alone has numerator at least $7924528>6792453$. On the third pattern one of those two primes must have size below $.271$, since
\[
 .16675+2\cdot .271+.2945>1.
\]
The corresponding numerator is $15849056>14716982$. Both comparisons use the actual size sum $\log_N(N-p)<1$. They apply before any passage to angular mass.
\end{proof}

\subsection{The signed sum}\label{subsec:signed_weight_choice}

\begin{definition}[Complete finite estimates]\label{def:finite_signed_vector}
For $J\in\mathcal J$, put
\[
 e_J:=\begin{cases}
 t_J,&J\in\mathcal E_{\rm f},\\
 \sigma_J10^5 b_J,&J\notin\mathcal E_{\rm f}.
 \end{cases}
\]
Here the retained pairs are $\mathcal P=\{(7,7),(6,8),(7,8),(8,8)\}$. The other retained counts are one singleton and 25 triples. Each remaining estimate is chosen for an entire count before summation.
\end{definition}

\begin{lemma}\label{lem:signed_row_improvement}
Before the common finite loss, the signed lower coefficient in units of $H_N$ is at least
\[
 \frac{S_{\rm new}}{18},\qquad S_{\rm new}:=\frac{66119865232667557281801503}{7\cdot10^{23}}.
\]
This exceeds the lower coefficient $S_0/18$ of Lemma~\ref{lem:signed_linear_sum} by more than $6141725694533/10^{15}$.
\end{lemma}
\begin{proof}
The fine estimates of Lemmas~\ref{lem:single_integrals}, \ref{lem:pair_integrals}, \ref{lem:triple_integrals} and~\ref{lem:quadruple_integral} combine with the retained estimates of Lemma~\ref{lem:unchanged_signed_inputs}. For $1\le k\le4$ we have
\[
 L_k(e)=(-1)^k10^5 B_k+
 \sum_{J\in\mathcal E_{\rm f}\cap\mathcal J_k}n_Jt_J.
\]
For instance $n_{(0,3)}=90000000$ includes the coarse contribution $58387598$, so the original fine numerator is $31612402$. The expanded coefficient already counts both contributions. Substituting the four sums and the 30 retained estimates gives
\[
\begin{aligned}
 L_1(e)&=-1568580460808230140442170,\\
 L_2(e)&=352924018881972634002010,\\
 L_3(e)&=-44580982062624905272088,\\
 L_4(e)&=27005535900000000000.
\end{aligned}
\]
Consequently
\[
\begin{aligned}
 S_{\rm new}&=B_0+10^{-22}\sum_{k=1}^4 L_k(e)\\
 &=\frac{66119865232667557281801503}{7\cdot10^{23}}\\
 &>S_0+18\cdot\frac{6141725694533}{10^{15}},
\end{aligned}
\]
where the first equality follows from Lemma~\ref{lem:signed_linear_sum}, the second substitutes the four integer sums and $B_0$, and the inequality follows by cross multiplication.
\end{proof}

\subsection{Refining two single counts and four pair counts}\label{subsec:finite_six_refinements}

\begin{lemma}\label{lem:finite_six_refinements}
The six complete counts below allow an additional increase of
\[
 R_6:=\frac{3120801144515327603}{9\cdot10^{22}}
\]
in the lower coefficient after division by 18, with the same absolute coefficient sum. The replacements have the same signs as in Lemma~\ref{lem:signed_row_improvement}.
\end{lemma}
\begin{proof}
We give the finite version of the calculation in Sections~\ref{subsec:asymptotic_averaging} and~\ref{subsec:asymptotic_recursion}. Only the rules for averaging, subdivision and rational arithmetic from those sections are used. All sieve inputs here are Lemmas~\ref{lem:signed_sieve_inputs} and~\ref{lem:verified_corrections}. In particular we keep a constant level on every box, stop at four marks and use only ordinary estimates and their corrections from Section~\ref{sec:sieve_corrections}.

For clarity, the identity underlying this calculation is
\[
 \frac C t=\frac C w-\int_w^t\frac C v\frac{\d v}{v},\qquad
 C:=1122918967134/10^{12}.
\]
Buchstab's identity has the same subtraction, with the last integrand coming from a count with one further prescribed prime. Hence upper errors above the reference density and lower errors below it add when the sign is reversed at the new prime. Use nonnegative upper bounds on these errors. The chord bounds in Lemmas~\ref{lem:asymptotic_grid}, \ref{lem:asymptotic_fixed} and~\ref{lem:asymptotic_moving} and the triangle calculation in Lemma~\ref{lem:asymptotic_recurse} are inequalities for the real integrals. They use no passage to the limit. This permits selection of a complete estimate on each parent before the finite distribution theorem is applied.

Use the integer rounding rules in the proof of Lemma~\ref{lem:asymptotic_gain}, including its local scales $D:=1149\cdot10^7$, $P_*:=10^{12}$ and $V_*:=10^{18}$. Use the following widths in units of $10^{-6}$ and stopping integers.
\[
\begin{array}{c|r|l|r}
 |J|&q_0&(q_1,\ldots,q_d)&T\\ \hline
 1&30&(95,235,460)&3000000\\
 2&42&(370,630)&7000000
\end{array}
\]
Begin at the exact band endpoints, including $a$. Take the upper sign for a single and the lower sign for a pair. The first coordinate is the larger size in a pair. With $m,M$ as in Section~\ref{subsec:ordinary_switched_estimates}, start at $.499999$. For each successive prefix inherit the previous level when permitted by the new square test. Also try every nonempty subset containing the new position. Use the largest admissible constant level, rounding the bound of Lemma~\ref{lem:signed_sieve_inputs} down at denominator $D$ after the $10^{-5}$ reserve. Thus the two residual endpoints are $x:=\lambda-M$, $y:=\lambda-m$.

Use at most index 2 for a lower and 3 for an upper correction. Take the largest such index satisfying $1-M\ge(\rho_i+10^{-7})(y+1/D)$, allowing index zero by $2\lambda\le1+s_0$. The corrections are the entries in Definition~\ref{def:asymptotic_defects}. They round the arrays proved valid in the proof of Lemma~\ref{lem:verified_corrections} down before the polynomial comparison. Use no correction unless $M+w<1/2$ and $x>2w$, with $w$ the upper endpoint for a moving cutoff. Use the uncorrected rule across 2 and the zero lower estimate where specified in Section~\ref{subsec:asymptotic_recursion}. Omit the alternative upper estimate $3.764/w$ throughout. For the next cutoff use $p_0:=\max(.012,\lfloor Dx/9\rfloor/D)$. The same lower limit is used in the stopping test. All other operations, including the order of testing cutoffs, the full contribution of each intervening interval, and the half mass on a repeated last interval, are as in that section.

We verify the ranges. The level from the first coordinate alone is at least $(1+h_1)/2-.000032$, where $h_1$ is its upper endpoint. Indeed on these first bands the first affine bound is minimal, and the width is at most $.000042$. This level stays admissible, since the later square tests are bounded by $h_1+4a$ for singles and $h_1+.1195+3a$ for pairs. The largest $M$ is at most $.18375+.1195+2a<.5$. For singles, before adjoining each further mark the respective residual lower endpoints exceed $.440,.353,.266$. For pairs the two bounds are $.288,.201$. Thus the new cutoff endpoints exceed $.0488,.039,.029$ for singles and $.031,.022$ for pairs. Every upper evaluation has ratio above 2. This includes the third position in the pair calculation since $.201>2a$. A lower evaluation at the fourth position may cross 2. All selected cutoffs and levels are constant on the parent cells, with the last prime itself allowed as a moving cutoff.

Order the six lists as $\mathcal L:=((0),(1),(0,5),(0,6),(1,5),(1,6))$. For $J\in\mathcal L$ put $d:=5$ for a singleton and $d:=1$ for a pair. Number the initial intervals of the largest prime from zero in increasing order. Let $I_{J,h}$ be the sum of the unsigned bounds just obtained for the boxes whose first index is $h$ modulo $d$. Set
\[
 r_J:=\sigma_J\sum_{h=0}^{d-1}\lfloor\sigma_J10^{15}I_{J,h}\rfloor,
 \qquad \Delta_J:=\sigma_J(r_J-10^5 b_J).
\]
Thus the sign gives an upper ceiling in each singleton class and a lower floor for a complete pair. The two single bands have 599 and 484 intervals. The four pairs have 590562 initial rectangles in total. None of the pairs belongs to $\mathcal P$. Subtracting the bounds of Lemmas~\ref{lem:single_integrals} and~\ref{lem:pair_integrals} gives
\[
\begin{aligned}
 (\Delta_J)_{J\in\mathcal L}={}&(16859852460,6452925411,19160226436,\\
 &\phantom{(}11541345233,13268312306,7941283649).
\end{aligned}
\]
Hence
\[
 \frac{\sum_{J\in\mathcal L}n_J\Delta_J}{10^{15}P}
 =\frac{6241602289030655206}{10^{15}P}=R_6,
\]
where the first step substitutes the six differences and the multipliers of Definition~\ref{def:signed_multipliers}, and the second uses $P=180000000$. The weight itself is unchanged.
\end{proof}

\subsection{Increasing six triple coefficients}\label{subsec:triple_coefficients}

\begin{definition}[Six changes of coefficient]\label{def:triple_changes}
For the ordered list of indices
\[
 ((1,4,5),(0,5,5),(2,3,5),(0,4,6),(2,4,4),(1,3,5))
\]
take the corresponding increments
\[
 (a_J):=(8113206,2830190,3962264,2877358,4056604,283018)
\]
and put $a_J:=0$ elsewhere. Define $\Delta:=\sum_J a_JM_J$ and $W^\dagger:=W'-\Delta/P$.
\end{definition}

\begin{lemma}\label{lem:triple_signed_cost}
The modification preserves the weight on primes and semiprimes and decreases the signed lower coefficient by at most
\[
 B_\Delta:=\frac{\sum_J a_Jb_J}{10^{10}P}
 =\frac{3396409622970982}{10^{10}P}.
\]
\end{lemma}

\begin{proof}
All six multiplicities vanish for fewer than three factors. In the order of Definition~\ref{def:triple_changes}, Lemma~\ref{lem:triple_integrals} gives
\[
 (b_J)=(162177825,176490751,157070790,243934032,52772180,151254867).
\]
The six terms enter with negative signs. Their scalar product with the increments gives the numerator of $B_\Delta$, and $\sum_J a_J=22122640$. The same subdivisions apply after the change.
\end{proof}

\begin{lemma}\label{lem:angular_reduction}
For each positive list of length five through seven affected by the increments, at most one position has label 15. If $B$ ranges over its regions of constant total deduction numerator $d_B$, the decrease in the integrated upper coefficient is at least
\[
 \frac{4000}{609P}\sum_B g_B\int_B \d\mu_L,\qquad
 g_B:=\min\{\Delta_L,[w_L-d_B]_+\},
\]
where $\Delta_L:=\sum_Ja_JM_J(L)$.
\end{lemma}

\begin{proof}
The identity $[W']_+-[W^\dagger]_+=g_B/P$ follows by taking the positive part on either side of the subtraction. On all other lists monotonicity suffices.

At most one position has label 15 on each list used here. Indeed, the minimum total in one of the six triples is at least $a+2\cdot.15175$. This excludes two such positions at lengths six and seven since $2a+2\cdot.15175+2\cdot.26275>1$. At length five use $c_5=0$ in Lemma~\ref{lem:angular_support}.

Retain the upper sieve on each angular region from Lemma~\ref{lem:signed_finite_transfer}. Write $p_L(x)$ for its unit coefficient before multiplication by the weight. The actual positive part has integrated upper coefficient at most the original one, since the averaging inequality of Lemma~\ref{lem:angular_support} bounds the positive part from above. On the lists used here the averaging is exact, as there is at most one position of label 15. Upper rounding of masses and lower rounding of savings can only increase the old bound. The decrease of the integrated coefficient on each of the selected lists is at least
\[
 \frac1P\sum_{B\subseteq L}g_B\int_B p_L(x)\,\d\mu_L
 \ge\frac{4000}{609P}\sum_{B\subseteq L}g_B\int_B \d\mu_L,
\]
where the first expression uses the pointwise difference of weights and the inequality follows from Lemma~\ref{lem:angular_unit_bound}. This compares two upper bounds using the same sieve on the same sets. It does not require a lower estimate for a count of prime tuples.
\end{proof}

\begin{definition}[Angular polynomials]\label{def:angular_regions}
For each list with no label 15, take the entire region as $B$ and put $d_B:=0$. Otherwise split that one coordinate at $u_0,u_4,u_{18}$. The four successive values of $d_B$ are $15849056,10188679,7924528,0$. These are unions of the original deduction intervals. Use only regions with positive measure and $g_B>0$.

Write $l_i,h_i$ for the endpoints of coordinate $i$ in $B$. We require $\sum_i l_i<1<\sum_i h_i$. Put
\[
 R_B:=1-\sum_i l_i,\qquad H_i^*:=\min(h_i,l_i+R_B),\qquad
 c_i:=(l_i+H_i^*)/2.
\]
The upper cutoff $H_i^*$ removes no point of the open slice. Set $u_i^*:=1-x_i/c_i$ and define
\[
 Q_B(x):=\frac1{\prod_i c_i}\sum_{\substack{j_i\ge0\\\sum_i j_i\le5}}\prod_i(u_i^*)^{j_i}.
\]
\end{definition}

\begin{lemma}\label{lem:angular_polynomial}
For $x_i>0$, we have $Q_B(x)\le 1/\prod_i x_i$.
\end{lemma}
\begin{proof}
For real $z$, Taylor's formula with integral remainder gives $e^z\ge\sum_{j=0}^5 z^j/j!$, since the remainder is $z^6\int_0^1 e^{tz}(1-t)^5\,\d t/5!$. In this inequality put $z:=\sum_i u_i^*t_i$, multiply by $e^{-\sum_i t_i}$ and integrate over $t_i\ge0$. The exponential integral factors into $\prod_i(1-u_i^*)^{-1}$. On expanding each power by the multinomial theorem, the factorials cancel because $\int_0^\infty e^{-t}t^j\,\d t=j!$. Dividing by $\prod_i c_i$ gives the claim even when the $u_i^*$ have different signs.
\end{proof}

\begin{lemma}\label{lem:angular_savings}
The decrease in the upper coefficient of the positive part from lengths five through seven is at least
\[
 G:=\frac{5371063143455743596092417}{27405\cdot10^{23}}.
\]
On $J_1$ of Lemma~\ref{lem:zero_four_patterns} there is a further saving of at least $G_4:=7732337691/10^{15}$.
\end{lemma}

\begin{proof}
For each $S\subseteq\{1,\ldots,k\}$ define
\[
 z_i:=\begin{cases}H_i^*&i\in S,\\l_i&i\notin S,\end{cases}
 \qquad r_S:=1-\sum_i z_i.
\]
Omit the terms with $r_S\le0$. Put
\[
 C_{S,\nu}:=[y^\nu]Q_B(z_1+y_1,\ldots,z_k+y_k),\qquad |\nu|:=\sum_i\nu_i,
\]
where the brackets extract the coefficient of $\prod_i y_i^{\nu_i}$. Let $m_j$ be the multiplicity of label $j$ in $L$. Put
\[
 I_B:=\frac{1}{\prod_j m_j!}
 \sum_{S:r_S>0}(-1)^{|S|}
 \sum_{|\nu|\le5} C_{S,\nu}\frac{r_S^{k-1+|\nu|}\prod_i\nu_i!}{(k-1+|\nu|)!}.
\]
The outer sum imposes the upper endpoints by inclusion-exclusion. After the translation $x_i=z_i+y_i$, the integral of $y^\nu$ on $y_i\ge0$, $\sum_i y_i=r_S$, against $\d y_1\cdots \d y_{k-1}$ is the factorial expression in the inner sum. This follows by successive integration from $\int_0^t x^a(t-x)^b\,\d x=t^{a+b+1}a!b!/(a+b+1)!$ for nonnegative integers $a,b$. The factorial divisor restores the ordering on repeated intervals. Hence Lemma~\ref{lem:angular_polynomial} gives $\int_B \d\mu_L\ge I_B$.

For each length $k$ define $N_k:=\sum_B g_B\max(0,\lfloor10^{20}I_B\rfloor)$. Summing over the multiplicities in Lemma~\ref{lem:angular_support}, with the restrictions above, gives
\[
\begin{array}{c|r|r}
 k&\#B&N_k\\ \hline
 5&176&3082189072138276907632644\\
 6&2222&2013901545877233809423711\\
 7&1712&274972525440232879036062
\end{array}
\]
For example, on $(0,0,4,6,24)$ we have $w_L=7924525$, $g_B=2\cdot2877358=5754716$ and $\lfloor10^{20}I_B\rfloor=21507963666250739$. For length six there are $1553$ regions without label 15 and $170,160,172,167$ from its four successive intervals. At length seven three of the floors vanish. Thus the extra decrease of the positive-part coefficient after division by 18 is at least
\[
 G=\frac{4000}{609\cdot10^{20}P}\sum_{k=5}^7 N_k
 =\frac{5371063143455743596092417}{27405\cdot10^{23}}
 >\frac{1959884380023}{10^{15}},
\]
where the equality uses the three integer sums and the inequality follows by clearing denominators.

An independent check uses Lemma~\ref{lem:angular_mass_enclosures}. In its inclusion-exclusion formula use the endpoints of $B$ in place of the full intervals. Multiply by $g_B/10^7$ instead of $[w_L]_+/10^7$. For $k=5,6,7$, respectively, the lower floors of $10^{17}\sum_B (g_B/10^7)\int_B \d\mu_L$ are
\[
 (308218937452461,201390181817102,27497260393835).
\]
The upper ceilings exceed the corresponding floors by one. Multiplying each lower floor by $10^{10}$ gives an integer exceeding the corresponding $N_k$. The polynomial calculation alone suffices for $G$.

\textit{The deduction on the first four-factor pattern.}
The averaging inequality of Lemma~\ref{lem:angular_support} loses a positive quantity on $J_1$ of Lemma~\ref{lem:zero_four_patterns}. We evaluate part of this loss directly. Write $w:=6792453$ and let $x_2\le x_3$ be the two sizes of label 15. The upper bound for the positive part in Lemma~\ref{lem:signed_finite_transfer} uses the average, before integration,
\[
 \frac{[w-2d(x_2)]_++[w-2d(x_3)]_+}{2P}.
\]
Indeed, the deduction for a subinterval containing $j$ of these two positions is $(j/2)\min(w,2d)/P$ in that bound. Subtracting the sum of these deductions from $w/P$ gives the displayed average. Thus the original estimate pays for this average even though the actual positive part is zero. We use the same upper sieve on the same angular regions, as in the comparison for $G$.

Restrict the larger of the two sizes to $x_3\ge u_{18}$. Put
\[
 l:=(.15175,.26275,u_{18},.2945),\qquad
 h:=1-\sum_{j=1}^4 l_j=312721/28725000.
\]
The resulting slice is exactly $x_j=l_j+y_j$, with $y_j\ge0$ and $\sum_j y_j=h$, up to null sets. In fact
\[
 h<\min\{.16675-.15175,u_{18}-.26275,.2945-u_{18},.315-.2945\}.
\]
Hence every upper endpoint and the ordering are automatic. On this slice $2d(x_2)>w$ and $d(x_3)=0$. The average is therefore $w/(2P)$. There is no ordering divisor since the two positions of label 15 now have disjoint intervals.

Let $I$ be its angular mass. In the proof of Lemma~\ref{lem:angular_polynomial} the centers can be any positive numbers, since the only condition on $1-x_i/c_i$ for the exponential integral is that it be below one. Take $c_i:=l_i$. We get
\[
\begin{aligned}
 I&\ge \frac{h^3}{\prod_i l_i}
 \sum_{j=0}^5\frac{(-h)^j}{(3+j)!}
 \sum_{\nu_1+\cdots+\nu_4=j}\prod_{i=1}^4\frac{\nu_i!}{l_i^{\nu_i}}\\
 &>\frac{62394164359945}{10^{18}},
\end{aligned}
\]
where the first step integrates the polynomial term by term by the simplex integral above and the second follows by clearing denominators in the 126 terms. The decrease in the normalized upper coefficient is at least
\[
 \frac{4000}{609}\frac{w}{2P}I>G_4,\qquad G_4=\frac{7732337691}{10^{15}},
\]
where the factor $4000/609$ follows from Lemma~\ref{lem:angular_unit_bound} and the strict inequality follows by multiplication. This decrease is disjoint from $G$, which uses only lengths five through seven. The endpoint $u_{18}$ already occurs among the original deductions. No further subdivision is needed.
\end{proof}

\subsection{The excluded pairs and the finite loss}\label{subsec:excluded_pair_comparison}

\begin{proof}[Proof of Theorem~\ref{thm:signed_goldbach}]
We verify the finite bounds for Lemma~\ref{lem:signed_finite_transfer}. The initial roughness count and its coefficient are unchanged. Lemma~\ref{lem:weight_cap_check} gives the original norm. The absolute sum after expansion, before division by 18, is bounded by
\[
 A:=739.3281823+\frac{5\cdot58387598+2\cdot43869536+3\cdot27821561}{10^7}
 =785.6423568.
\]
The multipliers $5,2,3$ count the additional occurrences when one term is replaced by six, three, and four terms, respectively. The increase on the six triples gives the new bound
\[
 A^\dagger:=A+22122640/10^7=787.8546208<1000.
\]
We use $\epsilon(A^\dagger)=21\cdot10^{-6}+3\cdot10^{-7}A^\dagger/18$. The additional terms use the same marked families and the same signs. On each angular region the new positive part is no larger than the old one. The cuts at the deduction endpoints were already present, and the integration of the polynomial on the limiting plane adds no cuts on the primes.

When a new ordinary descendant inherits the level, the previously selected subset stays fixed and all appended marks lie in its complement. In particular each newly required complementary test is the same as the corresponding full test. The original distribution estimate is used on the whole family in a box, with the total level fixed there. A cut meeting an endpoint of a box is imposed on the primes themselves. The boundary between an inherited lower bound and zero is $3t=R$, with zero contribution on the boundary. Thus this change also uses only a linear cut.

The added cutoffs are at least $.012$. For the pairs the two additional ranges have reciprocal masses below $1.2$ and $2$, since the lower endpoints are at least $.028$ and $.012$ and the upper endpoint is at most $.087033$. For the single marks the three additional ranges have masses below $.8,1.1,2$, respectively, from lower endpoints $.04,.03,.012$. Thus the sum of the products of successive masses, including the empty product, is below $5$ in either case. This is within the factor $2\cdot 5^2$ for additional integrations in the cutoff allowance. All arguments entering a correction are tested on closed intervals, with ordinary sieve estimates on the remaining parts. The forty generations and at most five outer steps give at most 45 steps. An upper bound for the number of prescribed primes on a path is $1+4+2\cdot440+6=891<900$. At a cutoff equal to a marked prime the possible repeated prime belongs to the square exceptions. A strict separation of the cutoff and the last mark can also be made by lowering the cutoff by $10^{-15}$ in the exponent and charging the intervening interval in the cutoff allowance of Lemma~\ref{lem:signed_finite_transfer}. For example the number of integers below $N$ divisible by the square of any integer at least $N^{.012}$ is at most $N/(N^{.012}-1)$. The selected starting cutoffs are constant on their respective boxes. In the estimate for the larger single marks, the final upper cutoff is either the third prime itself or a fixed smaller cutoff on a subinterval. Order faces and faces for the ratio of a residual level to a prime size are linear after multiplication by that positive size.

For clarity, the fixed-chart bound in Lemma~\ref{lem:signed_finite_transfer} permits fewer than $10^{169}$ charts. Apart from the outer coordinates, the factors for the initial regions, permutations of labels, angular grids, subintervals, modulus choices, length classes, terminal pieces and remaining subdivisions are bounded by
\[
 T_0:=10^{35}(3\cdot10^{15})8001^2\cdot20\cdot127^8\cdot6^{40}\cdot96\cdot10^{12}\cdot10^{25}.
\]
For pairs, the band lengths are at most $.01825$. Each fine coordinate uses fewer than 10000 intervals, the third uses fewer than 1400 and the fourth uses fewer than 450. For triples these bounds are 400 per marked coordinate and 720 for the fourth. For single marks of indices 10 through 14 the bounds are 40000, 10000 and 1200, with at most 801 intervals in the changed variable. For indices 0 through 9 the bounds are 310, 800, 900 and 700, including the triangle. The four prescribed marks require at most 240 intervals per coordinate. For Lemma~\ref{lem:finite_six_refinements} the single bands need at most 610 initial intervals and the next three coordinates at most 440, 220 and 140, respectively, including the triangle. The pairs need at most 440 intervals in each initial coordinate and at most 200 and 120 in the next two. These bounds follow by dividing the available range above each stated lower endpoint by the corresponding width and allowing a final partial interval. The lower endpoints also lie above the respective cutoffs used for the reciprocal mass bounds. Each cutoff is chosen once. Allowing an extra factor for each optimized inner cutoff, at most sixteen subset choices and four alternatives gives the bound
\[
\begin{aligned}
 64T_0(&32001^3\cdot752^2+10000^2\cdot1400\cdot450^2\\
       &+400^3\cdot720^2+40000\cdot10000\cdot1200\cdot801\\
       &+310\cdot800\cdot900^2\cdot700^2+240^4\\
       &+610\cdot440^2\cdot220^2\cdot140^2+440^2\cdot200^2\cdot120^2)<10^{169}.
\end{aligned}
\]
The first summand covers the original regions. The subdivision into smaller rectangles is already counted at the finer width, which divides both parent widths. The 40 iterations with the child counts in Lemma~\ref{lem:verified_corrections} fit the same finite error allowance. Thus the finite loss is paid once for the entire signed sum.

Set $b:=b_*=321139/459204$. For an excluded product $n=rq$ with $q^b<r\le q$, one has $\log r/\log n>b/(1+b)$. The truncation $n<N/(1+\log N)^{12}$ is included in the finite loss. Above it $\log_N n>.99$, since $12\log(1+\log N)<.01\log N$ throughout the stated range. Consequently
\[
 .4<.99b/(1+b)<\log_N r\le \log_N q\le 1/(1+b)<.6,
\]
where the lower bound for $r$ follows from the product truncation and the upper bound for $q$ follows from $q^{1+b}<n<N$. Both sizes exceed $.2945$, so $W^\dagger=W'=1$ by Lemma~\ref{lem:weight_cap_check}. The three savings in the excluded-pair estimate concern the primes in the sieve modulus and are independent of the position of the angular wall. The new angular wall is $459204\log r=321139\log q$. Its coefficients are at most $10^6$ and equality is impossible by unique factorization. In the coordinate $\log r/\log n$ only the endpoint changes, so the bound for the complete product in Lemma~\ref{lem:signed_finite_transfer} applies.

The angular mass is $\int_{b/(1+b)}^{1/2}\d t/(t(1-t))=\log(1/b)$. Put $z:=(1-b)/(1+b)$. Then
\[
 K\log(1/b)\le K(2\sum_{j=0}^{23}\frac{z^{2j+1}}{2j+1}
       +\frac{2z^{49}}{49(1-z^2)})<\frac{2372374563675015}{10^{15}},
\]
where the first inequality bounds the remaining positive series by a geometric sum and the second follows by rational arithmetic.

On each squarefree rough complement subtract $[W^\dagger]_+$ from $W^\dagger$ if there are at least three prime factors, and subtract one for an excluded semiprime. The result is at most the indicator defining $D_b(N)$, since the six added terms vanish on primes and semiprimes and Lemma~\ref{lem:weight_cap_check} applies there. Each admissible complement determines a unique prime summand.

Put $C_*:=2372374563696393/10^{15}$. Before excluding the pairs we have a lower coefficient of at least
\[
\begin{aligned}
 T_0'&:=\frac{S_{\rm new}-50.61008897929524-1.14535255548448}{18}+R_6,\\
 T&:=T_0'+G-B_\Delta-\epsilon(A^\dagger)\\
 &=\frac{13003012473125018428036861339}{5481\cdot10^{24}}\\
 &>\frac{2372379579114216}{10^{15}}>C_*,
\end{aligned}
\]
where the first line uses Lemmas~\ref{lem:signed_row_improvement}, \ref{lem:signed_finite_transfer} and~\ref{lem:finite_six_refinements}, the second includes the angular decrease and signed cost of Lemmas~\ref{lem:angular_savings} and~\ref{lem:triple_signed_cost} and the common error, the equality substitutes the exact rational values, and the inequalities follow by clearing denominators. The angular deduction in the first line uses the full published bound. At this stage $T$ includes no saving on the three patterns in Lemma~\ref{lem:zero_four_patterns} and no gain from rounding the original masses.
We obtain
\[
\begin{aligned}
 \frac{D_b(N)}{H_N}
 &\ge T-K\log(1/b)\\
 &>\frac{2372374563696393-2372374563675015}{10^{15}}\\
 &=\frac{21378}{10^{15}},
\end{aligned}
\]
where the first step uses the pointwise comparison and the bound for the excluded pairs, the second uses the lower bound on $T$ and the upper bound on the logarithm, and the third is exact subtraction.

The same argument applies at $b_1=62584/89471$. Its angular interval is smaller and both coefficients of its wall remain below $10^6$. We have
\[
 \frac{D_{b_1}(N)}{H_N}\ge T-K\log(1/b_1)>C_*-2.370944264945>\frac{1430}{10^6},
\]
where the first step uses the comparison at this cut, the second uses $T>C_*$ and the same logarithm bound with $z=(89471-62584)/(89471+62584)$, and the third follows by subtraction.

For the finer cut we use the actual sizes of the twenty deductions. Their numerators sum to
\[
 15849056+4\cdot10188679+14\cdot7924528=167547164.
\]
Replacing the common upper bound in Lemma~\ref{lem:weight_cap_check} gives the absolute coefficient sum
\[
 A_{\rm f}:=A^\dagger-\frac{20\cdot15849056-167547164}{10^7}=772.9112252.
\]
This changes only the error estimate. In the signed sum the deductions were already counted with their actual sizes. The initial count retains its separate allowance. We can also remove $G_4$ from the upper bound on the positive part. Put
\[
\begin{aligned}
 T_{\rm f}&:=T+G_4+\epsilon(A^\dagger)-\epsilon(A_{\rm f})\\
 &=T+\frac{7732337691}{10^{15}}+\frac{3\cdot149433956}{18\cdot10^{14}}\\
 &>\frac{2372387560508500}{10^{15}},
\end{aligned}
\]
where the equality substitutes the linear error allowance and the inequality uses the exact rational expression for $T$. The wall for $b_{\rm f}$ has coefficients below $10^6$ and satisfies $.99b_{\rm f}/(1+b_{\rm f})>.4$ and $1/(1+b_{\rm f})<.6$. Therefore
\[
\begin{aligned}
 D_{b_{\rm f}}(N)/H_N&\ge T_{\rm f}-K\log(1/b_{\rm f})\\
 &>\frac{2372387560508500-2372387560507138}{10^{15}}\\
 &=\frac{1362}{10^{15}},
\end{aligned}
\]
where the first step uses the same pointwise comparison, the second uses the lower bound on $T_{\rm f}$ and the logarithm estimate with $z=(193529-135342)/(193529+135342)$, and the third is subtraction.

Finally $C_N\ge C_2>1/2$, since the factors in the first product defining $C_N$ are a proper subset of those in the telescoping product $\prod_{j=2}^\infty(1-j^{-2})=1/2$. Cross multiplication gives $b_{\rm f}<.69933705027<b_*<.69933842040<62584/89471<.69948922$.

Set $b_3:=342535/489799$. Both wall coefficients are below $10^6$, with $.99b_3/(1+b_3)>.4$ and $1/(1+b_3)<.6$. At $z:=(1-b_3)/(1+b_3)$ the preceding 24-term estimate yields $K\log(1/b_3)<2372379579110164/10^{15}$. Thus
\[
 D_{b_3}(N)>(4052/10^{15})H_N,\qquad b_3<.69933789167,
\]
by subtraction and cross multiplication. This uses the same threshold as Theorem~\ref{thm:signed_goldbach}.

Among rational cuts with denominator at most $10^6$, the least positive one for which $C_*-K\log(1/b)>0$ is $b_*$. Indeed, put $b_0:=463104/662203$, $z_0:=(1-b_0)/(1+b_0)$. Then
\[
 K\log(1/b_0)>2K\sum_{j=0}^{23}\frac{z_0^{2j+1}}{2j+1}
 > C_*+\frac{9816}{10^{15}},
\]
where the first inequality drops the positive remainder and the second is rational arithmetic. Let $p,q$ and $r,s$ be the displayed numerators and denominators of $b_*$ and $b_0$, respectively. Direct multiplication gives $ps-qr=1$ and $q+s>10^6$. If $r/s<h/k<p/q$ with positive integers $h,k$, then
\[
 k=q(sh-rk)+s(pk-qh)\ge q+s,
\]
where the equality uses $ps-qr=1$ and the inequality uses positivity and integrality of both differences. Thus every smaller positive cut with this denominator bound is at most $b_0$, and the expression using $C_*$ there is negative.
\end{proof}

\subsection{Combining the complete counts in the limit}\label{subsec:combined_counts}

\begin{theorem}\label{thm:combined_counts}
Put $b_\infty:=88981/127367$ and $b_2:=230446/329851$. Then
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{D_{b_\infty}(N)}{H_N}>\frac{55801}{10^{15}},\qquad
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{D_{b_2}(N)}{H_N}>\frac{14455}{10^{15}}.
\]
In particular every sufficiently large even $N$ has $\gg N/(\log N)^2$ distinct primes $p$ with $N=p+rq$, where $q$ is prime, $r$ is either 1 or a prime and $r\le q^{b_\infty}$. Here $1+b_\infty<1.69861895154$.
\end{theorem}

\begin{proof}
Take the finite vector $e$ of Definition~\ref{def:finite_signed_vector} with the six refinements of Lemma~\ref{lem:finite_six_refinements}. Specifically, for these six lists replace $e_J$ by $(-1)^k r_J$, where $k:=|J|$. This counts $R_6$ exactly once. The multiplier in absolute value is $(n_J+a_J)/P$. Whenever $a_J>0$, the estimate is still $-10^5 b_J$, as in Lemma~\ref{lem:triple_signed_cost}.

Write $v_J:=10^{15}d'_J$ for the signed integer from the proof of Lemma~\ref{lem:asymptotic_gain}. Its absolute value is the integer denoted there by $b_I$ at $I=J$, including the nine counts whose estimates are retained there. Its sign is $(-1)^k$. By Lemmas~\ref{lem:asymptotic_admit}, \ref{lem:asymptotic_recurse} and the individual estimates in the proof of Lemma~\ref{lem:asymptotic_gain}, this gives a lower bound $v_J/10^{15}$ for the limit inferior of the signed count in units of $H_N$. Indeed the marked primes in Definition~\ref{def:asymptotic_count} are ordered by size, so each subset with the prescribed multiplicities occurs once. The cutoff on the remaining factors is $a$ in both counts. Removing repeated prime factors changes the normalized count by $o(1)$, since there are at most $1/a$ prime factors and $\sum_{j\ge N^a}N/j^2=O(N^{1-a})$.

For six pairs we refine the limiting estimate once more. In the calculation of Lemma~\ref{lem:asymptotic_gain} change only the widths to $(190,710,1080,1370)$ in units of $10^{-6}$, keeping the stopping integer $7000000$. Use the full limiting rule of that lemma, including the fifth mark. In this calculation there are 39560 initial rectangles. The upper endpoints and all tests on a shortened final cell are evaluated at the shortened endpoint. Denote the resulting lower floors at scale $10^{15}$ by $v_J^*$. They are
\[
\begin{array}{c|rrr}
 &j=5&j=6&j=7\\ \hline
 v_{(0,j)}^*&223513534688386&227365340436760&140689724754424\\
 v_{(1,j)}^*&152244055604531&153592720198738&94223552158889
\end{array}
\]
Replace $v_J$ by $\max(v_J,v_J^*)$ on these pairs. This change affects only the present comparison. The totals in Lemma~\ref{lem:asymptotic_gain} use its original widths.

Select the limiting estimate exactly when $v_J>e_J$. This choice concerns an entire signed count before summation. The estimates retained from Theorem~\ref{thm:signed_goldbach} cost at most the same $\epsilon(A^\dagger)$, since their error bounds use absolute coefficients and omitting terms can only decrease that sum. The finitely many replacements together cost $o(1)$ after normalization. The multipliers in $W^\dagger$ have not changed, so neither the positive part nor the deductions require a new estimate.

Put $F_k:=\sum_{J\in\mathcal J,\ |J|=k}(n_J+a_J)[v_J-e_J]_+$. For instance $J=(1,4,5)$ contributes
\[
 (12075472+8113206)(16217782500000-15964029299026)
 =5122941665933372372.
\]
Summing the integer products gives
\[
\begin{array}{c|r|r|r}
 k&\#J&\#\{J:v_J>e_J\}&F_k\\ \hline
 1&16&6&94588903042570056716\\
 2&83&73&768455500839259102778\\
 3&86&77&361724945029872035378\\
 4&1&1&126552875455800000
\end{array}
\]
With $T$ as in the proof of Theorem~\ref{thm:signed_goldbach}, the resulting coefficient before the exclusion of pairs is at least
\[
\begin{aligned}
 T_2&:=T+\frac{\sum_{k=1}^4 F_k}{10^{15}P}\\
 &=T+\frac{1224895901787156994872}{18\cdot10^{22}}\\
 &=\frac{13040310553334437358530713739}{5481\cdot10^{24}}\\
 &>\frac{2379184556346366}{10^{15}}>\frac{2379034683860050}{10^{15}},
\end{aligned}
\]
where the first equality adds the four contributions and uses $P=18\cdot10^7$, the second substitutes the exact value of $T$, and the inequalities follow by clearing denominators.

The two coefficients of the wall for $b_2$ are below $10^6$. The inequalities $.99b_2/(1+b_2)>.4$ and $1/(1+b_2)<.6$ ensure that the excluded pairs above the truncation have weight one and satisfy the size conditions of Lemma~\ref{lem:signed_finite_transfer}. Thus
\[
\begin{aligned}
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{D_{b_2}(N)}{H_N}
 &\ge T_2-K\log(1/b_2)\\
 &>\frac{2379034683860050-2379034683845595}{10^{15}}\\
 &=\frac{14455}{10^{15}},
\end{aligned}
\]
where the first step applies the same indicator inequality as in Theorem~\ref{thm:signed_goldbach}, the second uses the bound on $T_2$ and the logarithm estimate there with $z=(329851-230446)/(329851+230446)$, and the third is subtraction. The assertion on the number of primes follows from $C_N>1/2$.

The stronger lower bound for $T_2$ also applies to $b_4:=571307/817764<.69862087351$. Both wall coefficients are below $10^6$, and $.99b_4/(1+b_4)>.4$ and $1/(1+b_4)<.6$. Substitution of $z=(817764-571307)/(817764+571307)$ in the 24-term upper bound gives $K\log(1/b_4)<2379184556335194/10^{15}$. Consequently
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{D_{b_4}(N)}{H_N}
 >\frac{2379184556346366-2379184556335194}{10^{15}}
 =\frac{11172}{10^{15}},
\]
where the first step uses the same comparison for this angular wall and the second is integer subtraction.

For $b_\infty$ we retain the saving $G_4$ and charge the finite cutoff error only on the counts still using a finite estimate. Let $\mathcal H:=\{J\in\mathcal J:v_J\le e_J\}$. For $k=1,\ldots,4$ put
\[
 Y_k:=\sum_{\substack{J\in\mathcal H\\ |J|=k}}(n_J+a_J).
\]
The same comparisons as for $F_k$ give
\[
 (Y_1,Y_2,Y_3,Y_4)=(859245283,243018868,191603773,0).
\]
There are ten single counts, ten pair counts and nine triple counts. The 157 remaining estimates have total error $o(1)$ in units of $H_N$. Each contributes one fixed multiple of a term tending to zero. The two counts for $\circ$ and all the subinterval deductions retain their finite estimates. Hence the argument of $\epsilon$ for the retained terms is
\[
 A_\infty:=\frac{2\cdot53207547+167547164+\sum_kY_k}{10^7}=156.7830182.
\]
We keep the full constant term of $\epsilon$, including the separate allowance for the initial count. This calculation uses the cutoff error per unit of absolute coefficient in Lemma~\ref{lem:signed_finite_transfer}. It leaves the pointwise weight unchanged. Put
\[
\begin{aligned}
 T_\infty&:=T_2+G_4+\epsilon(A^\dagger)-\epsilon(A_\infty)\\
 &=T_2+\frac{7732337691}{10^{15}}+\frac{3\cdot6310716026}{18\cdot10^{14}}\\
 &>\frac{2379202806544101}{10^{15}},
\end{aligned}
\]
where the equality substitutes the two absolute coefficient sums and the inequality uses the exact value of $T_2$. Both coefficients of the new wall are below $10^6$. Since $.99b_\infty/(1+b_\infty)>.4$ and $1/(1+b_\infty)<.6$, we obtain
\[
\begin{aligned}
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{D_{b_\infty}(N)}{H_N}
 &\ge T_\infty-K\log(1/b_\infty)\\
 &>\frac{2379202806544101-2379202806488300}{10^{15}}\\
 &=\frac{55801}{10^{15}},
\end{aligned}
\]
where the first step uses the comparison on the new sector, the second uses the lower bound on $T_\infty$ and the logarithm estimate with $z=(127367-88981)/(127367+88981)$, and the third is subtraction.

\end{proof}

\subsection{A bound on the effect of changing the coefficients}\label{subsec:coefficient_limit}

\begin{definition}[Variable coefficients]\label{def:varying_coefficients}
Use $\mathcal J$ from Definition~\ref{def:signed_multipliers} and $e_J,v_J$ from the proof of Theorem~\ref{thm:combined_counts}, including both sets of six refinements. Put $s_J:=\max(e_J,v_J)/10^{15}$ and let $h_i:=v_i/10^{14}$ denote the twenty unsigned subinterval costs from Section~\ref{subsec:unchanged_signed_terms}. For $0\le\eta\le1$ and arbitrary nonnegative real numbers $c_J,g_i$, define
\[
\begin{aligned}
 V&:=1-\eta\mathbf 1_{m_0>0}+\sum_{J\in\mathcal J}\sigma_Jc_JM_J-\sum_{i=0}^{19}g_i m_i',\\
 R&:=(1-\eta)R_a+\eta R_{.105}+\sum_{J\in\mathcal J}c_Js_J-\sum_{i=0}^{19}g_i h_i.
\end{aligned}
\]
Here $V$ is evaluated on ordered factor sizes at least $a$. Let $\mu_k$ be the measure of Section~\ref{subsec:positive_weight_patterns} over the whole ordered slice of length $k$, with total size one. We omit all finite losses, charge nothing for even lengths at least four and use the coefficient 4 on odd lengths at least three.
\end{definition}

\begin{lemma}\label{lem:odd_slice_bound}
For every choice of the multipliers above,
\[
 R-4\sum_{k\in\{3,5,7,9,11\}}\int [V]_+\,\d\mu_k\le4.
\]
\end{lemma}
\begin{proof}
For a lower cutoff $z$ and total size $t\ge z$, let $O_z(t)$ and $E_z(t)$ be the sums of the ordered slice integrals over odd and positive even lengths respectively, with $x_j\ge z$ and $\sum_j x_j=t$. The singleton contributes $1/t$. Multiplying the density by $t=\sum_j x_j$ cancels one denominator at a time. Without ordering, the $k$ possible choices change the divisor $k!$ to $(k-1)!$. Thus
\[
 tO_z(t)=1+\int_z^{t-z}E_z(u)\,\d u,\qquad
 tE_z(t)=\int_z^{t-z}O_z(u)\,\d u,
\]
where an empty range contributes zero. Consequently
\[
 O_z(t)=F(t/z)/z,\qquad E_z(t)=f(t/z)/z.
\]
Indeed $tO_z(t)=1$ up to $3z$ and $tE_z(t)=0$ up to $2z$. Differentiation gives the defining equations of Section~\ref{subsec:ordinary_switched_estimates}, which determine the two functions successively on intervals of length $z$.

Let $\mathcal I$ denote integration over all odd lengths at cutoff $a$ and total one, including the singleton. For a list $J$ with label multiplicities $k_i$, put
\[
 L_J:=\prod_{i=0}^{15}\frac{(\log(e_{i+1}/e_i))^{k_i}}{k_i!}.
\]
In $\mathcal I(M_J)$, separate the chosen factors from the rest. Their reciprocal measure on the prescribed intervals has total mass $L_J$. Indeed, sorting the chosen and remaining factors separately and then interleaving them counts exactly the choices in $M_J$. The residual total $t$ is greater than $a$, since for at most three marks $3\cdot.2945<1-a$, and the only list of length four is $(0,0,0,1)$. The remaining density is $O_a(t)$ for even $|J|$ and $E_a(t)$ for odd $|J|$.

Put $c:=2e^{-\gamma}$. We have
\[
 1.12291<4f(8)\le c\le4F(8)<1.12293,
\]
where the inner bounds use monotonicity and the limit in Lemma~\ref{lem:fixed_regions_distribution}. For the outer bounds, the first recurrence of Lemma~\ref{lem:sieve_mesh_bounds} gives
\[
 10^{13} B_{8J_0}^-=22458332064173,\qquad 10^{13} A_{8J_0}^+=22458426593927.
\]
In particular $4F(s)\ge c\ge4f(s)$ for all $s>0$.

For the four lengths the signed estimates satisfy
\[
\begin{aligned}
 \min_{|J|=1}a|s_J|/L_J&>1.12312,&
 \max_{|J|=2}a|s_J|/L_J&<1.11880,\\
 \min_{|J|=3}a|s_J|/L_J&>1.18013,&
 \max_{|J|=4}a|s_J|/L_J&<.54951.
\end{aligned}
\]
Also $\min_i ah_i/\log(u_i/u_{i-1})>1.25505$. For these checks, bound each $\log(H/L)$ with $y:=(H-L)/(H+L)$ by the sum $2\sum_{j=0}^{23}y^{2j+1}/(2j+1)$ below and the same sum plus $2y^{49}/(49(1-y^2))$ above. Use the upper endpoints for the minima and the lower endpoints for the maxima. The extremal lists in order are $(0),(0,0),(0,0,0),(0,0,0,1)$, and the minimum over subintervals occurs at $i=0$.

For even $|J|$ the remaining density is at least $c/(4a)$, and for odd $|J|$ it is at most $c/(4a)$. Hence $s_J\le4\sigma_J\mathcal I(M_J)$ and $-h_i\le-4\mathcal I(m_i')$. The two starting terms satisfy $zR_z<1.12291$ for $z=a,.105$. Moreover $\mathcal I(1)=O_a(1)$ and $\mathcal I(\mathbf 1_{m_0=0})=O_{.105}(1)$. It follows that
\[
 R\le4\mathcal I(V)\le4+4\sum_{k\in\{3,5,7,9,11\}}\int [V]_+\,\d\mu_k,
\]
where the first step sums the termwise bounds with nonnegative multipliers, and the second uses $V=1$ at the singleton and $V\le[V]_+$ elsewhere.
\end{proof}

\begin{lemma}\label{lem:coefficient_obstruction}
For $0<b<1$ let $B_b$ denote the coefficient obtained from $R$ in Definition~\ref{def:varying_coefficients} by subtracting the positive part on products with at least three factors and on excluded pairs with the complete-product upper sieves of Lemma~\ref{lem:angular_unit_bound}. Then
\[
 B_b\le4-\frac4{.609}\min\{\log(1411/589),\log(1/b)\}.
\]
In particular, positivity requires $b>e^{-.609}$, and $B_{1/5}<-1.73$.
\end{lemma}

\begin{proof}
For $0<b<1$ put $t_b:=\max\{.2945,b/(1+b)\}$. On the part $t_b<t\le1/2$ of the two-factor slice the smaller size is $t$ and the larger one is $1-t$. No mark or deduction occurs there. Thus every such pair is excluded and has $V=1$.

Write $\beta:=609/1000$. Each unit upper coefficient is at least $4/\beta>4$ by Lemma~\ref{lem:angular_unit_bound}. Hence
\[
\begin{aligned}
 B_b&\le R-4\sum_{k\in\{3,5,7,9,11\}}\int[V]_+\,\d\mu_k
           -\frac4\beta\int_{t_b}^{1/2}\frac{\d t}{t(1-t)}\\
 &\le 4-\frac4\beta\log((1-t_b)/t_b),
\end{aligned}
\]
where the first step keeps only the indicated nonnegative charges at reduced or equal rates, and the second applies Lemma~\ref{lem:odd_slice_bound} and integrates by partial fractions. In particular $B_b>0$ requires $b>e^{-.609}$. Indeed
\[
 \log((1-t_b)/t_b)=\min\{\log(1411/589),\log(1/b)\},
\]
and $\log(1411/589)>2\sum_{j=0}^4 .411^{2j+1}/(2j+1)>.8736$. At $b=1/5$ this gives $B_b< -1.73$. The obstruction applies only to these signed estimates and this way of charging the angular regions. It gives no obstruction to the existence of the desired representations.
\end{proof}

\section{An asymptotic bound for the exponent}\label{sec:asymptotic_goldbach}

\subsection{The counts and the original bounds}\label{subsec:asymptotic_counts}
\begin{definition}[Marked count]\label{def:asymptotic_count}
Let $x_i:=\log_N p_i$ for distinct prime divisors $p_1>\dots>p_k$ of $N-p$.
For a region $B$ of these exponents, let $S_B(w)$ count the tuples
$(p,p_1,\dots,p_k)$ with $p$ prime, $x\in B$, and $(N-p)/(p_1\cdots p_k)$
free of prime divisors below $N^w$.
The cutoff $w$ can depend on $x$.
The integer $1$ satisfies every such restriction. For the estimates below
$0.009\le w\le x_k$ and $x_1\le0.2945$. A prime in a fixed power range
has reciprocal measure $\,\d x_i/x_i$ in the limit.
For the integrals below let $\,\d\mu(x):=\prod_i\,\d x_i/x_i$.
An order restriction on exponents always restricts the measure as well.
\end{definition}

\begin{definition}[Signed count]\label{def:asymptotic_row}
For a list of bands $I$ and $\varepsilon\in\{1,-1\}$,
let $T_{\varepsilon,I}:=\varepsilon S_{B_I}(a)/H_N$, where $B_I$ prescribes
the bands of the $k$ marks in Definition~\ref{def:asymptotic_count}. Each subset of positions
with the prescribed band multiplicities is counted once.
Write $T_J:=T_{\sigma_J,J}$ for $J\in\mathcal J$. The count depends only on the multiplicities of the labels.
\end{definition}

\begin{definition}[Original bounds]\label{def:asymptotic_source}
Set $R_0:=S_0$ and put
\[
 P_0:=50.61008897929524,\qquad M_0:=1.14535255548448,\qquad K_\infty:=6.633835.
\]
The coefficients $R_0,P_0,M_0$ precede division by 18 in Lemmas~\ref{lem:signed_finite_transfer} and~\ref{lem:signed_linear_sum}. The angular upper coefficient $K_\infty$ comes from Lemma~\ref{lem:fixed_regions_distribution}.
\end{definition}

\subsection{Sieve estimates}\label{subsec:asymptotic_estimates}
\begin{definition}[Selection]\label{def:asymptotic_selection}
We use the normalization of $A_-$, $A_+$, $f$ and $F$ in
Section~\ref{subsec:ordinary_switched_estimates}.
For a total level exponent $\lambda$, let $m:=\sum_i x_i$, $r:=\lambda-m$
and $s:=r/w$. Only $r>0$ is used for an ordinary sieve estimate.
For a nonempty subset $I$ of the marks let $u:=\sum_{i\in I}x_i$ and
$V(u):=\min\{(1+u)/2,121/128-3u/2,105/128-u,(32-34u)/39\}$.
An enhanced level satisfies $0.499999<\lambda\le V(u)-3/10^6$.
Each selection must satisfy both
square conditions throughout the closed box.
\begin{equation}\label{eq:asymptotic_squares}
\begin{aligned}[b]
 \sum_{i<j}x_i+2x_j&<\lambda &&(1\le j\le k),\\
 u+\sum_{i<j,\,i\notin I}x_i+2x_j&<\lambda &&(j\notin I).
\end{aligned}
\end{equation}
The classical level $0.499999$ requires only $m<0.499999$. It uses no selection.
\end{definition}

\begin{definition}[Correction arrays]\label{def:asymptotic_arrays}
Use $40$ generations in Section~\ref{sec:sieve_corrections}, the $22$ two-step choices of Definition~\ref{def:double_step_parameters} and denominator $10^{15}$ in Section~\ref{subsec:correction_arithmetic}.
Group each comparison by previous array entry. Round down the nonnegative coefficients and then the products, including ordinary tail products.
Use the lower endpoint of the constant term, round the quotient down and subtract $10^{-6}$.
\end{definition}

\begin{definition}[Correction integers]\label{def:asymptotic_integers}
For $0\le i\le3$ take $V\in\{\mathfrak h_i,\mathfrak H_i\}$ from Definition~\ref{def:asymptotic_arrays} before the polynomial bounds of Section~\ref{subsec:verified_profiles}.
Put $n_k(V):=\lfloor10^{10}V[k]\rfloor$.
On the $600$ intervals of width $1/200$ in $(2,5)$, the first value, last value and sum in units of $10^{-10}$ are
\[
 n_{602}(V),\qquad n_{2399}(V),\qquad \sum_{j=0}^{599}n_{602+3j}(V).
\]
\end{definition}

\begin{definition}[Corrections]\label{def:asymptotic_defects}
For $\rho_i\le(1-m)/r$ put $\theta:=\rho_i$ and take $(g,V)\in\{(h,\mathfrak h_i),(H,\mathfrak H_i)\}$ as in Definition~\ref{def:asymptotic_integers}.
On $2+j/200<s<2+(j+1)/200$ put $g_\theta(s):=10^{-10}n_{602+3j}(V)$ for $0\le j<600$.
Use the smaller adjacent value at a shared endpoint and zero for $s\ge5$.
One may also set both corrections identically to zero.
\end{definition}

\begin{definition}[Sieve densities]\label{def:asymptotic_densities}
For $s>2$ use the corrections of Definition~\ref{def:asymptotic_defects} and put
\begin{equation}\label{eq:asymptotic_ordinary}
 \mathcal L(r,w):=\frac{4(A_-(s)+h_\theta(s))}{r},
 \qquad
 \mathcal U(r,w):=\frac{4(A_+(s)-H_\theta(s))}{r}.
\end{equation}
For $s\le2$ put $\mathcal L(r,w):=0$ and $\mathcal U(r,w):=4(1-H_\theta(2+))/r$, where $H_\theta(2+)$ is the value on the first interval.
Integrate these densities against $\d\mu$ on the fixed region.
\end{definition}

\subsection{The signed comparison in the limit}\label{subsec:asymptotic_replacement}
\begin{lemma}\label{lem:asymptotic_transfer}
Let $0<b<1$. For $J\in\mathcal E_\infty$ set $d_J:=t_J$ as in Lemma~\ref{lem:unchanged_signed_inputs}. For every other $J\in\mathcal J$ take a lower bound $\liminf T_J\ge d_J/10^{15}$ through even $N$. Then
\[
 \liminf\frac{D_b(N)}{H_N}
 \ge\frac{\mathcal S(d)-P_0-M_0}{18}
 -\frac1{25000}-K_\infty\log(1/b).
\]
\end{lemma}
\begin{proof}
Apply $18W'$ from Definition~\ref{def:signed_weight} to the integers $N-p$ free of prime divisors below $N^a$. By Lemma~\ref{lem:weight_cap_check} the weight is at most 18 on primes and semiprimes.
The cost $P_0$ bounds the positive part on integers with at least three prime
factors, and $M_0$ pays for the deductions in the lower estimate.
The integer $1$ contributes $O(1)$. The contribution from repeated prime
factors of size at least $N^\delta$ is negligible for each fixed $\delta>0$,
since $\sum_{p\ge N^\delta}N/p^2=O(N^{1-\delta})$ and the multiplicities are bounded.

For $0<b<1$ and the excluded products $rq$ with $q^b<r\le q$ we use the uniform
prime-complement upper coefficient of Lemma~\ref{lem:fixed_regions_distribution}.
For $t:=\log r/\log(rq)$ the angular integral is
\[
 \int_{b/(1+b)}^{1/2}\frac{\,\d t}{t(1-t)}=\log(1/b).
\]
Indeed one may first restrict $rq$ to $[N/(\log N)^{12},N]$.
Prime summation in $q$, followed by reciprocal summation in $r$, gives this
integral in units of $N/\log N$ for the unsifted mass. The omitted products
contribute $o(H_N)$. The upper weight $18$ applies across every band edge.
This accounts for all excluded semiprimes without a condition on the band
containing $r$.

Expand the coarse pairs by Lemma~\ref{lem:signed_linear_sum}. The signed contribution of the complete fine counts and the two rough counts is bounded below by $\mathcal S(d)$ before the common loss. There are only finitely many counts, so their individual limiting errors sum to $o(1)$. For the retained estimates the coefficient norm is at most
\[
 739.3281823+\frac{5\cdot58387598+2\cdot43869536+3\cdot27821561}{10^7}=785.6423568,
\]
where the extra terms account for the three expansions into six, three and four pairs. The error after division by 18 is at most $\epsilon(785.6423568)<1/25000$ by Lemma~\ref{lem:signed_finite_transfer}.
\end{proof}

\subsection{The estimates after a new mark}\label{subsec:asymptotic_admissibility}
\begin{lemma}\label{lem:asymptotic_admit}
For $1\le k\le 6$, the estimates in Eq.~\eqref{eq:asymptotic_ordinary}
apply on the boxes of Definition~\ref{def:asymptotic_selection} satisfying Eq.~\eqref{eq:asymptotic_squares}.
\end{lemma}
\begin{proof}

We verify the support in Lemma~\ref{lem:fixed_regions_distribution}, including continuations with $m\ge1/2$. For each enhanced choice use the factor placement of Section~\ref{subsec:ordinary_switched_estimates} with $b=u$, $c:=\lambda+10^{-7}$ and $e:=3\cdot10^{-6}-10^{-7}$. That calculation uses just the two square tests, the four bounds for $V$ and $v<1/3<c$. In particular the exceptional exponent is at most $(39c+34u+23\zeta)/16$, which is less than 2 by a fixed margin. The complete level is less than $233/384<2/3$. For two prescribed primes, $2x_1<\lambda$ and $x_1+2x_2<\lambda$ give $m<3\lambda/4<1/2$.

For residual sieve factors in decreasing order the upper odd cube
conditions imply the square at each odd position and the following
position. For the lower sign the first square follows from $2w<r$,
and the even cube conditions give all remaining squares. Each residual
factor follows all the marks, so its two square tests coincide.
In applying Lemma~\ref{lem:fixed_regions_distribution} we check separately the products with at most two large modulus primes. For one prescribed mark the sum with a second factor
is at most $(\lambda+x_1)/2<1/2$. For two prescribed marks use $m<1/2$.
For $k\ge3$ the modulus already has three prescribed prime factors.
The long variable estimates require $\lambda<2/3$, with room for the
small prime support. The classical choice instead uses the fixed level
below $1/2$ throughout.

The additional comparisons of Lemma~\ref{lem:continuation_estimates} keep the
selected group and the total level fixed. A further ordinary mark of
relative exponent $v$ satisfies $2v<1$. Two new marks $v\ge u'$ satisfy
$2v<1$ and $v+2u'<1$ on their ordinary domains. These are exactly the
additional square tests. If their total relative exponent is $z$, the
ratio $\theta'=(1-m)/r$ changes to $(\theta'-z)/(1-z)\ge\theta'$.
All ordinary descendants therefore preserve the initial admissibility.
The other comparisons use the complete product bounds already charged
in Section~\ref{subsec:switched_masses}. Apply Lemmas~\ref{lem:signed_sieve_inputs} and~\ref{lem:continuation_estimates} to the marked families.
The induction of Lemma~\ref{lem:verified_corrections} gives the arrays of Definition~\ref{def:asymptotic_arrays}.
Interval $j$ in Definition~\ref{def:asymptotic_defects} consists, up to endpoints, of the three cells with indices $600+3j$, $601+3j$ and $602+3j$.
By Lemma~\ref{lem:correction_monotonicity} the last cell gives the smallest correction.
Rounding it down therefore gives a lower bound throughout the interval. For $s\le2$, decreasing the cutoff to $r/(2+\epsilon)$ and taking $\epsilon\downarrow0$ gives the upper density of Definition~\ref{def:asymptotic_densities} since $A_+=1$ there.

Finally refine the fixed boxes before taking the limit in $N$. On each
refinement freeze the lower endpoint of the allowed level and use the
appropriate endpoint of the cutoff interval for each sign. This suffices
by monotonicity of the count and convergence of the reciprocal prime
measures. The boundaries of the finitely many tests can be approached
from the interior, using the weaker value at a jump. A moving upper
cutoff can be approached from below. For a lower cutoff equal to the last
prime, one may use the actual last prime as in
Lemma~\ref{lem:fixed_regions_distribution}, or bound the thin excess interval by the
upper sieve for one more factor. The excess tends to zero on compact
subsets of $s>2$. When $s\le2$ the lower estimate is zero.
\end{proof}

\begin{lemma}\label{lem:asymptotic_physical}
For $m+2w<1$, a second admissible upper density is $3.764/w$, which also gives $3.769/w$.
\end{lemma}
\begin{proof}
Split the remaining cofactor into its ordered prime factors. The lower cutoff $.009$ bounds their number by $111$, so this is a fixed finite family. The quotient 1 contributes $o(H_N)$ since $m\le1-.018$. On the remaining products the upper density is bounded by
\[
 K_\infty\frac{\omega((1-m)/w)}w\le \frac{6.633835\cdot.5672}w<\frac{3.764}w,
\]
where the first expression follows from Lemma~\ref{lem:fixed_regions_distribution}, the first inequality uses $(1-m)/w>2$ and Section~\ref{subsec:switched_masses}, and the second follows by multiplication.
\end{proof}

\subsection{Averaging the errors}\label{subsec:asymptotic_averaging}
\begin{definition}[Reference density]\label{def:asymptotic_reference}
Let $C:=1122918967134/10^{12}$. For a requested lower bound use the error
$C/w-\mathcal L(r,w)$, and for an upper bound use $\mathcal U(r,w)-C/w$.
Both errors may be increased to their positive parts.
\end{definition}

\begin{lemma}\label{lem:asymptotic_convex}
The function $F$ is decreasing and convex on $(0,\infty)$.
The function $f$ is increasing and concave on $[2,\infty)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:fixed_regions_distribution}, the two functions have a common limit.
The differential equations in Section~\ref{subsec:ordinary_switched_estimates} give, on the nonconstant branches,
$sf'(s)=F(s-1)-f(s)$ and $sF'(s)=f(s-1)-F(s)$.
The standard inequalities $f\le e^{-\gamma}/2\le F$ give the signs.
Differentiating again gives $sf''(s)=F'(s-1)-2f'(s)$ and
$sF''(s)=f'(s-1)-2F'(s)$. The first derivatives match at the
internal breakpoints, including $s=3$ for $F$. This gives both assertions.
\end{proof}

\begin{lemma}\label{lem:asymptotic_grid}
The piecewise linear functions constructed below give nonnegative, decreasing,
convex majorants of $w$ times the errors in Definition~\ref{def:asymptotic_reference}.
\end{lemma}
\begin{proof}
On $[2,10]$ for the lower sign and $[3/5,10]$ for the upper sign,
use nodes $s_i:=i/200$. At a node use respectively
$C-4f(s_i)$ and $4F(s_i)-C$, rounded up.
For each interval with $2\le s_i<5$ let $d_i$ be its defect
from Definition~\ref{def:asymptotic_defects}. The saving throughout that interval
is at least $4d_i/s_{i+1}$. At each endpoint subtract at most the
smaller adjacent saving, with zero saving beyond $5$. At $2$ on the
lower branch use the limit from the right when the box lies in $s>2$.
For the upper branch below $2$ the improved normalized term
$4(1-H_\theta(2+))/s$ is itself convex. By Lemma~\ref{lem:asymptotic_convex}
each resulting chord bounds the required function from above.
Apply the positive part to the ordinates. From the last interval to the
first, raise the left ordinate if necessary to the extrapolation of
the next segment, starting with a constant continuation past $10$.
This makes all slopes nonpositive and nondecreasing. Monotonicity
of the ordinary errors justifies the constant continuation.

For completeness, the endpoint computation integrates the two delay
equations in Section~\ref{subsec:ordinary_switched_estimates} by the trapezoid rule at
spacing $1/50000$. On every open integration segment the integrand
is $f$ or $F$ on $[1,9]$. Its second derivative has absolute value
at most $3$ by the formulas in Lemma~\ref{lem:asymptotic_convex} and
$F(s)=1/s$ up to $3$. All breakpoints are mesh points. The error
per interval is at most $3/(12\cdot50000^3)<10^{-14}$.
Rounding both ends outwards and adding this allowance at every
step gives enclosures by induction.

If a lower box meets $s=2$, use the ordinary majorant without
defects and continue it to the left by $C+2(2-s)$. It has value
$C$ at $2$ and first slope at least $-2$, both checked on the
rounded grid. This continuation bounds the cost of the zero
lower estimate. One may also take the zero lower estimate on
the whole box. A box lying entirely below $2$ uses only that estimate.
\end{proof}

\begin{lemma}\label{lem:asymptotic_fixed}
For a fixed cutoff $w$, the mean majorant in Lemma~\ref{lem:asymptotic_grid} is at
most the mean of its values at the two opposite corners.
\end{lemma}
\begin{proof}
Let $G$ denote the majorant and put $x^-:=(l_i)_i$, $x^+:=(h_i)_i$
for the vectors of all lower and all upper endpoints. Each chosen
$\lambda$ is either constant or a concave function of the selected
sum $u$ whose slopes are at most $1/2$. Replace the latter function
by its chord over the range of $u$. The chord gives a lower affine
bound for $r=\lambda-m$, exact at the two corners, with nonpositive
coefficients. The mean of each coordinate under $\,\d x_i/x_i$ is
at most its arithmetic midpoint. For ordered coordinates in identical
intervals the same holds for their sum, and we use a constant
level on such boxes. Thus the mean of $r$ is at least the midpoint of
its extreme values. These values are $r(x^+)$ and $r(x^-)$ since $r$
is decreasing in each coordinate. The decreasing chord of $G$ between
the corresponding arguments $r/w$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:asymptotic_moving}
For $w=x_k\in[l,h]$ independent of the preceding coordinates, the
mean error is at most $(1/l+1/h)\sum G(r/w)/8$ over four corners.
\end{lemma}
\begin{proof}
Condition on $w$ and apply Lemma~\ref{lem:asymptotic_fixed} to the preceding
coordinates. At each of their two opposite corners, $r(w)$ is concave
in $w$. The change of variable $y:=1/w$ gives uniform measure
$|\,\d y|=\,\d w/w^2$ after including the factor $1/w$ in the error.
The function $y r(1/y)$ is concave by the perspective inequality.
Its composition with the decreasing convex $G$ is convex. The trapezoid
bound in $y$ therefore uses the two remaining endpoints $l,h$ at each
earlier corner. The normalization is
$(1/l-1/h)/\log(h/l)\le(1/l+1/h)/2$ by convexity of the exponential
in the logarithmic coordinate. Combining the two averages proves the claim.
If the last coordinate shares its interval with an earlier one, we use
the supremum bound $G(r(x^+)/h)/l$ instead.
\end{proof}

\subsection{Recursive estimates and exact totals}\label{subsec:asymptotic_recursion}
\begin{lemma}\label{lem:asymptotic_recurse}
A valid bound for the mean error at cutoff $t$ is the fixed-cutoff
error at $w\le t$ plus the integrated errors of the opposite sign
for every new prime in $[N^w,N^t)$.
\end{lemma}
\begin{proof}
Buchstab's identity removes the least prime of the remaining cofactor.
For each tuple of marked primes, its count at $t$ is the count at $w$
minus the sum of counts with one further mark of exponent $v\in[w,t)$
and new cutoff $v$. The corresponding identity for
Definition~\ref{def:asymptotic_reference} is
\[
 \frac C t=\frac C w-\int_w^t \frac C v\frac{\,\d v}{v}.
\]
Consequently a lower estimate subtracts upper estimates for the new
counts and an upper estimate subtracts lower ones. The normalized
errors add with the measure $\,\d v/v$. All choices are fixed on
entire boxes before applying Lemmas~\ref{lem:asymptotic_admit} and~\ref{lem:asymptotic_physical}.

When $t=x_k\in[l,h]$ we divide the new interval into full boxes
between $w$ and $l$, and the triangle $l\le v<t\le h$.
Under the two logarithmic measures this triangle has half the mass
of the square. On it we use a nonnegative supremum bound for the new
error, multiplied by $\log(h/l)/2$ after normalization.
If $t$ is the smallest of several ordered coordinates with this
interval, the fraction is at most $1/2$ by symmetry.
In each full box use Lemma~\ref{lem:asymptotic_moving}. Use
Lemma~\ref{lem:asymptotic_fixed} for the term at $w$. The alternative upper
density in Lemma~\ref{lem:asymptotic_physical} has error $(3.764-C)/v$,
so the same reciprocal average applies. Induction from the final
boxes proves the claim. A minimum over complete choices is valid
since each choice bounds the same average. In particular the argument
requires no pointwise distribution estimate for a prescribed prime.
\end{proof}

\begin{lemma}\label{lem:asymptotic_gain}
The estimates in Lemma~\ref{lem:asymptotic_transfer} can be chosen so that
\[
 \mathcal S(d)=\frac{66202750991147442834481103}{7\cdot10^{23}}>R_0+.227795.
\]
\end{lemma}
\begin{proof}

We give the rational calculation. Throughout this proof put $D:=1149\cdot10^7$, $P_*:=10^{12}$ and $V_*:=10^{18}$. For $L>0$ write $d_L(t):=\lfloor Lt\rfloor/L$, $u_L(t):=\lceil Lt\rceil/L$. The symbol $+\infty$ means that no estimate of the requested sign is used. One may replace an error bound of at least 5000 by $+\infty$.

\textit{Parameter grid.}
Use the endpoints $s_i:=i/200$ of Lemma~\ref{lem:asymptotic_grid}. The following specifies the rounding of its construction. Set $J:=50000$, $S:=10^{14}$. At $n/J$ start each numerator with its exact initial values multiplied by $S$. On the nonconstant part, put $d:=n-1-J$ and denote the integer lower and upper bounds for the opposite numerator at $j/J$ by $L_j,U_j$. Increment the preceding lower and upper integers respectively by
\[
\begin{aligned}
 &\lfloor(\lfloor L_d/d\rfloor+\lfloor L_{d+1}/(d+1)\rfloor)/2\rfloor-1,\\
 &\lceil(\lceil U_d/d\rceil+\lceil U_{d+1}/(d+1)\rceil)/2\rceil+1.
\end{aligned}
\]
These are the directed trapezoid increments with the error allowance already proved. Continue through $10J$. At node $i$ use $n=250i$. Round the uncorrected error times the cutoff up with $u_{P_*}$. From this subtract the following quantity rounded down with $d_{P_*}$. For $400\le i<1000$ take $4$ times the smaller adjoining correction divided by $s_{i+1}$, using only the right correction at 400. For the upper sign below 400 take $4H_\theta(2+)/s_i$. Elsewhere use zero. For the uncorrected choice use zero throughout.

Take the positive part to obtain $G_i$, set $G_{2001}:=G_{2000}$, and in descending order from 1999 replace $G_i$ by $\max\{G_i,2G_{i+1}-G_{i+2}\}$ down to 400 or 120, respectively. For $i:=\lfloor200s\rfloor<2000$ on this grid evaluate
\[
 G(s):=u_{P_*}(G_i-(G_i-G_{i+1})d_{10^5}(200s-i)).
\]
The interpolation argument is rounded down because the slopes are nonpositive. Use $G_{2000}$ for $s\ge10$, and discard an upper evaluation below $3/5$. If a lower box crosses 2, use the uncorrected choice on the entire box, with $C+u_{P_*}(2(2-s))$ on $s\le2$. If all arguments are at most 2 use the zero lower density. In each case the error for the zero lower density is $C/w$.

\textit{Boxes and levels.}
For each length $k$ the initial width $q_0$, the list of subsequent widths and a stopping integer $T$ are
\[
\begin{array}{c|r|l|r}
 k&q_0&(q_1,\ldots,q_d)&T\\ \hline
 1&150&(820,1250,1700,2400)&3000000\\
 2&315&(1000,1580,2200)&7000000\\
 3&600&(1120,1660)&7000000\\
 4&1200&(1550,2250)&7000000
\end{array}
\]
Multiply all widths by $10^{-6}$. Divide each initial band from its left endpoint, shortening the last interval as necessary. Take the prescribed bands in descending order. In the same band the next cell may be the preceding one or any earlier cell. A repeated cell imposes the corresponding order restriction.

Process each prefix of a box in order. Write $l_j,h_j$ for its endpoints, $m_-:=\sum l_j$, $m_+:=\sum h_j$ and $b_0:=.499999$. Start with the constant $b_0$. Write $L_-,L_+$ for the levels at the all-low and all-high corners, rounded down by $d_D$. The score of a choice is $L_-+L_+$. Let $g:=\max_j(\sum_{i<j}h_i+2h_j)$. First retain the preceding prefix's choice if its smaller endpoint level exceeds $\max(g,b_0)$. The last mark is then unselected. If any cells coincide, use that smaller level as a constant.

If $g<.606780$, try also the subsets containing the last position, in increasing order of $\sum_{j\in I}2^{j-1}$. Put $l:=\sum_{j\in I}l_j$, $h:=\sum_{j\in I}h_j$. The candidate is $V(u)-10^{-5}$. Write $A,B$ for its rounded levels at $l,h$. Require $\min(A,B)>\max(g,b_0)$, both square tests at the upper endpoints with this smaller level, and $A+B$ strictly greater than the current score. For coincident cells also require that the smaller level improve the current minimum, and adopt the constant $\min(A,B)$. Otherwise adopt the candidate function. For an early rejection one may skip a subset when
\[
 1+l+d_D((h-l)/2)\le L_-+L_++2\cdot10^{-5}.
\]
Indeed the first affine bound implies the score cannot increase. For an inherited choice all preceding tests persist and the last complementary test is the full test. Thus these choices satisfy Lemma~\ref{lem:asymptotic_admit}. After subtracting the total marked size the level is concave and nonincreasing in each coordinate. At a corner round the level down before subtracting the marked size. This increases the majorant. Write $x:=L_+-m_+$, $y:=L_--m_-$. For an ordinary estimate require $x>0$ and also $m_+<1/2$ for fewer than three positions. Use the largest index from zero through three for which either the index is zero or
\[
 1-m_+\ge (\rho_i+10^{-7})(y+1/D).
\]
The extra unit covers rounding and index zero follows from $2\lambda\le1+m$.

\textit{Error on a box.}
At a fixed cutoff $w$, start with
\[
 u_{P_*}((G(x/w)+G(y/w))/(2w)).
\]
For a lower estimate cap the mean numerator by $C$ before dividing by $w$, since the zero estimate is available. At a moving cutoff in $[l,h]$ take the four residual levels obtained by selecting all preceding endpoints low or all high and either $l$ or $h$ last. Evaluate the chosen level at each such corner. Let $Q$ be the sum of the four values of $G$ at the residual level divided by the corresponding last size. For a lower estimate replace $Q$ by $\min(Q,4C)$. Use
\[
 u_{P_*}(Q/(8l))+u_{P_*}(Q/(8h)).
\]
If the last cell is repeated, use $u_{P_*}(G(x/h)/l)$ instead, capping the numerator at $C$ for a lower estimate. When the ordinary estimate is unavailable use the zero lower estimate and infinite upper error. The zero lower estimate at a moving cutoff uses the same formulas with constant $G=C$. In the upper case with $m_++2h<1$, take the smaller of the available moving bound and the result with constant $G=3.764-C$, even if the ordinary estimate is unavailable. These bounds follow from Lemmas~\ref{lem:asymptotic_physical}, \ref{lem:asymptotic_fixed} and~\ref{lem:asymptotic_moving}.

\textit{Recursion.}
At depth $j$ let $B_{\rm dir}$ denote the direct error and put $z:=a$ at the initial box, $z:=l$ at a moving cutoff. Take the upper sign for odd initial length $k$, the lower sign for even $k$. Use $B:=B_{\rm dir}$ whenever $j=d$, $B_{\rm dir}\le T/P_*$, the ordinary estimate is unavailable, $z\le.009$, or the sign is lower and $10y<17z$.

For each new interval $[p,q]$ use the logarithmic upper bound
\[
 t:=u_{P_*}((q-p)/(q+p)),\quad e:=u_{P_*}(t^2),\quad
 L(p,q):=2t+u_{P_*}(2te/(3(1-e))).
\]
The odd power series for the logarithm gives the bound by replacing each reciprocal odd index after the first by $1/3$. Set $A_0:=0$ at the initial box. For a moving cutoff let $E_0$ be the direct error for the opposite sign after adjoining a second copy of $[l,h]$ with the same rule for the level. Put $A_0:=u_{P_*}(E_0 L(l,h)/2)$ for the triangle in Lemma~\ref{lem:asymptotic_recurse}.

Set $p_*:=\max\{.009,d_D(x/9)\}$. When $z\le p_*$ take $B:=B_{\rm dir}$. Otherwise let $w:=q_{j+1}$, $m:=\lceil(z-p_*)/w\rceil$ and $p_i:=\max\{p_*,z-iw\}$ for $0\le i\le m$. Denote by $E_i$ the opposite-sign error at depth $j+1$ for the moving cutoff on the box extended by $[p_i,p_{i-1}]$. For a missing estimate take $E_i:=+\infty$. With $E_{\rm fix}$ the fixed error on the parent, put
\[
\begin{aligned}
 A_i&:=A_0+\sum_{r=1}^{i}u_{P_*}(E_r L(p_r,p_{r-1})),\\
 \mathcal I&:=\{1\le i\le m:\text{the sign is upper or }x>2p_i\},\\
 B&:=\min(\{B_{\rm dir}\}\cup\{A_i+E_{\rm fix}(p_i):i\in\mathcal I\}).
\end{aligned}
\]
Every term of the sum is nonnegative. In particular an unavailable term excludes that choice and all later choices. Each candidate includes the full error between $p_i$ and $z$.

\textit{Integral and rounding.}
For a cell $[p,q]$ put $u:=d_{V_*}((q-p)/(p+q))$ and $v:=u+1/V_*$. For the odd powers use the bounds
\[
 l_0:=u,\quad h_0:=v,\quad
 l_{i+1}:=d_{V_*}(l_i d_{V_*}(u^2)),\quad
 h_{i+1}:=u_{V_*}(h_i u_{V_*}(v^2)).
\]
Let $m$ be the least positive index with $h_m\le 1/V_*$, or 20 if this occurs later. Then
\[
 2\sum_{i=0}^{m-1}d_{V_*}(l_i/(2i+1))\le\log(q/p)
 \le 2\sum_{i=0}^{m-1}u_{V_*}(h_i/(2i+1))+4h_m,
\]
where the first inequality truncates the positive series and rounds down, and the second rounds up and bounds the tail by a geometric series since $v<1/2$.

Multiply the resulting intervals in the order of decreasing prime size, starting at 1. At each occurrence of a cell divide also by its occurrence number in that box. Round each multiplication and division out at denominator $V_*$. This accounts for each ordering factorial once. Denote the endpoints for a box by $\mu_-,\mu_+$. For a fine list $I$ let $b_I$ be the nonnegative integer
\[
 b_I:=\begin{cases}
 \lceil10^{15}\sum\mu_+(u_{P_*}(C/a)+B)\rceil&k\text{ odd},\\
 \lfloor10^{15}\sum\mu_-[d_{P_*}(C/a)-B]_+\rfloor&k\text{ even},
 \end{cases}
\]
where each sum runs over the initial boxes of $I$ and uses their error bounds. The products and sums inside the final rounding are exact. Nonnegativity permits the use of $\mu_+$ for odd $k$ and $\mu_-$ for even $k$. Thus $d'_I:=(-1)^k b_I/10^{15}$ is a lower estimate for $\liminf T_I$ for every $I\in\mathcal J_k$.

For instance $b_{(0)}=2421991869063946$ and $b_{(0,0,0,1)}=899903441972$. The unweighted sums over $\mathcal J_k$ for $k=1,2,3,4$ are
\[
 16297733685819688,\quad5789491008171651,\quad1503806657049101,\quad899903441972.
\]
Put $d_J:=t_J$ on $\mathcal E_\infty$ and $d_J:=10^{15}d'_J$ elsewhere. The nine retained estimates are fixed before the comparison. For each $k$ we obtain
\[
 L_k(d)=(-1)^k\sum_{J\in\mathcal J_k\setminus\mathcal E_\infty}n_J b_J
 +\sum_{J\in\mathcal J_k\cap\mathcal E_\infty}n_J t_J.
\]
With Definitions~\ref{def:signed_multipliers} and~\ref{def:retained_estimates}, the four values are
\[
\begin{aligned}
 L_1(d)&=-1568489975291250477660245,\\
 L_2(d)&=353662295027417192431815,\\
 L_3(d)&=-44225788013926217245538,\\
 L_4(d)&=27132088775455800000.
\end{aligned}
\]
It follows that
\[
 \mathcal S(d)=\frac{154334594524376326101658863+70\sum_k L_k(d)}{7\cdot10^{23}}
 =\frac{66202750991147442834481103}{7\cdot10^{23}},
\]
where the first equality uses the value of $B_0$ in Lemma~\ref{lem:signed_linear_sum} and the second adds the four signed contributions. Subtracting $R_0=94.34639926988061$ gives the asserted strict inequality.
\end{proof}

\begin{theorem}[Bound for the original weight]\label{thm:original_weight_bound}
Every sufficiently large even integer $N$ satisfies
$D_{6987/10000}(N)>(3/10000)H_N$.
\end{theorem}
\begin{proof}

Set $b:=6987/10000$ and $z:=(1-b)/(1+b)=3013/16987$. We use
\[
 \log(1/b)\le 2\sum_{j=0}^{23}\frac{z^{2j+1}}{2j+1}+\frac{2z^{49}}{49(1-z^2)},
\]
where the last term bounds the omitted positive tail. It follows that
\[
\begin{aligned}
 \liminf_{N\to\infty,\ 2\mid N}\frac{D_b(N)}{H_N}
 &\ge \frac{\mathcal S(d)-P_0-M_0}{18}-\frac1{25000}-K_\infty\log(1/b)\\
 &>\frac{42.8187527}{18}-\frac1{25000}-\frac{2378454160174}{10^{12}}\\
 &>\frac{325}{10^6},
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:asymptotic_transfer}, the second uses $R_0-P_0-M_0\ge42.59095773510089$, Lemma~\ref{lem:asymptotic_gain} and the rational logarithm bound, and the third is rational arithmetic. Since $325/10^6>3/10000$, the stated bound holds for all sufficiently large even $N$.
\end{proof}

\section{A distribution estimate for a selected product}\label{sec:selected_product_distribution}

The quotient of the difference of the two medium variables by their
common modulus occurs as a factor of a Fourier index. We use a high
moment for the polynomial in this quotient. To separate it from the
other factor, we sum the divisors from the inverse Hecke relation
together with the frequencies from Poisson summation.

\subsection{The last square in the dispersion argument}\label{subsec:last_dispersion_square}

\begin{definition}[Lengths]\label{def:dist_scales}
Use the lengths, sequences, convention $\preceq$ and residue of Definition~\ref{def:medium_sequences}. Put
\[
\begin{aligned}
 d&:=n-q,\qquad B:=n+\rho,\qquad D:=UR,\qquad F_*:=U/Q,\\
 K_*&:=DS,\qquad P:=D^2 S/x,\qquad \Delta:=P/F_*.
\end{aligned}
\]
We assume $0<s<1/4$, $d>0$, $2B+s<1$, with fixed positive margins,
and take $\kappa$ sufficiently small in terms of $\epsilon>0$.
A bar on an integer in a modular phase denotes inversion in the indicated modulus. Let $w_1,w_2$ be fixed smooth nonnegative functions supported
on compact subintervals of $(0,\infty)$. Let $\psi$ be smooth with fixed
compact support away from zero and $i$th derivative $O_i(x^{i\epsilon})$.
Let $|\lambda_v|\le1$ with support on squarefree $v\asymp S$.
Here $b,c,v$ run over positive integers and $h,j$ run over integers.
\end{definition}
\begin{definition}[Dispersion square]\label{def:dist_square}
For $1\ll H\le x^\epsilon S\Delta$ put
\[
 W:=\sum_{(b,c)=1}w_1(b/D)w_2(c/K_*)\sum_{0<|j|\le 2F_*}
 \lvert \sum_{(v,Nc)=1}\lambda_v
 \sum_h\psi(h/H)e(Njh\overline{bv}/c)\rvert^2.
\]
\end{definition}
\begin{definition}[Difference coefficients]\label{def:dist_coeff}
In the expansion of $W$ from Definition~\ref{def:dist_square}, let $v_1,v_2$ denote the two indices. Put $g:=(v_1,v_2)$, $a_i:=v_i/g$, $m:=ga_1a_2$ and $z:=a_2 h-a_1h'$. Then $g,a_1,a_2$ are squarefree and pairwise coprime. The phase is $e(Njz\overline{mb}/c)$ with $(c,mb)=1$.
For $g\asymp G$, put $A:=S/G$ and $M:=S^2/G$.
Let $|z|\asymp Y$, $|j|\asymp J$ with $1\ll Y\ll HA$ and $1\ll J\ll F_*$.
Define $c_z:=\sum_{a_2h-a_1h'=z}\psi(h/H)\overline{\psi(h'/H)}$.
In particular $a_1,a_2\asymp A$, $m\asymp M$ and $Y\preceq\Delta M$.
We group by $G,J,Y$ dyadically, separating signs. After reflection
we may take $j,z>0$ in the moment bounds. All smooth functions of a
single normalized variable below have fixed compact support away from zero
and derivative bounds as for $\psi$. Extra Fourier parameters from the
completion formula may enter the estimates with fixed polynomial growth.
\end{definition}

\subsection{Moments of Hecke polynomials}\label{subsec:hecke_polynomial_moments}
\begin{definition}[Spectral families]\label{def:distribution_norms}
Use Definition~\ref{def:spectral_conventions}. Let $\lVert\cdot\rVert_p$ denote the unweighted $p$-norm over either Maass family at the indicated level, and $\widetilde\rho_f:=\widetilde\rho_{f,0}$. The sequence $\lambda_v$ of Definition~\ref{def:dist_scales} is independent of the Hecke eigenvalues $\lambda_f(v)$.
\end{definition}
\begin{lemma}\label{lem:powers}
For a fixed positive integer $k$ and coefficients $b_n$ on $n\asymp L$,
the primitive forms of level $\ell$ in either Maass family of Definition~\ref{def:distribution_norms} satisfy
\[
 \sum_f |L_f(b)|^{2k}\preceq(\ell+L^k)(\sum_n|b_n|^2)^k .
\]
\end{lemma}
\begin{proof}
For two polynomials $L_f(a),L_f(b)$ the product has coefficients
\[
 c_j:=\sum_{(r,\ell)=1}\sum_{uv=j}a_{ru}b_{rv}
\]
by Lemma~\ref{lem:spectral_large_sieves}. For fixed $r$, Cauchy's
inequality and the divisor bound give an $\ell^2$ norm
$\preceq\|a_{r\cdot}\|_2\|b_{r\cdot}\|_2$. The triangle inequality
and Cauchy's inequality in $r$ give
$\|c\|_2\preceq\|a\|_2\|b\|_2$, since an index occurs at most its
number of divisors times. Iteration gives coefficients of
$L_f(b)^k$ of norm $\preceq\|b\|_2^k$ supported up to $O_k(L^k)$.
On dyadic intervals apply the large sieve and the bound for the first coefficient of primitive forms from Lemma~\ref{lem:spectral_large_sieves}.
\end{proof}

\subsection{Summing the common divisors}\label{subsec:dist_divisors}
\begin{definition}[Divisor block]\label{def:block}
For $\ell\mid m$, $\delta\mid m/\ell$, $\delta\mid E$, let
$1\le A_0\ll F_*$, $L:=Y/(EA_0)$, $B_0:=a_2/(a_2,E)$ and
$Z:=\max\{1,a_2/H\}$. For $|\gamma_r|\le1$ put
\[
 b_v:=\Phi(v/L)\sum_{r\asymp A_0}\gamma_r c_{Erv},
 \qquad \mathcal B:=\min\{\Delta,Y/M+Y^2/M^{3/2}\}.
\]
\end{definition}
Here $\Phi$ is a smooth cutoff as in Definition~\ref{def:dist_coeff}.
In the proofs through Lemma~\ref{lem:dist_smooth} we assume
$F_*\le S\Delta$ and $s\ge1/5$. Lemma~\ref{lem:dist_dispersion} verifies
these inequalities in the range where the moment estimate is needed.

\begin{definition}[Dual frequencies]\label{def:frequencies}
Reduce $-trE\overline{a_1}/a_2$ modulo one to $u/c$ with $(u,c)=1$.
Set $u^*:=\pm\overline{u\ell/(\ell,c)}\bmod c$ for $c>1$, with a fixed sign,
and $u^*:=0$ for $c=1$. For $|\beta_{r,t}|\le1$, put
\[
 B_n(c):=\frac{H}{a_2}
 \sum_{\substack{r\asymp A_0,\ 0<|t|\le x^{2\epsilon}Z\\
 B_0/(tr,B_0)=c}}\beta_{r,t}e(u^*n/c).
\]
\end{definition}
\begin{lemma}\label{lem:energy}
If $H\le a_2$ and $L'\gg1$, then
\[
 \sum_{n\asymp L'}|B_n(c)|^2
 \preceq\min\{L'A_0^2,(L'+c)(A_0/Z+A_0^2/B_0)\}.
\]
\end{lemma}
\begin{proof}
The first estimate follows by counting the pairs and using $H/a_2=1/Z$.
Each nonzero integer $tr$ has $x^{o(1)}$ representations and is divisible
by $B_0/c$. There are $\preceq A_0 Zc/B_0$ such products.
The map from $tr/(B_0/c)$ to the dual residue is a permutation of the
units modulo $c$, since $a_2$ and $\ell$ are squarefree.
Thus each residue occurs $\preceq1+A_0Z/B_0$ times, also for $c=1$.
Orthogonality over a period and $c\le B_0$ give the bound
\[
 \frac{L'+c}{Z^2}\frac{A_0Zc}{B_0}
       (1+\frac{A_0Z}{B_0})
 \le (L'+c)(A_0/Z+A_0^2/B_0)
\]
up to the allowed small powers of $x$.
\end{proof}

\begin{lemma}\label{lem:divisor_block_fourth_moment}
Under Definition~\ref{def:block}, the primitive forms at level $\ell$
in either Maass family satisfy
\[
 \frac{\delta}{m}\|L_f(b)\|_4^2
 \preceq A_0G^2\sqrt M\,\mathcal B .
\]
\end{lemma}
\begin{proof}
We can take $L\gg1$. Since $(a_1,a_2)=1$, the solutions of the
difference equation in Definition~\ref{def:dist_coeff} form a progression
of steps $a_1,a_2$. Hence $|c_z|\ll 1+H/A\preceq G$.
Lemma~\ref{lem:powers} with $k=2$ gives a bound
\[
 \frac{\delta}{m}(\sqrt\ell+L)A_0^2G^2 L
 \ll A_0G^2(Y/\sqrt M+Y^2/M),
\]
where $\delta L\le Y/A_0$. It remains to obtain the bound with $\Delta$.

Apply Lemma~\ref{lem:poisson_progression} in $h'$ on
$h'\equiv -Erv\overline{a_1}\pmod {a_2}$. This gives
\[
 c_{Erv}=\frac H{a_2}\sum_{t\in\mathbb Z}
 e(-trE\overline{a_1}v/a_2)
 \int_{\mathbb R}\psi(\frac{Y(r/A_0)(v/L)+a_1Hu}{a_2H})
            \overline{\psi(u)}e(-tHu/a_2)\,\d u .
\]
We truncate at $|t|\le x^{2\epsilon}Z$ by integration by parts.
Since $Y\ll a_2H$, the integral, as a function of $v/L$, has
derivatives of order $i$ bounded by $O_i(x^{i\epsilon})$, uniformly
in $r,t$. Multiplying by a cutoff equal to one on the support
of $\Phi$ and applying Fourier inversion leaves the common weight
$\Phi(v/L)e(\xi v/L)$. For each fixed $j\ge0$ the integral of
$(1+|\xi|)^j$ times the supremum of the absolute Fourier coefficients
over $r,t$ is $\preceq1$. This follows by integrating by parts
$j+2$ times for $|\xi|\ge1$. After factoring out this supremum we
can use $|\beta_{r,t}|\le1$.

Fix $c\mid B_0$. The Voronoi formula of
Lemma~\ref{lem:exact_divisor_transform} has conductor
$\mathfrak C=\ell c^2/(\ell,c)$ and prefactor $L/\sqrt{\mathfrak C}$.
Since $\delta\mid E$ and $m$ is squarefree, $c/(\ell,c)$ divides
$m/(\ell\delta)$, so $\delta\mathfrak C/m\le c$.
The scalar at the exact divisor is independent of the reduced numerator.
At each sign the nonzero $t$ therefore give the coefficients $B_n(c)$
of Definition~\ref{def:frequencies}. The terms $t=0$ occur only at
$c=1$ and give coefficients of size $O(A_0H/a_2)$.

On a dyadic interval $n\asymp L':=\tau\mathfrak C/L$, Fourier
inversion in $n/L'$ separates the spectral parameter from the
coefficients. By the derivative bounds in
Lemma~\ref{lem:exact_divisor_transform}, the cost in fourth norm is
at most a fixed polynomial in $1+|\xi|$ times
\[
 \mathcal H(\tau):=
 \begin{cases}
  \tau^{-7/64}(1+|\log\tau|),&0<\tau\le1,\\
  \tau^{-4},&\tau>1
 \end{cases}
\]
up to the allowed small powers. Indeed one can take the supremum
over the spectral parameter after two integrations by parts in
$n/L'$. The rapid decay for large $\tau$ permits truncation
at a fixed power of $x$. Denote the resulting coefficients
before the Fourier twist by $b_n^*$. The twist has modulus one.
After removing $\mathcal H(\tau)^2$ and the polynomial cost,
Lemma~\ref{lem:powers} bounds the squared fourth norm with $\delta/m$
by $\mathcal J(\sqrt\ell)+\mathcal J(L')$, where
\[
 \mathcal J(y):=\frac{\delta L^2y}{m\mathfrak C}
                    \sum_{n\asymp L'}|b_n^*|^2 .
\]

For $H\le a_2$ the trivial estimate gives
$\mathcal J(\sqrt\ell)\preceq\tau A_0 Y/\sqrt M$.
For $t\ne0$, the other estimate in Lemma~\ref{lem:energy} gives
\[
 \mathcal J(L')\preceq
 \tau^2 c(A_0/Z+A_0^2/B_0)+2\tau cY A_0/m .
\]
Here the term with $L'$ uses $\delta\mathfrak C/m\le c$,
and the one with $c$ uses $\delta L\le Y/A_0$.
For $t=0$ we have $\mathcal J(L')\preceq\tau^2 A_0^2$.
Now $c/Z\le H$, $c\le B_0\le a_2\ll\sqrt M$,
$A_0\ll F_*\le S\Delta$ and $S=\sqrt{GM}$.
Thus the sum is $\preceq(\tau+\tau^2)A_0G^2\sqrt M\,\Delta$.

For $H>a_2$ we use $|b_n^*|\preceq A_0H/a_2$ for every $c$.
The bound becomes
\[
 (H/a_2)^2(\tau A_0Y/\sqrt M+\tau^2 cA_0^2)
 \preceq(\tau+\tau^2)A_0G^2\sqrt M\,\Delta ,
\]
since $H/a_2\preceq G\Delta$ and $A_0\Delta\ll F_*\Delta=P<1$.
The dyadic sum of $(\tau+\tau^2)^{1/2}\mathcal H(\tau)$ converges.
Minkowski's inequality over these intervals, the divisors $c$ and
the Fourier integrals proves the claim.
\end{proof}
\subsection{Separating the quotient}\label{subsec:dist_quotient_two_medium_variables}
\begin{definition}[Polynomial at the second cusp]\label{def:quotient}
For $e_0\mid N$ and a fixed triple $g,a_1,a_2$ with $(m,N)=1$, put
\[
 \mathcal L_f:=\sum_{\substack{j\in I,\ z\ge1\\e_0\mid jz}}
 \Psi(j/J)\Phi(z/Y)c_z\widetilde\rho_f(jz/e_0),
\]
where $I$ is an interval in $[J,2J]$ and $\Psi,\Phi$ are smooth cutoffs.
\end{definition}

\begin{lemma}\label{lem:separation}
For each fixed integer $k\ge 2$, on either Maass family at level $m$,
\[
 \|\mathcal L_f\|_{4k/(k+2)}^2
 \preceq J(m+J^k)^{1/k} G^2\sqrt M\,\mathcal B .
\]
\end{lemma}
\begin{proof}
Put $h_0:=(j,e_0)$, $j=h_0j_0$ and $z=(e_0/h_0)z_0$.
Thus $(j_0,e_0/h_0)=1$ and the Fourier index is $j_0z_0$.
By Lemma~\ref{lem:spectral_large_sieves} each term from a primitive
form $f_0$ of level $\ell\mid m$ is a scalar of size
$\preceq\sqrt{\delta_0/m}$ times
$\lambda_{f_0}(j_0z_0/\delta_0)$, where
$\delta_0\mid m/\ell$ and $\delta_0\mid j_0z_0$.
Put $\delta_1:=(j_0,\delta_0)$, $\delta:=\delta_0/\delta_1$,
$j_0=\delta_1 j_1$, $z_0=\delta v_0$. Then $(j_1,\delta)=1$.
Inverting the Hecke product formula gives
\[
 \lambda_{f_0}(j_1v_0)=
 \sum_{\substack{r\mid(j_1,v_0)\\ (r,\ell)=1}}
 \mu(r)\lambda_{f_0}(j_1/r)\lambda_{f_0}(v_0/r).
\]
Take $j_1=ri$, $v_0=rv$, $E=(e_0/h_0)\delta$, and group $r\asymp A_0$.
The lengths of $i$ and $v$ are $R_0:=J/(h_0\delta_1A_0)$ and
$L=Y/(EA_0)$ up to constant factors. All coprimalities on
$\delta_1ri$ and $ri$ separate into restrictions on $r$ and $i$.

For clarity, the interval $I$ causes only a logarithmic cost.
In the variable $\log(j/J)$ enlarge the endpoints of its integer
range to the adjacent half-integers in $j$, then smooth the indicator
on a scale $1/(20J)$ in the logarithmic variable.
This preserves its values at the integers. Its Fourier transform is
$O(\min\{1,|\xi|^{-1},J|\xi|^{-2}\})$ by integration by parts.
Mellin inversion therefore separates the factors of $j$ with
integrated absolute coefficient $O(\log(2J))$.
The smooth weights in $j/J$ and $z/Y$ are separated in the same
way with cost $\preceq1$, retaining fixed smooth cutoffs on
$i/R_0$ and $v/L$. The resulting twists are powers of modulus one.
Their frequencies on $v/L$ have arbitrarily many integrable moments
up to the allowed powers of $x$, since only $\Phi$ supplies this twist.

We obtain the product of a polynomial on $i\asymp R_0$ with
one-bounded coefficients and $L_{f_0}(b)$ of Definition~\ref{def:block}.
In particular the sum over $r$ remains inside $b$. Apply
H\"older's inequality with norms $2k$ and $4$ to this product.
By Lemmas~\ref{lem:powers} and~\ref{lem:divisor_block_fourth_moment} the square of the
resulting norm, including the oldform coefficient, is
\[
 \preceq \delta_1 R_0(\ell+R_0^k)^{1/k}
          A_0 G^2\sqrt M\,\mathcal B.
\]
Use $\delta_1R_0 A_0=J/h_0\le J$. The oldspace multiplicities are
bounded by the number of divisors of $m$. Summing over the dyadic
intervals and the remaining divisor choices gives the result.
\end{proof}

\subsection{Completion of the dispersion square}\label{subsec:dist_completion_square}
\begin{definition}[Moment factor]\label{def:moment_factor}
For a fixed integer $k\ge2$ put
\[
 \mathcal C_k:=(x^{-9/32}(S^2+F_*^k))^{1/k}.
\]
\end{definition}

\begin{lemma}\label{lem:dist_maass}
For either Maass family the contribution $W_{\rm M}$ to $W$ from
$z\ne0$ and nonzero completion frequency satisfies
\[
 |W_{\rm M}|^2\preceq D^2S^7\sqrt x\,F_*\Delta\,\mathcal C_k .
\]
\end{lemma}
\begin{proof}
Use a smooth dyadic partition in $|z|$. Group $jz$ as a single
index of length $JY$. At every level $m$ the triples $(g,a_1,a_2)$
have divisor-bounded multiplicity. The additional scalar
$\lambda_{v_1}\overline{\lambda_{v_2}}$ is one-bounded.
Apply Lemma~\ref{lem:spectral_completion} with lengths $D,K_*$,
level $m\asymp M$ and residue $\pm N$. The frequency scale $U_0$
and the parameter $X$ satisfy
\[
 1\ll U_0\ll Sx^{2\epsilon},\qquad
 X^2=\frac{K_*^2M}{NU_0JY}\gg x^{-3\epsilon-\kappa},
\]
since $JY\ll F_*HA\ll x^\epsilon PM$.
Separate the twist on $jz/(JY)$ by Fourier inversion on a fixed
rectangle in $j/J,z/Y$. The polynomial cost in its frequency is
absorbed by the rapid decay in Lemma~\ref{lem:spectral_completion}.
This leaves the coefficients of the short polynomial $P_f$
common to all levels. By the inverse Hecke relation at $(N,m)=1$,
the polynomial at the other cusp is a sum over $e_0\mid N$ of
$\mu(e_0)\lambda_f(N/e_0)\mathcal L_f$ from Definition~\ref{def:quotient}.

Take the exceptional spectrum first. Set $\vartheta=7/32$ and
\[
 W_0=\max\{1,M^2/U_0^3\},\qquad V_0=\max\{1,X^2/\sqrt{W_0}\}.
\]
Then $\max\{1,X\}^{\vartheta_f}\le V_0^{\vartheta/2}W_0^{\vartheta_f/4}$.
Apply H\"older's inequality over the levels and forms to
$\lambda_f(N/e_0)$, $W_0^{\vartheta_f/4}P_f$ and $\mathcal L_f$
with respective exponents
\[
 \frac{2k}{k-1},\qquad 4,\qquad\frac{4k}{k+2}.
\]
Their reciprocal exponents sum to one. Lemmas~\ref{lem:spectral_large_sieves}
and~\ref{lem:spectral_moments} give
\[
 \|\lambda_f(N/e_0)\|_{2k/(k-1)}^2
 \preceq (M\sqrt x)^{1-1/k} x^{7/(32k)},
 \qquad
 \|W_0^{\vartheta_f/4}P_f\|_4^2\preceq U_0 .
\]
Indeed $M\le S^2\le\sqrt x$ up to constants, and the first bound
interpolates the fixed-index second moment with the unramified
pointwise bound. By Lemma~\ref{lem:separation}, summing over the
levels gives
\[
 \|\mathcal L_f\|_{4k/(k+2)}^2
 \preceq J M G^2 \mathcal B
            (M(M+J^k))^{1/k}.
\]
Combining the two factors raised to $1/k$ with the interpolation
loss gives
\[
 (M\sqrt x)^{-1/k}x^{7/(32k)}(M(M+J^k))^{1/k}
 \ll\mathcal C_k .
\]
The square of the outside factor is $\preceq D^2M$.

To estimate $U_0\mathcal B V_0^\vartheta$, use $K_*^2=xPS$ and $N\gg x$ to obtain
\[
 V_0\ll\max\{1,PSM/(U_0JY\sqrt{W_0})\}.
\]
The product of $U_0$ with this last maximum raised to $\vartheta$
is nondecreasing on both sides of $U_0=M^{2/3}$.
Thus we may set $U_0=S$ up to $x^{O(\epsilon)}$, giving
$W_0=\max\{1,S/G^2\}$. We have
\[
 \mathcal B\max\{1,PM/(JY\sqrt{W_0})\}^\vartheta
 \ll\Delta(F_*/J)^\vartheta G^{3\vartheta/4}.
\]
Indeed, bound $\mathcal B$ by
$\min\{\Delta,Y/M\}+\min\{\Delta,Y^2/M^{3/2}\}$.
For these two terms the maxima occur respectively at
$Y=\Delta M$ and $Y=\sqrt\Delta M^{3/4}$.
The ratios inside the maximum at these points are
$(F_*/J)/\sqrt{W_0}$ and
$(F_*/J)\sqrt\Delta M^{1/4}/\sqrt{W_0}$.
Now $M^{1/4}/\sqrt{W_0}\le G^{3/4}$, by separating $G\le\sqrt S$
and $G>\sqrt S$.

Since $G^2M^3=S^6/G$, the squared bound on the block is
\[
 \preceq D^2S^7\sqrt x\, F_*\Delta\,\mathcal C_k\,
 G^{-1+3\vartheta/4}(J/F_*)^{1-\vartheta}.
\]
For the real spectrum the weights $V_0,W_0$ are absent and
Lemma~\ref{lem:spectral_moments} gives the additional factor
$\sqrt{1+G}$ in the squared bound with $\vartheta=0$.
Taking square roots and summing over the blocks proves the lemma.
\end{proof}

\begin{lemma}\label{lem:dist_square}
For $k$ as in Definition~\ref{def:moment_factor}, suppose
\[
 s<\frac14-\frac7{64(k+1)},\qquad
 2s+d<\frac12+\frac9{32k}
\]
with fixed margins. Then $W\ll x^{-\nu}D^2S^3$ for some $\nu>0$.
\end{lemma}
\begin{proof}
For $z=0$ the number of choices of $v_1,v_2,h,h'$ is
$\preceq SH$ by factoring the nonzero product $v_2h=v_1h'$.
Their contribution divided by $D^2S^3$ is
$\preceq F_*H/S\preceq P$, which saves a power.

For $z\ne0$ the zero completion frequency costs
$\preceq DS^2H^2F_*$ by Lemma~\ref{lem:spectral_completion},
since the sum of $(Njz,c)/c$ over $c\asymp K_*$ is
$O(\tau(Njz))$ for each nonzero $Njz$. Its square is
$\preceq D^2 S^7\sqrt x\,F_*\Delta$, since $H\preceq S\Delta$,
$F_*\Delta=P\le1$ and $S\le\sqrt x$.

On the holomorphic and continuous spectra extract $N$ using
Lemma~\ref{lem:spectral_large_sieves}. At each level the squared
coefficient norm for the remaining polynomial is
$\preceq JH^2(1+HG/S)$, by counting equal differences and using
the divisor bound for $jz$. Restricting to $e_0\mid jz$ does not
increase this norm. Its length is $O(JY/e_0)\preceq M$.
Cauchy's inequality and the two large sieves of
Lemma~\ref{lem:spectral_large_sieves} bound the square of either
contribution by
\[
 \preceq D^2M\cdot MS\cdot MJH^2(1+HG/S)
 \preceq D^2S^9F_*\Delta^2\le D^2 S^7\sqrt x\,F_*\Delta .
\]
Since $s\ge1/5$, $\mathcal C_k\ge1$. Applying Lemma~\ref{lem:dist_maass}
and dividing the squared bound by $D^4S^6$ gives the ratio
\[
 \frac{S\sqrt x\,F_*\Delta}{D^2}\mathcal C_k
 = \frac{S^2}{\sqrt x}(x^{-9/32}(S^2+F_*^k))^{1/k}.
\]
The two exponents are $2s-1/2+(2s-9/32)/k$ and
$2s-1/2+d-9/(32k)$. Both are negative by the hypotheses.
Choose $\epsilon,\kappa$ small enough to preserve the two savings.
\end{proof}
\begin{lemma}\label{lem:dist_smooth}
Assume the conditions of Lemma~\ref{lem:dist_square}. Suppose the second group is squarefree and all its prime factors exceed a fixed positive power of $x$. Then for some $\eta>0$ the second sum in Lemma~\ref{lem:dispersion_reduction} satisfies $E_2\ll x^{-\eta}U^2/Q$.
\end{lemma}
\begin{proof}
Fix the smooth divisors and the rough dyadic scales before the first
Cauchy inequality as in Lemma~\ref{lem:dispersion_reduction}. The second
group consists of products of large modulus primes. Its smooth
divisor is one. For the third group use its actual rough length
in place of $R$. The two lengths differ by a factor $x^{o(1)}$,
which is absorbed by the fixed margins. In Lemma~\ref{lem:positive_square_input}, the nonzero
frequency after reciprocity has length at most
\[
 Q R^2 S^2 x^{o(1)}/V=(DS)^2 x^{o(1)}/(xF_*).
\]
Use a smooth partition by sign and dyadic magnitude on the full Poisson
series, before truncation.
The tail above this range times $x^{\epsilon/10}$ is negligible
by rapid Fourier decay. Apply Cauchy's inequality separately on
each retained block.
This leaves one sign and one scale $H$ for the two copies of the frequency.

To keep this variable smooth, separate the five-variable weight
in Lemma~\ref{lem:positive_square_input} by Fourier inversion in the
normalized coordinates. More precisely, for the variables
$q',w_1,w_2,n_1,h$ use scales $Q,RS,RS,U,H$.
Besides fixed smooth cutoffs the two varying factors are
\[
 \widehat{\psi_0}(hV/(q'd_0w_1w_2)),\qquad
 e(Nh/(q'd_0w_1w_2n_1)),
\]
where $d_0=x^{o(1)}$ is fixed. On each block the first factor
has bounded derivatives of any fixed order in these coordinates
by rapid decay. The phase has size at most $x^{\kappa+\epsilon/10+o(1)}$,
as do its derivatives of positive fixed order. Multiply by smooth
cutoffs equal to one on the required boxes, keeping the sharp
arithmetic restrictions outside the smooth function.
With $\kappa<\epsilon/10$, repeated integration by parts makes
frequencies above $x^\epsilon$ negligible to any power. The remaining
Fourier density has $L^1$ norm $O(x^{5\epsilon})$ by the volume bound.
The resulting $h$ weight is smooth of complexity $x^\epsilon$,
and its frequency does not depend on any arithmetic variable.
The $q'$ twist is removed by one partial summation at cost
$O(1+x^\epsilon)$. The twists in $w_i$ can also be removed by
partial summation, leaving the product cutoffs of
Lemma~\ref{lem:positive_square_input}. The twist in $n_1$ enters its coefficient.

Now retain all coprimalities and the product cutoffs as in
Lemma~\ref{lem:positive_square_input}. The index $j$ is
$(n_1-n_2)/(d_0q')$. It is nonzero. At a fixed Fourier frequency for the first product cutoff, the bounded scalar depending on $r_1$ can be removed outside the squared absolute value. The selected modulus retains a one-bounded coefficient independent of $r_1$. After the square is formed we can drop the
congruence in the outer variables. The substitutions
$b=n_2r_1$ and $c=n_1r_2s_2$ have divisor-bounded multiplicity,
and a smooth product majorant is permissible by positivity.
The variables $r_i,s_i$ here are the two copies of the third
and second modulus factors, respectively.
This yields Definition~\ref{def:dist_square}. The factor outside
$W^{1/2}$ in Lemma~\ref{lem:positive_square_input} is
$x^{O(\epsilon)}U/(QRS^{3/2})$. Lemma~\ref{lem:dist_square}
therefore gives a power saving relative to $U^2/Q$.
The exponent $\epsilon$ may be chosen arbitrarily small compared
with the two fixed gaps in Lemma~\ref{lem:dist_square}.
\end{proof}
\subsection{Admissible exponents}\label{subsec:dist_admissible_exponents}
\begin{definition}[Distribution hypotheses]\label{def:distribution_setup}
Use Definition~\ref{def:dist_scales} with $0<n<1/2$, $T<0.625$.
Take a squarefree second group whose primes exceed a fixed power
of $x$. Let $\mathcal E:=\mathfrak D$ from
Definition~\ref{def:medium_sequences}. All the margins are fixed.
\end{definition}

\begin{lemma}\label{lem:dist_dispersion}
Under Definition~\ref{def:distribution_setup}, suppose that for a fixed integer $k\ge7$
\[
 s<\frac14-\frac7{64(k+1)},\qquad
 B+3s<\frac{137}{128}+\frac9{64k}.
\]
Then $\mathcal E\ll_A x(\log x)^{-A}$ for every $A>0$ and sufficiently
small $\kappa>0$.
\end{lemma}
\begin{proof}
Take $\sigma>0$ small compared with the margins.
The restrictions on $n,q,T,n+q,2n+T$ in Lemma~\ref{lem:medium_moduli}
hold since $n+q<1$ and $2n+T<1.625$. Also
$U^2SR^2=x^{2B+s}<x^{1-8\sigma}$.
In Lemma~\ref{lem:dispersion_reduction} the first nonzero frequency
has size at most
\[
 QSRx^{o(1)}/V=x^{T+n-1+o(1)}<1.
\]
Here $T+n=2B+s-\rho-d<1$. It remains to treat the second sum.

Let $\eta>0$ be small compared with the margins. If
$2B-d+4s<105/64-\eta$, then $2B-d+5s<121/64-\eta$ since $s<1/4$.
The identity $n+q+2\rho=2B-d$ gives both tests in the maximum
of Lemma~\ref{lem:medium_moduli} for sufficiently small
$\sigma,\kappa$. Thus Lemma~\ref{lem:dispersion_reduction} suffices.

Otherwise $2B-d+4s\ge105/64-\eta$. From $2B+s<1$ we obtain
\[
 0<d<3s-41/64+\eta<0.11,\qquad s>1/5.
\]
Also
\[
 \log_x(S\Delta)=2B+2s-1-d\ge41/64-2s-\eta>0.14.
\]
This proves $F_*\le S\Delta$, as required for the moment estimates.
Finally
\[
 2s+d\le 2B+6s-105/64+\eta<1/2+9/(32k).
\]
Thus Lemma~\ref{lem:dist_smooth} gives a power saving for $E_2$.
Applying Lemma~\ref{lem:dispersion_reduction} proves the result.
\end{proof}

\begin{definition}[Prescribed prime positions]\label{def:prime_slot_tests}
Let $t_1\ge\cdots\ge t_h$ be the logarithms to base $N$ of the
prescribed modulus primes. For $I\subseteq\{1,\dots,h\}$ put
$u:=\sum_{i\in I}t_i$. We require the two square conditions
\begin{equation}\label{eq:dist_slots}
\begin{aligned}[b]
 \sum_{i<j}t_i+2t_j&<\lambda &&(1\le j\le h),\\
 u+\sum_{i<j,\,i\notin I}t_i+2t_j&<\lambda &&(j\notin I).
\end{aligned}
\end{equation}
Appended primes in decreasing order must obey the first condition
at every new position. After the last selected position this also
gives the second condition. These are the strict versions of the tests in
Lemma~\ref{lem:modulus_slot_normalization}. The set of prime slots is fixed, and their
exponents are bounded below by a fixed positive constant. The
arbitrarily small extra support of the small-prime sieve is treated
separately.
\end{definition}
\begin{definition}[Additional levels]\label{def:additional_distribution_levels}
For an integer $k\ge7$ and $0<u<1/4-7/(64(k+1))$ let
\[
 V_k(u):=\min\{\frac{1+u}{2},\frac{137}{128}+\frac9{64k}-2u\}.
\]
For $0<u<1/4$ set $V_*(u):=V_\infty(u):=\min\{(1+u)/2,137/128-2u\}$.
\end{definition}

\begin{lemma}\label{lem:additional_level_admissibility}
Under Eq.~\eqref{eq:dist_slots}, every $1/2<\lambda<V_k(u)$
is admissible for the medium variables of Lemma~\ref{lem:medium_product_reduction}.
The largest value of $V_k$ over the allowed $k,u$ is $2769/4480$.
\end{lemma}
\begin{proof}
For $k=\infty$ a sufficiently large fixed integer $k$ works on any
compact subset of the strict inequalities. For every finite $k\ge7$,
$V_k$ is bounded above by the minimum of the two affine functions
at $k=7$ extended to all $u$. These meet at $u=529/2240<121/512$,
where their common value is $2769/4480$. Here
$121/512=1/4-7/(64\cdot8)$, so the maximum is attained.

Take $2\zeta\le n\le1/3+\zeta/2$, where $\zeta$ is small relative
to all the margins, and put $a=n-\zeta$.
If $a\le\lambda-u$, put the selected primes in group two.
Place each remaining factor in order in one of groups one and
three, with capacities $a$ and $\lambda-u-a$. The second test
in Eq.~\eqref{eq:dist_slots} ensures that the two unused capacities
sum to at least twice the exponent at each insertion.
Here $s=u$, $B+s\le\lambda+\zeta$, and
$2B+s\le2\lambda-u+2\zeta<1$.

If $a>\lambda-u$, distribute all the factors between capacities
$a$ and $\lambda-a$ in groups one and two by the first test in
Eq.~\eqref{eq:dist_slots}. Leave group three empty. Now
$s\le\lambda-a<u$, $B+s\le\lambda+\zeta$ and
$2B+s\le n+\lambda+\zeta<1$.
In both cases $B+3s\le\lambda+2u+\zeta<137/128+9/(64k)$.

Apply Lemma~\ref{lem:modulus_slot_normalization} on endpoint boxes,
keeping squarefreeness inside the second coefficient. Put the
small-prime support in the third group. The change of scale,
enlargements and this support can be chosen small relative to
the margins by Lemma~\ref{lem:medium_product_reduction}.
In particular $T<0.619$ and $q<n$.
For $s>0$ use Lemma~\ref{lem:dist_dispersion}. When the second
group is empty, $s=0$ and $2B-d<1$. The two tests in the
maximum of Lemma~\ref{lem:medium_moduli} hold and the first
frequency sum is empty, so Lemma~\ref{lem:dispersion_reduction}
applies. The low-rank and long-variable cases are checked separately
when applying the sieve.
\end{proof}
\subsection{A sparse fourth moment for larger modulus factors}\label{subsec:sparse_fourth_moment}

At larger values of $s$ the two frequency variables $h,h'$ are short.
Counting the nonzero coefficients of their difference allows us to
apply Lemma~\ref{lem:sparse_spectral_large_sieve} after squaring a Hecke polynomial.
We use two bounds, one from the ordinary large sieve and one from
the trace formula.

\begin{definition}[Longer selected product]\label{def:longer_selected_product}
Use Definitions~\ref{def:dist_scales}--\ref{def:dist_coeff}, now
with $1/4\le s\le 0.3124$ in place of $s<1/4$. Set
\[
 H_*:=S\Delta,\qquad Z_*:=F_*H_*=D^2S^2/x,\qquad
 z_*:=\log_x Z_*=2B+2s-1 .
\]
Retain $2B+s<1$ and $d>0$. We only consider nonempty blocks,
so $1\preceq H_*$ and $Z_*<S$.
\end{definition}

\subsection{Divisibility of the Fourier index}\label{subsec:sparse_coeff}
\begin{definition}[Primitive coefficients]\label{def:primitive_coefficients}
In Definition~\ref{def:quotient} fix a primitive level $\ell\mid m$ and
$\delta\mid m/\ell$. Let $b_n$ be the coefficient of the term with
$jz=e_0\delta n$ before multiplication by the oldform scalar. Put
$\delta':=(\delta,a_1a_2)$, $L:=JY$, and
\[
 \mathcal V:=JH^2,\qquad \mathcal V_1:=
 \begin{cases}JH&Y\le A,\\ \mathcal V&Y>A.\end{cases}
\]
The same estimates apply with any extra one-bounded twists on $j,z$.
\end{definition}
\begin{lemma}\label{lem:primitive_coefficient_bounds}
The coefficients of Definition~\ref{def:primitive_coefficients} satisfy
\[
 \sum_n|b_n|^2\preceq \frac{G \mathcal V_1}{\sqrt{\delta'}},
 \qquad
 \sum_n|b_n|(n,\ell)^{1/4}\preceq \frac{G^{1/4}\mathcal V}{\delta'} .
\]
\end{lemma}
\begin{proof}
For $a\mid a_1a_2$, the condition $a\mid jz$ assigns each prime
of $a$ to $j,h$ or $h'$. Indeed a prime of $a_1$ dividing
$z=a_2h-a_1h'$ divides $h$, and one of $a_2$ divides $h'$.
For a fixed assignment of products $a_j,a_h,a_{h'}$ there are
$O(JH^2/a)$ choices, since all three variables are nonzero.
If $Y\le A$, fixing either $h$ or $h'$ gives $O(1)$ choices of
the other, as $a_1,a_2\asymp A$. We may thus use
$O(JH/(a_j\max(a_h,a_{h'})))\ll JH/\sqrt a$ instead.
The number of assignments is divisor bounded.

Each $n$ has divisor-boundedly many representations by $j,z$,
and the multiplicity at $z$ is $\ll1+H/A\preceq G$.
The counts at $a=\delta'$ give the squared norm bound.
For the second bound, the part of $(n,\ell)$ supported on $g$
is at most $g$. For $e\mid(\ell,a_1a_2)$ dividing $n$ use the
first count with $a=e\delta'$, since $(e,\delta')=1$. Summing
$e^{1/4}/e$ over these divisors proves the result.
\end{proof}

\begin{lemma}\label{lem:sparse_fourth_moment}
At level $m$ on either Maass family,
\[
 \|\mathcal L_f\|_4^2\preceq
 \frac{G^{3/2}\mathcal V_1}{\sqrt M}+
 \min\{\frac{GL\mathcal V}{M},\frac{G\mathcal V^2\sqrt L}{M}\}.
\]
\end{lemma}
\begin{proof}
Expand in primitive forms by Lemma~\ref{lem:spectral_large_sieves}
and fix $\ell,\delta$ as in Definition~\ref{def:primitive_coefficients}.
The squared norm includes a scalar $\preceq\delta/m$.
The Hecke product in Lemma~\ref{lem:powers} gives
$L_f(b)^2=L_f(c)$, with $c$ supported up to $O((L/\delta)^2)$
and $\|c\|_2\preceq\|b\|_2^2$. Also
\[
 \sum_n|c_n|(n,\ell)^{1/4}
 \preceq(\sum_n|b_n|(n,\ell)^{1/4})^2 ,
\]
since the output index divides the product of the two input indices
and every pair occurs at most a divisor-bounded number of times.
Apply Lemma~\ref{lem:primitive_coefficient_bounds}. The ordinary large sieve and Lemma~\ref{lem:sparse_spectral_large_sieve}, respectively,
bound the squared fourth norm by
\[
 \preceq\frac{\delta}{m}(
 \sqrt\ell\,\frac{G \mathcal V_1}{\sqrt{\delta'}}
 +\min\{\frac{L}{\delta}G\mathcal V,
       \sqrt{\frac L\delta}\frac{\sqrt G\mathcal V^2}{(\delta')^2}\}).
\]
Use $\ell\delta\le m$, $\delta/\delta'\le g$ and sum the oldspace
terms by the triangle inequality, as in Lemma~\ref{lem:separation}.
\end{proof}

\subsection{The two bounds after completion}\label{subsec:sparse_after}

\begin{lemma}\label{lem:sparse_maass_contribution}
In Definition~\ref{def:longer_selected_product} the contribution of either Maass
family to the nonzero blocks satisfies
\[
 \frac{|W_{\rm M}|^2}{D^2 S^7 F_*H_*^2}\preceq
 \min\{Z_*,F_* H_*^2\sqrt{Z_*/S}\}
 +\max\{1,Z_*/\sqrt S\}^{\vartheta}
 +\frac{(Z_*\sqrt S)^\vartheta}{H_*}.
\]
\end{lemma}
\begin{proof}
Use the completion, separation of the smooth twists and extraction
of $N$ from Lemma~\ref{lem:dist_maass}. Apply H\"older's inequality
with exponents $2,4,4$ to the fixed eigenvalue, short polynomial
and $\mathcal L_f$, respectively. The squared bound outside these
norms is $\preceq D^2M$. The fixed-index squared norm is
$\preceq M S^2$, since $\sqrt x\le S^2$.
For each of the three bounds from Lemma~\ref{lem:sparse_fourth_moment} the
sum over levels costs $\sqrt M$ in the squared fourth norm.

On the real spectrum the squared fourth norm of the short sum
is $\preceq S\sqrt G$. On the exceptional spectrum, with the weight
$W_0$ of Lemma~\ref{lem:spectral_moments}, it is $\preceq U_0$.
As in Lemma~\ref{lem:dist_maass} the remaining squared weight is
at most $\max\{1,X^2/\sqrt{W_0}\}^{\vartheta}$. After multiplication
by $U_0$ we may evaluate at $U_0=S$, with an admissible loss.
Thus the extra factor on this spectrum is at most
\[
 \preceq \max\{1,Z_* A/(JY\max(1,\sqrt S/G))\}^{\vartheta}.
\]
Here we used $K_*^2=xZ_*$ and $M=SA$.

For both terms inside the minimum of Lemma~\ref{lem:sparse_fourth_moment},
the powers of $J,H,Y$ remain increasing after insertion of the
weight, since $\vartheta<1/2$. Take $J=F_*$, $H=H_*$, $Y=H_*A$.
Then $L=Z_*A$ and the extra factor is bounded. The common
factor before the bound of Lemma~\ref{lem:sparse_fourth_moment} is at most
\[
 D^2M\cdot MS^2\cdot S\sqrt G\cdot\sqrt M=D^2S^8/G^2 .
\]
Since $A=S/G$ and $M=S^2/G$, this gives the minimum asserted above.

For the first term of Lemma~\ref{lem:sparse_fourth_moment}, the real bound
after normalization is at most one. The exceptional estimate
saves a further $G^{-1/2}$ before the extra factor.
If $Y>A$, this factor is at most
$\max\{1,G Z_*/\sqrt S\}^\vartheta$, since $J\gg1$.
If $Y\le A$, it is $\preceq(Z_*\sqrt S)^\vartheta$, and
$\mathcal V_1\preceq F_*H_*$. The two remaining terms follow since
$\vartheta<1/2$.
\end{proof}

\begin{lemma}\label{lem:longer_product_distribution}
Suppose $0\le q<n<1/2$, $T+n<1$, $T<0.619$,
$2(n+\rho)+s<1$, with fixed margins. Assume the second group is squarefree with prime divisors
exceeding a fixed positive power of $x$. For $1/4\le s\le0.3124$,
either of the following sets of strict inequalities suffices for
$\mathfrak D\ll_A x(\log x)^{-A}$ for every $A>0$,
with $\kappa$ sufficiently small.
\[
\begin{array}{lll}
 \textup{(i)}&s<0.30,&4B+7s-d<3,\\
 \textup{(ii)}&z_*<s/3,&14B+19s-4d<9,\qquad 2B+5s-d<2 .
\end{array}
\]
\end{lemma}
\begin{proof}
The first frequency sum in Lemma~\ref{lem:dispersion_reduction}
is empty since $n+T<1$. The conditions on $n,q,T,n+q,2n+T$
hold for small $\sigma$, as $2n+T<3/2$ and $n+q<1$.
The separation in the proof of Lemma~\ref{lem:dist_smooth} uses
only the frequency scale, the squarefree support, and the fixed
margins. It reduces the second sum to proving
$W\ll x^{-\nu}D^2S^3$ for some $\nu>0$.

The terms with difference zero save a power by $2B+s<1$ as
in Lemma~\ref{lem:dist_square}. For nonzero difference the
zero completion frequency and the holomorphic and continuous
contributions have squares
\[
 \preceq D^2 S^4 H_*^4 F_*^2
          + D^2 M^3 S F_* H_*^2(1+H_*G/S)
 \preceq D^2 S^7 F_* H_*^2 .
\]
Indeed $F_*H_*<S$ and $H_*\le S$. The calculation for these spectra
uses $JY\preceq M$ and does not require $S^2<\sqrt x$.

Dividing $D^2 S^7 F_* H_*^2$ by $D^4 S^6$ gives $x^{e_0}$ with
$e_0:=3s+z_*-d-1=2B+5s-d-2$. By Lemma~\ref{lem:sparse_maass_contribution} the
two alternatives inside the minimum give the exponents
\[
 e_0+z_*=4B+7s-d-3,\qquad
 e_0+2z_*-d+(z_*-s)/2=(14B+19s-4d-9)/2 .
\]
The first one dominates $e_0+\vartheta\max(0,z_*-s/2)$ up to
the admissible loss since $1\preceq Z_*$. The latter exponent
equals $e_0$ in case \textup{(ii)}.
Finally the term with $1/H_*$ gives exponent
$3s-1+\vartheta(z_*+s/2)$. In case \textup{(i)} this is at most
$(3+3\vartheta/2)s-1<0$ since $z_*<s$.
In case \textup{(ii)} it is at most $(3+5\vartheta/6)s-1<0$.
Thus all required powers save a fixed amount for sufficiently small
$\epsilon,\kappa$. The conclusion follows from
Lemma~\ref{lem:positive_square_input} and
Lemma~\ref{lem:dispersion_reduction}.
\end{proof}

\subsection{Placement of the selected primes}\label{subsec:sparse_placement}
\begin{definition}[Two further levels]\label{def:additional_sieve_levels}
Set
\[
 W_1(u):=3(1-u)/4\qquad (0.260417\le u<0.30),
 \qquad
 W_2(u):=(9-5u)/14\qquad (3/11<u\le0.3124).
\]
\end{definition}
\begin{lemma}\label{lem:additional_sieve_level_bounds}
For either choice $W_i$ in Definition~\ref{def:additional_sieve_levels}, under
Eq.~\eqref{eq:dist_slots} every $1/2<\lambda<W_i(u)$ is admissible
for the medium terms of Lemma~\ref{lem:medium_product_reduction}.
\end{lemma}
\begin{proof}
Use exactly the two placements of Lemma~\ref{lem:additional_level_admissibility}.
They give $s\le u$, $T\le\lambda$ and $B+s\le\lambda+\zeta$
before an arbitrarily small enlargement. In the first placement
$2B+s\le 2\lambda-u+2\zeta<1$ and in the second
$2B+s\le n+\lambda+\zeta<1$. The first frequency sum is empty.
For $s<1/4$, use Lemma~\ref{lem:dispersion_reduction}. Both
tests in the maximum of Lemma~\ref{lem:medium_moduli} hold,
since $2\lambda+3s<1.862$ and $2\lambda+2s<1.612$.
Here and below $\zeta$ is small relative to the fixed margins.

For $1/4\le s<0.30$ and $4\lambda+3s<3$, use case
\textup{(i)} of Lemma~\ref{lem:longer_product_distribution}. This includes $W_1$, and
$W_2$ with $s\le3/11$ since $W_2(u)<6/11$.
For $W_2$ with $s>3/11$ we have
\[
 2\lambda-1<(2-5s)/7<s/3,\qquad
 14\lambda+5s<9,\qquad
 2\lambda+3s<(9+16s)/7<2 .
\]
Apply case \textup{(ii)} of Lemma~\ref{lem:longer_product_distribution}. As in
Lemma~\ref{lem:additional_level_admissibility}, the squarefree support in group two
and the fixed margins persist on the refined boxes.
\end{proof}
\subsection{One prescribed prime}\label{subsec:sparse_firstslot}
\begin{definition}[First position]\label{def:first_prime_position}
For $0.272728\le t\le0.29995$ put
\[
 L_1(t):=1-\frac53t-3\cdot10^{-6}.
\]
Allow $t=t_1$ in Definition~\ref{def:prime_slot_tests} without the
first square at $j=1$. Retain the full square test at every later
position. There is no preassigned set $I$ in this placement.
\end{definition}

\begin{lemma}\label{lem:first_prime_level}
For one original prime in Lemma~\ref{lem:medium_product_reduction},
the medium and long estimates hold for the placement in
Definition~\ref{def:first_prime_position} at level $L_1(t)$.
\end{lemma}
\begin{proof}
Put $\eta:=10^{-7}$, $L:=L_1(t)+10^{-6}$ and
\[
 w:=L/2+4\eta,\qquad v:=t+\eta,\qquad e:=1-L-\eta .
\]
At the two endpoints of the range for $t$ one checks
\[
 \begin{gathered}
 \tfrac12<L<6/11,\quad L-t<w<t<v<e<\tfrac12,\quad
 4w>1+2\eta,\quad 3v<1-2\eta,\\
 2w+e>1+\eta,\quad 2e+w>1+\eta,\quad
 v+L<1-2\eta,\quad 3L/2<2e-\eta .
 \end{gathered}
\]
These are affine inequalities. Use Lemma~\ref{lem:fixed_prime_decomposition}
and keep the total exponent within $\eta/10$ of one. Choose $\zeta$
so small that all factors shorter than $x^{2\zeta}$ have total
exponent below $\eta/10$. Use a medium factor if its exponent
$n$ belongs to $[2\zeta,w]\cup[v,e]$, applying
Lemma~\ref{lem:fixed_medium_extension} above $1/3+o(1)$.

If there is no such factor, at most three exponents belong to
$(w,v)$. Two or three of these are insufficient alone and rule
out a further exponent above $e$. One leaves exactly one long
factor above $e$, of exponent greater than $L+\eta$. With none,
one or two factors exceed $e$. These long factors are smooth
integer variables, possibly with a logarithm. Use
Lemma~\ref{lem:fixed_long_variables}, since the two largest in the
two-variable case have sum greater than $3L/2+\eta$.

For a medium factor let $0<\delta\ll\zeta$.
When $n\le w$ put the prime in group two. Pack the rest into
groups one and three with respective capacities
$a:=\min(n-\delta,L-t)$ and $L-t-a$. The remaining squares
suffice as their first position follows this prime. If $a=n-\delta$,
then $B+s\le L+\delta$. Otherwise $\rho=0$ up to the arbitrarily
small support of the small primes and $B=n\le w$. In both cases
$2B+s\le2w+t+O(\delta)<1$ and $s=t$. The bounds
\[
 \begin{aligned}
 z_*&\le2w+2t-1+O(\delta)<t/3,\\
 14B+19t-4d&\le10w+4(L-t)+19t+O(\delta)
                =9L+15t+40\eta+O(\delta)<9,\\
 2B+5t-d&\le w+L+4t+O(\delta)<2
 \end{aligned}
\]
follow from $B\le w+O(\delta)$ and $B-d=q+\rho\le L-t$.
Use case \textup{(ii)} of Lemma~\ref{lem:longer_product_distribution}.

When $v\le n\le e$, put the prime into group one. Pack the rest
into the unused first capacity $n-\delta-t$ and the second
capacity $L-n+\delta$, leaving group three empty. Again the later
squares suffice. We have $B=n$, $2B+s\le e+L+\delta<1$,
$B+s\le L+\delta$, and $s\le L-v+\delta<3/11$.
For $s\ge1/4$, $4B+7s-d\le7L-3v+7\delta<3$,
so case \textup{(i)} applies. Below $1/4$ the two tests in the
maximum of Lemma~\ref{lem:medium_moduli} hold since $2L+3s<1.842$
and $2L+2s<1.592$. Use Lemma~\ref{lem:dispersion_reduction}.

Both placements have $n<1/2$, $q<n$, $T+n\le L+e<1$
and $2n+T<3/2$. The fixed margins permit insertion of the
small-prime coefficient in group three and passage to dyadic
scales by Lemma~\ref{lem:modulus_slot_normalization}.
\end{proof}

\subsection{The additional levels in the sieve}\label{subsec:extra_levels_sieve}
\begin{definition}[Choices of level]\label{def:extra_levels}
Under Eq.~\eqref{eq:dist_slots}, take $1/2<\lambda<V_k(u)$ or $1/2<\lambda<W_i(u)$
with fixed margins in the domains of Definitions~\ref{def:additional_distribution_levels} and~\ref{def:additional_sieve_levels}.
For a single original prime also allow Definition~\ref{def:first_prime_position}
at the largest prescribed exponent in the box.
\end{definition}

\begin{lemma}\label{lem:admissible_summary}
The levels of Definition~\ref{def:extra_levels} apply to the signed sieve and to the ordinary continuations of Lemma~\ref{lem:fixed_marked_comparisons}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:fixed_sieve_signs}, the upper sieve uses a cube at each odd position. Decreasing order gives the square there and at the next position. In the lower sieve the first square follows from the residual
level being greater than twice the cutoff exponent whenever the
lower estimate is nonzero. The even cube conditions give the
remaining squares. Each ordinary comparison appends at most two
marks. If their exponents relative to the residual level are $a\ge b'$,
its domain requires $2a<1$ and $a+2b'<1$, with just the first condition
for a single mark. These are precisely the additional squares.
The two tests for appended primes coincide in Eq.~\eqref{eq:dist_slots}.
The exceptional first position of Definition~\ref{def:first_prime_position}
is retained throughout its continuations.

For a total level $\lambda<0.619$ a single mark has exponent
$t_1\le\lambda/2$, except in Definition~\ref{def:first_prime_position},
where $t_1<0.30$. With a second modulus prime the sum is at most
$(\lambda+t_1)/2<1/2$. The same bound holds for a list of two
prescribed marks. Thus the low-rank restriction holds, and a longer
prescribed list already contains three primes. Use
Lemma~\ref{lem:fixed_ordinary_long} for the ordinary long terms and
Lemma~\ref{lem:first_prime_level} for the exceptional placement. The medium terms follow from Lemmas~\ref{lem:additional_level_admissibility}, \ref{lem:additional_sieve_level_bounds} and~\ref{lem:first_prime_level}. For a single original prime pass to the sharp endpoint by Lemma~\ref{lem:fixed_sharp_endpoint}. Finally the ratio
of the complementary exponent to the residual level can only increase
when the same positive quantity is subtracted from both. Thus the
same defect bounds apply on their ordinary descendants.
\end{proof}

\subsection{Grouping the modulus primes}\label{subsec:grouping_modulus_primes}

\begin{definition}[Group lengths]\label{def:group_lengths}
Use Definition~\ref{def:medium_sequences} with $d:=n-q>0$, $B:=n+\rho$,
$T<0.625$, $2B+s<1$ and $0\le s<1/4$. The second group is squarefree
and all its primes exceed a fixed power of $x$. An empty group has
exponent zero. The strict inequalities have fixed margins.
\end{definition}

\begin{definition}[Moment parameters]\label{def:moment_parameters}
For an integer $k\ge7$ let
\[
 u_k:=\frac14-\frac7{64(k+1)},\qquad
 D_k(s):=\frac12+\frac9{32k}-2s,\qquad
 C_k:=\frac{137}{128}+\frac9{64k}.
\]
\end{definition}

\begin{definition}[Distribution tests]\label{def:group_tests}
With the parameters of Definition~\ref{def:moment_parameters}, the three tests are
\[
 2B-d+4s<105/64,\qquad
 s<u_k\ \text{and}\ d<D_k(s),\qquad
 s<u_k\ \text{and}\ B+3s<C_k .
\]
\end{definition}

\begin{lemma}\label{lem:group_discrepancy_bound}
Under Definition~\ref{def:group_lengths}, any test in Definition~\ref{def:group_tests}
gives $\mathfrak D\ll_A x(\log x)^{-A}$ for every $A>0$. In particular,
$s\le0.23615$ suffices.
\end{lemma}
\begin{proof}
By Definition~\ref{def:group_lengths}, $n<1/2$, $n+q<1$ and $2n+T<1.625$.
These inequalities and $2B+s<1$ give the preliminary bounds of
Lemma~\ref{lem:dispersion_reduction} for sufficiently small $\sigma,\kappa$.
The first frequency sum is empty since $T+n=2B+s-\rho-d<1$.
The first test implies $2B-d+5s<121/64$ by $s<1/4$.
Thus both bounds for the second sum in Lemma~\ref{lem:medium_moduli}
hold, and Lemma~\ref{lem:dispersion_reduction} gives the claim.

For the other two tests let $\eta>0$ be small compared with their
margins. It remains to consider $2B-d+4s\ge105/64-\eta$.
Since $2B+s<1$, this requires $d<3s-41/64+\eta$.
In particular $d<0.11$ and $s>1/5$. In the notation of
Definition~\ref{def:dist_scales},
$\log_x(S\Delta)=2B+2s-1-d\ge41/64-2s-\eta>0.14$.
Hence $F_*\le S\Delta$. The second test now gives the hypotheses
of Lemma~\ref{lem:dist_smooth}. For the third test, the assumed
lower bound on $2B-d+4s$ gives
$2s+d\le2B+6s-105/64+\eta$. Substituting $B+3s<C_k$ with its
fixed margin gives $2s+d<1/2+9/(32k)$ by
Definition~\ref{def:moment_parameters}. This is the second test.
Lemmas~\ref{lem:dist_smooth} and~\ref{lem:dispersion_reduction}
therefore give the claimed estimate in either case.
Finally, for $s\le0.23615$ we have $s<u_7$ and
$B+3s<(1+5s)/2<C_7$, so the third test applies.
\end{proof}

\begin{definition}[Prescribed positions]\label{def:slots}
Let $t_1\ge\cdots\ge t_h$ be the prescribed exponents in
Definition~\ref{def:prime_slot_tests}, $m_0:=\sum_i t_i$ and
$\lambda<0.625$. Require the first square at every position, including
later primes. Impose the complementary square only where specified.
\end{definition}

\begin{lemma}\label{lem:group_boxes}
Under Definition~\ref{def:slots}, the placements may be chosen
on refined boxes of lengths before normalizing the coefficients.
\end{lemma}
\begin{proof}
In the switched count, discarding products $m<N/(\log N)^{12}$
costs $o(H_N)$ by the bounded multiplicity in
Definition~\ref{def:fixed_positive_products}. On the remaining boxes
$x\asymp m$, so exponents to bases $N$ and $x$ differ by $o(1)$.
For the marked counts use the local scales in
Lemma~\ref{lem:medium_product_reduction}. Take all enlargements
and the small-prime support in the third group sufficiently small
relative to the margins.

For two groups whose unused capacities sum to at least twice
the next exponent, one of the groups can receive that prime.
When a square is strict, this argument applies to a sufficiently
fine box of endpoints. The ordinary continuations satisfy the
required squares by the cube argument in the proof of
Lemma~\ref{lem:admissible_summary}.
With at most two rough positions the total exponent is at most
$3\lambda/4<1/2$, by applying the first two squares in succession.
Thus Lemma~\ref{lem:fixed_classical_level} handles these terms.

On a fixed box choose one assignment, using the upper endpoints for
required lengths and lower endpoints for available capacities.
For equal intervals fix an order of their labels.
Lemma~\ref{lem:modulus_slot_normalization} retains the multiplicities
under this partition, with the factorials for equal intervals.
It also bounds the error from repeated rough primes.
The assigned groups therefore have separate coefficients, and
Lemma~\ref{lem:fixed_sieve_refinement} permits a common refinement
of all the finitely many choices.
\end{proof}

\begin{definition}[A distinguished prime]\label{def:group_known}
In Definition~\ref{def:fixed_positive_products} distinguish one prime
of exponent $n\in[a,b]\subset[0.04,0.335]$.
For a partition of the positions of Definition~\ref{def:slots} let
$q_0,s_0,\rho_0$ denote the three sums and let $e:=b-\inf q_0$
on the box.
\end{definition}

\begin{definition}[Capacity of the second group]\label{def:cap}
In Definition~\ref{def:group_known} take $u:=0.23615$ or choose
$0<u<u_k$ with $e<D_k(u)$ as in Definition~\ref{def:moment_parameters}.
Require $q_0<n$, $s_0\le u$ and $2(n+\rho_0)+s_0<1$.
\end{definition}

\begin{table}
\centering
\begin{tabular}{|c|c|c|}
\hline
Fixed group & Additional restriction & Level limit\\
\hline
First & $n+\rho_0<(1-u)/2$ & $q_0+(1+u)/2-n$\\
Second & None & $(1+s_0)/2$\\
Third & None & $\min\{n+\rho_0+u,1-n-\rho_0\}$\\
\hline
\end{tabular}
\caption{Level limits for a distinguished prime of exponent $n$.}
\label{tab:levels}
\end{table}

\begin{lemma}\label{lem:admissible_level_limits}
Under Definition~\ref{def:cap}, each row of Table~\ref{tab:levels}
allows every level strictly below its limit.
\end{lemma}
\begin{proof}
Take the distinguished prime as $U$.
Lemma~\ref{lem:prime_coefficients} gives the progression estimate, also for the
separated smooth weights by partial summation. The complementary
product has divisor-bounded coefficients. The smooth approximations
in Lemma~\ref{lem:medium_product_reduction} allow the order
restrictions to be imposed by boxes with arbitrarily small boundary
mass.

In the three rows the capacities of the two unfixed groups, in
their original order, are respectively
\[
 (u,(1-u)/2-n),\qquad (n,(1-s_0)/2-n),\qquad
 (n,\min\{u,1-2(n+\rho_0)\}).
\]
Reduce the strict capacities slightly, keeping the initial positions
inside them. In each row the sum of the two capacities and the fixed
group still reaches $\lambda$. Lemma~\ref{lem:group_boxes} and
the squares therefore place every later prime.
We obtain $2B+s<1$, $s\le u$ and $0<d\le e$.
If $u>0.23615$, then $d<D_k(s)$ by the decrease of $D_k$.
In either case Lemma~\ref{lem:group_discrepancy_bound} supplies the discrepancy estimate.
\end{proof}

\begin{lemma}\label{lem:transfer}
Under both squares let $s<u_k$ be the selected sum and $t<D_k(s)$
a selected exponent with $s-t\le0.23615$.
Then every $\lambda<(1+s)/2$ is admissible.
\end{lemma}
\begin{proof}
Use the decomposition in Lemma~\ref{lem:medium_product_reduction}.
For a medium term let $2\zeta\le n\le1/3+\zeta/2$.
Choose $\lambda'\ge\lambda$ with $\lambda'<(1+s)/2$ and
$\lambda'-s>1/3+\zeta$. This is possible since $s<1/4$.
Put the selected primes in group two and distribute the others
between groups one and three with capacities $n-\zeta$ and
$\lambda'-s-n+\zeta$. Both squares remain valid at $\lambda'$,
so Lemma~\ref{lem:group_boxes} gives the placement.
We have $B+s\le\lambda'+\zeta$ and hence $2B+s<1$ for sufficiently
small $\zeta$.

If $d\le(t+D_k(s))/2$, use the second test of Lemma~\ref{lem:group_discrepancy_bound}.
Otherwise move the indicated prime to group one. Now $d'=d-t>0$,
$B'=B$ and $s'=s-t\le0.23615$. Thus $2B'+s'<1$ and
Lemma~\ref{lem:group_discrepancy_bound} again applies. This choice uses only lengths,
as required in Lemma~\ref{lem:group_boxes}.
Lemma~\ref{lem:fixed_ordinary_long} gives the long-variable
estimates since $\lambda<2/3$. For a single original prime,
Lemma~\ref{lem:fixed_sharp_endpoint} gives the sharp endpoint.
This proves admissibility.
\end{proof}

\begin{definition}[First rejection]\label{def:group_rejection}
In rows two and three of Table~\ref{tab:levels}, give group one
priority and let $L$ be the initial unused capacity of the other
unfixed group. Put $e':=\min\{e,t_h,(0.625-m_0)/2,L\}$.
\end{definition}

\begin{lemma}\label{lem:first_rejection_threshold}
In Definition~\ref{def:group_rejection} one may use $e'$ instead
of $e$ in the test for $u$ if the initial placement passes
Lemma~\ref{lem:group_discrepancy_bound} with $d\le e$.
\end{lemma}
\begin{proof}
Use the capacities in the proof of Lemma~\ref{lem:admissible_level_limits}.
Until the first rejection, $B=n+\rho_0$, $s=s_0$ and $d\le e$.
For example, if $n+\rho_0+3s_0<1.07030$ and $s_0<1/4$, the
third test of Definition~\ref{def:group_tests} holds for a sufficiently
large fixed $k$. The first rejected prime has exponent at most $t_h$
by the ordering, and at most $(0.625-m_0)/2$ by the first new
square. It fits in the other group, so its exponent is also at most
$L$. At rejection the unused first capacity is smaller than this
exponent and cannot subsequently increase. Hence $d\le e'+\eta$
for an arbitrarily small reserve $\eta$ in the first capacity.
In row three we may use $1/4-s_0$ as an upper bound for $L$.
The fixed margin at $e'$ absorbs $\eta$ in Lemma~\ref{lem:group_discrepancy_bound}.
\end{proof}

\begin{lemma}\label{lem:couple}
Under Definition~\ref{def:cap}, if $2(n+\rho_0)+u<1$, every
$\lambda<(1+u-n+q_0)/2$ is admissible.
\end{lemma}
\begin{proof}
For sufficiently small $\eta>0$ use capacities
$n-\eta,u,(1-u)/2-n-\eta$. Let $H$ be their sum minus $\lambda$.
The level bound gives $n-\eta-q_0<2H$.
Let $A,C,E$ denote the unused capacities before inserting a prime of
exponent $t$. Until we change the capacities, the square gives
$A+C+E>2t+H$.

If no group fits, put $z:=t-E>0$.
Then $z<A+C-t-H$ by the square. Since $C<t$ and $A<2H$, this
implies $z<H$. Also $A<\min\{t,2H\}$, so
$A+C/2<t+H$ by considering $t\le2H$ and $t>2H$ separately.
Substitution in the bound for $z$ gives $2z<C$.
Increase the third capacity by $z$ and decrease the second by $2z$.
The prime fills group three and the total capacity remains above
$\lambda$. All subsequent primes fit in the first two groups by
Lemma~\ref{lem:group_boxes}. With or without this change we have
$q<n$, $s\le u$, $2B+s\le1-2\eta$ and $d\le e$.
The tests of Lemma~\ref{lem:group_discrepancy_bound} now hold as in Lemma~\ref{lem:admissible_level_limits}.
\end{proof}

\begin{definition}[Prime pairs]\label{def:group_pairs}
Let $\alpha\in\{0.400,0.455\}$ and let both original prime exponents
lie in $[\alpha,1-\alpha]$. In Lemma~\ref{lem:fixed_prime_decomposition}
call a factor tiny if its exponent is below $2\zeta$, where $\zeta>0$
is sufficiently small compared with the fixed margins.
\end{definition}

\begin{lemma}\label{lem:non_tiny_product_selection}
For a pair in Definition~\ref{def:group_pairs}, any nonempty product of
non-tiny factors can supply $U$ if its length passes Lemma~\ref{lem:group_discrepancy_bound}.
\end{lemma}
\begin{proof}
Put $z:=x^{1/(\log\log x)^3}$. Both original primes exceed $z$.
Insert $\mathbf1_{P^-(m)>z}$ on each original variable $m$ before
decomposition. This indicator factors over the resulting variables.
Separate the smooth weights as in Lemma~\ref{lem:medium_product_reduction}
and divide out their logarithmic bounds.
By Lemma~\ref{lem:group_rough}, every M\"obius factor has exponent
at most $0.600/3+o(1)$. Any individual factor used in $U$ has
exponent at most $n<1/2$. Lemma~\ref{lem:fixed_medium_extension}
therefore gives the progression estimate on its subintervals.
For the convolution, freeze all but one factor. If the frozen
product is coprime to the progression modulus, invert it in the
residue class. Otherwise both the progression and the coprime mean
vanish. The additional coprimality condition factors over the variables.
A further interval restriction on the product only changes the endpoints
for the free variable. Summing its estimate over the frozen variables
gives the progression estimate in Definition~\ref{def:medium_sequences}
for the convolution.

Let $c(u)$ denote the resulting coefficient.
All prime divisors of $u$ exceed $z$, and $|c(u)|\le\tau(u)^r$
for a fixed $r$. For any fixed positive integer $j$ we have
\[
 \sum_{U\le u\le2U}|c(u)|^j
 \ll_j U\prod_{z<p\le 2U}(1+C_j/p)
 \ll_j U(\log\log x)^{O_j(1)} .
\]
The first step follows by inserting $2U/u$ and bounding the local
series by $1+\sum_{i\ge1}(i+1)^{rj}/p^i\le1+C_j/p$.
The last step uses $\sum_{z<p\le2U}1/p\ll1+\log(\log(2U)/\log z)$
by partial summation in Lemma~\ref{lem:prime_number_theorem_and_mertens_bound}.

Discard $|c(u)|>\log x$. On this set $|c(u)|^2\le
|c(u)|^j(\log x)^{2-j}$ for $j\ge2$. Taking $j$ sufficiently
large gives arbitrary logarithmic savings in both the first and
second moments of the discarded part, hence also in each progression
and its mean. Let $E(m)$ be its convolution in absolute value
with the absolute complementary coefficient. Then
$\sum_m E(m)\ll_A x(\log x)^{-A}$ for every $A>0$, since the
complementary coefficient is divisor bounded.
Also $E(m)\le\tau(m)^{O(1)}$ and $m\ll x$.
For $m\ne N$ the total multiplicity of counting moduli is bounded
by $\tau(|N-m|)^J$ for fixed $J$. By Cauchy's inequality,
\[
 \sum_{m\ne N}E(m)\tau(|N-m|)^J
 \le (\sum_m E(m))^{1/2}
      (\sum_{m\ne N}E(m)\tau(|N-m|)^{2J})^{1/2}.
\]
Lemma~\ref{lem:group_divisors} bounds the second factor by
$x^{1/2}(\log x)^{O(1)}$. The diagonal costs $x^{0.625+o(1)}$.
The coprime means cost only a logarithmic power times $\sum_mE(m)$,
by the divisor bound and $d/\varphi(d)\le\tau(d)$.
Thus the discarded part is negligible. Divide the retained coefficient
by $\log x$ and absorb this factor in the accuracy of Lemma~\ref{lem:group_discrepancy_bound}.
\end{proof}

\begin{definition}[Available medium exponents]\label{def:group_medium}
For $T\le F<0.625$ let $G$ be a union of intervals of exponents for
which Lemma~\ref{lem:non_tiny_product_selection} applies. At zero we require only
positive exponents at least $2\zeta$. All intervals may use separate
assignments on the boxes of Lemma~\ref{lem:group_boxes}.
\end{definition}

\begin{definition}[One interval]\label{def:group_one}
In Definition~\ref{def:group_medium} the first condition is
$[a,b]\subset G$, $0\le2a<b$, $2b>1-\alpha$ and $a<1-3F/2$.
\end{definition}

\begin{definition}[Two intervals]\label{def:group_two}
With $G$ as in Definition~\ref{def:group_medium} the second condition is $[a,x_0]\cup[y_0,z_0]\subset G$,
$0\le2a<x_0<y_0<z_0$, $2x_0>y_0$, $2y_0+a<\alpha$,
$3z_0>2(1-\alpha)$ and $a<1-3F/2$.
Require also $x_0+z_0>1-\alpha$ or $a+y_0<1-3F/2$.
\end{definition}

\begin{lemma}\label{lem:pair_decomposition_coverage}
Either Definition~\ref{def:group_one} or Definition~\ref{def:group_two}
suffices for distribution on all terms of the pair decomposition.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:non_tiny_product_selection}, it remains to consider a term for which
no nonempty subset of the non-tiny exponents has sum in $G$.
There are at most twelve factors by Lemma~\ref{lem:fixed_prime_decomposition},
so the tiny exponents total at most $24\zeta$.
The non-tiny exponents below $a$ sum to less than $a$ if $a>0$.
Otherwise the first partial sum reaching $a$ would be below $2a$,
inside the first interval. For $a=0$ this set of factors is empty.

Under Definition~\ref{def:group_one}, each original prime has at
most one remaining factor since $2b>1-\alpha$. At least one remains since the
discarded exponents sum to at most $a+24\zeta<1-3F/2$ and the
total exponent is $1+o(1)$. The remaining factors exceed $b$ in exponent, so
they are smooth integer variables, possibly with logarithmic weights,
by Lemma~\ref{lem:group_rough}. Their complement has exponent
at most $a+24\zeta<1-3F/2$.

Under Definition~\ref{def:group_two}, the remaining exponents lie
in $(x_0,y_0)$ or exceed $z_0$. Two in the gap sum to more than
$y_0$, so their sum exceeds $z_0$. Three in one original prime
would have total greater than $3z_0/2>1-\alpha$ by adding the
three pairwise sums. At most two, even with the factors of total
exponent at most $a+24\zeta$, cannot supply an original prime
since $2y_0+a<\alpha$. Both primes therefore have a smooth factor
of exponent above $z_0$. There is at most one gap exponent overall,
since two would bring the total above $3z_0>1$.
If $x_0+z_0>1-\alpha$ there is none and the complement has
exponent at most $a+24\zeta<1-3F/2$. Otherwise its exponent is at
most $a+y_0+24\zeta<1-3F/2$.

In both cases the complementary length $M$ satisfies
$M x^{3F/2}\le x^{1-\eta}$ for some fixed $\eta>0$.
Lemma~\ref{lem:fixed_long_variables} with modulus bound $x^F$
gives the required discrepancy for the one or two smooth variables.
\end{proof}

\begin{definition}[Available length]\label{def:state}
In Definition~\ref{def:slots} choose a sum $s<u_k$ for group two
with $\lambda<(1+s)/2$. Put $P:=\lambda-m_0$. Let $q_0$ be a sum
of unselected positions and $\rho_0:=m_0-s-q_0$.
Take $0<\delta<D_k(s)$ and $\lambda-\delta\le F<0.625$.
\end{definition}

\begin{lemma}\label{lem:high}
In Definition~\ref{def:state}, $q_0<n<q_0+P$ suffices if
$n<q_0+\delta$, $T>F$ or $s\le0.23615$.
\end{lemma}
\begin{proof}
Use capacities $n-\zeta$ and $\lambda-s-n+\zeta$ for groups one
and three. The initial sums $q_0,\rho_0$ fit since
$n>q_0$ and $n+\rho_0<\lambda-s$.
Give group one priority when inserting later primes.
Their squares and Lemma~\ref{lem:group_boxes} guarantee a placement.
Thus $d>0$, $d\le n-q_0$ and $T+d=B+s\le\lambda+\zeta$.
In particular $2B+s<1$ for sufficiently small $\zeta$.
If $n<q_0+\delta$, then $d<\delta$. If $T>F$, then
$d\le\lambda+\zeta-T<\delta+\zeta$. Both give $d<D_k(s)$
because $\delta$ has a fixed margin. These cases and $s\le0.23615$
are covered by Lemma~\ref{lem:group_discrepancy_bound}.
\end{proof}

\begin{lemma}\label{lem:group_high}
Under the complementary square of Definition~\ref{def:slots},
the choices of Definition~\ref{def:state} with $\lambda-s>0.37$
suffice for $T>F$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:medium_product_reduction}. For
$2\zeta\le n\le1/3+\zeta/2$ both capacities in the proof of
Lemma~\ref{lem:high} are positive. The complementary square puts
the unselected prescribed positions into these capacities.
The later squares give $T+d\le\lambda+\zeta$ and $2B+s<1$
as before. Hence $T>F$ gives $d<D_k(s)$.
Lemma~\ref{lem:group_discrepancy_bound} handles these terms and
Lemma~\ref{lem:fixed_ordinary_long} handles those without
a medium variable.
\end{proof}

\begin{definition}[Possible failure]\label{def:fail}
For the placement in Lemma~\ref{lem:high} let
$z:=\lambda+\zeta-(B+s)$, $D_0:=\delta$ and
$R_0:=2\lambda+2s-105/64+\epsilon_0$, where $\epsilon_0>2\zeta$.
A failure means no available assignment passes Lemma~\ref{lem:group_discrepancy_bound}.
\end{definition}

\begin{definition}[Reassignment]\label{def:group_change}
Change only the prescribed positions, changing $q_0$ by $v<D_0$
and replacing $s$ by $s'\ge s-2v$ with $s'<u_j$ for some $j\ge7$.
For a reserve $\epsilon>2\zeta$ let $D':=v+D_j(s')-\epsilon$
and $R':=2\lambda+2s'-v-105/64+\epsilon$.
\end{definition}

\begin{lemma}\label{lem:exchange}
Failure requires $d>D_0$ and $d+2z<R_0$.
Each reassignment permits $D_0:=\max\{D_0,D'\}$ and
$R_0:=\min\{R_0,R'\}$. If $s'\le0.23615$ failure is impossible.
\end{lemma}
\begin{proof}
By Definition~\ref{def:fail}, $z\ge0$ and
$2B-d+4s=2\lambda+2s+2\zeta-d-2z$.
If $d\le D_0$, apply the second test of Definition~\ref{def:group_tests}.
If $d+2z\ge R_0$, apply the first. Both tests leave fixed margins.

Assume the two necessary inequalities hold before a change.
The change $v$ in Definition~\ref{def:group_change} may have either sign. The new difference is $d'=d-v>0$.
The total length $T$ is unchanged, so $B'+s'=B+s-v$ and
$2B'+s'=2B+s+s-s'-2v\le2B+s$.
Thus $s'\le0.23615$ suffices by Lemma~\ref{lem:group_discrepancy_bound}.
Otherwise $d\le D'$ implies $d'\le D_j(s')-\epsilon$.
For the ordinary test, substitution gives
\[
 2B'-d'+4s'=2\lambda+2s'-v+2\zeta-d-2z.
\]
If $d+2z\ge R'$, the right side is at most
$105/64+2\zeta-\epsilon$. Thus failure requires
$d>D'$ and $d+2z<R'$, which gives the indicated updates.

Each comparison starts from the original assignment.
For a box of changes take a lower bound on $v$ in $D'$ and $R'$,
an upper bound when testing $v<D_0$, and an upper bound on $s'$
in both updates. In testing $s'\ge s-2v$ use a lower bound for
$s'$ and an upper bound for $s-2v$. The strict distribution tests
retain their margins even at equality in this last comparison.
\end{proof}

\begin{definition}[Usable initial length]\label{def:group_use}
After the updates of Lemma~\ref{lem:exchange} let $L:=\min\{P,D_0\}$.
Take $L:=P$ if $R_0\le D_0$ or failure is impossible.
If $\min\{t_h,P/2\}\le D_0$, one may increase $L$ to
$P-\max\{0,(R_0-D_0)/2\}$ when this is larger.
\end{definition}

\begin{lemma}\label{lem:greedy}
With $L$ from Definition~\ref{def:group_use}, every $q_0<n<q_0+L$
is admissible.
\end{lemma}
\begin{proof}
In the initial placement $d\le n-q_0$ and $z\ge0$.
Thus the first two choices follow from Lemma~\ref{lem:exchange}.
For the last choice each later exponent is at most
$\min\{t_h,P/2\}$ by the ordering and the first new square.
The first rejection from group one forces $d\le D_0+\zeta$,
and later insertions cannot increase $d$.
Choose $\zeta$ smaller than the spare margins in
$\delta<D_k(s)$ and the updates of Definition~\ref{def:group_change}.
The tests used for $d\le D_0$ then still hold up to $D_0+\zeta$.
If there is no rejection, $B=n+\rho_0$ and
$z=q_0+P-n+\zeta$ by Definition~\ref{def:state}.
The last choice of $L$ implies that $d>D_0$ forces $d+2z>R_0$.
This excludes failure in every case.
\end{proof}

\begin{definition}[Ordinary capacity]\label{def:ordinary_capacity}
Use $V_j(s)$ from Definition~\ref{def:additional_distribution_levels} on $0<s<u_j$
and set $V_j(0):=1/2$.
For a partition $(q_1,s_1,\rho_1)$ of the prescribed positions
put $u:=F-q_1-\rho_1$. Use each capacity only within its domain.
\end{definition}

\begin{table}
\centering
\begin{tabular}{|c|c|c|}
\hline
Group receiving later positions & Lower endpoint for $n$ & Upper endpoint for $n$\\
\hline
Third & $q_1$ & $q_1+V_j(s_1)-F$\\
First & $F-s_1-\rho_1$ & $V_j(s_1)-s_1-\rho_1$\\
Second & $q_1$ & $V_j(u)-u-\rho_1$\\
\hline
\end{tabular}
\caption{Additional open intervals for the medium exponent.}
\label{tab:medium_exponent_intervals}
\end{table}

\begin{lemma}\label{lem:ordinary_partition_intervals}
For $T\le F$, every partition in Definition~\ref{def:ordinary_capacity}
gives the intervals of Table~\ref{tab:medium_exponent_intervals}.
\end{lemma}
\begin{proof}
It suffices to show $q<n$ and $B+s<V_j(s)$, since these give
$2B+s<1$ and the third test of Lemma~\ref{lem:group_discrepancy_bound}.
In the first row $q=q_1$ and $B+s=T+n-q_1\le F+n-q_1$.
In the second row $q=T-s_1-\rho_1\le F-s_1-\rho_1$
and $B+s=n+\rho_1+s_1$. In the third row $q=q_1$, $s\le u$
and $B=n+\rho_1$. Since $V_j(s)-s$ decreases with $s$, the last
upper endpoint gives $B<V_j(s)-s$. This proves all three claims.
\end{proof}

\begin{lemma}\label{lem:admissible_medium_interval}
For $T\le F$ and $V_j(s_1)>F+t_h$, the interval
$q_1<n<q_1+V_j(s_1)-m_0$ is admissible.
\end{lemma}
\begin{proof}
Keep group two fixed. Place each later prime in group one if it
fits below $n-\zeta$ and otherwise in group three.
Before any rejection $B+s=n+\rho_1+s_1<V_j(s_1)$ by the upper
endpoint. After the first rejection $d\le t_h+\zeta$, so that
$B+s=T+d<V_j(s_1)$ for sufficiently small $\zeta$.
In both cases $q<n$ and Lemma~\ref{lem:group_discrepancy_bound} applies.
\end{proof}

\begin{lemma}\label{lem:group_union}
For the pairs in Definition~\ref{def:group_pairs}, one may combine the
available intervals separately on each range of $T$ in Lemma~\ref{lem:pair_decomposition_coverage}.
\end{lemma}
\begin{proof}
For $T>F$, under the complementary square and $\lambda-s>0.37$,
apply Lemma~\ref{lem:group_high}. Without the complementary square,
take the union of $(q_0,q_0+P)$ over all initial choices of $q_0$.
Lemma~\ref{lem:high} gives these full intervals for $T>F$.
Thus Lemma~\ref{lem:pair_decomposition_coverage} applies with modulus exponent $\sup\lambda$
whenever this union satisfies one of its conditions.
Without the complementary square the shorter intervals
$(q_0,q_0+\min\{P,\delta\})$ also work for all $T\le\lambda$
by Lemma~\ref{lem:high}. If $s\le0.23615$, the full intervals work
for all $T\le\lambda$. With the complementary square and $\lambda-s>0.37$,
the same extension to all $T$ follows for $s\le0.23615$ from the
placement in Lemma~\ref{lem:group_high}, since Lemma~\ref{lem:group_discrepancy_bound}
then applies without testing $d<D_k(s)$.

For $T\le F$, whether or not the complementary square holds,
combine Lemmas~\ref{lem:greedy}, \ref{lem:ordinary_partition_intervals} and~\ref{lem:admissible_medium_interval}
over the available partitions. Apply Lemma~\ref{lem:pair_decomposition_coverage} with
modulus exponent $F$. In both ranges the choices depend only on
lengths, so Lemma~\ref{lem:group_boxes} preserves the required
coefficient factorization.
\end{proof}

\subsection{Averaging over factored moduli}\label{subsec:average_moduli}
We keep one factor of the modulus inside the sum after applying
Cauchy's inequality. Completion in the other factor gives a sum
over levels, with one short polynomial common to all levels.

\begin{definition}[Lengths]\label{def:average_size}
Let $x=KV$, $V=x^w$, $S=x^s$, $DS=x^T$, and $c_0x\le N\le x^{1+\kappa}$,
with $c_0>0$ fixed, $0<w<1$ and $0.49<T<0.626$. Assume
\[
 0<s<1/4,\quad
 s>\max\{T-w,1-w-T\},\quad 2s+(1-w-T)_+<1/2
\]
with fixed margins. Put $H_*=DS/V$, $L=K/D$ and $E=\max\{1,K/(DS)\}$.
Use the convention $\preceq$ of Definition~\ref{def:medium_sequences}, with $\kappa$ sufficiently small
compared with $\epsilon$.
\end{definition}

\begin{definition}[Bilinear weights on the moduli]\label{def:average_weights}
Take coefficients $\alpha_k,\beta_d,\lambda_r$ of modulus at most one
on $k\asymp K$, $d\asymp D$, $r\asymp S$, with $(dr,N)=1$
on the support and $r$ squarefree. For a smooth function $F$
supported on $[1,2]$, put
\[
 \mathcal D(F):=\sum_{k,d,r}\alpha_k\beta_d\lambda_r\sum_v F(v/V)
 (\ind_{kv\equiv N\bmod dr}
       -\frac{\ind_{(kv,dr)=1}}{\varphi(dr)}).
\]
We allow $F^{(j)}\ll_j(\log x)^{C_j}$ for each fixed $j$.
\end{definition}

\begin{definition}[Square]\label{def:average_square}
For $1\le H\preceq H_*$ let $\psi$ be smooth with fixed compact
support away from zero and derivatives of order $j$ bounded by
$O_j(x^{O(j\epsilon)})$. For smooth nonnegative $w_1,w_2$ of fixed
compact support in $(0,\infty)$ put
\[
 \mathcal W:=\sum_{(d,k)=1}w_1(d/D)w_2(k/K)
 |\sum_{(r,k)=1}\lambda_r\sum_h\psi(h/H)
       e(\frac{Nh\overline{dr}}{k})|^2 .
\]
A bar in a phase denotes inversion modulo its denominator.
\end{definition}

\begin{lemma}\label{lem:average_poisson}
Under Definitions~\ref{def:average_size} and~\ref{def:average_weights},
$|\mathcal D(F)|\preceq K+(V/(DS))\sqrt{KD}\sup\mathcal W^{1/2}$
where the supremum runs over the separated weights of Definition~\ref{def:average_square}
and is zero if the range is empty.
\end{lemma}
\begin{proof}
Only $(k,dr)=1$ contributes. By Lemma~\ref{lem:poisson_progression} the zero frequency on
the progression is $V\widehat F(0)/(dr)$. Inclusion-exclusion gives the same main term for the coprime mean, with error
$O(\tau(dr)(\log x)^{O(1)}/\varphi(dr))$. Summing gives
$O(Kx^{o(1)})$. Each nonzero term has factor
\[
 \frac V{dr}\widehat F(\frac{hV}{dr})
 e(-\frac{Nh\overline{dr}}k)e(\frac{Nh}{kdr})
\]
by reciprocity. Truncate at $|h|\le x^\epsilon H_*$ by rapid decay
and take dyadic intervals of one sign. Separate the smooth factors
in $k/K,d/D,r/S,h/H$ by Fourier inversion as in Lemma~\ref{lem:dist_smooth}.
Indeed, after removing $V/(DS)$ each derivative of order $j$ costs
at most $x^{O(j\epsilon)+o(1)}$ since $NH/(KDS)\ll x^{\kappa+\epsilon}$.
With fixed smooth cutoffs, integration by parts truncates the Fourier
integrals to a box of side $x^{O(\epsilon)}$ with negligible error.
Their absolute integrals are $\preceq1$. The twist on $r$ enters
$\lambda_r$ and the twist on $h$ enters $\psi$.
Cauchy's inequality over $(k,d)$ now gives the result, using smooth
majorants for their intervals and changing the sign of $h$.
\end{proof}

\subsection{The fourth moments for one smooth variable}\label{subsec:average_moments}
\begin{definition}[Differences]\label{def:average_diff}
For $r_1,r_2$ in the square put $g=(r_1,r_2)$, $a_i=r_i/g$,
$m=ga_1a_2$ and $z=a_2h-a_1h'$. For $g\asymp G$ put
$A=S/G$, $M=S^2/G$. Write
\[
 c_z:=\sum_{a_2h-a_1h'=z}\psi(h/H)\overline{\psi(h'/H)},\quad
 \Delta:=H_*/S,\quad
 \mathcal B:=\min\{\Delta,Y/M+Y^2/M^{3/2}\}
\]
on a dyadic interval $|z|\asymp Y$ with $1\ll Y\ll HA\preceq H_*A=\Delta M$.
\end{definition}

\begin{lemma}\label{lem:average_fourth}
For either Maass family at level $m$ in Definition~\ref{def:average_diff} and $e_0\mid N$,
\[
 \|\sum_{\substack{z>0\\e_0\mid z}}\Phi(z/Y)c_z
          \widetilde\rho_{f,0}(z/e_0)\|_4^2
 \preceq G^2\sqrt M\,\mathcal B ,
\]
where $\Phi$ is a smooth dyadic cutoff as in Definition~\ref{def:block}.
\end{lemma}
\begin{proof}
Use the oldform expansion of Lemma~\ref{lem:spectral_large_sieves} at primitive level $\ell\mid m$.
For $\delta\mid m/\ell$ the polynomial has coefficients
$\Phi(e_0\delta v/Y)c_{e_0\delta v}$ and a scalar of size
$\preceq\sqrt{\delta/m}$. Apply the proof of Lemma~\ref{lem:divisor_block_fourth_moment} with
$A_0=1$, the single index $r=1$ and the integer $e_0\delta$
in place of its $E$. Its difference coefficients are exactly those of
Definition~\ref{def:average_diff}.

We detail the parameter dependence since the lengths here differ
from the lengths in Definition~\ref{def:dist_scales}.
The elementary fourth moment in Lemma~\ref{lem:divisor_block_fourth_moment} gives $G^2(Y/\sqrt M+Y^2/M)$. For the other bound
the two estimates after Voronoi summation in Lemma~\ref{lem:divisor_block_fourth_moment} use
$Y\ll HA$, $H\preceq S\Delta$, $1\preceq S\Delta$ and $\Delta<1$.
For $H\le a_2$ the terms after removal of the transform weight
are bounded, up to the allowed powers of $x$, by
\[
 (\tau+\tau^2)(Y/\sqrt M+H+1+AY/M)
 \preceq(\tau+\tau^2)G^2\sqrt M\,\Delta .
\]
Here $\tau$ is the dyadic transform parameter of Lemma~\ref{lem:divisor_block_fourth_moment}. For $H>a_2$ the corresponding bound is
\[
 (\tau+\tau^2)(H/a_2)^2(Y/\sqrt M+A)
 \preceq(\tau+\tau^2)G^2\sqrt M\,\Delta
\]
since
$H/a_2\preceq G\Delta$. Summing the transform weights as in
Lemma~\ref{lem:divisor_block_fourth_moment} and summing the divisor choices gives the assertion.
Both bounds use only $s>0$ in place of $s\ge1/5$.
\end{proof}

\begin{lemma}\label{lem:average_maass}
On a block of Definition~\ref{def:average_diff} the nonzero completion frequencies
on either Maass spectrum contribute $\mathcal W_{\rm M}$ with
\[
 \frac{|\mathcal W_{\rm M}|^2}{K^2D^2S^4}
 \preceq\frac{S^2}{\sqrt x}E .
\]
\end{lemma}
\begin{proof}
Expanding the square gives the phase $e(Nz\overline{md}/k)$
with $(k,md)=1$. The level $m$ is squarefree and coprime to $N$.
At fixed $m$ there are at most $\tau(m)^{O(1)}$ triples $(g,a_1,a_2)$.
Use Lemma~\ref{lem:spectral_completion}, with completion in $d$, separately for the two
signs of $z$. Its frequency length $P$ and spectral parameter $X$ satisfy
\[
 1\ll P\preceq L,\qquad X^2=\frac{K^2M}{NPY},\qquad
 x^{-O(\epsilon)}\ll X^2\ll \frac{L\Delta M}{PY},
\]
since $K^2/x=L\Delta$. The squared outside factor is $\preceq D^2M$.

Extract $N$ by the inverse Hecke relation of Lemma~\ref{lem:spectral_large_sieves} as in
Lemma~\ref{lem:dist_maass}. For each $e_0\mid N$ apply H\"older with exponents
$2,4,4$ to $\lambda_f(N/e_0)$, the polynomial of length $P$
and the polynomial in Lemma~\ref{lem:average_fourth}. All norms now include
the levels $m\asymp M$. The squared first norm is $\preceq M\sqrt x$
by Lemma~\ref{lem:spectral_moments} since $M\ll S^2<\sqrt x$ and $N\le x^{1+\kappa}$. The squared last norm is
$\preceq MG^2\mathcal B$ by Lemma~\ref{lem:average_fourth}.
Fourier twists of the smooth cutoffs have polynomial cost absorbed
by the integrals in Lemma~\ref{lem:spectral_completion}.

On the real spectrum the squared middle norm is
$\preceq L\sqrt{1+L^2/M}\ll LE\sqrt G$ by Lemma~\ref{lem:spectral_moments}.
On the exceptional spectrum put $\theta=7/32$ and
$W_0=\max\{1,M^2/P^3\}$. Lemma~\ref{lem:spectral_moments} absorbs
$W_0^{\vartheta_f/4}$ into the middle polynomial.
The squared middle norm including the residual weight satisfies
\[
 \|\max\{1,X\}^{\vartheta_f}P_f\|_4^2\preceq P\max\{1,L\Delta M/(PY\sqrt{W_0})\}^{\theta}.
\]
This expression increases with $P$, so take $P=L$ up to the
admissible loss. After multiplication by $\mathcal B$ it is
$\preceq L\Delta E\sqrt G$. Indeed, split $\mathcal B$ into
the two bounds $\min(\Delta,Y/M)$ and
$\min(\Delta,Y^2/M^{3/2})$ by subadditivity.
The maxima of the two products occur at $Y=\Delta M$ and
$Y=\sqrt\Delta M^{3/4}$, respectively. In the second case use
\[
 M^{1/4}/\sqrt{W_0}\le G^{3/4}E^{3/2},
 \qquad 3\theta/4<1/2,\quad 3\theta/2<1.
\]
Combining the factors and using $M=S^2/G$ gives
\[
 |\mathcal W_{\rm M}|^2
 \preceq D^2M^3\sqrt x\,G^{5/2} L\Delta E
 \le D^2 S^6\sqrt x\,L\Delta E .
\]
Divide by $K^2 D^2 S^4$ and use $L\Delta=K^2/x$.
\end{proof}

\begin{lemma}\label{lem:average_saving}
For some $\eta>0$ the square of Definition~\ref{def:average_square}
satisfies $\mathcal W\ll x^{-\eta}KDS^2$.
\end{lemma}
\begin{proof}
For $z=0$ the equality $r_2 h=r_1h'$ gives $\preceq SH$ choices
by the divisor bound. Relative to $KDS^2$ this costs $\preceq H_*/S$.
For $z\ne0$ the zero completion frequency of Lemma~\ref{lem:spectral_completion} costs
$\preceq DS^2H_*^2$ since $\sum_{k\asymp K}(Nz,k)/k\ll\tau(|Nz|)$.
Its relative size is $\preceq H_*^2/K=x^{2T-w-1}$.
Both ratios save powers by Definition~\ref{def:average_size}.

For the holomorphic and continuous spectra use the bound of
Lemma~\ref{lem:spectral_large_sieves} after extracting $N$ as in Lemma~\ref{lem:dist_square}.
Since each difference occurs $O(1+H/A)$ times, the squared
coefficient norm on the difference side is $\preceq H_*^2G$,
and its length is $\preceq M$. The short side has squared norm
$\preceq L$ before the large sieve, and
$1+L/M\ll G$ since $s>1-w-T$.
Cauchy's inequality over the forms and levels gives for either contribution
\[
 |\mathcal W_{\rm reg}|^2\preceq D^2M\cdot M^2 LG\cdot H_*^2G .
\]
After division by $K^2D^2S^4$ this is
$\preceq S^2 H_*^2/(DK)=S^3H_*/x$, which saves a power since
$H_*<S$ and $4s<1$. Lemma~\ref{lem:average_maass} saves a power by
$2s+(1-w-T)_+<1/2$. Sum the dyadic blocks with $\epsilon$
sufficiently small.
\end{proof}

\begin{lemma}\label{lem:average_main}
Under Definitions~\ref{def:average_size} and~\ref{def:average_weights} there exists
$\delta>0$ such that $\mathcal D(F)\ll x^{1-\delta}$.
\end{lemma}
\begin{proof}
Insert Lemma~\ref{lem:average_saving} into Lemma~\ref{lem:average_poisson}.
The resulting bound is $\preceq K+x^{1-\eta/2}$. Use $K=x^{1-w}$.
Fixed divisor powers in the three coefficients cost only $x^{o(1)}$.
\end{proof}

\subsection{A covering test for prime pairs}\label{subsec:average_pairs}
\begin{lemma}\label{lem:average_rough}
Lemma~\ref{lem:average_main} gives $\mathcal D(F)\ll_B x(\log x)^{-B}$
for every $B>0$ if we insert $\ind_{P^-(v)>z}$, where
$z=x^{1/(\log\log x)^3}$. We may also restrict $v$ to an interval
and insert $\log v$.
\end{lemma}
\begin{proof}
Write $R=\lfloor(\log\log x)^2\rfloor$.
Truncate inclusion and exclusion at fewer than $R$ distinct primes
at most $z$. Each retained divisor $j$ satisfies $j\le z^R=x^{o(1)}$.
Replace $v$ by $jv'$ and $k$ by $k'=jk$, with the new coefficient
supported on multiples of $j$. This leaves $kv$, $x$ and $N$ unchanged.
The margins in Definition~\ref{def:average_size} persist at the new lengths
$jK,V/j$. Thus Lemma~\ref{lem:average_main} gives a power saving after summing
over $j$. A logarithm on the original smooth variable is absorbed by $F$.

For each $A>0$ the error from truncation is supported on at most
\[
 O(V)\frac{(\sum_{p\le z}1/p)^R}{R!}\ll_A V(\log x)^{-A}
\]
integers $v$, by partial summation in Lemma~\ref{lem:prime_number_theorem_and_mertens_bound} and $R!\ge(R/\mathrm e)^R$.
The absolute error is at most $\tau(v)$. Interval endpoints can likewise
be smoothed in strips of length $V(\log x)^{-A}$ before truncation.
For either error the products $a=kv$ occupy $O_A(x(\log x)^{-A})$
integers. Off $a=N$ the total weight at $a$ is bounded by
\[
 (\log x)^{O(1)}\tau(a)^{O(1)}\tau(|N-a|)^{O(1)} .
\]
Indeed the moduli on the progression divide $|N-a|$, and their
coprime means cost a logarithmic power since $q/\varphi(q)\le\tau(q)$.
For a fixed integer $C\ge1$ take an integer $a_0\ge 2^C$. Writing $\tau_{a_0}$ for the ordered divisor function, we have
$\tau(q)^C\le\tau_{a_0}(q)$, by the prime
power inequality
$(1+1/h)^C\le1+(2^C-1)/h$ for $h\ge1$.
Summing $\tau_{a_0}(q)/q$ up to $2x$ costs $O((\log x)^{a_0})$.
Cauchy's inequality and Lemma~\ref{lem:group_divisors} give the result on taking $A$
sufficiently large. The diagonal $a=N$ costs at most $x^{0.626+o(1)}$.
\end{proof}

\begin{definition}[Positions]\label{def:average_packing}
Let $1/2<\lambda<0.625$. For the rough prime positions of
Definition~\ref{def:slots}, including later positions, write
$t_1\ge\cdots\ge t_h$ and $T=\sum_i t_i$. Assume
$\sum_{i<j}t_i+2t_j\le\lambda$ at each position.
\end{definition}

\begin{lemma}\label{lem:average_pack}
In Definition~\ref{def:average_packing} let $T\ge1/2$ and $w>2\lambda/3$
with a fixed margin. The positions admit a partition satisfying
Definition~\ref{def:average_size}.
\end{lemma}
\begin{proof}
Give the two groups capacities $\lambda/3$ and $2\lambda/3$.
At step $j$ their remaining capacities sum to at least $2t_j$.
Put the prime into any group having room for it. If $s$ is the
exponent of the first group, then
\[
 T-2\lambda/3\le s\le\lambda/3<1/4.
\]
In particular $s>T-w\ge1-w-T$, and
$2s+(1-w-T)_+\le 2\lambda/3+(1/2-w)_+<1/2$.
All the resulting inequalities in Definition~\ref{def:average_size} have
fixed margins. They persist for $T$ slightly below $1/2$.
\end{proof}

\begin{lemma}\label{lem:average_cover}
Let $0.389\le\alpha\le0.480$ in Definition~\ref{def:group_pairs} and assume Definition~\ref{def:average_packing}.
Lemma~\ref{lem:pair_decomposition_coverage} holds with $1-4\lambda/3$ in place of $1-3F/2$
throughout Definitions~\ref{def:group_one} and~\ref{def:group_two}.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:fixed_classical_level} on moduli a fixed distance below level $1/2$
before decomposing the primes. On the remaining boxes use
Lemmas~\ref{lem:medium_product_reduction}, \ref{lem:fixed_prime_decomposition} and~\ref{lem:non_tiny_product_selection}. Each M\"obius exponent is
at most $0.611/3+o(1)$ by Lemma~\ref{lem:group_rough}, so the proof of
Lemma~\ref{lem:non_tiny_product_selection} applies throughout this range of $\alpha$.
If a nonempty subset of the non-tiny
exponents is available, the corresponding medium estimate applies.
Otherwise the argument of Lemma~\ref{lem:pair_decomposition_coverage} leaves at most two smooth
variables whose exponents sum to at least $1-a-24\zeta+o(1)$ in
the one-interval case. In the two-interval case the same bound holds
if $x_0+z_0>1-\alpha$, and otherwise the sum is at least
$1-a-y_0-24\zeta+o(1)$. Indeed, two gap exponents have sum above $z_0$.
Three in one prime would sum to more than $3z_0/2>1-\alpha$.
Two or fewer cannot supply that prime since $2y_0+a<\alpha$.
Thus each prime supplies a factor above $z_0$, smooth by
Lemma~\ref{lem:group_rough}. At most one gap exponent remains since $3z_0>1$. The strict hypotheses give at least one smooth variable
of exponent $w>2\lambda/3$ for small enough $\zeta$.

Use Lemma~\ref{lem:average_pack} and choose the partition on refined boxes
as in Lemma~\ref{lem:group_boxes}. Keep the first group squarefree, attaching the
small primes to the second group. Lemma~\ref{lem:modulus_slot_normalization} separates their
coefficients and bounds the error from repeated rough primes.
Any sufficiently small changes of the lengths are absorbed by the
fixed margins. Convolve all the remaining product variables into
$\alpha_k$ and apply Lemma~\ref{lem:average_rough} to the smooth factor.
This gives the required saving after separation, with arbitrary
logarithmic accuracy. Lemmas~\ref{lem:fixed_sieve_refinement} and~\ref{lem:group_union} allow the choices to
vary with the range of $T$.
\end{proof}

\subsection{A short factor of the product}\label{subsec:short_product_factor}
Poisson summation gives two ways to use Lemma~\ref{lem:average_saving}.
Before reciprocity the inner coefficient can come from the product
being counted. After reciprocity it can come from the modulus.
We use the first choice for the smaller moduli and the second for
the larger ones.

\begin{definition}[Three product variables]\label{def:inside_lengths}
Write $x=KRV$, $V=x^w$, $R=x^r$ and $Q=x^T$. Assume
$3/8<w<0.42$, $0.49<T<0.625$, $T-w<r<1/4$ with fixed margins.
Use $N$, $\kappa$ and $F$ as in Definitions~\ref{def:average_size}
and~\ref{def:average_weights}. For divisor-bounded coefficients on
$k\asymp K$, $a\asymp R$, $d\asymp Q$ with $(d,N)=1$ put
\[
 \mathcal E(F):=\sum_{k,a,d}\alpha_k\gamma_a\beta_d\sum_v F(v/V)
 (\ind_{kav\equiv N\bmod d}
       -\frac{\ind_{(kav,d)=1}}{\varphi(d)}).
\]
\end{definition}

\begin{lemma}\label{lem:inside_inner}
Under Definition~\ref{def:inside_lengths}, if $a$ is squarefree and
$(a,N)=1$ on the support, then $\mathcal E(F)\ll x^{1-\eta}$ for some $\eta>0$.
\end{lemma}
\begin{proof}
Normalize the coefficients to modulus at most one at cost $x^{o(1)}$.
Only $(ka,d)=1$ contributes. As in Lemma~\ref{lem:average_poisson},
the zero frequency cancels the coprime mean up to $O(KRx^{o(1)})$.
By Lemma~\ref{lem:poisson_progression} the terms at $h\ne0$ have weight
\[
 \frac Vd\,\widehat F(hV/d)e(Nh\overline{ka}/d).
\]
Truncate at $|h|\le x^\epsilon Q/V$ by rapid decay. Separate the
weights on dyadic intervals of one sign by Fourier inversion in
$d/Q,h/H$ as in Lemma~\ref{lem:average_poisson}. Apply Cauchy's inequality
in $d,k$, keeping both $a$ and $h$ inside. Smooth upper bounds on the
outer intervals give
\[
 |\mathcal E(F)|\preceq KR+\frac VQ\sqrt{QK}\sup \mathcal W^{1/2},
\]
where the supremum is over the separated blocks and
\[
 \mathcal W:=\sum_{(d,k)=1}w_1(k/K)w_2(d/Q)
 |\sum_{(a,d)=1}\gamma_a\sum_h\psi(h/H)e(Nh\overline{ka}/d)|^2.
\]
In Definitions~\ref{def:average_size} and~\ref{def:average_square}
use the lengths
\[
 (K',D',S',V')=(Q,K,R,x/Q).
\]
Then $K'V'=x$, $D'S'/V'=Q/V$, $T'=1-w$, $w'=1-T$ and $s'=r$.
In particular $0.49<T'<0.626$,
\[
 \max\{T'-w',1-w'-T'\}=T-w<r,\qquad
 2r+(1-w'-T')_+=2r<1/2 .
\]
Lemma~\ref{lem:average_saving} gives
$\mathcal W\ll x^{-\nu}QKR^2$ for some $\nu>0$.
Since $KRV=x$, taking $\epsilon$ sufficiently small proves the claim.
\end{proof}

\begin{lemma}\label{lem:inside_rough}
In Definition~\ref{def:inside_lengths} assume $P^-(a)>z=x^{1/(\log\log x)^3}$.
With the restrictions on $v$ of Lemma~\ref{lem:average_rough},
$\mathcal E(F)\ll_A x(\log x)^{-A}$ for every $A>0$.
\end{lemma}
\begin{proof}
If $a$ is not squarefree or $(a,N)>1$, the product $m=kav$
is divisible by $p^2$ for some $p>z$ or by $p\mid N$ with $p>z$.
The number of such $m\ll x$ is
\[
 \ll x(\sum_{p>z}p^{-2}+\sum_{\substack{p\mid N\\p>z}}p^{-1})
 \ll x(1+\log N)/z .
\]
Off $m=N$ the divisor bound for the total weight in
Lemma~\ref{lem:average_rough} and Cauchy's inequality with
Lemma~\ref{lem:group_divisors} therefore give arbitrary logarithmic
saving. The diagonal costs at most $Qx^{o(1)}$.
For the remaining $a$, truncate inclusion and exclusion on $v$
and smooth the endpoints as in Lemma~\ref{lem:average_rough}.
The divisor $j=x^{o(1)}$ there changes $K,V$ to $jK,V/j$
and leaves $a$ unchanged. The strict margins persist, so
Lemma~\ref{lem:inside_inner} applies to each retained term.
The same exceptional set estimates as in Lemma~\ref{lem:average_rough}
bound the truncation and smoothing errors.
\end{proof}

\begin{lemma}\label{lem:inside_pack}
In Definition~\ref{def:average_packing} suppose $3/8<w\le0.417$
and $T>2\lambda+1/2-3w$, with fixed margins.
For $T\ge1/2$ the positions admit a partition as in Definition~\ref{def:average_size}.
\end{lemma}
\begin{proof}
Give the groups capacities $\lambda-w+\xi$ and $w-\xi$
with $\xi>0$ sufficiently small. The squares give a placement
as in Lemma~\ref{lem:average_pack}. The first exponent $s$ satisfies
\[
 T-w+\xi\le s\le\lambda-w+\xi<1/4,\qquad
 2s+1-w-T\le2\lambda+1-3w-T+2\xi<1/2.
\]
Since $T-w\ge1-w-T$, these are the required inequalities.
They persist for $T$ slightly below $1/2$.
\end{proof}

\begin{lemma}\label{lem:inside_two}
Under Definition~\ref{def:average_packing}, two smooth factors of
total exponent greater than $3/4$ with a fixed margin suffice for
distribution on a separated term of the pair decomposition for $T\ge1/2$.
\end{lemma}
\begin{proof}
Write $w\ge y$ for their exponents and $r=1-w-y$ for the
complementary exponent. Thus $w>3/8$ and $r<1/4$ with fixed
margins. For $w>0.417$ use Lemmas~\ref{lem:average_pack}
and~\ref{lem:average_rough} since $2\lambda/3<0.417$.

For $w\le0.417$ the two ranges
\[
 T>2\lambda+1/2-3w,\qquad T<w+r
\]
overlap with a fixed margin. Indeed,
$w+r=1-y\ge1-w$ and $1-w-(2\lambda+1/2-3w)=1/2+2w-2\lambda>0$.
In the first range apply Lemmas~\ref{lem:inside_pack}
and~\ref{lem:average_rough} to the factor of exponent $w$.
Separate the two modulus coefficients as in Lemma~\ref{lem:average_cover}.
In the second range use the same smooth factor for $v$, the other
one for $k$ and the remaining product for $a$ in
Definition~\ref{def:inside_lengths}. The roughness insertion of
Lemma~\ref{lem:non_tiny_product_selection} gives $P^-(a)>z$.
Convolution preserves a fixed divisor bound. Keep the entire
modulus coefficient on $d$ and apply Lemma~\ref{lem:inside_rough}.
Choose the ranges on refined boxes by Lemma~\ref{lem:group_boxes}.
Both arguments allow $T$ slightly below $1/2$.
\end{proof}

\begin{lemma}\label{lem:inside_cover}
Under the hypotheses of Lemma~\ref{lem:average_cover}, one may replace
$1-4\lambda/3$ there by $1/4$.
\end{lemma}
\begin{proof}
Use the classical estimate and the available medium exponents as
in Lemma~\ref{lem:average_cover}. In the absence of such a subset,
the same counting argument leaves at most two smooth factors.
The discarded exponents sum to at most $a+24\zeta$ or
$a+y_0+24\zeta$ as applicable. Each original prime has exponent
at least $0.389+o(1)$, so each supplies one of the remaining factors.
Their total exponent exceeds $3/4$ with a fixed margin for sufficiently
small $\zeta$. Apply Lemma~\ref{lem:inside_two}.
\end{proof}

\section{A signed weight with at most seven marks}\label{sec:weight_calculation}

\subsection{Marked counts and prime complements}\label{subsec:weight_two_sieve_estimates}

\begin{definition}[Marked regions]\label{def:weight_regions}
Use $D_b(N)$ and $H_N$ of Definition~\ref{def:goldbach_count}. All limits are through even integers. Extend $S_B(w)$ of Definition~\ref{def:asymptotic_count} to any fixed number $k$ of marks with
\[
 .009\le w\le t_k\le\cdots\le t_1\le .367,\qquad
 m:=\sum_i t_i,\quad r:=\lambda-m,\quad s:=r/w,
 \qquad \d\mu:=\prod_i \d t_i/t_i .
\]
Here $t_i$ is the logarithm to base $N$ of the $i$-th marked prime, $\lambda$ is the total level, and $S_\emptyset(w)$ denotes the count with no marks. Set $a_1:=1/25$ and $\delta_0:=10^{-6}$.

For the families of Definition~\ref{def:fixed_positive_products} call $K$ admissible if every such family of limiting mass at most $J$ satisfies
\begin{equation}\label{eq:weight_uniform_switch}
 \limsup\frac{1}{H_N}\sum_{\substack{n<N\\N-n\ \mathrm{prime}}}W_N(n)\le KJ.
\end{equation}
\end{definition}

\begin{definition}[Corrected densities]\label{def:weight_defects}
Use the thresholds $\theta_i$ of Definition~\ref{def:fixed_correction_tables}. For $(1-m)/r\ge\theta_i$ take $h:=h_{\theta_i}$ and $H:=H_{\theta_i}$ from that definition. The ordinary choice sets $h:=H:=0$. For $r>0$ and $s>2$ put
\begin{equation}\label{eq:weight_ordinary}
 \mathcal L(r,w):=4\frac{A_-(s)+h(s)}r,\qquad
 \mathcal U(r,w):=4\frac{A_+(s)-H(s)}r.
\end{equation}
For $0<s\le2$ put $\mathcal L(r,w):=0$ and $\mathcal U(r,w):=4(1-H(2+))/r$, where $H(2+)$ is the first value to the right of 2. The zero lower estimate is also available when $r\le0$.
\end{definition}

\begin{lemma}[Continuation after a mark]\label{lem:weight_admit}
For each fixed $k\ge1$, the densities of Definition~\ref{def:weight_defects} bound the marked count in units of $H_N$ after integration against $\d\mu$ on the boxes at the classical or selected levels of Definition~\ref{def:asymptotic_selection}, subject to its tests. The corrected choices additionally require an admissible $K\le6.633834718896$. The cutoff may equal the last marked prime.
\end{lemma}
\begin{proof}
A marked prime dividing $N$ must equal the prime $p$ in $N-p$, giving at most $O(\log N)$ choices with bounded multiplicity. Remove these choices. For the classical level use Lemma~\ref{lem:fixed_classical_level}. For a selected sum $u$, let $n\le1/3+\zeta/2$ be a medium exponent as in Lemma~\ref{lem:medium_product_reduction}. Reserve $\eta>0$ from the first capacity, with $\eta$ and $\zeta$ sufficiently small relative to the fixed margins. If $n-\eta\le\lambda-u$, reserve the selected primes for the second group and give the other two groups capacities $n-\eta$ and $\lambda-u-n+\eta$. Otherwise use the first two groups with capacities $n-\eta$ and $\lambda-n+\eta$. In each case one of the remaining capacities accepts the next factor, since their sum is at least twice its size by Lemma~\ref{lem:modulus_slot_normalization}.

The diagonal bound in the first case follows from $2\lambda-u<1$, and in the second from $n+\lambda<1$. The calculation in Lemma~\ref{lem:asymptotic_admit} uses only the two square tests and the bounds defining $V$. It applies here since the number of factors is fixed. In particular $\lambda<233/384$, $3\lambda+1/6<1021/512$, the two regular bounds follow from $2\lambda+3u<121/64$ and $2\lambda+2u<105/64$, and products with at most two large modulus factors have exponent less than $1/2$. On a residual upper sieve the odd cube tests imply the squares at each odd position and its successor. For the lower sieve $2w<r$ supplies the first square and the even cubes supply the others. The two tests coincide for every newly appended factor. The long factors are covered by Lemma~\ref{lem:fixed_ordinary_long}. Lemmas~\ref{lem:fixed_regions_distribution}, \ref{lem:fixed_sieve_signs} and~\ref{lem:fixed_euler_means} therefore give the ordinary densities.

For the corrections, keep the selected group and level fixed as in Lemma~\ref{lem:fixed_marked_comparisons}. A new relative size $v$ satisfies $2v<1$, and two new sizes $v\ge v'$ satisfy also $v+2v'<1$ on the ordinary regions of Lemma~\ref{lem:continuation_estimates}. If their relative sum is $z$ and $\theta:=(1-m)/r$, the new ratio is
\[
 \frac{1-m-rz}{r-rz}=\frac{\theta-z}{1-z}\ge\theta,
\]
where the equality divides by $r$ and the inequality uses $\theta\ge2$ and $0\le z<1$. These checks replace the below-half restriction on the marked product in the finite estimate. For a corrected choice use the assumed coefficient in the positive switched terms. Lemma~\ref{lem:ordered_corrections} now applies with any of the six thresholds passed by the parent. There are only 40 generations. On compact subregions all newly exposed factors stay above fixed positive powers, even if their exponents are smaller than $.009$.

For a moving cutoff use the endpoint argument of Lemma~\ref{lem:asymptotic_admit}. Lemma~\ref{lem:fixed_last_cutoff} allows equality with the last prime. On compact subsets of $s>2$ the excess strip in a lower estimate has vanishing mass by the upper estimate with one more mark. For $s\le2$ apply Lemma~\ref{lem:fixed_defect_bounds}.
\end{proof}

\begin{lemma}[A second upper density]\label{lem:weight_physical}
For admissible $K$ and $m+2w<1$, an upper density for the marked count is $c_\omega K/w$, where $c_\omega:=.567144$.
\end{lemma}
\begin{proof}
Order the prime factors of the remaining quotient. There are at most 111, since $w\ge.009$. The unit quotient contributes $o(H_N)$ because $m<1-.018$. By Lemma~\ref{lem:fixed_regions_distribution}, the unsifted mass in units of $N/\log N$ tends to
\[
 \int_B \omega((1-m)/w)\frac{\d\mu}{w}.
\]
For $2\le z\le3$ one has $z\omega(z)=1+\log(z-1)$. The maximum of $1+\log(z-1)-c_\omega z$ is $-\log c_\omega-c_\omega<0$, since $c_\omega\sum_{j=0}^8 c_\omega^j/j!>1$. Integrating $(z\omega(z))'=\omega(z-1)$ on successive unit intervals propagates the bound $\omega(z)\le c_\omega$ to all $z\ge2$. Apply \eqref{eq:weight_uniform_switch} to the finitely many resulting product families.
\end{proof}

\subsection{Choice of the level}\label{subsec:weight_choosing_level}

\begin{definition}[Selected levels]\label{def:weight_choices}
Use the classical level $.499999$ when $m<.499999$. For a nonempty selection of sum $u$ subtract $3\delta_0$ from one of $V(u)$, $V_k(u)$, $W_1(u)$ and $W_2(u)$ in Definitions~\ref{def:asymptotic_selection}, \ref{def:additional_distribution_levels} and~\ref{def:additional_sieve_levels}, allowing $k=\infty$. Require the corresponding domain and both tests of Eq.~\eqref{eq:dist_slots} on the closed box.
\end{definition}

\begin{definition}[A large prescribed prime]\label{def:weight_large}
For $.2702\le t\le.2851$ put $B(t):=(121-256t)/96-3\delta_0$. If the first prime has exponent in a cell $[l,h]\subseteq[.2702,.2851]$, allow the level $B(h)$ when $\sum_{i<j}t_i+2t_j<B(h)$ for every $j\ge2$. For $[l,h]\subseteq[.272728,.299950]$ also allow $L_1(h)$ of Definition~\ref{def:first_prime_position} with the same tests at that level. In each case only the first square is omitted.
\end{definition}

\begin{lemma}[Placement of the large prime]\label{lem:weight_window}
The level $B(h)$ of Definition~\ref{def:weight_large} is admissible on the medium and long pieces of the original prime decomposition in Lemma~\ref{lem:fixed_prime_decomposition}.
\end{lemma}
\begin{proof}
It suffices to treat the actual size $t:=t_1$. Indeed $B(h)\le B(t)$
and we can refine the cells before making the assignment.
Put $\eta:=10^{-7}$ and
\[
 L:=B(t)+\delta_0,\qquad
 w:=121/64-4t-L-\eta,\qquad v:=t+\eta,\qquad e:=1-L-\eta .
\]
Substitution at $t=0.2702,0.2851$ gives the following affine inequalities
throughout the interval.
\[
\begin{aligned}
 0<w<t<v<e<1/2,\qquad &1/2<L<0.54,\qquad e>1/3+\eta,\\
 4w>1+2\eta,\qquad &3v<1-2\eta,\qquad 2w+e>1+\eta,\\
 2e+w>1+\eta,\qquad &v+L+2\eta<1,\qquad 3L/2<2e-\eta .
\end{aligned}
\]
In particular $2w+e-1=57\eta$. Use the order-three decomposition of Lemma~\ref{lem:fixed_prime_decomposition}.
Choose the trim and endpoint enlargements so that the total exponent
of the bounded number of factors differs from one by less than $\eta/10$.
Take a sufficiently small
$\zeta>0$ compared with $\eta$. A factor of size $n$ in
$[2\zeta,w]\cup[v,e]$ gives a medium variable. A factor above $e$
is a smooth integer variable, possibly with a logarithm, since every
M\"obius factor has size at most $1/3+o(1)$.

Suppose no medium variable exists. The factors below $2\zeta$
have total size less than $\eta/10$. At most three factors have size
in $(w,v)$. Two or three such factors are too short alone and exceed
the total with any factor above $e$. One such factor leaves exactly
one factor above $e$, of size greater than $L+\eta$.
With none, one or two factors lie above $e$. The one-long-variable
estimate applies when the other factors have total size below
$1-L-\eta$. For two long factors use $1-2e+3L/2<1-\eta$.
These are the two long-variable conditions in Lemma~\ref{lem:fixed_long_variables}.

In the remaining case fix a medium variable and take
$0<\delta\ll\zeta$. If $n\le w$, put the marked prime alone into
group two. The first and third capacities are
$\min\{n-\delta,L-t\}$ and its complement in $L-t$.
If $n\ge v$, put the prime into group one and distribute the
other factors between the unused part of $n-\delta$ and $L-n+\delta$
in group two. Leave group three empty. In either placement the
squares for $j\ge2$ in Definition~\ref{def:weight_large} suffice for
greedy assignment as in Lemma~\ref{lem:weight_admit}.

Write $q,s,\rho$ for the group exponents, $d:=n-q$, $B:=n+\rho$, $T:=q+s+\rho$ and $u:=[w+t-L]_+$. For $j\in\{4,5\}$, up to $O(\delta)$ in each coordinate,
\[
 (2B+s,\ 2B-d+js)\le
 \begin{cases}
 (2L-t+2u,\ 2L+(j-2)t+u),&n\le w,\\
 (e+L,\ jL-(j-2)v),&n\ge v.
 \end{cases}
\]
The first line substitutes the capacities $\min\{n,L-t\},t,[L-t-n]_+$, and the second uses $v\le n\le e$ with capacities $n,L-n,0$. Each right side is a maximum of affine functions of $t$. Substitution at $.2702$ and $.2851$ bounds the first coordinate strictly below 1 and the second strictly below $105/64$ for $j=4$ and $121/64$ for $j=5$. In particular $w+L+4t=121/64-\eta$.

For the remaining tests take $a:=\min\{n-\delta,L-t\}$ if $n\le w$, and $a:=n-\delta$ otherwise. Then $q\le a$, $s+\rho\le L-a$, $n+q\le2e<1$ and $2n+T\le2e+L<17/10$. Also
\[
 n+5q/2+3(s+\rho)\le n+3L-a/2
 \le\max\{e/2+3L+\delta/2,\ w+5L/2+t/2\}<1021/512,
\]
where the first step uses the group capacities, the second substitutes the two choices of $a$, and the third follows by evaluation at both endpoints for sufficiently small $\delta$. Lemma~\ref{lem:fixed_medium_extension} permits the chosen variable. The last inequality verifies the first frequency bound in Lemma~\ref{lem:fixed_first_frequency}. The two regular inequalities give the second frequency bound in Lemma~\ref{lem:dispersion_reduction}. Thus Lemma~\ref{lem:medium_moduli} applies with a sufficiently small fixed $\sigma>0$. The margins absorb the change of scale, the additional small primes and the enlargement of the intervals as in Lemma~\ref{lem:medium_product_reduction}.
\end{proof}

\begin{lemma}[Support of the two sieves]\label{lem:weight_sieve_support}
For the levels in Definitions~\ref{def:weight_choices} and~\ref{def:weight_large}, the marked densities apply under the hypotheses of Lemma~\ref{lem:weight_admit}. On prime complements use zero corrections and only $V,V_k$ or the classical level.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:weight_admit} handles $V$ and the classical level, and Lemma~\ref{lem:weight_window} handles $B(h)$. For $V_k,W_i$ and $L_1$ above $1/2$ apply Lemma~\ref{lem:admissible_summary}, using Lemmas~\ref{lem:additional_level_admissibility}, \ref{lem:additional_sieve_level_bounds} and~\ref{lem:first_prime_level}. Below $1/2$ use the classical estimate. At equality the fixed margins permit a small increase of the level. All levels are below $.619$ by Lemma~\ref{lem:additional_level_admissibility} and the domains of the other choices. Lemma~\ref{lem:fixed_ordinary_long} covers the ordinary long terms and Lemma~\ref{lem:fixed_sharp_endpoint} permits the sharp prime endpoint.

With two large modulus primes the second square gives $t_1+t_2\le(.367+.619)/2<1/2$, even if the second prime comes from the residual sieve. The classical pieces have the required gap by definition. Apply Lemmas~\ref{lem:modulus_slot_normalization} and~\ref{lem:medium_product_reduction} to the signed coefficients. For the corrections, $2\lambda\le 1+m$ gives $(1-m)/r\ge2$ for $r>0$. Every ordinary continuation keeps its level, satisfies the new squares and has at least the initial ratio by Lemma~\ref{lem:weight_admit}. The prime-complement estimate below uses only the ordinary densities. We apply the corrections after proving that estimate.
\end{proof}

\subsection{Bounds on a box of exponents}\label{subsec:weight_mean_errors}

\begin{definition}[Levels on a box]\label{def:weight_box_level}
For a box $D:=\prod_i[l_i,h_i]$ of decreasing exponents, order the coordinates in repeated intervals. Put $l:=(l_i)_i$, $h:=(h_i)_i$, $m_-:=\sum_i l_i$, $m_+:=\sum_i h_i$, and
\[
 \nu(D):=\frac{\prod_i\log(h_i/l_i)}{\prod_J n_J!},
\]
where $n_J$ counts copies of interval $J$. Use levels in units of $10^{-10}$, rounding down at the corners. Start at the classical level. At the first position also allow the two constant choices of Definition~\ref{def:weight_large} for a marked count, retaining the largest available level. At each subsequent position retain the preceding level if its minimum exceeds both $.499999$ and $m_++h_k$, with $k$ the current length.

At each position consider selections containing that position, of sum $u$ in $[u_-,u_+]$. If $u_+\le .249999$ use $V_j$ with the least $7\le j\le25$ satisfying $u_++\delta_0<u_j$ in Definition~\ref{def:moment_parameters}, or $j=\infty$ if none exists. Otherwise, for marked counts use $W_2$ if $[u_-,u_+]\subseteq[.272728,.312400]$, then $W_1$ if the first test fails and $[u_-,u_+]\subseteq[.260417,.299999]$. In all remaining cases use $V$. Subtract the reserve of Definition~\ref{def:weight_choices}. Require the smaller endpoint level to exceed $.499999$ and every applicable left side of \eqref{eq:dist_slots} evaluated at $h$. Choose the admissible level maximizing $\lambda(l)+\lambda(h)$, keeping the earlier choice in a tie and ordering new selections by increasing $\sum_{i\in I}2^{i-1}$. On a box with repeated intervals replace each candidate by its smaller endpoint level before comparison. If the minimum residual exponent is nonpositive, or $k<3$ and $m_+\ge1/2$, omit the ordinary upper estimate and take zero for the ordinary lower estimate.
\end{definition}

\begin{definition}[Errors for a prescribed sign]\label{def:weight_initial_cost}
Let $C$ be as in Definition~\ref{def:asymptotic_reference}. Write $+$ for an upper estimate and $-$ for a lower estimate. Use the majorants $G_\pm$ of Lemma~\ref{lem:asymptotic_grid} with the profiles in Definition~\ref{def:weight_defects}. Put $r_-:=\lambda(h)-m_+$, $r_+:=\lambda(l)-m_-$. For the marked counts take the largest index among 0 and those $i\in\{1,\ldots,5\}$ with
\[
 1-m_+\ge(\theta_i+10^{-7})(r_++10^{-10}).
\]
Use zero corrections on the prime-complement side. At a fixed cutoff exponent $t$ the initial mean error is bounded by
\[
 e_\pm(D,t):=\frac{G_\pm(r_-/t)+G_\pm(r_+/t)}{2t}.
\]
For $t=t_k\in[L,U]$, use instead
\[
 e_\pm(D,t_k):=\frac{1/L+1/U}{8}
 \sum_{a\in\{l',h'\}}\sum_{v\in\{L,U\}}
 G_\pm((\lambda(a,v)-\sum_j a_j-v)/v),
\]
where $l',h'$ omit the final coordinate and both terms are counted if the two vectors coincide. For a repeated last interval use $G_\pm(r_-/U)/L$.

For the lower estimate take the smaller of this bound and the cost of zero, $C$ times the upper bound for the mean of $1/t$. This bound is $1/t$ for fixed $t$, $(1/L+1/U)/2$ for a moving cutoff and $1/L$ for a repeated last interval. For a lower box meeting $s=2$, use the uncorrected extension in Lemma~\ref{lem:asymptotic_grid}. Omit ordinary upper estimates with $s<3/5$ anywhere on the box. At a moving cutoff and at the initial fixed cutoff on the marked side also minimize the upper error against $(c_\omega K-C)$ times the same reciprocal bound when $m_++2\sup t<1$. Write $e_\pm$ for the resulting bounds, with an unavailable upper estimate assigned $+\infty$.
\end{definition}

\begin{lemma}[Successive changes of cutoff]\label{lem:weight_box_recurrence}
Fix a lower cutoff $w_0>0$. Let $E_\pm(D,t;\mathbf d)$ be the mean error bound for a finite sequence $\mathbf d$ of positive widths, using the already selected level for the fixed estimates at smaller cutoffs and extending the choice for each new mark. For the empty sequence take $e_\pm(D,t)$. For $\mathbf d=(d,\mathbf d')$, take $y_0:=t$ at a fixed cutoff and $y_0:=L$ at a moving cutoff. Put
\[
 y_j:=\max\{y_*,y_0-jd\},\qquad
 y_*:=\max\{w_0,10^{-10}\lfloor10^{10}r_-/9\rfloor\},
\]
ending at the first $y_j=y_*$ if $y_*<y_0$. With $D_i:=D\times[y_i,y_{i-1}]$, a valid bound is
\[
\begin{aligned}
 E_\pm(D,t;\mathbf d):=\min\{&e_\pm(D,t),\\
 &\min_{j\ge1}[e_\pm(D,y_j)+B_\pm+
 \sum_{i=1}^j\log(y_{i-1}/y_i)E_\mp(D_i,t_{k+1};\mathbf d')]\},
\end{aligned}
\]
where the inner minimum is over the indicated finite range. It is omitted if $y_*\ge y_0$. At a fixed cutoff $B_\pm:=0$. At a moving cutoff put
\[
 B_\pm:=\tfrac12\log(U/L)e_\mp(D\times[L,U],t_{k+1}).
\]
Any subset of the alternatives may be used, provided at least one valid bound remains.
\end{lemma}
\begin{proof}
For each selected level the sum enters a concave function with slopes at most $1/2$. A constant choice satisfies the same condition. In the later applications the same argument allows slopes up to one, since subtracting the full sum still gives a nonincreasing residual level in every coordinate. Downward rounding at the corners can only increase the error bounds. The criterion for the index uses a lower bound for $1-m$ and an upper bound for $r$. Index zero is available by $2\lambda\le1+m$. The fixed and moving estimates follow from Lemmas~\ref{lem:asymptotic_fixed} and~\ref{lem:asymptotic_moving}, respectively, and the second upper estimate follows from Lemma~\ref{lem:weight_physical}.

For each $j$, remove the least remaining prime in the entire interval from $y_j$ up to the cutoff. Each full interval reverses the sign and contributes its reciprocal mass times the new mean error by Lemma~\ref{lem:asymptotic_recurse}. The part $L\le t_{k+1}<t_k\le U$ has at most half the full relative mass. Its cost is bounded by $B_\pm$ because the last interval is now repeated. Induction on the number of remaining widths proves the formula. Every alternative estimates the same integral over the whole parent box.
\end{proof}

\begin{definition}[Directed bounds]\label{def:weight_rounding}
Use $d_L(u):=\lfloor Lu\rfloor/L$ and $u_L(u):=\lceil Lu\rceil/L$. Use the numerator increments, directed interpolation, logarithmic bounds and ordering divisors in the proof of Lemma~\ref{lem:asymptotic_gain}. The level denominator here is $10^{10}$. The numerator, error and reciprocal mass denominators remain $10^{14},10^{12},10^{18}$, respectively. In the interpolation replace the corrections by those of Definition~\ref{def:weight_defects}. For zero corrections the ordinate at $s=10$ satisfies
\[
 10^{12}(G_+(10),G_-(10))=(4207,4248).
\]
Round each fixed error upwards, and at a moving cutoff round the two terms with denominators $8L,8U$ upwards separately. The supremum on a repeated interval requires only one rounding. Round the products of each continuation error with its logarithmic upper bound upwards, including the factor $1/2$ before rounding the triangular term.

In Lemma~\ref{lem:weight_box_recurrence}, let $\xi$ denote a stopping tolerance. Keep only the initial estimate if its error is at most $\xi$, the ordinary estimate is unavailable, or only one width remains and the minimum endpoint level exceeds $.6138$. For the lower sign also keep only that estimate if $10r_+<17y_0$ or $m_-+2y_0\ge .618081$, and omit alternatives with $r_-\le2y_j$. At a reduced fixed cutoff use just the ordinary estimate with the specified corrections. An infinite error rules out every alternative containing it. These restrictions discard choices in a minimum.
\end{definition}

\subsection{The prime-complement estimate}\label{subsec:prime_complement_estimate}

\begin{lemma}\label{lem:weight_switch_price}
The coefficient $K:=6.535364$ is admissible in \eqref{eq:weight_uniform_switch}.
\end{lemma}
\begin{proof}
Put $\rho:=.2032$ and $\tau:=.01$. Sift $N-n$ by primes coprime to $N$. Prime remainders below $N^\rho$ cost $O(N^{\rho+o(1)})$. For prescribed primes of exponents $t_1\ge\cdots\ge t_j$, let $S_j(w)$ count the remainders sifted at $N^w$ after these primes are removed. In this proof $\sum_j$ includes all strictly decreasing choices of $j$ such primes of sizes in $[\tau,\rho)$. Then
\[
 S_0(\rho)=S_0(\tau)-\sum_1 S_1(\tau)+\sum_2 S_2(\tau)-\sum_3 S_3(t_3).
\]
Three applications of Lemma~\ref{lem:fixed_least_prime} give the identity, including the multiplicity $W_N(n)$. The next upper endpoint excludes the preceding prime. The residual sieve divisors are therefore coprime to the prescribed primes.

Use the classical level in the first three terms and the choices of Definition~\ref{def:weight_choices} from rank three onwards, with zero corrections. By Lemmas~\ref{lem:weight_sieve_support} and~\ref{lem:fixed_sieve_signs}, upper estimates for added terms and lower estimates for subtracted terms give a nonnegative pointwise majorant. A fixed divisor has bounded multiplicity because the number of exposed prime factors is bounded. The mean in Lemma~\ref{lem:fixed_euler_means} uses the same signed coefficients. Each prescribed prime contributes $1/\varphi(p)$, which gives $\d t/t$ in the limit by Lemma~\ref{lem:prime_number_theorem_and_mertens_bound}. Removing primes dividing $N$ changes the mass by $o(1)$ on every fixed positive power interval.

Take the common partition of $[\tau,\rho]$ with consecutive endpoints and widths, in units of $10^{-6}$,
\[
\begin{aligned}
 (b_i)_{i=0}^6&:=(10000,60000,108000,135000,165000,185000,203200),\\
 (d_i)_{i=1}^6&:=(1000,600,450,300,250,200).
\end{aligned}
\]
Thus the $i$-th range has $(b_i-b_{i-1})/d_i$ intervals, 461 in all. In Lemma~\ref{lem:weight_box_recurrence} put $w_0:=\tau$ and $\mathbf d:=10^{-6}(650,1050,1500)$. Use $\xi:=18\cdot10^{-6}$ in Definition~\ref{def:weight_rounding}. For the third position include the inherited level computed by Definition~\ref{def:weight_box_level} on the first two positions, even though their own fixed terms use the classical estimate. For a first interval $I=[l,h]$, let $D_j$ range over the decreasing boxes of length $j$ starting with $I$, allowing repetitions. Define
\[
\begin{aligned}
 A(I)&:=\nu(I)e_-(I,\tau)+\sum_{D_2}\nu(D_2)e_+(D_2,\tau)
        +\sum_{D_3}\nu(D_3)E_-(D_3,t_3;\mathbf d),\\
 B(I)&:=\min\{A(I),C/l-C/h\}.
\end{aligned}
\]
The alternative $C/l-C/h$ bounds the cost of taking zero for the first subtracted count without expanding it. The reference terms cancel by Lemma~\ref{lem:asymptotic_recurse}, leaving the upper bound
\[
 C/\rho+e_+(\emptyset,\tau)+\sum_I B(I).
\]
To evaluate $A(I)$, factor out $\nu(I)$. Round each remaining reciprocal mass upwards at denominator $10^{18}$ after division by all ordering factorials. Round the inner sum upwards at denominator $10^{12}$, then multiply by the upper bound for $\nu(I)$ and round upwards again. In the other choice round $C/l$ up and $C/h$ down. Group the resulting bounds for $B(I)$ by the six ranges above. In units of $10^{-12}$ their respective upper bounds are
\[
 (1717821,2749248371,44330510436,229096847384,310553217983,422455769905).
\]
The empty upper error at $s\ge10$ is at most $4207\cdot10^{-12}/\tau$ by Definition~\ref{def:weight_rounding}. Hence the coefficient is at most
\[
 10^{-12}(5526176019361+420700+1009187311900)=6.535363751961<K,
\]
where the first number rounds $C/\rho$ upwards, the second is the empty error and the third sums the six bounds. The strict margin permits a common finite refinement with the small-prime support in Lemma~\ref{lem:medium_product_reduction}. At each boundary enlarge positive terms and shrink subtracted ones as in Lemma~\ref{lem:fixed_sieve_refinement}. This yields a majorant of cost $K$ in Definition~\ref{def:fixed_prime_majorant}. Apply Lemma~\ref{lem:fixed_prime_complement}.
\end{proof}

\subsection{The signed weight}\label{subsec:weight_coefficients}

\begin{definition}[Interval endpoints]\label{def:weight_endpoints}
For $0\le i\le34$ put $\alpha_i:=a_1+10^{-5}\sum_{j=0}^{i-1}\Delta_j$, where $a_1$ is as in Definition~\ref{def:weight_regions} and the successive widths $\Delta_0,\dots,\Delta_{33}$ in units of $10^{-5}$ are
\[
\begin{aligned}
 &2080,2270,1911,1311,1122,951,723,1542,1724,621,900,40,900,845,1144,1229,438,\\
 &606,1163,1422,148,519,276,569,638,1893,477,2354,1437,867,3880,14000,18000,28000.
\end{aligned}
\]
\end{definition}

\begin{definition}[Intervals and sublists]\label{def:weight_intervals_and_sublists}
For the endpoints of Definition~\ref{def:weight_endpoints}, put $J_i:=[\alpha_i,\alpha_{i+1})$ for $0\le i<34$, including $1$ in $J_{33}$.
For a squarefree integer $1<n\le N$ with no prime factor below $N^{a_1}$, let $T(n)$ be the nondecreasing list of labels of its prime factors, where a prime $p$ has label $i$ if $\log_N p\in J_i$. Let $m_i(T)$ be the multiplicity of $i$ in a list $T$.
\end{definition}

\begin{definition}[Signed coefficients]\label{def:weight_vector}
Let $I_1:=(0,0,0,0,19)$ and $I_2:=(0,0,0,1,19)$. Let $\mathcal I$ consist of $I_1,I_2$ and the candidate lists of Definition~\ref{def:small_mark_rule}, before the test involving $\beta_I$. The latter have labels at most $18$, whose intervals are unchanged under subdivision. For $I\in\mathcal I$ choose $x_I\ge0$. Put
\[
 \varepsilon_I:=(-1)^{|I|},\qquad m_I(T):=\prod_{i\in\operatorname{supp} I}\binom{m_i(T)}{m_i(I)},
\]
\[
 W_0(T):=1+\sum_{I\in\mathcal I}\varepsilon_I x_I m_I(T).
\]
Here $\operatorname{supp} I$ denotes the set of distinct labels in $I$. The same multiplicity formula applies on every subdivision, with $m_{\emptyset}(T):=1$.
\end{definition}

\begin{definition}[Weighted counts]\label{def:weight_sums}
For a weight $F$ on lists let $R_N(F)$ be the sum of $F(T(N-p))$ over primes $p<N$ for which $N-p$ meets Definition~\ref{def:weight_intervals_and_sublists}, divided by $H_N$. Let $P_N(F)$ be the corresponding sum of $[F(T(N-p))]_+$ on lists of length at least three, divided by $H_N$.
\end{definition}

\begin{lemma}[Excluded products]\label{lem:weight_master}
Suppose $F(T)\le1$ for $|T|\le2$ and $0<b<1$. Put $u:=\log r/\log(rq)$ for primes $r\le q$. If $Q_b(N)$ counts primes $p$ with $N-p=rq$ and $b/(1+b)<u\le1/2$, then
\[
 D_b(N)/H_N\ge R_N(F)-P_N(F)-Q_b(N)/H_N .
\]
On any subinterval $I$ of this range the product mass in units of $N/\log N$ is bounded above in the limit by $\int_I \d u/(u(1-u))$.
\end{lemma}
\begin{proof}
Subtracting the positive part on longer lists leaves a nonpositive contribution. On a pair, $q^b<r$ is equivalent to $u>b/(1+b)$. Thus the remaining positive contributions come from primes counted by $D_b(N)$ and are at most one each.

Discard products below $N/(\log N)^{12}$ at cost $o(N/\log N)$. Otherwise $u=\log_N r+o(1)$ uniformly. Since $N/r\ge\sqrt N$, Lemma~\ref{lem:prime_number_theorem_and_mertens_bound} bounds the number of choices for $q$ by $(1+o(1))N/(r\log(N/r))$. Reciprocal summation over $r$ gives the stated integral. The endpoints have measure zero, so the same estimate holds in the limit of arbitrarily small outer enlargements.
\end{proof}

\subsection{The signed count}\label{subsec:weight_signed_count}

\begin{definition}[Bounds for sublists]\label{def:weight_mark_prices}
For $I\in\mathcal I$, let $B_I$ prescribe the intervals of the marks with the multiplicities in $I$. Write $k:=|I|$. Take the initial width $b_k$, tolerance $\xi_k$ and subsequent widths $\mathbf d_k$ specified below for this $k$.
Partition each prescribed interval from the left, shortening its last cell if necessary. For $k=1$ use width $50\cdot10^{-6}$ whenever the current left endpoint is at least $.252$. Use decreasing boxes $D$ with repetitions as in Definition~\ref{def:weight_box_level}. Take $w_0:=.009$, $K:=6.54$, and keep the same $\xi_k$ on every continuation of an initial box of length $k$.

Let $\nu_-(D),\nu_+(D)$ be the directed bounds on $\nu(D)$ from Definition~\ref{def:weight_rounding}. Put $C_-:=d_{10^{12}}(C/a_1)$, $C_+:=u_{10^{12}}(C/a_1)$, and $E_\pm(D):=E_\pm(D,a_1;\mathbf d_k)$ with the same rounding rules. Define
\[
 P_I:=\begin{cases}
 u_{10^{15}}(\sum_{D\subseteq B_I}\nu_+(D)(C_++E_+(D))),&k\text{ odd},\\
 d_{10^{15}}(\sum_{D\subseteq B_I}\nu_-(D)[C_--E_-(D)]_+),&k\text{ even},
 \end{cases}
\]
where the sums are over the initial boxes and the products within each sum are exact. Set $g_I:=\varepsilon_I P_I$ and $v_0:=28.072973437949$.
\end{definition}

\begin{table}[H]
\centering
\begin{tabular}{|c|r|r|l|}
\hline
$k$ & $10^6 b_k$ & $10^6\xi_k$ & $10^6\mathbf d_k$\\
\hline
1 & 75 & 3 & $750,1150,1700,2100$\\
2 & 215 & 4.3 & $810,1300,1900$\\
3 & 480 & 3.8 & $900,1340$\\
4 & 980 & 6.7 & $1370,1820$\\
5 & 1280 & 7.8 & $1550$\\
6 & 1500 & 7 & $1700$\\
7 & 1900 & 8.1 & $2230$\\
\hline
\end{tabular}
\caption{Widths and tolerances for the marked counts.}
\label{tab:moment_steps}
\end{table}

\begin{lemma}[Linear lower bound]\label{lem:weight_signed}
We have $\liminf R_N(W_0)\ge v_0+\sum_{I\in\mathcal I}g_I x_I$.
\end{lemma}
\begin{proof}
There are at most $24$ prime factors since $25a_1=1$ and $N-p<N$. All multiplicities are bounded, and the number of complements with a repeated prime is at most $\sum_{j\ge N^{a_1}}N/j^2=O(N^{1-a_1})$. The unit complement costs at most one. Hence
\[
 R_N(W_0)=\frac{S_\emptyset(a_1)}{H_N}
 +\sum_{I\in\mathcal I}\varepsilon_I x_I\frac{S_{B_I}(a_1)}{H_N}+o(1),
\]
where $m_I(T)$ in Definition~\ref{def:weight_vector} counts each subset of positions exactly once.

Start at $\tau:=.01$ with classical level $.499999$. By Lemma~\ref{lem:fixed_least_prime}, subtract the one-mark counts with $\tau\le t<a_1$ and moving cutoff $t$. Use the $150$ intervals $I$ of width $.0002$, zero corrections, $V$ and the classical level, with $K=6.65$ by Lemma~\ref{lem:weight_switch_price}. In Lemma~\ref{lem:weight_box_recurrence} take $w_0:=\tau$, $\xi:=1.5\cdot10^{-6}$ and $\mathbf d:=10^{-6}(1100,1800,2400)$. By Definition~\ref{def:weight_rounding} the initial lower error is at most $424800\cdot10^{-12}$. Adding the interval errors gives
\[
 424800\cdot10^{-12}+\sum_I u_{10^{12}}(\nu_+(I)E_+(I,t;\mathbf d))
 \le740401\cdot10^{-12}.
\]
The reference terms telescope by Lemma~\ref{lem:asymptotic_recurse}. Thus the unmarked lower bound is $d_{10^{12}}(C/a_1)-740401\cdot10^{-12}=v_0$.

For the other terms use Lemmas~\ref{lem:weight_sieve_support}, \ref{lem:weight_box_recurrence} and~\ref{lem:weight_switch_price}. At odd length the marked count is subtracted, so we use its upper bound. At even length it is added and we may replace a negative lower bound by zero on each box. Thus $\liminf\varepsilon_I S_{B_I}(a_1)/H_N\ge g_I$. Summing with the nonnegative coefficients $x_I$ gives the assertion.
\end{proof}

\subsection{The positive part on products of at least three primes}\label{subsec:positive_part_three_or_more_primes}

\begin{definition}[Angular masses]\label{def:weight_angular_mass}
Let $\mathcal T$ consist of the nondecreasing lists $T=(i_1,\ldots,i_k)$ in $\{0,\ldots,33\}$ with $3\le k\le24$ and
\[
 \sum_{j=1}^k\alpha_{i_j}<1<\sum_{j=1}^k\alpha_{i_j+1}.
\]
Write $m_i:=m_i(T)$ and set
\[
 J(T):=\frac1{\prod_i m_i!}
 \int_{\substack{x_j\in J_{i_j}\ (1\le j\le k)\\x_1+\cdots+x_k=1}}
 \frac{\d x_1\cdots\d x_{k-1}}{x_1\cdots x_k}.
\]
The integral eliminates $x_k$. In particular the order in an
interval with repeated labels is accounted for by its factorial.
\end{definition}

\begin{lemma}[Angular upper bound]\label{lem:weight_angular}
For every admissible $K$ and every weight $F$,
\[
 \limsup P_N(F)\le K\sum_{T\in\mathcal T}[F(T)]_+J(T).
\]
\end{lemma}
\begin{proof}
There are at most $24$ prime factors by Lemma~\ref{lem:weight_signed}.
Fix the labels. Count prime tuples of product below $N$ with these
sizes, first without the condition that the complementary summand
is prime. We may discard products below $N/(\log N)^{12}$
at a cost $o(N/\log N)$. Hold the first $k-1$ primes fixed,
with product $r$. The last prime has upper bound $N/r$.
On the remaining tuples its size differs from
$1-\sum_{j<k}x_j$ by at most $12\log\log N/\log N$.
Lemma~\ref{lem:prime_number_theorem_and_mertens_bound} bounds the last-prime count by
$(1+o(1))N/(r\log(N/r))$ uniformly since $N/r\ge N^{a_1}$.
Reciprocal summation over the preceding primes now gives the
integral in units of $N/\log N$. Repeating a prime contributes
$o(N/\log N)$ by the square-divisor estimate in Lemma~\ref{lem:weight_signed}.
Permuting distinct primes within each common interval gives the
factor $\prod_i m_i!$. The boundaries have measure zero in the
$k-1$ free coordinates and the integrand is bounded on the region.
In particular any omitted list with $3\le k\le24$ has limiting mass zero. The same upper bound holds in the limit of positive smooth
outer approximations. Eq.~\eqref{eq:weight_uniform_switch} applies
to each of these finitely many families. Multiplying by the positive
part of the weight and adding proves the lemma.
\end{proof}

\begin{lemma}[Polynomial majorants]\label{lem:weight_moment}
For each weight $F$ there are rational upper bounds $M_T(F)\ge J(T)$ defined by the following finite sums, with $10^{20}M_T(F)$ integral.
\end{lemma}
\begin{proof}
Use the common denominator $D:=10^6$ for the endpoints and scale
each variable by $D$. Thus the sum of the scaled variables is $D$
and the integral has an outside factor $D$.
For a scaled interval $[a,b]$ take the least positive even $p$
with $10^8(b-a)^p\le(a+b)^p$. On this interval use
\[
 \frac1x\le Q_{a,b}(x):=
 \frac{2\sum_{j=0}^{p-1}(a+b)^{p-1-j}(a+b-2x)^j}
 {(a+b)^p-(b-a)^p}.
\]
Indeed $xQ_{a,b}(x)$ is the ratio of
$(a+b)^p-(a+b-2x)^p$ to $(a+b)^p-(b-a)^p$.
Use this product of majorants before applying inclusion and
exclusion to the rectangular domain.

At a corner $u$ choose one endpoint $u_i$ of each scaled interval.
Let $q$ count the chosen upper endpoints and let $Y:=D-\sum_i u_i$.
The contribution vanishes for $Y\le0$. For $Y>0$ expand the $i$th
polynomial at $u_i$ and let $B_i(z)$ have as coefficient of $z^r$
the coefficient of $y^r$ in $Q_{a_i,b_i}(u_i+y)$ multiplied by $r!$.
Let $b_j$ be the coefficient of $z^j$ in $\prod_i B_i(z)$.
The signed corner contribution, including the outside factor, is
\[
 (-1)^q D\sum_j b_j\frac{Y^{k+j-1}}{(k+j-1)!}.
\]
The sign comes from the $q$ upper faces. The factor $Y^{k+j-1}$
comes from integrating each monomial on
$y_i\ge0$, $\sum_i y_i=Y$ with the last variable eliminated.
Successive beta integrals give the numerator $\prod_i r_i!$
and the denominator $(k-1+\sum_i r_i)!$.
The polynomials outside the rectangle cancel identically by
inclusion and exclusion. For the reflected calculation use $Y:=\sum_i u_i-D$ and
$Q_{a_i,b_i}(u_i-y)$ in the expansion. The sign is now
$(-1)^{k-q}$ since the excluded faces are the lower ones.

Divide the sum over the corners by $\prod_i m_i!$.
For intervals $[a_i,b_i]$ we also have the simpler bound
\[
 J(T)\le U(T):=\frac{D\min\{D-\sum_i a_i,\sum_i b_i-D\}^{k-1}}
 {(k-1)!\prod_i a_i\prod_i m_i!}
\]
when the rectangle meets the hyperplane in positive volume.
Indeed use $1/x_i\le1/a_i$ and either of the two simplices
obtained by dropping the opposite faces. Let $V(T)$ denote the polynomial integral just evaluated, including the multiplicity divisor. Define
\[
 M_T(F):=10^{-20}\lceil10^{20}L_T\rceil,\qquad
 L_T:=\begin{cases}
 U(T),&U(T)[F(T)]_+\le10^{-11},\\
 V(T),&U(T)[F(T)]_+>10^{-11}.
 \end{cases}
\]
For a repeated interval of multiplicity $m$ it suffices to choose the number $r$ of upper endpoints and multiply that corner term by $\binom mr$. Thus the corner sum has at most $\prod_i(m_i+1)$ terms. Each term is rational and no rounding is needed before the final ceiling.
\end{proof}

\subsection{The two cutoffs}\label{subsec:weight_two_cutoffs}

\begin{definition}[Upper angular sum]\label{def:angular}
For a weight $F$ put $M(F):=\sum_{T\in\mathcal T}[F(T)]_+M_T(F)$ with the rounded majorants of Lemma~\ref{lem:weight_moment}.
\end{definition}

\begin{definition}[Five terms at the second cutoff]\label{def:weight_change}
Put $a:=a_1$ and $h:=\alpha_1$. Let $S_B$ count the marks with intervals indexed by $B$ and let $0,B$ denote prepending a zero. Set
\[
 (B_1,\ldots,B_5):=((12,13),(11,15),(4,8,8),(5,6,9),(8,17)).
\]
For $z:=m_0(T)$ define
\[
 U_i(T):=\begin{cases}
 \mathbf 1_{\{z=0\}}m_{B_i}(T),&1\le i\le4,\\
 (1-z+\binom z2)m_{B_i}(T),&i=5.
 \end{cases}
\]
Set $U:=10^{-10}\sum_{i=1}^5 d_i U_i$, where
\[
 (d_1,\ldots,d_5):=(612831066,985224809,-196020715,-192130390,342728547).
\]
\end{definition}

\begin{lemma}\label{lem:three_term_cutoff_bound}
For $B=(8,17)$ we have
$S_B(a)-S_{0,B}(a)+S_{0,0,B}(a)\ge S_B(h)$.
\end{lemma}
\begin{proof}
Fix the two marked primes and let $m$ count factors in interval $0$.
The left side counts this choice $1-m+\binom m2$ times. This equals
$1$ for $m=0$ and $(m-1)(m-2)/2\ge0$ for $m\ge1$.
The right side counts it exactly once for $m=0$ and zero times otherwise.
\end{proof}

\begin{lemma}[Contribution at the second cutoff]\label{lem:second_cutoff_contribution}
The five terms satisfy
\[
 10^{25}\liminf R_N(U)\ge26414394723131631751538.
\]
\end{lemma}
\begin{proof}
For $B=B_i$ with $1\le i\le4$, the condition $m_0(T)=0$ restricts the remaining prime factors to exponents at least $h$. Thus $R_N(U_i)=S_B(h)/H_N+o(1)$ by the repeated factor estimate in Lemma~\ref{lem:weight_signed}. For $i=5$, Lemma~\ref{lem:three_term_cutoff_bound} gives the corresponding lower bound. Apply Definition~\ref{def:weight_mark_prices} with initial cutoff $h$ in place of $a_1$ and mesh sizes as follows. All prescribed intervals lie above $h$. The two-mark sums are below $1/2$ and the other two lists already have three marks, so Lemma~\ref{lem:weight_sieve_support} applies. Use $K=6.54$ in Lemma~\ref{lem:weight_physical}.

The initial and successive mesh widths in millionths
are $(40,500,780,1100)$ for the first two rows, $(220,680,1050)$
for the next two and $(110,810,1300,1900)$ for the last. Subdivide the initial intervals from the left, shortening
the last cell. Subdivide downwards from $h$ for the first added
mark and from the preceding lower endpoint thereafter, stopping at
or above $0.009$. The three groups use error thresholds $0.000002$, $0.0000025$ and $0.0000043$, respectively. Retain the current estimate when its error is at most the threshold. Applying the directed
rounding in Definition~\ref{def:weight_rounding} gives the five
integers
\[
\begin{aligned}
 (p_1,p_2,p_3)&:=(23879465886118,1797799785539,17609952015859),\\
 (p_4,p_5)&:=(4289639248798,41680696896832).
\end{aligned}
\]
They bound $10^{15}S_{B_i}(h)/H_N$ in the limit from below for $i=1,2,5$ and from above for $i=3,4$. Hence
\[
 10^{25}\liminf R_N(U)\ge\sum_{i=1}^5 d_i p_i
 =26414394723131631751538,
\]
where the inequality uses the signs of $d_i$ and the equality follows by multiplication.
\end{proof}

\subsection{Improving the signed estimate}\label{subsec:weight_signed_gain}

\begin{definition}[Upper charges]\label{def:upper_charges}
On a product region of angular mass $J$ and constant weight $w$, call
$[w]_+KJ$ its upper charge if Eq.~\eqref{eq:weight_uniform_switch}
holds on that region with coefficient $K$.
\end{definition}

\begin{lemma}\label{lem:improved_signed_estimates}
For each indicated list $I$ the estimate $p$ below satisfies
$\liminf \varepsilon_I R_N(m_I)\ge\varepsilon_I p$. Here we take $I\in\mathcal I$.
\end{lemma}
\begin{proof}
Use the subdivisions and tolerances of Definition~\ref{def:weight_mark_prices}.
At each position include that position, of exponent $t$, in the
new selections. For a selected sum $s$, take the least
$7\le k\le25$ with $\sup s+10^{-6}<u_k$, if one exists.
In the stopping rule of Definition~\ref{def:weight_rounding} replace $.618081$ by $.625$. In addition to the previous levels allow
$\lambda:=(1+s)/2-3\cdot10^{-6}$ when both squares of
Definition~\ref{def:slots} hold on the box and
\[
 \sup s>0.23615,\qquad \sup(s-t)\le0.23615,\qquad
 2\sup s+\sup t+6\cdot10^{-6}<1/2+9/(32k).
\]
The last inequality gives $t<D_k(s)$ by Definition~\ref{def:moment_parameters}.
Hence Lemma~\ref{lem:transfer} applies.

To see that the corrections remain available, put $m_0:=\sum_i t_i$
and $r:=\lambda-m_0$. For a prime appended after the selection
the two squares coincide. The odd cube tests of the upper sieve
supply each odd square and the following even square. For the lower
sieve $2w<r$ gives the first square at cutoff $w$, and each even
cube supplies two more. By Lemma~\ref{lem:weight_admit} the one or
two additional marks in the ordinary comparisons also satisfy these
squares. With at most two modulus primes their total exponent is at
most $3\lambda/4<0.469$, so Lemma~\ref{lem:group_boxes} applies.
Since $s\le m_0$, we have $2r\le1-m_0$. At fixed $\lambda$,
the ratio $(1-m_0)/r$ increases as $m_0$ increases with $r>0$.
This gives the first range of Definition~\ref{def:weight_defects}
and preserves every higher range verified on a box.

Apply Lemma~\ref{lem:weight_box_recurrence} and the directed bounds
of Definition~\ref{def:weight_rounding}, using $K=6.54$ in
Lemma~\ref{lem:weight_physical} as in Lemma~\ref{lem:weight_signed}.
For repeated intervals take the smaller endpoint level.
As in Lemma~\ref{lem:weight_signed}, use the upper estimate at odd length and the lower estimate at even length.
\end{proof}

\subsection{Prime complements on product regions}\label{subsec:weight_switched_costs}

\begin{definition}[Errors on a first interval]\label{def:switched_costs}
Put $\tau:=0.01$ and take a partition of $[\tau,v]$ with
$\tau<v\le0.206$. For a first interval $I$, let $D_j$ run
over decreasing boxes of length $j$ starting with $I$, allowing
repeated intervals. With the masses of Definition~\ref{def:weight_box_level}
and errors of Lemma~\ref{lem:weight_box_recurrence}, set
\[
 A(I):=\nu(I)e_-(I,\tau)+\sum_{D_2}\nu(D_2)e_+(D_2,\tau)
        +\sum_{D_3}\nu(D_3)E_-(D_3,t_3;\mathbf d).
\]
Use zero corrections, $w_0:=\tau$ and the classical level
$0.499999$ for the two fixed cutoffs. At rank three and above
allow any of the levels verified for the product region.
\end{definition}

\begin{lemma}\label{lem:charge_rule}
In Definition~\ref{def:switched_costs}, with $C:=1.122918967134$,
one may take
\[
 K:=C/v+420700/10^{12}+\sum_{I=[l,h]}\min\{A(I),C/l-C/h\}.
\]
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:weight_switch_price}, apply
Lemma~\ref{lem:fixed_least_prime} three times to the sifted count
on the region. The signs after the empty term are minus, plus and
minus. At ranks one and two the prescribed primes have total
exponent at most $2v\le0.412$. At rank three the cutoff is
the last prescribed prime. Include the inherited level from the
first two positions as in Lemma~\ref{lem:weight_switch_price}.
With zero corrections the ordinary densities are $4A_\pm(r/w)/r$
by Eq.~\eqref{eq:weight_ordinary} for $r/w>2$, with the conventions
of Definition~\ref{def:weight_defects} below this range.
Lemma~\ref{lem:fixed_euler_means} gives the measure
$\prod_i\d t_i/t_i$ for the prescribed exponents, including
the ordering divisors on repeated intervals. The reference terms
$C/w$ cancel down to $C/v$ by Lemma~\ref{lem:asymptotic_recurse}.
The empty error is at most $4207\cdot10^{-12}/\tau$ by
Definition~\ref{def:weight_rounding}. In place of the entire
expansion for $I=[l,h]$, the zero lower estimate costs
$\int_l^h C\,\d t/t^2=C/l-C/h$.

For each variable level used below, the varying part is a concave function
of one group sum, with slopes at most one. Its chord is a lower
bound, and subtracting the full sum of the prescribed exponents
makes the chord nonincreasing in each coordinate. Thus the endpoint
estimates of Lemmas~\ref{lem:asymptotic_fixed}
and~\ref{lem:asymptotic_moving} apply. On a box with repeated
intervals use the smaller endpoint level throughout. At each
continuation take the smaller of the direct error and the available
bounds from Lemma~\ref{lem:weight_box_recurrence}, including the
triangle for a moving cutoff.

Use the rounding in Definition~\ref{def:weight_rounding} with the
stopping rules specified below. Factor out $\nu(I)$ in $A(I)$
and round the remaining reciprocal masses up at denominator
$10^{18}$ after division by the ordering factorials. Round the
inner sum and then its product with the upper bound for $\nu(I)$
up at denominator $10^{12}$. Round $C/l$ up and $C/h$ down.
The choices can be made on a common refinement by
Lemma~\ref{lem:group_boxes}. Lemma~\ref{lem:fixed_prime_complement}
now gives Eq.~\eqref{eq:weight_uniform_switch} on the region,
taking arbitrarily small enlargements at the endpoints.
\end{proof}

\begin{definition}[Prime intervals]\label{def:triple_numerical}
For $0\le i<59$ put $\beta_i:=0.04+0.005i$ and $I_i:=[\beta_i,\beta_i+0.005]$.
Put $L:=10^{12}$. For the partition $0.01=v_0<\dots<v_m=0.206$ below, take $C$ from Lemma~\ref{lem:charge_rule} and let $B_{ij}$ be $L$ times its rounded summand for $[v_{j-1},v_j]$. Set
\[
 K_i:=\frac{1}{L}\min_{1\le k\le m}\{420700+\lceil LC/v_k\rceil+\sum_{j=1}^k B_{ij}\}.
\]
\end{definition}

\begin{lemma}\label{lem:known_coefficient}
The coefficient $K_i$ of Definition~\ref{def:triple_numerical} is admissible for products with a distinguished prime of exponent in $I_i$.
In particular, $K=6.497$ suffices for a prime exponent in $[0.04,0.335]$.
\end{lemma}
\begin{proof}
Fix $I_i=[a,b]$. For a distinguished exponent $n\in[a,b]$
use the prime-complement levels of Lemma~\ref{lem:weight_switch_price}.
For a selected sum $s$, the complementary square is used only to
place the unselected prescribed primes. We may instead put them
directly into capacities $n-\eta$ and $\lambda-s-n+\eta$
when they fit, for a sufficiently small fixed $\eta>0$.
The later squares still place each new prime. This gives
$B+s\le\lambda+\eta$, so $2B+s<1$ by the reserve below
$(1+s)/2$. For $s<1/4$ the same moment restrictions on
$\lambda$ give the tests of Lemma~\ref{lem:group_discrepancy_bound}.
For the ordinary level, including boxes meeting $s=1/4$,
we have $T+n\le2B+s<1$. Hence only the second frequency sum
in Lemma~\ref{lem:dispersion_reduction} remains. Its two bounds
follow from $2\lambda+3s<121/64$ and $2\lambda+2s<105/64$
with their fixed margins.

For the second group fixed at $s_0$, also allow
$(1+s_0)/2-3\cdot10^{-6}$ when Lemma~\ref{lem:admissible_level_limits} applies.
For up to five prescribed positions try all partitions in
Definition~\ref{def:group_known}. With $e$ as there, use
$u:=0.23615$ if $e>0.065$. Otherwise round $e$ upwards to
a multiple of $0.00005$ and take the largest of $0.23615$
and the following values for $7\le k\le500$,
\[
 \min\{u_k,1/4+9/(64k)-e/2\}-4\cdot10^{-6}.
\]
These values satisfy the capacity test in Definition~\ref{def:cap}
since $e<D_k(u)$ for the maximizing $k$ when $u>0.23615$.
In the second and third cases of Definition~\ref{def:cap} also allow the
smaller bound on $e$ from Lemma~\ref{lem:first_rejection_threshold} after checking
the initial placement. The three respective trial levels are
\[
\begin{aligned}
 \lambda_1&:=q_0+(1+u)/2-b-10^{-5},\\
 \lambda_2&:=(1+s_0)/2-8\cdot10^{-6},\\
 \lambda_3&:=\min\{a+\rho_0+u,1-b-\rho_0\}-2\cdot10^{-5}.
\end{aligned}
\]
For the first group Lemma~\ref{lem:couple} also permits
$(1+u-b+q_0)/2-2\cdot10^{-5}$ under its additional restriction.
Check the hypotheses throughout each box and retain the first
square at every position. Use the smaller level at repeated
intervals and compare the sums of the two endpoint levels as in
Definition~\ref{def:weight_box_level}.

Apply Lemma~\ref{lem:charge_rule} with all widths and endpoints in millionths.
Partition $[10000,206000]$ from the left with width $1100$ and shorten the last interval.
Use $1580$, $2160$ and $3100$ for the next three widths.

For indices $0$, $5$, $22$, $23$, $41$ and $55$ through $58$, start with width $1200$.
Change to $950$, $800$ and $620$ at the first left endpoint reaching $80000$, $135000$ and $165000$, respectively. Use $1450$, $2000$ and $2850$ for the next three widths.

In both partitions stop if the error is at most $0.000020$.
At ranks three, four and five stop also if the smaller endpoint level exceeds $0.622$, $0.616$ and $0.609$, respectively. For the lower estimate replace $.618081$ by $.625$ in the test on $m_-+2y_0$.

For $10\le i\le19$, $26\le i\le38$, $i=44$ and
$46\le i\le49$ the three rows suffice without
Lemmas~\ref{lem:first_rejection_threshold} and~\ref{lem:couple}. For $i=5,23$
omit only Lemma~\ref{lem:couple}. Elsewhere use its level in
place of the first row.

Let $A_{ij}$ be the upper bound for $A([v_{j-1},v_j])$ rounded as in the proof of Lemma~\ref{lem:charge_rule}.
In the notation of Definition~\ref{def:triple_numerical},
\[
 B_{ij}=\min\{L A_{ij},\lceil LC/v_{j-1}\rceil-\lfloor LC/v_j\rfloor\}.
\]
At cutoff $v_k$ only the first $k$ intervals contribute. Minimizing the bound of Lemma~\ref{lem:charge_rule} over $k$ gives $K_i$.
The two partitions have $179$ and $220$ intervals, respectively. Of the $59$ minima, the largest occurs for $i=57$ at $v_{217}=0.20456$. Hence
\[
 \max_{0\le i<59}K_i=K_{57}=\frac{6496796215109}{10^{12}}<6.497.
\]
If several factors qualify, distinguish one on each region
of the common subdivision, so each product is counted once.
\end{proof}

\subsection{The excluded pairs}\label{subsec:weight_excluded_pairs}

\begin{definition}[Reduced upper cutoff]\label{def:pair_shrink}
In Lemma~\ref{lem:weight_box_recurrence} let $t_k\in[L,U]$ be a
moving cutoff with $m_-+3L\ge0.625$.
Put $z:=10^{-10}\lceil10^{10}(0.625-m_-)/3\rceil$ and
$h:=2/(L+U)$, taking $h:=1/U$ on a repeated last interval.
\end{definition}

\begin{lemma}\label{lem:pair_shrink}
For the upper sign and $w_0<z$ in Definition~\ref{def:pair_shrink},
the continuation may start with $y_0:=z$ and $B_+:=C/z-Ch$.
\end{lemma}
\begin{proof}
Since $z\le L$, the sifted count at $t_k$ is bounded above by
the count at $z$. On an unrepeated interval the last coordinate
has measure proportional to $\d t/t$ on $[L,U]$.
Its mean is at most $(L+U)/2$, by pairing points equidistant
from the midpoint. Convexity gives mean reciprocal at least
$2/(L+U)$. On a repeated interval $1/t\ge1/U$ pointwise.
Thus the change of the reference term costs at most $C/z-Ch$.
Apply Lemma~\ref{lem:weight_box_recurrence} at the fixed cutoff $z$.
\end{proof}

\begin{lemma}\label{lem:pair_sieve_constants}
For the pairs in Definition~\ref{def:group_pairs} one may take
$K=6.512103$ at $\alpha=0.400$ and
$K=6.502921$ at $\alpha=0.455$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:charge_rule} with the ordinary selections
and Lemma~\ref{lem:transfer}. At ranks three through six also
try the following levels. For a selected sum $s$ put
$\bar s:=\sup s$ on the box and choose the least $7\le k\le512$
such that $\bar s+8\cdot10^{-6}<u_k$, if one exists.
In Definition~\ref{def:state} take
\[
 \lambda:=(1+s)/2-8\cdot10^{-6},\qquad
 \delta:=D_k(\bar s)-8\cdot10^{-6},\qquad
 F:=\sup\lambda-\delta+4\cdot10^{-6}.
\]
On a box with any repeated intervals take $\inf\lambda$ throughout.
Require the first square. For $T>F$ the complementary square
suffices by Lemma~\ref{lem:group_high}, since $\lambda-s>0.37$.
If it fails, use at most five prescribed positions and test
\[
 \bigcup_{q_0}(q_0,q_0+P)
\]
by Lemma~\ref{lem:pair_decomposition_coverage} with modulus exponent $\sup\lambda$.
Here $q_0$ runs over the sums of unselected positions.
Lemma~\ref{lem:group_union} gives this test. If $\bar s\le0.23615$,
the same placements work on the whole range of $T$.

For $T\le F$ and $\bar s>0.23615$ use $\epsilon_0:=6\cdot10^{-6}$
in Definition~\ref{def:fail} and $\epsilon:=8\cdot10^{-6}$ in
Definition~\ref{def:group_change}. For every $q_0$ take the interval
from Lemma~\ref{lem:greedy}. Through rank five allow the updates
of Lemma~\ref{lem:exchange} and include the intervals from
Lemmas~\ref{lem:ordinary_partition_intervals} and~\ref{lem:admissible_medium_interval}. Test their union by
Lemma~\ref{lem:pair_decomposition_coverage} with modulus exponent $F$. If this fails
at rank three or four and both squares hold, decrease $\lambda$
by $0.0022$ and recompute $P,F$ and the intervals whenever both
squares still hold. The decreased level still has $\lambda-s>0.37$.

Take endpoints after cancelling common summands. For example,
$q_0+P=\lambda-s-\rho_0$ takes its minimum at the upper corner.
For $u=F-q_1-\rho_1$ the last upper endpoint in
Definition~\ref{def:ordinary_capacity} equals
\[
 \min\{(1-F+q_1-\rho_1)/2,\ C_j-3F+3q_1+2\rho_1\}.
\]
Use lower bounds for both expressions. Contract the intervals
for $n$ by $5\cdot10^{-6}$ on each side, keeping a left endpoint
of zero. These reserves allow the refinement in
Lemma~\ref{lem:group_boxes}. Discard trials that do not improve
the retained estimate.

Measure widths and endpoints in millionths. Start at $10000$ with
width $1500$ and end at $206000$, shortening the last cell.
At the first left endpoint reaching $60000$, $108000$, $135000$,
$165000$ and $185000$ change the width to $815$, $640$, $550$,
$410$ and $300$, respectively. Use the four further widths
$900,1190,1760,2600$.
In Lemma~\ref{lem:weight_box_recurrence} use
$y_*:=\max\{w_0,10^{-10}\lfloor10^{10}r_-/6\rfloor\}$,
which only shortens the final interval or omits alternatives.
When Lemma~\ref{lem:pair_shrink} applies, use its continuation,
rounding $C/z$ up and $Ch$ down at denominator $10^{12}$.

Stop if the error is at most $0.000020$. For the lower estimate
replace $0.618081$ by $0.625$ in the test on $m_-+2y_0$.
From rank four onwards stop also when the error is below $0.005$.
At ranks four, five and six stop if the smaller endpoint level
exceeds $0.618$, $0.6135$ and $0.604$, respectively.

For $\alpha=0.455$, keep the placements for $\alpha=0.400$ on
the $254$ intervals for $t_1$ up to $0.19018$.
They apply on this smaller region. On the other $53$ intervals
use $\alpha=0.455$ in Lemma~\ref{lem:pair_decomposition_coverage}.

The sums in Lemma~\ref{lem:charge_rule} at $v=0.206$, including
$C/v$ and the empty error, give the following upper bounds.
\begin{table}[H]
\centering
\begin{tabular}{|c|r|l|r|}
\hline
$\alpha$ & Intervals & Further widths & $10^{12}K$\\
\hline
$0.400$ & 307 & $900,1190,1760,2600$ & 6512102609112\\
$0.455$ & 307 & $900,1190,1760,2600$ & 6502920805718\\
\hline
\end{tabular}
\caption{Upper estimates for pairs of primes.}
\label{tab:pair}
\end{table}
Rounding up at denominator $10^6$ gives the claim.
\end{proof}

\begin{definition}[Cost of excluded pairs]\label{def:pair_charge}
For $3/5\le b\le a:=2/3$ and $c:=455/545$ put
\[
 P(b):=6.535364\log\frac ab+6.512103\log\frac ca+6.502921\log\frac1c .
\]
\end{definition}

\begin{lemma}\label{lem:pair_charge}
For $b$ in Definition~\ref{def:pair_charge}, the count in Lemma~\ref{lem:weight_master} satisfies $\limsup Q_b(N)/H_N\le P(b)$.
\end{lemma}
\begin{proof}
For $r\le q$ let $u:=\log r/\log(rq)$ and $v:=u/(1-u)$.
Lemma~\ref{lem:weight_master} gives the mass element $\d u/(u(1-u))=\d v/v$
on $b<v\le1$. The thresholds $a,c$ correspond to $u=0.400,0.455$.
Discard $rq<N/(\log N)^{12}$ at cost $o(H_N)$ in the count.
The prime exponents to base $N$ are now $u+o(1),1-u+o(1)$.
On compact subintervals of $(a,c)$ and $(c,1]$ apply
Lemma~\ref{lem:pair_sieve_constants} with $\alpha=0.400,0.455$, respectively.
On $(b,a)$ and arbitrarily narrow boundary strips use Lemma~\ref{lem:weight_switch_price}.
Let the widths of the strips tend to zero. Integration gives $\limsup Q_b(N)/H_N\le P(b)$.
\end{proof}

\subsection{Medium variables in the signed estimate}\label{subsec:one_prime_signed}

\begin{definition}[Medium exponents for one prime]\label{def:one_prime_medium}
Apply Lemma~\ref{lem:fixed_prime_decomposition} to the prime in the marked count. Call an exponent tiny if it is below $2\zeta$. For $T\le F<0.625$ let $G$ be a union of intervals on which the placements satisfy Lemma~\ref{lem:group_discrepancy_bound}. At a left endpoint of zero require this only from $2\zeta$ onwards.
\end{definition}

\begin{lemma}\label{lem:one_prime_medium}
In Definition~\ref{def:one_prime_medium}, it suffices that $[a,b]\subseteq G$ with
$0\le2a<b$, $3b>1$ and $a+3F/2<1$.
\end{lemma}
\begin{proof}
Suppose a nonempty subset of the non-tiny exponents has sum $n\in[a,b]$. Its product may supply $U$. Indeed $n<1/2$ by the placement tests. Each M\"obius factor has exponent at most $1/3+o(1)$, and any larger factor is smooth or logarithmic. Thus Lemma~\ref{lem:fixed_medium_extension} applies to each factor. Freeze all but one and invert the frozen product in the progression when it is a unit. Otherwise both the count and its coprime mean vanish. Summing over the frozen variables gives the progression estimate on each subinterval of the product. The divisor moment and truncation argument in the proof of Lemma~\ref{lem:non_tiny_product_selection} uses only roughness, a bounded number of factors and Lemma~\ref{lem:group_divisors}. It applies to the present convolution of at most six factors. This gives the coefficients required by Lemma~\ref{lem:group_discrepancy_bound}.

Otherwise the non-tiny exponents below $a$ have sum less than $a$ when $a>0$, since the first partial sum reaching $a$ would be below $2a<b$. For $a=0$ there are none. The tiny exponents sum to at most $12\zeta$. Since the total exponent is $1+o(1)$, one or two factors remain above $b$. They are smooth or logarithmic by $3b>1$. Their complement has length $M\le x^{a+12\zeta+o(1)}$. For sufficiently small $\zeta$ we have $Mx^{3F/2}\le x^{1-\eta}$ for some $\eta>0$. Lemma~\ref{lem:fixed_long_variables} applies to either number of remaining factors.
\end{proof}

\begin{lemma}\label{lem:one_prime_trials}
For one prime, Lemma~\ref{lem:one_prime_medium} applies to the interval unions specified below.
With the complementary square assume $\lambda-s>0.37$.
\end{lemma}
\begin{proof}
In the notation of Definition~\ref{def:state}, without the complementary square take the union over all sums $q_0$ of unselected positions of
\[
 (q_0,q_0+\min\{P,\delta\}),\qquad P=\lambda-m_0,
\]
using $q_0+P$ as right endpoint if $s\le0.23615$. Each interval supplies its own initial assignment. The selected positions form group two, those of sum $q_0$ form group one, and the rest form group three. In fact,
\[
 q_0<n,\qquad n+(m_0-s-q_0)<\lambda-s.
\]
Hence these positions already fit the two capacities in Lemma~\ref{lem:high}. Only the later primes require the square test for insertion. Lemma~\ref{lem:high} applies for all $T\le\lambda$. Use Lemma~\ref{lem:one_prime_medium} with $F=\sup\lambda$ on this union.

With the complementary square and $\lambda-s>0.37$, use Lemma~\ref{lem:group_high} for $T>F$. For $T\le F$ combine the intervals of Lemmas~\ref{lem:greedy} and~\ref{lem:ordinary_partition_intervals} and apply Lemma~\ref{lem:one_prime_medium} at $F$. The choices depend only on lengths, so Lemma~\ref{lem:group_boxes} applies in both cases. Even without the complementary square the first square still holds, giving the bound $3\lambda/4<1/2$ for at most two rough positions.

For the marked densities, the ordinary continuations satisfy the later squares by the cube argument in the proof of Lemma~\ref{lem:admissible_summary}. They preserve each initial correction range by the ratio calculation in Lemma~\ref{lem:improved_signed_estimates}, since $2\lambda\le1+s\le1+m_0$. Lemma~\ref{lem:fixed_sharp_endpoint} supplies the sharp prime endpoint.
\end{proof}

\begin{lemma}\label{lem:one_prime_buchstab}
In Lemma~\ref{lem:weight_physical} one may use $c_\omega=0.5616$ when $m+4w<1$.
\end{lemma}
\begin{proof}
Put $c:=0.5616$, $C_*:=0.567144$, and $f(y):=(1+\log(y-1))/y$ for $2\le y\le3$. This function is concave since
\[
 y^3f''(y)=2(1+\log(y-1))-2y/(y-1)-y^2/(y-1)^2<0 .
\]
Write $E(y):=y(\omega(y)-c)$. Define
\[
 A_0:=1+\log 2-3c,\qquad
 A_{j+1}:=A_j+\frac{f(2+(2j+1)/24)-c}{12}
 \quad(0\le j<12).
\]
Integration of $E'(y)=\omega(y-1)-c$ and the midpoint inequality give $E(3+j/12)\le A_j$. On each following interval of length $1/12$ use $E'\le C_*-c$ by Lemma~\ref{lem:weight_physical}. Thus for $4\le y\le5$,
\[
 E(y)\le A_{12}+
 \sum_{j=0}^{11}\frac{[A_j+(C_*-c)/12]_+}{36+j}
 <-0.000488+0.000407<0 .
\]
For the two numerical bounds substitute, with $v=(u-1)/(u+1)$,
\[
 \log u\le 2\sum_{j=0}^8\frac{v^{2j+1}}{2j+1}
      +\frac{2v^{19}}{19(1-v^2)}\qquad(1\le u\le2).
\]
Integration on successive unit intervals gives $E(y)\le0$ for all $y\ge4$. Apply Lemma~\ref{lem:weight_physical} with this bound.
\end{proof}

\begin{definition}[Additional trials on a box]\label{def:one_prime_rules}
Put $\epsilon_1:=10^{-6}$. Let $\underline u,\bar u$ be the endpoints of a subset sum $u$ on the box. Use $k(v)$ for the least integer $7\le k\le512$ with $v+8\epsilon_1<u_k$ when $v<1/4-10\epsilon_1$. Omit any trial needing an undefined index. Round capacities and differences $D_k$ down in units of $10^{-10}$.
\end{definition}

\begin{definition}[Selected positions]\label{def:one_prime_selection}
With $k(v)$ from Definition~\ref{def:one_prime_rules}, for $2\le h\le5$ prescribed positions take a nonempty selection of sum $s$ with $\bar s<0.249780$. For $k:=k(\bar s)$ require the first square throughout at $\underline\lambda$, where
\[
 \lambda:=(1+s)/2-8\epsilon_1,\qquad
 \delta:=D_k(\bar s)-8\epsilon_1,\qquad
 F:=\bar\lambda-\delta+4\epsilon_1,\qquad P_-:=\underline\lambda-m_+ .
\]
\end{definition}

\begin{definition}[Interval test]\label{def:one_prime_criterion}
Bound left endpoints from above and right endpoints from below. Contract each end by $5\epsilon_1$ except at zero. Remove empty intervals and those starting at or above $0.45$. At modulus bound $F_0$ accept a component $[a,b]$ of the closed union if
\[
 b>0.333345,\qquad 2a+\epsilon_1<b,\qquad
 a<1-3F_0/2-16\epsilon_1 .
\]
\end{definition}

\begin{lemma}\label{lem:one_prime_union_test}
For Definition~\ref{def:one_prime_selection}, the test of Definition~\ref{def:one_prime_criterion} on the intervals of Lemma~\ref{lem:one_prime_trials} suffices for the marked densities.
\end{lemma}
\begin{proof}
The three inequalities imply Lemma~\ref{lem:one_prime_medium}. If the complementary square fails, use $F_0=\bar\lambda$ and the intervals of Lemma~\ref{lem:one_prime_trials}, with $P_-$ in place of $P$.

If both squares hold, retain the previous choices for $\bar s\le0.23615$. Otherwise $\lambda-s>0.37$, even after the decrease below. Only $T\le F$ needs a test, with $F_0=F$. If $F<m_--8\epsilon_1$ this case is empty. For each initial sum $q_0$ use
\[
 D_0:=\delta,\quad R_0:=2\bar\lambda+2\bar s-105/64+6\epsilon_1 .
\]
Apply Definition~\ref{def:group_use} with $P_-$ for the available length and $\min\{\bar t_h,(\bar\lambda-m_-)/2\}$ for the rejection test, rounding $(R_0-D_0)/2$ upwards. Take the resulting interval of Lemma~\ref{lem:greedy}.

If $D_0<\min\{P_-,R_0\}$, also use the following reassignments. Scan nonempty first groups in increasing order of $\sum_{i\in I}2^{i-1}$ and subsets of their complement for the second group in decreasing order. Cancel common positions in the change $v$ of first sum. Require
\[
 \underline v\ge-0.008,\qquad \bar v+5\epsilon_1<D_0,\qquad
 \underline{s'}\ge\bar s-2\underline v,\qquad \overline{s'}<0.249770 .
\]
For $\overline{s'}\le0.23615$ the entire length $P_-$ works. Otherwise apply Lemma~\ref{lem:exchange} with $j=k(\overline{s'})$ and $\epsilon=8\epsilon_1$. Stop after a first group giving $D_0\ge\min\{P_-,R_0\}$. Repeat the scan once if $D_0$ increased and is still below this minimum. Use Lemma~\ref{lem:greedy} again with the updated bounds.

Include the first two rows of Definition~\ref{def:ordinary_capacity} for each partition with
\[
 V^-:=\min\{(1+\underline{s_1})/2,C_{k(\overline{s_1})}-2\overline{s_1}\}
 \ge F+6\epsilon_1,
\]
taking $V^-=1/2$ at $s_1=0$. Use $V^-$ as the capacity and $\max\{0,F-\underline{s_1}-\underline{\rho_1}+5\epsilon_1\}$ as the second left endpoint before contraction. For the third row use $u=F-\underline{q_1}-\underline{\rho_1}$ and $j=k(u)$. These choices give inner intervals by Lemma~\ref{lem:ordinary_partition_intervals}.

If this last union fails with $h\le4$, decrease $\lambda$ by $0.0022$ and repeat the calculation for both squares when they still hold and the new minimum level exceeds the retained mean of the two endpoint levels. The bounds for $P_-$ and $F$ decrease by the same amount. All tests therefore use the margins of Lemma~\ref{lem:one_prime_trials}.
\end{proof}

\begin{lemma}\label{lem:one_prime_gain}
For each indicated list $I$ the estimate $p$ below satisfies
$\liminf \varepsilon_I R_N(m_I)\ge\varepsilon_I p$. Here we take $I\in\mathcal I$.
\end{lemma}
\begin{proof}

Keep the subdivisions, tolerances and stopping tests of Lemma~\ref{lem:improved_signed_estimates}. At each position apply Lemma~\ref{lem:one_prime_union_test} after the previous choices, considering all nonempty selections in increasing order of $\sum_{i\in I}2^{i-1}$. Skip the trials when the greater of the retained mean endpoint level and the largest first square expression at the upper endpoints is at least $0.624980$. For $\bar s<0.236145$ omit a selection if
\[
 \underline s<0.185\qquad\text{or}\qquad
 2\bar t_1+\bar s\le(1+\underline s)/2-10\epsilon_1 .
\]
Retain a new level only when it strictly increases the mean of the two endpoint levels. For repeated intervals use the smaller endpoint level. The additional levels are affine with slopes at most $1/2$ or constant. On a repeated interval the decrease only reduces the set of moduli, so the original capacities and threshold $F$ still apply. The endpoint estimates and the recursion of Lemma~\ref{lem:weight_box_recurrence} therefore remain valid.

In the second upper estimate of Definition~\ref{def:weight_initial_cost} use Lemma~\ref{lem:one_prime_buchstab} if $m_++4\sup t<1$. Use $K=6.497$ when the first or second prescribed interval lies in $[0.04,0.335]$. The corresponding prime remains a factor of every complete product in the proof of Lemma~\ref{lem:weight_physical}, so Lemma~\ref{lem:known_coefficient} applies. The boundary strips at the endpoints have vanishing mass by Lemma~\ref{lem:weight_switch_price}. Elsewhere keep $K=6.54$.

The directed rounding of Definition~\ref{def:weight_rounding} preserves the required inequality.
\end{proof}

\subsection{An auxiliary weight for the original prime}\label{subsec:auxiliary}

\begin{definition}[Prescribed marks]\label{def:aux_mark_box}
For one to three marks as in Definitions~\ref{def:weight_regions} and~\ref{def:weight_box_level}, put $[l,h]:=[l_1,h_1]$, $\delta:=10^{-6}$ and $e:=1-\lambda-5\delta$.
Require $0.286\le l<h\le0.338160$, $m_+<0.497$, $1/2<\lambda\le0.535$ and the strict full square tests after the first mark.
\end{definition}

\begin{definition}[Medium ranges]\label{def:medium_exponent_ranges}
In Definition~\ref{def:aux_mark_box}, if $h\le0.3124$, put $(a,b):=(0.17,0.333)$ and require $14\lambda+5h<9$, $2\lambda-1<l/3$ and $2\lambda+3h<2$.
Otherwise require $l\ge0.31$ and take $a:=0.12$, with $b:=0.333$ for $h<0.33295$ and $b:=0.339$ for $h\ge0.33295$.
\end{definition}

\begin{lemma}\label{lem:gap_place}
For the finite approximations of Lemma~\ref{lem:fixed_sieve_refinement} in Definition~\ref{def:medium_exponent_ranges}, a medium exponent
$n\in[\eta,a]\cup[b,e]$ is admissible for fixed sufficiently small $\eta>0$.
\end{lemma}
\begin{proof}
Use the exponents $q,s,\rho$ of Definition~\ref{def:medium_sequences},
with $B=n+\rho$, $d=n-q$ and $T=q+s+\rho\le\lambda$.
Reserve $\epsilon>0$ sufficiently small compared with $\eta$ and all strict margins.
Each later position satisfies the square test by the cube conditions
as in the proof of Lemma~\ref{lem:weight_sieve_support}, taking the zero lower estimate at residual parameter
at most two. With at most two large modulus factors the exponent is
at most $(0.33816+0.535)/2<1/2$ before inserting the small primes.
The estimates below allow the perturbations of Lemmas~\ref{lem:modulus_slot_normalization} and~\ref{lem:medium_product_reduction}.

For $b\le n\le e$, put the largest mark in group one.
Use capacities $n-\epsilon$ and $\lambda-n+\epsilon$ for groups one and two,
leaving group three empty. The two free spaces have total $\lambda-t_1$.
Each next factor fits since the sum of the remaining spaces exceeds twice
its size. Here $B=n$, $s\le0.202+\epsilon$ and
$2B+s\le n+\lambda+\epsilon<1$.

For $n\le a=0.12$, put the largest mark alone in group three.
Use capacities $n-\epsilon$ and $\lambda-t_1-n+\epsilon$ for groups one
and two. These are positive since $t_1+n\le0.45816$. The same argument
packs all remaining factors. We have
\[
 s\le0.225+\epsilon,\qquad
 2B+s\le\lambda+t_1+n+\epsilon\le 0.99316+\epsilon<1.
\]
In both cases Lemma~\ref{lem:group_discrepancy_bound} applies since $q<n$, $s<0.23615$ and
$T\le0.535$. The second group is squarefree with prime factors above a
fixed power after discarding repetitions and putting the small-prime
coefficient in group three as in Lemma~\ref{lem:modulus_slot_normalization}.

For $n\le a=0.17$, put the first mark in group two.
Use capacities $n-\epsilon$ and $\lambda-t_1-n+\epsilon$ for groups
one and three, which are positive since $\lambda-t_1>0.187$.
Here $B+s\le\lambda+\epsilon$, with $s=t_1$. Thus
\[
 \begin{aligned}
 2B+s&\le 2\lambda-l+2\epsilon<1,&
 2B+2s-1&\le 2\lambda-1+2\epsilon<s/3,\\
 14B+19s-4d&\le14\lambda+5h+14\epsilon<9,&
 2B+5s-d&\le 2\lambda+3h+2\epsilon<2 .
 \end{aligned}
\]
Group two consists of a single prime. We have $T+n\le0.705$.
After changing to the local scale, $s$ is at most $0.3124+o(1)$.
The proof of Lemma~\ref{lem:longer_product_distribution}(ii) applies up to $s=0.313$,
since the last exponent there is bounded by
$(3+5(7/32)/6)0.313-1<0$ and the other inequalities have fixed margins.
This gives the required estimate.
\end{proof}

\begin{definition}[Support of the auxiliary weight]\label{def:aux_domain}
Fix a sufficiently large $L$. For $N/(\log N)^L\le x<N$ set $y_i:=\log p_i/\log x$ for the prime factors $p_i$ of $x$. With $a,b,e$ from Definition~\ref{def:medium_exponent_ranges}, let $\mathcal X$ consist of the squarefree $x$ in this range with all $p_i\ge N^a$ and no subset sum of the $y_i$ in $[b,e]$.
\end{definition}

\begin{definition}[Auxiliary weight]\label{def:auxiliary_weight}
For $x\in\mathcal X$ of Definition~\ref{def:aux_domain} put
\[
 G(x):=1-\sum_{y_i<b}(1-2\mathbf1_{y_i>0.333})
       +\sum_{i<j}\mathbf1_{y_i+y_j<b}
       +\frac12\sum_{d\mid x}\mathbf1_{x^e<d<x^{1-e}} .
\]
Put $G:=0$ elsewhere and $F(x):=G(x)-\mathbf1_{\mathbb P}(x)\mathbf1_{N/(\log N)^L\le x<N}$.
\end{definition}

\begin{lemma}\label{lem:auxiliary_weight_nonnegativity}
The weight $F$ is nonnegative for all sufficiently large $N$.
\end{lemma}
\begin{proof}
On the trimmed range $G$ is one on primes. A composite excluded by a subset sum or
by a prime below $N^a$ has weight zero.
For an included composite with $k$ factors let $j$ count the exponents above $e$ and $r$ those in $(0.333,b)$. There are $2^{k-1}-1$
unordered proper splits. In each split missed by the last sum of
Definition~\ref{def:auxiliary_weight}, exactly one side has size below $b$.
It is a singleton or pair since $3a>b$. Conversely every such short
singleton or pair gives one missed split. Thus
\[
 G(x)=2^{k-1}-2(k-j)+2r .
\]
For $k=2$ we have $j\ge1$ since $2b<1$. For $k=3$ either $j\ge1$
or $r\ge1$, since $3\cdot0.333<1$. For $k\ge4$ we have
$2^{k-1}\ge2k$. Hence $F(x)\ge0$ in all cases.
\end{proof}

\begin{lemma}\label{lem:rough_long}
For the moduli of Lemma~\ref{lem:gap_place}, Lemma~\ref{lem:fixed_long_variables} allows $N^a$-rough long variables if the length inequality has a fixed power saving.
\end{lemma}
\begin{proof}
We give the proof for two variables. For one variable omit the second
label. Put $z:=(2N)^{1/(\log\log(2N))^3}$.
We may omit a square of a prime above $z$ in the product. The number
of such integers is $O(N/z)$, and the multiplicities are divisor bounded.
Throughout this proof a set of size $O_A(N(\log N)^{-A})$ for arbitrarily
large $A$ may be discarded in both the residue sum and the mean.
Any diagonal $x=N$ introduced by enlarging the boxes costs
at most $N^{0.535+o(1)}$ by counting the moduli with their divisor bounds.
Off this diagonal the residue sum has the additional divisor weight
$\tau(N-x)^{O(1)}$ and the sum of the absolute mean coefficients is
bounded by a power of $\log N$. Apply Cauchy's inequality and
Lemma~\ref{lem:group_divisors} as in the proof of Lemma~\ref{lem:non_tiny_product_selection}.

First use inclusion and exclusion on each variable for primes at most $z$,
stopping at $r=\lfloor(\log\log N)^2\rfloor$. The error for one
variable is bounded by its number of $r$-element subsets of such prime
divisors. Before divisor weights the corresponding sum is at most
\[
 \frac{N}{r!}(\sum_{p\le z}1/p)^r\ll_A N(\log N)^{-A}.
\]
All retained small divisors have product at most $z^{2r}=N^{o(1)}$.

For primes in $(z,N^a)$ expand in strictly decreasing order across
the two variables, labelling each selected prime by the variable it
divides. Stop a branch when the selected product $U'$ first reaches
$N^\eta$, with $2\eta<\min\{a,\nu\}$ for $\nu$ from Definition~\ref{def:fixed_long_factors}. At this crossing keep the condition of
having no prime in $(z,P^-(U'))$ on the remaining variables, where
$P^-$ denotes the least prime factor. Indeed, summing over
all extensions of the selected decreasing prefix gives exactly
this condition, with the sign of the prefix. In a branch with
no crossing the selected product is below $N^\eta$ and no condition
remains. Absorb it and the small divisors in the complementary product
in Lemma~\ref{lem:fixed_long_variables}. Choose $\eta$ small enough to preserve the length inequality. The remaining long factors still have lengths at least $N^{\nu/2}$ for large $N$.

In a crossing branch $N^\eta\le U'\le N^a$ since, if there are at least two
selected primes, the last is below $N^\eta$. Divide each long
variable by its assigned product. Use $U'$ as the medium variable
in Lemma~\ref{lem:gap_place}. To separate the coefficients, partition
lengths, both assigned products and $P^-(U')$ into intervals of
relative width $(\log N)^{-D}$, with $D$ sufficiently large.
For the condition on remaining primes, a boundary error requires two
primes $p,q>z$ at relative distance $O((\log N)^{-D})$, costing before
divisor weights at most
\[
 N\sum_{z<p\le N}\frac1p
 \sum_{|q-p|\ll p(\log N)^{-D}}\frac1q
 \ll N((\log N)^{1-D}+1/z).
\]
For a boundary on an original long variable of size $Y$ the reciprocal
sum over the boundary interval is $O((\log N)^{-D}+1/Y)$.
Here $Y$ exceeds a fixed power of $N$. Conditions comparing a divisor
with a power of the product are handled by freezing the other
variables and solving for a long variable. Lemma~\ref{lem:group_divisors} absorbs the
divisor weights on these errors by increasing $D$.

The coefficient of $U'$ is bounded by $\tau(U')^2$ and is supported
on $z$-rough integers. To verify Definition~\ref{def:medium_sequences}, sum separately for
each label of the largest selected prime $p$. Freeze all other
primes and their labels, writing $U'=pv$. For $v>1$ the crossing
condition is $pv/P^-(v)<N^\eta\le pv$. Together with the ordering,
assignment and interval restrictions this gives an interval in $p$.
For $v=1$ the least prime is $p$ itself. Apply Lemma~\ref{lem:prime_coefficients} to the
free prime on dyadic subintervals and sum over $v$, using
$\sum_{v\le N}\tau(v)^2/v\ll(\log N)^4$.
Take $P\le p\le 2P$ and apply that lemma at scale $P^3$, so that
$P$ exceeds a fixed power of the local scale. Since
$\log P\gg\log N/(\log\log N)^3$, increasing the local saving gives
any required power of $\log N$.
A nonunit frozen product makes both progression terms vanish.
The moment and truncation argument of Lemma~\ref{lem:non_tiny_product_selection} applies to this
coefficient since it uses only the divisor bound and rough support.
The complementary coefficients are divisor bounded. There are
only logarithmic powers of boxes, giving the required saving.
\end{proof}

\begin{lemma}\label{lem:auxiliary_weight_discrepancy}
For each fixed finite sieve approximation of Lemma~\ref{lem:fixed_sieve_refinement} at the level $\lambda$ of Definition~\ref{def:aux_mark_box}, the progression discrepancy for $G$ is $o(H_N)$.
\end{lemma}
\begin{proof}
Fix the mesh and small-prime support in Lemma~\ref{lem:fixed_sieve_refinement}. The remaining modulus primes exceed a fixed power of $N$, so the number of their positions is bounded.
For moduli with at most two large primes, use the gap below $1/2$ in Lemma~\ref{lem:gap_place}. Factor $x$ completely,
use the bounded number of factors above $N^a$ and apply Lemma~\ref{lem:fixed_classical_level}
on each product region before expanding the roughness restrictions.
For the other moduli first omit the subset exclusion. In the constant, singleton and
pair terms of $G$, the designated prime product has size at most
$N^b$. The remaining integer is one long variable since
$b+\lambda\le0.874<1$. The last term has two long variables
with complementary length one, and $3\lambda/2<1$. Apply
Lemma~\ref{lem:rough_long} to the remaining integers in these
four terms. The squarefree restriction may be removed here at
cost $o(H_N)$, by the square estimate in its proof.
The endpoint conditions on $x$, on the designated primes and on
the final split separate by the same interval argument. The omitted
range $x<N/(\log N)^L$ costs $o(H_N)$ for $L$ sufficiently large
by Lemma~\ref{lem:group_divisors}.

Now restore the exclusion. Factor the removed integers completely
and order their prime factors. There are at most eight, all at least
$N^a$. Partition by the inequalities of Definition~\ref{def:auxiliary_weight}
and choose the first subset in a fixed order with sum in $[b,e]$.
Its product supplies the medium variable by Lemma~\ref{lem:gap_place}.
Indeed Lemma~\ref{lem:prime_coefficients} supplies the progression estimate for a single
prime, and freezing the other primes gives it for their product as
in Lemma~\ref{lem:non_tiny_product_selection}. The inequalities separate on logarithmically fine
boxes. For a boundary on a subset product, fix the complementary
product and apply the reciprocal interval bound from the proof of
Lemma~\ref{lem:rough_long}. Replacing $\log x$ by $\log N$ in the
placement changes the exponent by $o(1)$ within the fixed margins.
For these bounded prime products use Lemmas~\ref{lem:modulus_slot_normalization} and~\ref{lem:medium_product_reduction}.
For the crossing terms of Lemma~\ref{lem:rough_long}, Lemma~\ref{lem:modulus_slot_normalization}
normalizes only the modulus factors. The medium estimates apply
directly to the two coefficients verified there, independently of the
number of prime divisors of $U'$.
\end{proof}

\begin{definition}[Mass bound]\label{def:aux_mass_bound}
In Definition~\ref{def:medium_exponent_ranges}, put $J:=2\log((1-e)/e)+J_0$, where $J_0:=0$ for $a=0.17$. For $a=0.12$ take $J_0:=0.049$ if $b=0.333$ and $J_0:=0.162$ if $b=0.339$.
\end{definition}

\begin{lemma}\label{lem:auxiliary_weight_mass}
With $J$ from Definition~\ref{def:aux_mass_bound}, we have $\limsup (\log N/N)\sum_{x<N}F(x)\le J$.
\end{lemma}
\begin{proof}
Apply the prime product integral from the proof of Lemma~\ref{lem:weight_angular} to the finitely many
regions of Definition~\ref{def:auxiliary_weight}. In the notation of
Lemma~\ref{lem:auxiliary_weight_nonnegativity}, the case $j=2$ requires $k=2$ since
$2e+a>1$. Its weight is two and its integral without the weight is
$\int_e^{1/2}\d y/(y(1-y))=\log((1-e)/e)$.

For $a=0.17$, a pair of exponents below $b$ has sum greater than $b$
and hence greater than $e$. Thus there cannot be two such exponents
and one above $e$ together with a fourth factor. Five factors below
$b$ are impossible since two disjoint pairs and one remaining exponent
would exceed $2e+a$. The cases with $j\le1$ left by these restrictions
have weight zero by Lemma~\ref{lem:auxiliary_weight_nonnegativity} and $3b<1$.

For $a=0.12$, every triple has sum greater than $b$ and hence greater
than $e>0.464$. The smallest triple has sum at most $3/k$, so $k\le6$.
For $k=6$ every pair has sum below $b$, since otherwise the remaining
four contain a triple of sum at most $3(1-e)/4<e$.
We record the upper sums for $j=0,1$, rounded up in millionths after
summing at each length.
\begin{table}[H]
\centering
\begin{tabular}{|c|r|r|r|r|r|r|}
\hline
$b$ & $k=2$ & $k=3$ & $k=4$ & $k=5$ & $k=6$ & Total\\
\hline
$0.333$ & $0$ & $0$ & $47009$ & $13$ & $2$ & $47024$\\
$0.339$ & $54315$ & $41251$ & $64695$ & $200$ & $4$ & $160465$\\
\hline
\end{tabular}
\caption{Upper bounds for the additional mass after removing the two large factors.}
\label{tab:gapcost}
\end{table}

Use the following finite sums for the upper bounds on the masses.
In thousandths subdivide $[120,333]$ and $[333,1000b]$ separately
from the left with width $5$, shortening the last interval.
Order the first $k-1$ intervals $[l_i,h_i]$ from left to right,
allowing repetitions. The last exponent is determined by the sum.
Enclose it by $[l_k,h_k]$ obtained by intersecting
$[1000-\sum_{i<k}h_i,1000-\sum_{i<k}l_i]$ with
$[464,1000]$ for $j=1$ or $[l_{k-1},1000b]$ for $j=0$.
Discard empty or degenerate intervals. Discard a box if any pair
interval lies in $[1000b,464]$. At $k\ge5$ discard also if the first
three upper endpoints sum to at most $464$. At $k=6$ discard if two
of the first five lower endpoints sum to at least $1000b$.
Let $r'$ count the first $k-j$ upper endpoints above $333$.
With multiplicities $m_I$ among the first $k-1$ intervals, sum
\[
 [2^{k-1}-2(k-j)+2r']_+\,
 \frac{1000}{l_k\prod_I m_I!}\prod_{i<k}\frac{h_i-l_i}{l_i}.
\]
This bounds the integrand by its reciprocal endpoint bounds and drops
only the order condition between the last two variables on a shared
interval. The two totals give the claimed allowances.
\end{proof}

\begin{definition}[Errors for the auxiliary weight]\label{def:aux_errors}
Let $E_\pm(\lambda)$ be the uncorrected fixed-cutoff errors of Definition~\ref{def:weight_initial_cost} on a box as in Definition~\ref{def:medium_exponent_ranges}.
\end{definition}

\begin{lemma}\label{lem:auxiliary_count_error}
In Definition~\ref{def:aux_errors} we may bound the marked prime count with error $E_\pm(\lambda)+J(E_\pm(\lambda)+E_\mp(0.499999))$.
\end{lemma}
\begin{proof}
Put $A_N:=(\log N/N)\sum_{x<N}F(x)$. By
Lemma~\ref{lem:auxiliary_weight_mass}, $\limsup A_N\le J$. The prime number
theorem gives $G$ mass $1+A_N+o(1)$ in the same units.
Use the sieve on the complementary integer $N-x$ with the prescribed
marks. For any $\xi>0$ take the finite approximations of Lemma~\ref{lem:fixed_sieve_refinement} with normalized mean error at most $\xi$.
For an upper bound attach the upper small-prime weight to positive terms and the lower weight to negative terms. Reverse these choices for a lower bound. Lemmas~\ref{lem:fixed_sieve_signs} and~\ref{lem:auxiliary_weight_nonnegativity} justify these inequalities for both $G$ and $F$.
For $G$ use Lemma~\ref{lem:auxiliary_weight_discrepancy}. For $F$ use Lemma~\ref{lem:fixed_classical_level}
on each of its finitely many prime product regions, separating sharp
boundaries as in Lemma~\ref{lem:auxiliary_weight_discrepancy}. In the coprime mean, the
terms with $(x,d)>1$ are negligible for both weights. Indeed each
common prime exceeds $N^a$, so for a given $d$ the exceptional
count is $O(\tau(d)N^{1-a})$, and the sum of the mean weights
including this divisor factor is at most a power of $\log N$.
Prime factors of $N$ in $x$ cost $O(N^{1-a}\log N)$ before divisor
weights. Thus the sieve means of Lemmas~\ref{lem:fixed_sieve_signs} and~\ref{lem:fixed_euler_means} are multiplied
by $1+A_N+o(1)$ and $A_N$, respectively, up to normalized errors $O((1+A_N)\xi)$.
Since $\limsup A_N\le J$, these errors tend to zero on first letting $N\to\infty$ and then $\xi\to0$.
For residual parameter at most two
use zero below and decrease the cutoff to parameter $2+\epsilon$
above as in Lemma~\ref{lem:fixed_defect_bounds}, then let $\epsilon$ decrease to zero.

By Lemma~\ref{lem:auxiliary_weight_nonnegativity} both weights are nonnegative. Subtract
the opposite estimate for $F$ from the estimate for $G$.
Their reference densities cancel to $(1+A_N-A_N)C/w=C/w$.
The errors are nonnegative upper bounds and $\limsup A_N\le J$, which proves
the assertion after averaging over the marks.
\end{proof}

\begin{lemma}\label{lem:auxiliary_marked_estimates}
For each indicated list $I$ the estimate $p$ below satisfies
$\liminf \varepsilon_I R_N(m_I)\ge\varepsilon_I p$. Use lists in $\mathcal I$ of lengths one to three with largest label in $[24,27]$.
\end{lemma}
\begin{proof}
Use all lists of length $k\in\{1,2,3\}$ whose largest label is
$24,25,26$ or $27$. Recompute their bounds as in Lemma~\ref{lem:improved_signed_estimates}, with
the initial widths of Definition~\ref{def:weight_mark_prices} changed to $40,75,240$ millionths,
respectively. For the initial error at cutoff $w=0.04$ take the
minimum with the following additional choices before applying
the stopping rules. They apply only to the initial count, and no continuation uses the new levels.

When $h\le0.3124$ start at the level
\[
 \min\{(9-5h)/14,1/2+l/6,1-3h/2,l+0.2499,0.535\}-15\delta ,
\]
rounding each entry down to a multiple of $10^{-10}$.
Otherwise start at $0.535$. Decrease by $0.004$ at a time.
Apply Definition~\ref{def:medium_exponent_ranges} and require the level to exceed both
retained endpoint levels and, for $k\ge2$, $m_++h_k$.
For the lower estimate require $\lambda-m_+>2w$.
Omit the trials for an initial error below $10^{-8}$.
Stop if the new uncorrected error reaches the least error so far.

Use Lemma~\ref{lem:auxiliary_count_error} and Definition~\ref{def:weight_rounding} with zero corrections
for both new errors. For a lower estimate whose minimum parameter
is at most two, use $C/w$ as the error throughout. Omit unavailable
upper estimates. For $2\log((1-e)/e)$ use twice the upper bound
\[
 2z+\frac{2z^3}{3(1-z^2)},\qquad z:=1-2e,
\]
obtained by bounding the tail of the series for the logarithm.
Round $z$, its square and the last fraction upwards at scale $10^{12}$.
Round the product of $J$ with the error sum upwards at the same scale.
\end{proof}

\begin{definition}[Additional marks]\label{def:extra_marks}
For one to three marks use $[l,h]$, $m_+$ and $\delta=10^{-6}$ as in Definition~\ref{def:aux_mark_box}.
Require $0.264\le l<h\le0.3612$, $m_+<0.497$ and the strict full square tests after the first position.
\end{definition}

\begin{definition}[Additional placements]\label{def:extra_placements}
In Definition~\ref{def:extra_marks} take $0.12\le a\le0.16$, $0.333\le b\le0.362$, $1000b\in\mathbb Z$ and $h<b<3a$.
Require $0.5\le\lambda\le0.5699$, $2\lambda<0.8541+l$, $\lambda+h+a<1$ and $2e+a>1$ for $e:=1-\lambda-5\delta$.
\end{definition}

\begin{lemma}\label{lem:extra_placements}
The conclusion of Lemma~\ref{lem:gap_place} holds under Definition~\ref{def:extra_placements}.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:gap_place}. Take $\epsilon>0$ sufficiently small compared with $\eta$ and all fixed margins. When there are at least two large modulus primes, the square at the second position bounds the sum of the first two exponents by $(0.3612+0.5699)/2<1/2$. In each of the following assignments the two free spaces initially have total at least $\lambda-t_1$, so every later prime fits by the square test at its position.

For $b\le n\le e$ put the first prime in group one and take capacities $n-\epsilon$ and $\lambda-n+\epsilon$ in groups one and two. Then
\[
 s\le0.2369+\epsilon<u_8,\qquad 2B+s\le n+\lambda+\epsilon<1,\qquad
 B+3s\le3\lambda-2b+3\epsilon<C_8.
\]
Thus the third test in Definition~\ref{def:group_tests} applies.

For $n\le a$ put the first prime in group three. If $n+t_1\ge\lambda-0.2361$, take the capacities $n-\epsilon$ and $\lambda-t_1-n+\epsilon$ in groups one and two. The second is positive since $t_1+a<1-\lambda\le\lambda$. Hence $s\le0.2361+\epsilon$ and
$2B+s\le\lambda+t_1+n+\epsilon<1$.

Otherwise leave group one empty. Take capacities $0.2361$ and $0.38195-n-\epsilon$ in groups two and three, including the initial prime in the latter. It fits since $n+t_1<\lambda-0.2361<0.38195-\epsilon$. The sum of capacities is
\[
 0.61805-n-\epsilon>0.85415+t_1-\lambda-\epsilon>\lambda .
\]
Now $s\le0.2361$ and $2B+s\le1-2\epsilon$. In all three cases use Lemma~\ref{lem:group_discrepancy_bound}, with $T\le0.5699$ and the same small-prime assignment as in Lemma~\ref{lem:gap_place}.
\end{proof}

\begin{definition}[Short prime coefficient]\label{def:ramp}
Put $B_0:=1000b$ and $C_0:=\lfloor3(B_0-333)/2\rfloor$. For $B_0=333$ take $d(y):=0$. Otherwise take $d(y):=\min\{2,[2/3+(1000y-333)/C_0]_+\}$.
Use the parameters of Definition~\ref{def:extra_placements} in Definitions~\ref{def:aux_domain} and~\ref{def:auxiliary_weight}, replacing $2\mathbf1_{y_i>0.333}$ by $d(y_i)$.
\end{definition}

\begin{lemma}\label{lem:ramp}
Under Definition~\ref{def:extra_placements} the weight $F$ of Definition~\ref{def:ramp} is nonnegative.
\end{lemma}
\begin{proof}
For an included composite, the count of splits in Lemma~\ref{lem:auxiliary_weight_nonnegativity} gives
\[
 G=2^{k-1}-2(k-j)+\sum_{y_i<b}d(y_i).
\]
Only $k=3$, $j=0$ requires a check, and then $b>0.333$ since the three exponents sum to one. If any summand reaches two the assertion holds. Otherwise summing the three affine lower bounds gives at least $2+1/C_0$, since $\sum_i y_i=1$. Thus $G\ge0$ on composites. On primes in the trimmed range $G=1$, and hence $F\ge0$ everywhere.
\end{proof}

\begin{lemma}\label{lem:ramp_dist}
For the placements of Definition~\ref{def:extra_placements}, the discrepancy in Lemma~\ref{lem:auxiliary_weight_discrepancy} is $o(H_N)$ for $G$ of Definition~\ref{def:ramp}.
\end{lemma}
\begin{proof}

In the proof of Lemma~\ref{lem:auxiliary_weight_discrepancy} the one-variable length condition follows from $b+\lambda\le0.9319<1$ and the two-variable condition follows from $3\lambda/2<1$. Use Lemma~\ref{lem:extra_placements} at each crossing and for the excluded subsets. The additional coefficient is bounded and piecewise affine in $\log p_i/\log x$. Replacing it by its value on each logarithmically fine box has cost $O((\log N)^{-D})$ per term for an arbitrarily large fixed $D$. Lemma~\ref{lem:group_divisors} absorbs the divisor weights. In Lemma~\ref{lem:rough_long} the diagonal costs at most $N^{0.5699+o(1)}$, still $o(H_N)$. Thus Lemma~\ref{lem:rough_long} and the proof of Lemma~\ref{lem:auxiliary_weight_discrepancy} give the required discrepancy.
\end{proof}

\begin{lemma}\label{lem:ramp_mix}
Lemma~\ref{lem:auxiliary_count_error} holds for Definition~\ref{def:ramp} if $\limsup (\log N/N)\sum_{x<N}F(x)\le J$.
\end{lemma}
\begin{proof}
Put $A_N:=(\log N/N)\sum_{x<N}F(x)$. In the proof of Lemma~\ref{lem:auxiliary_count_error},
use Lemma~\ref{lem:ramp} for nonnegativity and Lemma~\ref{lem:ramp_dist} for $G$.
For $F$ the classical estimate applies on the same finite partition, refined at the
breakpoints of $d$. Subtracting the opposite estimate for $F$ leaves reference
density $C/w$ and error bounded in the limit by
\[
 E_\pm(\lambda)+J(E_\pm(\lambda)+E_\mp(0.499999)),
\]
since $\limsup A_N\le J$.
\end{proof}

\begin{definition}[Additional trials]\label{def:ramp_trials}
Put $A:=1000a$, $B_0:=1000b$ and let $E$ be a lower bound for $1000e$. Let $U$ denote an upper bound in millionths for the mass with $j\le1$. Use the following values of $(A,B_0,E,U)$.
\end{definition}

\begin{table}[H]
\centering
\begin{tabular}{|c|r|r|r|r|}
\hline
Trial & $A$ & $B_0$ & $E$ & $U$\\
\hline
1&120&333&440&43000\\
1&130&333&440&21000\\
1&140&333&430&7400\\
1&150&333&430&1700\\
1&160&333&430&180\\
\hline
2&120&333&464&49000\\
2&120&339&464&122000\\
2&120&342&464&157000\\
2&120&345&464&195000\\
2&120&348&465&228000\\
2&120&351&468&261000\\
2&120&353&470&280000\\
2&120&355&472&298000\\
2&120&358&475&320000\\
2&121&362&480&337000\\
\hline
\end{tabular}
\caption{Additional choices for the short primes.}
\label{tab:ramp}
\end{table}

\begin{lemma}\label{lem:ramp_mass}
Each choice in Definition~\ref{def:ramp_trials} with $1000e\ge E$ permits
$J=2\log((1-e)/e)+10^{-6}U$.
\end{lemma}
\begin{proof}
Use the notation of Definition~\ref{def:ramp_trials}. By $2e+a>1$ the case $j=2$ consists of two primes, with the same mass as in Lemma~\ref{lem:auxiliary_weight_mass}. Every sum of three prime exponents exceeds $b$ and hence exceeds $e>3/7$, so $k\le6$. When $j=1$ the remaining four factors of any product of length at least five would contain a triple of sum at most $3(1-e)/4<e$. At $k=6$, if a pair had sum at least $b$, it would exceed $e$ and the remaining four factors would give the same contradiction.

Use the sum in Lemma~\ref{lem:auxiliary_weight_mass} with endpoints $A,B_0,E$ in place of $120,1000b,464$. Replace $2r'$ by $\sum_{i\le k-j}d(h_i/1000)$, which bounds the coefficient by monotonicity. Use width three for the first trial and two for the second, retaining width five for the second trial at $B_0=333$. The upper sums rounded up in millionths at each length and then added are, in row order,
\[
\begin{aligned}
 &42231,20604,7395,1677,177,\\
 &47024,121880,156152,194649,227580,260458,279472,297239,319307,336953.
\end{aligned}
\]
These are below the respective bounds in Definition~\ref{def:ramp_trials}.
\end{proof}

\begin{lemma}\label{lem:ramp_signed}
For each indicated list $I$ the estimate $p$ below satisfies
$\liminf \varepsilon_I R_N(m_I)\ge\varepsilon_I p$. Use the trials only for the lengths and largest labels specified below.
\end{lemma}
\begin{proof}
Compute the errors as in Lemma~\ref{lem:auxiliary_marked_estimates}, with the additional choices of Lemmas~\ref{lem:ramp_mix} and~\ref{lem:ramp_mass}. In each trial use the recursion of Lemma~\ref{lem:improved_signed_estimates}. Apply the auxiliary estimate only at the initial cutoff. At each position after the first require the full square. Retain the same lower bound $1/2$ on the level and the same tests on $m_+$, both retained endpoint levels and the minimum residual parameter for a lower estimate.

First evaluate trial two for lists of length one to three whose largest label is $27$, $28$ or $29$. Use first widths $40,75,240$ millionths respectively. If $h<0.33295$ take the first row of trial two. Otherwise take the smallest remaining $b$ with $h<b$. Start at
\[
 \min\{0.535,1-a-h-20\delta\},
\]
also capping the level at $0.51999$ when $h\ge0.358$.

Then evaluate trial one for lengths one to three with largest label $22$ to $27$, using first widths $40,130,330$ millionths respectively. Require $l\ge0.264$ and $h<0.33295$. For each row of trial one start at
\[
 \min\{(0.8541+l)/2-20\delta,1-a-h-20\delta,L_a\},\qquad
 L_a:=\begin{cases}0.5599 & a<0.14,\\0.5699 & a\ge0.14.\end{cases}
\]
In both trials decrease by $0.004$ at a time, using the stopping rules of Lemma~\ref{lem:auxiliary_marked_estimates}. The starting levels give $1000e\ge E$ on each box by substitution. All the inequalities in Definition~\ref{def:extra_placements} persist as the level decreases down to $1/2$.

After each trial retain the larger signed bound for each list.
\end{proof}

\subsection{Distribution levels for the two auxiliary primes}\label{subsec:final_auxiliary}

\begin{definition}[Parameters]\label{def:final_trial}
Here $b$ denotes the endpoint in Definition~\ref{def:medium_exponent_ranges} or~\ref{def:extra_placements}.
Use the box of Definition~\ref{def:extra_marks} with $1\le k\le4$ marks. Put $w:=0.04$, $\delta:=10^{-6}$
and $v_*:=0.499999$. Put $\Delta:=125\delta$, $v_i:=1/2+i\Delta$
and $e_i:=1-v_i-5\delta$ for $1\le i\le559$. Put $e_0:=1/2$.
\end{definition}

\begin{definition}[Auxiliary weight]\label{def:final_aux}
In Definition~\ref{def:final_trial} take $\lambda:=v_d$ and $e:=e_d$ with $1\le d\le559$.
For $a=0.17$ use $F,G$ of Definition~\ref{def:auxiliary_weight} under Definitions~\ref{def:aux_mark_box} and~\ref{def:medium_exponent_ranges}.
Otherwise use Definition~\ref{def:ramp} under Definition~\ref{def:extra_placements}.
In both cases allow up to four marks.
\end{definition}

\begin{definition}[Partition]\label{def:final_bands}
For $1\le i\le d$ let $F_i$ be the restriction of $F$ to $x=p_1p_2$
with $p_1<p_2$ and $e_i<\log p_1/\log x\le e_{i-1}$.
Put $F_0:=F-\sum_{i=1}^d F_i$ and, for $i\ge1$, put
\[
 \mu_i:=2(\log\frac{e_{i-1}}{e_i}
              +\log\frac{1-e_i}{1-e_{i-1}}).
\]
\end{definition}

\begin{definition}[Additional rows]\label{def:additional_trial_rows}
Take integers $334\le B\le362$ and
$A:=\max\{120+5j,\lfloor B/3\rfloor+1\}$ for integers $0\le j\le8$
with $A+B\le501$. Set $a:=A/1000$, $b:=B/1000$ and
$E:=\max\{464,B-1+A\}$. Use $1000e\ge E$.
\end{definition}

\begin{definition}[Mass of the remaining products]\label{def:final_mass}
For each row in Definition~\ref{def:additional_trial_rows} form the sums of Lemma~\ref{lem:ramp_mass}
with width one in thousandths. Round each successive partial
volume up at denominator $10^{18}$. Round the final summand
up at the same denominator. Round each length sum up in
millionths and denote the sum of these integers by $U$.
\end{definition}

\begin{lemma}\label{lem:additional_row_mass_bound}
Definitions~\ref{def:additional_trial_rows} and~\ref{def:final_mass} give
$\limsup (\log N/N)\sum_{x<N}F_0(x)\le 10^{-6}U$
under the conditions of Definition~\ref{def:extra_placements}.
\end{lemma}
\begin{proof}
Here $b<3a$, $e>3/7$ and $2e+a>1$. The proof of
Lemma~\ref{lem:ramp_mass} bounds the length by six. Write $j$ for the number
of exponents above $e$. For $j=1$ the length is at most four,
and at length six all pairs have sum below $b$.

For each length $k$ and $j=0,1$ as above, take the ordered
intervals $[l_i,h_i]=[l_i,l_i+1]$ in $[A,B]$ for $i<k$.
Starting with one, multiply the partial volume by $1/(l_i m)$
at occurrence $m$ of this interval, rounding up after each step.
Enclose the last coordinate by intersecting
$[1000-\sum_{i<k}h_i,1000-\sum_{i<k}l_i]$ with
$[E,1000]$ for $j=1$ and $[l_{k-1},B]$ for $j=0$.
Discard empty and degenerate intersections. Discard a box
when a pair interval lies in $[B,E]$, when $k\ge5$ and the
first three upper endpoints sum to at most $E$, or when
$k=6$ and two of the first five lower endpoints sum to at least $B$.
Every discarded box has zero contribution by the subset restriction
or the preceding length bounds.

For the remaining boxes multiply the partial volume by
\[
 \frac{1000}{l_k}
 [2^{k-1}-2(k-j)+\sum_{i=1}^{k-j}d(h_i/1000)]_+ ,
\]
where $d(y)$ is the function of Definition~\ref{def:ramp}.
Monotonicity of $d(y)$ and the ordering factorials give the upper
bound as in Lemma~\ref{lem:ramp_mass}. For example, at $(A,B)=(130,339)$ the
five upper bounds in millionths are $39003,20999,24063,22,1$.
Over the $206$ rows their combined sum is $27193670$.
\end{proof}

\begin{definition}[Remaining mass]\label{def:final_cap}
Take $\mu_0:=0$ for $a=0.17$ and $\mu_0:=10^{-6}U$ otherwise.
For the latter use a choice in Definition~\ref{def:ramp_trials} with $1000e\ge E$ or
Definition~\ref{def:final_mass}.
\end{definition}

\begin{lemma}\label{lem:final_mass}
For $0\le i\le d$ we have $F_i\ge0$ and
$\limsup (\log N/N)\sum_{x<N}F_i(x)\le \mu_i$.
\end{lemma}
\begin{proof}
Use the partition of Definition~\ref{def:final_bands} and the bound $\mu_0$ in Definition~\ref{def:final_cap}.
The nonnegativity follows from Lemmas~\ref{lem:auxiliary_weight_nonnegativity} and~\ref{lem:ramp}.
Since $2e+a>1$, two exponents larger
than $e$ leave no room for another prime. Conversely both primes on
each of the indicated regions exceed $N^a$ for large $N$, and
neither exponent meets the excluded interval. The weight there is two.
The integral in Lemma~\ref{lem:auxiliary_weight_mass} on the $i$th interval is
\[
 2\int_{e_i}^{e_{i-1}}\frac{\d y}{y(1-y)}=\mu_i.
\]
All remaining terms have at most one exponent above $e$. The proofs
of Lemmas~\ref{lem:auxiliary_weight_mass} and~\ref{lem:ramp_mass} and Lemma~\ref{lem:additional_row_mass_bound} give the
asserted bound for their mass.
\end{proof}

\begin{definition}[Levels for the two primes]\label{def:final_levels}
Write $g:=\max(\{h_1\}\cup\{h_1+\cdots+h_j+h_j:2\le j\le k\})$
and $r_i:=v_i-\Delta-\delta$. Use $r_i$ for $F_i$ if $i\ge2$ and
either $r_i>g$ or $m_++2\delta<e_i$. Otherwise reset $r_i:=v_*$.
\end{definition}

\begin{lemma}\label{lem:two_prime_sieve_levels}
For $1\le i\le d$ the marked counts weighted by $F_i$ admit
the uncorrected sieve bounds at both $v_*$ and $r_i$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:fixed_classical_level} gives $v_*$. Suppose $r_i>v_*$. Fix a finite
approximation as in Lemma~\ref{lem:fixed_sieve_refinement}. Separate the two primes on
logarithmically fine boxes in the trimmed range as in Lemma~\ref{lem:auxiliary_weight_discrepancy}.
The inequalities defining the region are interval conditions on one
prime when the other is fixed. The boundary estimate there applies,
including at $p_1=p_2$. On each box put $U$ equal to the length
parameter for $p_1$ and $V$ to that for $p_2$. For $n=\log U/\log(UV)$
we have, uniformly,
\[
 e_i-o(1)\le n\le e_{i-1}+o(1),\qquad
 n+r_i\le 1-6\delta+o(1),\qquad n>0.43.
\]
Lemma~\ref{lem:prime_coefficients} supplies the progression estimate of Definition~\ref{def:medium_sequences}
for the prime in $U$. The other prime has a bounded coefficient.
We apply Lemma~\ref{lem:group_discrepancy_bound} directly to these two coefficients, keeping the
constant factor two outside the sum.

Choose $\epsilon>0$ sufficiently small compared with $\delta$ and the
strict margins in Definition~\ref{def:final_levels}. Use capacities
$n-\epsilon$ and $r_i-n+\epsilon$ in the first two groups of
Definition~\ref{def:group_lengths}. Both are positive. If $m_++2\delta<e_i$, put all
prescribed primes in the first group. Otherwise put the first prime
there, using $h_1\le0.3612$. At each subsequent prescribed position
the remaining capacities sum to more than twice the next exponent
by $r_i>g$, so one group accepts the prime.

For subsequent sieve positions the square tests follow from the
cube conditions as in Lemma~\ref{lem:gap_place}. Indeed an upper sieve imposes
a cube at each odd position, which implies the square there and at
the next position by the decreasing order. For the lower sieve
the even positions give the same conclusion from the second
position on. At the first position use $2w<r_i-m_+$, taking
the zero lower bound if this fails. For an upper estimate with
parameter at most two use the reduced cutoff of Lemma~\ref{lem:fixed_defect_bounds}.

With at most two large modulus primes the exponent before the
small primes is below $0.497$. Indeed, for two marks this follows
from $m_+<0.497$, and for one mark and a sieve prime the square
gives $(0.3612+0.5699)/2<0.497$.
Use Lemma~\ref{lem:fixed_classical_level} in this case. Otherwise normalize the fixed positions
by Lemma~\ref{lem:modulus_slot_normalization}, choosing the assignment on refined boxes as in the
proof of Lemma~\ref{lem:group_boxes}. The second group is squarefree and has only
primes above a fixed power. Reserve the third group for the small
primes, with exponent $\rho$ arbitrarily small. In Definition~\ref{def:group_lengths},
up to arbitrarily small enlargements, we have
\[
 q\le n-\epsilon,\quad s\le r_i-n+\epsilon<0.14,\quad
 2(n+\rho)+s\le n+r_i+2\rho+\epsilon<1,\quad
 T\le r_i+\rho<0.625.
\]
Choose the small-prime support and the enlargements within these
margins. Lemma~\ref{lem:group_discrepancy_bound} now gives any fixed logarithmic saving.
In the coprime mean, the exceptional divisibilities are negligible
as in Lemma~\ref{lem:auxiliary_count_error}, since both primes exceed $N^{0.43}$.
Lemmas~\ref{lem:fixed_sieve_signs} and~\ref{lem:fixed_euler_means} give the asserted bounds on passing to the
limit in the finite approximations.
\end{proof}

\begin{lemma}\label{lem:final_four}
The discrepancy bounds of Lemmas~\ref{lem:auxiliary_weight_discrepancy} and~\ref{lem:ramp_dist} for $G$
remain valid with four prescribed marks.
\end{lemma}
\begin{proof}
In Lemmas~\ref{lem:gap_place} and~\ref{lem:extra_placements} place the first mark by the same
case distinction on the medium exponent. The two remaining
capacities have total at least $\lambda-t_1$ after this placement.
For the second, third and fourth marks use
$\sum_{i<j}h_i+2h_j<\lambda$. Each step leaves room for
the indicated mark in one of the two groups. In the case
$a=0.17$ use the same two capacities as in Lemma~\ref{lem:gap_place}
and the same selected group in the complementary square.
The later sieve positions obey the square tests as in
Lemma~\ref{lem:two_prime_sieve_levels}. No modulus with at most two large
positions occurs, since the four prescribed primes are at least
$N^{0.04}$. The normalization of Lemma~\ref{lem:modulus_slot_normalization} applies to any fixed
number of positions. The two length inequalities in Lemma~\ref{lem:ramp_dist}
and the estimates for the remaining long variables depend only
on $b,\lambda$ and the admissible placements. Thus the proofs
of Lemmas~\ref{lem:auxiliary_weight_discrepancy} and~\ref{lem:ramp_dist} apply.
\end{proof}

\begin{definition}[Errors]\label{def:final_err}
Let $E_\sigma(v)$ be the fixed-cutoff error of Definition~\ref{def:weight_initial_cost}
with zero corrections, $\sigma=+$ above and $\sigma=-$ below.
Put $E_-(v):=C/w$ if $v-m_+\le2w$. Write
$L_i:=\min\{E_{-\sigma}(r_i),E_{-\sigma}(v_*)\}$ for $i\ge1$.
\end{definition}

\begin{lemma}\label{lem:final_transfer}
With Definition~\ref{def:final_err}, the error for the marked prime count is at most
\[
 (1+\sum_{i=0}^d \mu_i)E_\sigma(\lambda)
 +\mu_0E_{-\sigma}(v_*)+\sum_{i=1}^d\mu_iL_i .
\]
\end{lemma}
\begin{proof}
Put $A_i:=(\log N/N)\sum_{x<N}F_i(x)$. Use Lemma~\ref{lem:auxiliary_weight_discrepancy} or~\ref{lem:ramp_dist}
on $G$, with Lemma~\ref{lem:final_four} for four marks, and Lemma~\ref{lem:fixed_classical_level} on $F_0$. For each $F_i$ with $i\ge1$
choose the smaller error in Lemma~\ref{lem:two_prime_sieve_levels}.
Since the partition is fixed, take all finite approximations with
arbitrarily small total mean error. As in Lemmas~\ref{lem:auxiliary_count_error} and~\ref{lem:ramp_mix},
subtract the opposite estimates for $F_i$ from the estimate for $G$.
The reference density becomes
$(1+\sum_i A_i-\sum_i A_i)C/w=C/w$ up to $o(1)$.
Every error has a nonnegative coefficient, so
Lemma~\ref{lem:final_mass} gives the result. The omitted primes below
the trimmed range contribute $o(H_N)$.
\end{proof}

\subsection{The signed weight before subdivision}\label{subsec:weight_before_subdivision}

\begin{definition}[Intervals before subdivision]\label{def:final_intervals}
Keep labels $0,\ldots,29$ of Definition~\ref{def:weight_intervals_and_sublists}. For labels $30,\ldots,35$ use the consecutive endpoints
\[
 0.3612,\quad 0.375,\quad 0.3994,\quad 0.415,\quad 0.54,\quad 0.72,\quad 1 .
\]
Keep the same endpoint convention. Use the resulting lists $T$ in
Definitions~\ref{def:weight_sums} and~\ref{def:weight_angular_mass}.
\end{definition}

\begin{definition}[Individual estimates]\label{def:star_prices}
For $I\in\mathcal I$ let $\mathcal P_I$ consist of $P_I$ in Definition~\ref{def:weight_mark_prices} and the applicable estimates of Lemmas~\ref{lem:improved_signed_estimates}, \ref{lem:one_prime_gain}, \ref{lem:auxiliary_marked_estimates} and~\ref{lem:ramp_signed}. Put
\[
 p_I:=\varepsilon_I\max_{p\in\mathcal P_I}\varepsilon_I p.
\]
\end{definition}

\begin{lemma}[Combining the estimates]\label{lem:combined_signed_estimate}
For $W_0$ in Definition~\ref{def:weight_vector} we have
\[
 \liminf R_N(W_0)\ge v_0+\sum_{I\in\mathcal I}\varepsilon_I x_Ip_I.
\]
\end{lemma}
\begin{proof}
The unmarked contribution is at least $v_0$ in the limit by Lemma~\ref{lem:weight_signed}. For each $I$ the estimates in Definition~\ref{def:star_prices} bound the same count in the direction fixed by $\varepsilon_I$. Take the best bound separately for each $I$ and sum with the nonnegative factors $x_I$. The number of terms is fixed.
\end{proof}

\begin{definition}[Excluded pairs]\label{def:star_weight}
For a weight $F$ define $Q_N(F,b)$ as the sum of $[F(T(N-p))]_+$ over the excluded pairs in Lemma~\ref{lem:weight_master} satisfying Definition~\ref{def:weight_intervals_and_sublists}, divided by $H_N$. Use the labels of the partition on which $F$ is defined.
\end{definition}

\begin{lemma}\label{lem:final_reduce}
For $0<b<1$ and a weight $F$ bounded above by one on singletons and pairs,
\[
 D_b(N)/H_N\ge R_N(F)-P_N(F)-Q_N(F,b).
\]
\end{lemma}
\begin{proof}
After subtracting the two positive parts every excluded product has nonpositive contribution. Each remaining prime contributes at most one before division by $H_N$.
\end{proof}

\begin{lemma}\label{lem:final_initial}
For a marked count in Definition~\ref{def:weight_mark_prices}, the following stopping rules and auxiliary estimates preserve the upper bound at odd length and the lower bound at even length whenever the stated tests hold.
\end{lemma}
\begin{proof}
A prescribed set of positions contributes once to the corresponding
marked count of Definition~\ref{def:weight_regions}. As in Lemma~\ref{lem:weight_signed}, the squarefree
restriction changes each normalized count by $o(1)$.

Use Definitions~\ref{def:weight_box_level}, \ref{def:weight_initial_cost} and~\ref{def:weight_rounding} and the recurrence of Lemma~\ref{lem:weight_box_recurrence}
at the fixed cutoff $0.04$. Take $w_0=0.009$, $K=6.54$ and the level
choices of Lemma~\ref{lem:improved_signed_estimates}. For the initial boxes and the two subsequent
subdivisions, the respective widths in millionths are
$(180,1300,2300)$ for pairs and $(520,1700,2500)$ for triples.
Subdivide from the lower endpoint on each initial interval, shortening
the final cell. Divide by the factorial of each multiplicity in equal
cells. Use the upper density of Lemma~\ref{lem:weight_physical} when available.

At the initial cutoff also allow the first trial in Lemma~\ref{lem:ramp_signed}
on cells with first interval $[l,h]$ satisfying
$0.264\le l<h<0.33295$ and $m_+<0.497$. For
$a=0.12,0.13,0.14,0.15,0.16$, put
\[
 v=\min\{(0.8541+l)/2-0.00002,\ 1-h-a-0.00002,\ v_a\},
\]
where $v_a=0.5599$ for $a<0.14$ and $v_a=0.5699$ otherwise.
Try $\lambda=v-0.004j$ for integers $j\ge0$ with $\lambda\ge1/2$
and $\lambda$ above both retained endpoint levels. Require every full
square after the first and use $b=0.333$ in this trial. For a lower
estimate require $\lambda-m_+>2(0.04)$. Omit trials when the initial
error is below $10^{-8}$ or the opposite classical error is unavailable.
Use zero corrections and the rounding and stopping rules of
Lemma~\ref{lem:auxiliary_marked_estimates} for the two auxiliary errors. Lemmas~\ref{lem:auxiliary_count_error}, \ref{lem:ramp_mix} and~\ref{lem:ramp_mass}
justify these alternatives. Retain the least available error.

At error at most $0.00003$ stop the recurrence. As in Lemma~\ref{lem:improved_signed_estimates}
one may also stop a lower estimate if $r_+<1.7w$ or
$m_-+2w\ge0.625$, and at the last subdivision if the smaller endpoint
level exceeds $0.6138$. Here $w$ denotes the fixed cutoff or the left
endpoint of a moving cutoff. Stop a trial if the accumulated error
already reaches the retained error. These rules only discard alternatives.
Sum the signed bounds as in Definition~\ref{def:weight_mark_prices} and round outwards at
denominator $10^{15}$.
\end{proof}

\begin{lemma}\label{lem:final_large}
For the two single marks of labels $30,32$ in Definition~\ref{def:final_intervals},
\[
 10^{15}\limsup R_N(m_{30})\le1152544380026832,\qquad
 10^{15}\limsup R_N(m_{32})\le1607600927186305 .
\]
\end{lemma}
\begin{proof}
Take $\lambda=0.499999$, $r=\lambda-t$ and $s=r/0.04$ for a marked
prime of exponent $t$. Use the classical part of Lemma~\ref{lem:weight_admit}.
We justify its use beyond the upper endpoint in Definition~\ref{def:weight_regions}.
The mark and residual sieve together have total level $\lambda<1/2$.
Each ordinary continuation of Lemma~\ref{lem:fixed_marked_comparisons} keeps this level.
Consequently Lemma~\ref{lem:fixed_classical_level} applies throughout, with no placement of the
first prime in a modulus group. The initial ratio $(1-t)/r$ exceeds
four. After a relative sum $v$ of new marks the ratio becomes
$((1-t)/r-v)/(1-v)$ and can only increase. Positive switched terms
are covered by Lemma~\ref{lem:weight_switch_price}, whose coefficient is below $6.633834718896$.
Thus Lemma~\ref{lem:ordered_corrections} applies with $\theta=4$. Primes dividing $N$ and
repeated prime factors cost $o(H_N)$ as in Lemmas~\ref{lem:weight_admit} and~\ref{lem:weight_signed}.
The required upper bound on either interval is the integral of
\[
 \frac{4}{\lambda-t}(A_+(s)-H_4(s))\frac{\d t}{t}.
\]

Here $2<s<3.47$. By Definition~\ref{def:ordinary_numerators}, with $x=[s-3]_+$ we have
$A_+(s)=1+\int_0^x\log(1+y)/(2+y)\,\d y$.
Put $d_0=0$ and $2d_j=(-1)^{j+1}/j-d_{j-1}$ for $1\le j\le7$.
Multiplying $\sum_{j=1}^7d_j y^j$ by $2+y$ gives the seventh
Taylor polynomial of $\log(1+y)$ plus $d_7y^8$. Since $d_7>0$,
the alternating series bounds the integrand from above.

Partition each interval into cells $[l,h]$ of width $0.000005$.
Let $H$ be the least upper correction in Definition~\ref{def:fixed_correction_tables}
among the closed cells meeting $[(\lambda-h)/0.04,(\lambda-l)/0.04]$.
With $x_l=[(\lambda-l)/0.04-3]_+$, sum
\[
 \lceil 10^{15}\frac{4(h-l)}{l(\lambda-h)}
 (1+\sum_{j=1}^7\frac{d_jx_l^{j+1}}{j+1}-H)\rceil .
\]
There are $2760$ and $3120$ cells, respectively. The two integer sums
are the stated bounds.
\end{proof}

\begin{lemma}\label{lem:large_label_trials}
For one to four marks with largest label between $19$ and $29$, the following trials in Lemma~\ref{lem:final_initial} preserve the signed bound whenever the indicated tests hold.
\end{lemma}
\begin{proof}
For $k$ marks use the widths $(b_k,d_{k,1},d_{k,2})$ and tolerance $\xi_k$ in place of the preceding widths and tolerance, where
\[
 10^6(b_k,d_{k,1},d_{k,2},\xi_k):=
 \begin{cases}
 (25,1250,2100,8),&k=1,\\
 (65,1100,1650,6),&k=2,\\
 (240,1100,1600,6),&k=3,\\
 (630,1300,1800,6),&k=4.
 \end{cases}
\]

Replace the auxiliary trials in that recurrence by the following ones.
Use $0.264\le l<h\le0.3612$ and $m_+<0.497$. Only at the
initial cutoff try the levels $v_d$ of
Definition~\ref{def:final_aux} in increasing order. Require $v_d$ to exceed
$g$ and both retained endpoint levels, and $v_d-m_+>2w$ for a lower
estimate. Use the same omissions for an initial error below $10^{-8}$
or an unavailable opposite classical estimate. Require the following
conditions on $[l,h]$.
\begin{itemize}
\item For $2v_d+20\delta<0.8541+l$ take a row
with $v_d+h+a+20\delta\le1$. If $h<0.33295$, take the largest
$a$ in trial one of Definition~\ref{def:ramp_trials} passing this test, with $v_d\le0.5599$ when $a<0.14$.
Otherwise take $B=\max\{334,\lfloor1000h\rfloor+1\}$ in
Definition~\ref{def:additional_trial_rows}. Take the smallest available $U$ over
the permitted $A$, requiring $v_d\le0.535$. For $h\ge0.358$
also require $v_d\le0.51999$ and $v_d+h+0.121+20\delta\le1$.
\item For $l\ge0.286$, $h\le0.3124$ and $v_d\le0.535$ also try
$a=0.17$ whenever the three strict inequalities of Definition~\ref{def:medium_exponent_ranges} hold.
\end{itemize}
Omit unavailable rows. The first trial gives $2e+a>1$, since
$e\ge0.44012$ for $a<0.14$ and $e\ge0.43012$ otherwise.
For the additional rows impose $1000e\ge E$ directly. Thus the requirements in
Definition~\ref{def:final_aux} hold.

Keep the least error, including the ordinary choices.
In Lemma~\ref{lem:final_transfer} round each $\mu_i L_i$ for $i\ge1$
up at scale $10^{12}$. For the remaining increment over
$E_\sigma(\lambda)$ round up once at the same scale, using
\[
 2\log((1-e)/e) E_\sigma(\lambda)
 +\mu_0(E_\sigma(\lambda)+E_{-\sigma}(v_*)).
\]
For each logarithm of $x>1$ here and in $\mu_i$ use the upper bound
$2z+2z^3/(3(1-z^2))$ with $z=(x-1)/(x+1)$, as in Lemma~\ref{lem:auxiliary_marked_estimates}.

Use the same directed rounding as in Lemma~\ref{lem:final_initial}. Every retained trial is a one-sided estimate for the specified marked count, so taking the minimum upper bound or maximum lower bound preserves the inequality.
\end{proof}

\subsection{Upper bounds for products of three or more primes}\label{subsec:products_of_three_or_more_primes}

\begin{definition}[Product regions]\label{def:finer_product}
Put $I_i:=[0.04+0.0005i,0.04+0.0005(i+1)]$ for $0\le i<590$.
On a region of Definition~\ref{def:weight_angular_mass} of mass $J$, let $F$ be a nonempty set of indices.
For each $i\in F$ fix a prime position whose exponent lies in $I_i$ throughout the region.
Use half-open intervals in the partition and closed intervals in the distribution tests.
\end{definition}

\begin{definition}[Ordered boxes]\label{def:finer_ordered}
Put $C:=1.122918967134$ and $\tau:=0.01$. Partition $[\tau,0.206]$ from the left
with width $0.00127$, shortening the last interval. Write $J_j:=[l_j,h_j]$ for the
resulting intervals, $0\le j<155$.
\end{definition}

\begin{definition}[Interval bounds]\label{def:finer_interval}
For $i\in F$ in Definition~\ref{def:finer_product} let $A_{ij}$ be the bound $A(J_j)$
of Definition~\ref{def:switched_costs} using the prime in $I_i$. Let $B_{ij}$ be the lesser of
$A_{ij}$ and the bound for $C/l_j-C/h_j$, with the directed rounding of Lemma~\ref{lem:charge_rule}.
\end{definition}

\begin{definition}[Separate sums]\label{def:finer_partition}
Let $A_{ij0}$ be the sum at ranks one and two in $A_{ij}$.
At rank three let $r$ count the thresholds $0.09,0.12,0.15,0.18$ reached by the
second left endpoint and $s$ the thresholds $0.062,0.085$ reached by the third.
Let $A_{ij,1+3r+s}$ be the sum for this group. Round each sum as in Lemma~\ref{lem:charge_rule}
and then up to a multiple of $10^{-10}$.
\end{definition}

\begin{definition}[Choice on each interval]\label{def:finer_choice}
Put $B_j(F):=\min_{i\in F}B_{ij}$ for $j<93$. For $93\le j<155$ put
\[
 B_j(F):=\min\{\min_{i\in F}B_{ij},\sum_{g=0}^{15}\min_{i\in F}A_{ijg}\}.
\]
\end{definition}

\begin{definition}[Product coefficient]\label{def:finer_coefficient}
For $F$ in Definition~\ref{def:finer_product} put
\[
 K(F):=\min_{0\le m<155}\{\frac{\lceil10^{12}C/h_m\rceil+420700}{10^{12}}+\sum_{j=0}^m B_j(F)\}.
\]
\end{definition}

\begin{lemma}\label{lem:finer_local}
On the region of Definition~\ref{def:finer_product}, Eq.~\eqref{eq:weight_uniform_switch} holds with coefficient $K(F)$.
\end{lemma}
\begin{proof}
First subdivide the region if the distinguished positions vary. Fix a right endpoint $h_m$. In the three applications of Buchstab's
identity in Lemma~\ref{lem:charge_rule}, the first two ranks use the classical
level. At rank three the terms are subtracted. Each ordered box
therefore needs a lower estimate for the count on that box.
Every $i\in F$ provides one for the same count.
Changing the distinguished factor affects only its distribution
estimate. The product region, the ordering factorials in $J$, the
multiplicity of a given product and the reference term $C/w$ at
cutoff $w$ all stay fixed.

Thus each group in Definition~\ref{def:finer_partition} can use its own
minimizing index. The common refinement of Lemma~\ref{lem:group_boxes} separates
these choices before normalization of the coefficients. The total
error for $J_j$ is bounded by the sum of the group bounds, and the
estimate $B_{ij}$ for the entire interval is available independently.
This proves the formula for $B_j(F)$. With a single index the
separate sums round up at least as far as the undivided sum, so
$B_j(\{i\})=B_{ij}$. The empty error is at most
$420700/10^{12}$. Adding the reference term at $h_m$ and then
taking the minimum proves that $K(F)J$ bounds the normalized count
in Eq.~\eqref{eq:weight_uniform_switch}.
\end{proof}

\begin{definition}[Capacity]\label{def:finer_capacity}
Use $\epsilon:=10^{-6}$ and $[x]_{10}:=\lfloor10^{10}x\rfloor/10^{10}$.
For $e>0.065$ put $U(e):=0.23615$. Otherwise round $e$ up to a
multiple of $0.00005$ and let $U(e)$ be the largest of $0.23615$
and the following values for $7\le k\le500$,
\[
 \min\{1/4-[7/(64(k+1))]_{10},
 [(1/2+[9/(32k)]_{10}-e)/2]_{10}\}-4\epsilon .
\]
\end{definition}

\begin{definition}[Group endpoints]\label{def:finer_endpoints}
For a prescribed box write $q_\pm,s_\pm,\rho_\pm$ for the lower
and upper endpoints of three group sums $q_0,s_0,\rho_0$, and
$m_-$ for the sum of the lower endpoints of all positions.
For the last upper endpoint $t^+$ put
$t_*:=\min\{t^+,[(0.625-m_-)/2]_{10}+4\epsilon\}$.
\end{definition}

\begin{definition}[Levels]\label{def:finer_levels}
Use the levels of Lemma~\ref{lem:known_coefficient} on every $I_i=[a,b]$, including the
coupled placement of Lemma~\ref{lem:couple} in place of the first row and
the choice after the first rejection in Lemma~\ref{lem:first_rejection_threshold} in the other
two rows. All trials retain the first square. Use zero corrections.
\end{definition}

\begin{lemma}\label{lem:finer_maximum}
In Definition~\ref{def:finer_levels}, $\max_{i<590}K(\{i\})=\max_{i<420}K(\{i\})=6.491020087465$.
\end{lemma}
\begin{proof}
Write $[a,b]:=I_i$. In the notation of Definitions~\ref{def:finer_capacity} and~\ref{def:finer_endpoints}
let $e:=b-q_-$ and $B_+:=b+\rho_+$. The rounding error in $U(e)$ is at most $10^{-10}$, within the margin $4\epsilon$ in the test of Definition~\ref{def:moment_parameters}.
For the three placements require $q_++8\epsilon<a$.
In the first take $u:=U(e)$ and require
$s_+<u$ and $B_++10\epsilon<(1-u)/2$.

For the second require $0.236\le s_-\le s_+<0.249998$ and
$2B_++s_++20\epsilon<1$. If $B_++3s_+<1.07030$, replace $e$ by
\[
 \min\{e,t_*,(1-s_-)/2-a-\rho_-+2\epsilon\}.
\]
In either case require $s_+\le U(e)$. For the third placement
require $s_+<\min\{1-2B_+-8\epsilon,U(e)\}$ and take
$u:=U(\min\{e,t_*,1/4-s_-+2\epsilon\})$.
These replacements use the initial unused capacities and the
first new square as in Lemma~\ref{lem:first_rejection_threshold}.
The three trial levels through rank five are
\[
\begin{aligned}
 \lambda_1&:=(1+u-b+q_0)/2-2\cdot10^{-5},\\
 \lambda_2&:=(1+s_0)/2-8\cdot10^{-6},\\
 \lambda_3&:=\min\{a+\rho_0+u,1-b-\rho_0\}-2\cdot10^{-5}.
\end{aligned}
\]
Lemmas~\ref{lem:admissible_level_limits}, \ref{lem:first_rejection_threshold} and~\ref{lem:couple} justify these trials on each closed box
passing their tests. Retain the ordinary selections of Lemma~\ref{lem:weight_switch_price}
and the direct placement with the second group fixed in
Lemma~\ref{lem:known_coefficient}, allowing $(1+s_0)/2-3\cdot10^{-6}$ when its tests hold.
Use the endpoint comparison of Definition~\ref{def:weight_box_level}.
For a fixed choice of group two or three use the least available
bound on $e$ among the passing partitions. Enumerate fixed subsets
in increasing order of their binary masks, the first position
having weight one. At a common mask compare groups two, three and
one in that order, keeping the earlier choice in a tie.

For Lemma~\ref{lem:weight_box_recurrence} use successive widths
$10^{-6}(1640,2160,3000)$ and lower cutoff $\tau$. Keep the direct
bound when its error is at most $0.000020$, or below $0.002$ at
rank four or later. At ranks three, four and five also stop when
the smaller endpoint level exceeds $0.621,0.614,0.608$, respectively.
For the lower sign stop if $m_-+2y_0\ge0.625$, with the notation
of Lemma~\ref{lem:weight_box_recurrence}. Each stopping rule discards alternatives from a
minimum while retaining a valid estimate. Apply the directed
rounding of Definition~\ref{def:weight_rounding}.
Summing $B_{ij}$ up to each of the $155$ possible endpoints as in
Lemma~\ref{lem:finer_local} gives $6.491020087465$ for both maxima, attained at $i=2$.
\end{proof}

\begin{lemma}\label{lem:finer_triple}
For a weight $F$ on the intervals of Definition~\ref{def:final_intervals}, the contribution of triples to $\limsup P_N(F)$ is at most
\[
 \sum_D [F(D)]_+ K(F_D)M_D,
\]
with the refinement and angular bounds below.
\end{lemma}
\begin{proof}
Refine the $36$ intervals in Definition~\ref{def:final_intervals} at the endpoints of
Definition~\ref{def:finer_product}. Use the original labels for $F$ and the refined multiplicities for the ordering
factorials in $J$. Enumerate nondecreasing triples of refined
intervals whose lower endpoints sum to less than one and whose
upper endpoints sum to more than one. Retain only triples of positive weight.

For each such triple $D$, let $F_D$ consist of all indices $i$ for
which one of the three intervals lies in $I_i$. This set is nonempty
because the smallest exponent on the simplex is at most $1/3$.
Let $M_D$ be the angular upper bound from Lemma~\ref{lem:weight_moment} with common
denominator $10^5$ for the endpoints. Use the containing simplex
bound when its product with $F(D)$ is at most $10^{-11}$.
Otherwise use the polynomial majorants and inclusion and exclusion.
Round the resulting mass upwards to a multiple of $10^{-20}$
before multiplying by the weight.

For each such $D$, Lemma~\ref{lem:finer_local} gives the coefficient $K(F_D)$. Sum the upper charges of Definition~\ref{def:upper_charges} over the disjoint regions.
\end{proof}

\begin{lemma}\label{lem:finer_composite}
A product of two specified prime factors with summed exponent in
$I_i$ may supply the medium variable for $K(\{i\})$.
\end{lemma}
\begin{proof}
For the distribution argument of Lemma~\ref{lem:known_coefficient} it suffices to verify
the coefficient hypotheses for this choice of medium variable.
Use the argument of Lemma~\ref{lem:non_tiny_product_selection}. For a product $pq$ in a subinterval
of $[U,2U]$ first fix $p$. Use $k,d$ from Definition~\ref{def:medium_sequences}. If $p\mid kd$, both the count in a coprime class and its coprime mean vanish.
Otherwise invert $p$ modulo $d$. The product constraint gives an interval for $q$,
the order constraint changes its endpoints and the coprimality condition
reduces to $(q,k)=1$. Apply Lemma~\ref{lem:prime_coefficients} to $q$.

On a dyadic interval $P\le p<2P$ the error per choice of $p$ is
$O_A((U/P)\tau(k)^{C_0}(\log x)^{-A})$. Both primes exceed a fixed positive
power of $x$. After increasing $A$, summing over $p$ and the dyadic
intervals gives $O_A(U\tau(k)^{C_0}(\log x)^{-A})$.
The product has at most two ordered representations. Divide by two
for the coefficient bound if needed and restore this fixed factor
after the estimate. Both primes meet the roughness requirement.
The remaining factors have divisor-bounded coefficients, and the
common refinement of Lemma~\ref{lem:group_boxes} separates their size restrictions.
Thus the hypotheses used for Lemma~\ref{lem:known_coefficient} hold for this medium
variable, giving the claimed coefficient.
\end{proof}

\begin{definition}[Ranges for a subproduct]\label{def:finer_subproduct}
Let $T$ have exponent intervals $[l_j,h_j]$ as in Definition~\ref{def:final_intervals} or a subdivision thereof.
For a set $A$ of one or two positions put
\[
 L_A:=\max\{\sum_{j\in A}l_j,1-\sum_{j\notin A}h_j\},\qquad
 U_A:=\min\{\sum_{j\in A}h_j,1-\sum_{j\notin A}l_j\}.
\]
\end{definition}

\begin{definition}[Subproduct coefficients]\label{def:finer_subcost}
When $L_A<U_A\le0.335$, let $k_A$ be the maximum of $K(\{i\})$
over $I_i$ meeting $(L_A,U_A)$.
\end{definition}

\begin{definition}[Ranges of one or two factors]\label{def:final_ranges}
For $A$ as in Definition~\ref{def:finer_subproduct} write
$[l_A,h_A]$ for the sum of their closed intervals.
If $h_A\le0.335$, let $\mathcal I_A$ consist of the indices $i$ of
Definition~\ref{def:finer_product} such that $I_i$ meets $(l_A,h_A)$.
\end{definition}

\begin{definition}[Simultaneous upper bound]\label{def:final_group}
For $4\le |T|\le6$ take all $A$ in Definition~\ref{def:final_ranges} with $h_A\le0.335$.
In Definitions~\ref{def:finer_interval}--\ref{def:finer_coefficient} replace $B_{ij}$ and $A_{ijg}$ by
$\max_{i\in\mathcal I_A} B_{ij}$ and $\max_{i\in\mathcal I_A} A_{ijg}$,
respectively, and take the minima over $A$ in place of $i\in F$.
Call the resulting coefficient $K_T'$.
\end{definition}

\begin{lemma}\label{lem:final_groups}
The coefficient $K_T'$ in Definition~\ref{def:final_group} is valid on the
whole region of $T$.
\end{lemma}
\begin{proof}
The least exponent is at most $1/4$, so its interval ends below $0.335$ by Definition~\ref{def:final_intervals}.
Subdivide the region according to the intervals $I_i$ containing
each eligible sum. The boundary hyperplanes have zero angular mass.
For one position apply Lemma~\ref{lem:finer_local} and for two positions use
Lemma~\ref{lem:finer_composite} to supply the medium variable in its proof.
Each set $A$ now has a fixed index $i(A)\in\mathcal I_A$.
The choice of a position or a product affects only the distribution
estimate. In particular the count at the third rank, its reference
density and the ordering factorials are unchanged. Thus the proof of
Lemma~\ref{lem:finer_local} allows a separate choice in each of its groups.

On every piece the two entries for $i(A)$ are at most the corresponding
maxima in Definition~\ref{def:final_group}. All remaining operations are
sums and minima, which preserve these inequalities. Adding the
bounds over the partition proves the assertion.
\end{proof}

\begin{definition}[Coefficient for longer products]\label{def:final_long}
For $|T|\ge4$ let $k(T)$ be the minimum of $k_*:=\max_{i<420}K(\{i\})$ and
the available $k_A$ of Definition~\ref{def:finer_subcost}.
For $4\le |T|\le6$ include $K_T'$ of Definition~\ref{def:final_group} in this minimum.
\end{definition}

\begin{lemma}\label{lem:finer_longer}
Let $F$ be a weight on the intervals of Definition~\ref{def:final_intervals}. Lists of length at least four contribute to $\limsup P_N(F)$ at most
\[
 \sum_{|T|\ge4} [F(T)]_+ k(T)M_T
\]
with $k(T)$ as in Definition~\ref{def:final_long} and the angular majorants below.
\end{lemma}
\begin{proof}
Every such list has smallest exponent at most $1/4$ on the simplex.
Thus Lemma~\ref{lem:finer_maximum} gives the choice $k_*=6.491020087465$ in Definition~\ref{def:final_long}.
Lemma~\ref{lem:final_groups} gives the simultaneous bound for lengths four through six.
For any length the range $[L_A,U_A]$ of Definition~\ref{def:finer_subproduct} contains the exponent of the subproduct
on the simplex. Lemmas~\ref{lem:finer_local} and~\ref{lem:finer_composite}
apply after splitting this range at the endpoints of the $I_i$.
The maximum over the pieces bounds the coefficient on their union.
The boundaries have zero mass by Lemma~\ref{lem:weight_angular}, so arbitrarily thin
outer strips do not affect the limit.

For each positive list use the angular bounds $M_T$ of Lemma~\ref{lem:weight_moment} and Definition~\ref{def:angular}. For $|T|\ge7$ use the following refinement.
On a scaled interval $[a,b]$ put $H:=a+b$, $u:=(b-a)^2$,
$A:=2H^2-u$ and $B(x):=2(H-2x)^2-u$. Use
\[
 \frac1x\le\frac{A^2-B(x)^2}{x(A^2-u^2)}.
\]
Indeed $|B(x)|\le u$ and $A>u$. Since $B(0)=A$, the right side is
a cubic polynomial. Integrate its products by Lemma~\ref{lem:weight_moment}.
For the preliminary volume bound in that lemma also project onto
all variables except one whose interval is widest. The projection
has volume at most the product of the remaining widths. Take the
lesser of this and the simplex volume, using the same upper bounds
on the reciprocals. Use this preliminary bound if its product with
$F(T)$ is at most $10^{-11}$. Round up at denominator $10^{20}$.
Starting with the empty list, append each label no smaller than its
predecessor while the sum of the lower endpoints remains below one.
Record a list of length at least four if the upper endpoints sum to more than one.
Every lower endpoint is at least $1/25$, so the length is at most $24$.

Each nondecreasing list occurs once. Summing the resulting upper charges gives the asserted bound.
\end{proof}

\subsection{Refining the intervals of the signed weight}\label{subsec:refined_weight}

\begin{definition}[Refined labels]\label{def:refined_labels}
To the endpoints of Definition~\ref{def:final_intervals} adjoin $10^{-6}$ times the elements of
\[
\begin{aligned}
 &\{263500,274000,281500,332900,335500,355000,358000,365000,398170\}\\
 &\quad{}\cup\{s+3000i:s\in\{294000,317500\},\ 0\le i\le4\}\\
 &\quad{}\cup\{341000+3000i:0\le i\le3\},
\end{aligned}
\]
where $i$ is integral. Use labels $0,\ldots,58$ in increasing order with the endpoint convention of Definition~\ref{def:weight_intervals_and_sublists}. Let $\pi$ send each refined label to that of the containing interval before subdivision.
\end{definition}

\begin{definition}[Refined counts]\label{def:refined_counts}
On a subdivision use $R_N,P_N$ of Definition~\ref{def:weight_sums} and $Q_N$ of Definition~\ref{def:star_weight}, with multiplicities as in Definition~\ref{def:weight_vector}.
\end{definition}

\begin{lemma}[Projection of multiplicities]\label{lem:refined_reduce}
For a list $D$ on a subdivided partition and any original list $I$,
\[
 m_I(\pi(D))=\sum_{\pi(J)=I}m_J(D).
\]
The comparison of Lemma~\ref{lem:final_reduce} holds on the subdivision for every weight bounded above by one on singletons and pairs.
\end{lemma}
\begin{proof}
Every choice of positions with projected labels $I$ has a unique nondecreasing list of refined labels $J$. Equivalently, for each original label subdivided into classes of sizes $n_i$, the multiplicity of $r$ positions is
\[
 [X^r]\prod_i(1+X)^{n_i}=\binom{\sum_i n_i}{r}.
\]
The comparison follows by applying Lemma~\ref{lem:final_reduce} to the weight on the refined lists. The length and the criterion for excluding a pair do not depend on the partition.
\end{proof}

\subsection{Medium divisors on refined boxes}\label{subsec:refined_medium}

\begin{definition}[Marked box]\label{def:cancel_marks}
Use a box of Definition~\ref{def:weight_box_level} with $1\le k\le4$ marks and $w:=0.04$.
Set $l:=l_1$, $h:=h_1$, $m_-:=\sum l_j$, $m_+:=\sum h_j$ and
$g:=\max(\{h\}\cup\{\sum_{i\le j}h_i+h_j:2\le j\le k\})$.
\end{definition}

\begin{definition}[Placement conditions]\label{def:refined_place}
In Definition~\ref{def:cancel_marks} take $0.2552\le l<h\le0.3612$, $m_+<0.497$,
$0.5<\lambda\le0.57$, $\delta:=10^{-6}$ and $e:=1-\lambda-5\delta$.
Require $g<\lambda$, $2\lambda<0.8541+l$, $0<a<b<e$, $h<b$ and $a+h<1-\lambda$.
\end{definition}

\begin{lemma}\label{lem:cancel_medium}
Under Definition~\ref{def:refined_place}, every exponent
$n\in[\eta,a]\cup[b,e]$ is admissible in the medium estimate for sufficiently small fixed $\eta>0$.
\end{lemma}
\begin{proof}
Take a finite sieve approximation of Lemma~\ref{lem:fixed_sieve_refinement}. Denote the first
marked exponent by $t$ and the group exponents of Definition~\ref{def:group_lengths} by
$q,s,\rho$. Choose $\epsilon>0$ sufficiently small compared with
$\eta$, $\delta$ and the fixed margins. We check
\[
 q<n,\qquad s<0.23615,\qquad 2(n+\rho)+s<1.
\]
The first two large modulus primes have total exponent at most
$(0.3612+0.57)/2<1/2$ by the second square. With at most two
such primes use Lemma~\ref{lem:fixed_classical_level}. In the other cases it suffices to place
$t$ and leave two free spaces of total at least $\lambda-t$.
Indeed, $g<\lambda$ gives every later prescribed square.
The residual squares follow from the sieve cubes as in Lemma~\ref{lem:two_prime_sieve_levels},
using zero for a lower bound at parameter at most two.
Lemma~\ref{lem:group_boxes} then places every remaining position.

Suppose $n\ge b$. If $n\ge\lambda-0.2361$, use capacities
$n-\epsilon,\lambda-n+\epsilon$ in the first two groups with
$t$ in the first, since $t\le h<b$. The third group is empty.
Thus $s\le0.2361+\epsilon$ and $2n+s\le n+\lambda+\epsilon<1$.
Otherwise leave $t$ alone in the first group. Use capacities
$0.2361,0.38195-n-\epsilon$ in the other two groups.
The second capacity is positive since $n<\lambda-0.2361$.
Their sum exceeds $\lambda-t$, since
\[
 \lambda+n-t<2\lambda-0.2361-l<0.6180 .
\]
Here $2(n+\rho)+s\le2(0.38195-\epsilon)+0.2361<1$.

Now let $n\le a$. We have $n+t\le a+h<1-\lambda$.
If $n+t\ge\lambda-0.2361$, put $t$ alone in the third group.
The first two capacities $n-\epsilon,\lambda-t-n+\epsilon$ are positive.
Then $s\le0.2361+\epsilon$ and $2(n+t)+s\le n+t+\lambda+\epsilon<1$.
Otherwise leave the first group empty. Use capacities
$0.2361,0.38195-n-\epsilon$ in the second and third groups,
putting $t$ in the third. It fits since $n+t<\lambda-0.2361$.
Their sum exceeds $\lambda$ by $\lambda+n<2\lambda-0.2361-t<0.6180$.
Again $2(n+\rho)+s<1$.

In all cases the total exponent is at most $\lambda$ before enlargements.
Apply Lemma~\ref{lem:modulus_slot_normalization} and place the small primes in the third group.
The fixed margins absorb this addition and the changes of scale.
Lemma~\ref{lem:group_discrepancy_bound} gives the estimate.
\end{proof}

\begin{definition}[Short prime correction]\label{def:refined_parameters}
Use Definition~\ref{def:refined_place} with $l\ge0.264$ and $(\lambda,e)=(v_d,e_d)$
of Definition~\ref{def:final_trial}. Require $0.111\le a\le0.161$, $0.293\le b\le0.362$,
$1000b\in\mathbb Z$, $b<3a$ and $2e+a>1$. Use the weights of
Definition~\ref{def:ramp} with these parameters and with $d(y):=0$ for $b\le0.333$.
\end{definition}

\begin{lemma}\label{lem:refined_transfer}
The error estimate of Lemma~\ref{lem:final_transfer} holds under Definition~\ref{def:refined_parameters}
with any upper bound $\mu_0$ for the limiting mass of $F_0$.
\end{lemma}
\begin{proof}
For $x$ on the support let $k$ count its prime factors and $j$ the exponents above $e$.
Since $3a>b$, the count of missed splits in Lemma~\ref{lem:auxiliary_weight_nonnegativity} gives
\[
 G(x)=2^{k-1}-2(k-j)+\sum_{y_i<b}d(y_i)
\]
with $d$ as in Definition~\ref{def:refined_parameters}. On primes this is one.
On composites with $k=2$ we have $j\ge1$. At $k=3$ the case $j=0$
requires $b>1/3$ and the correction then sums to at least two by
Lemma~\ref{lem:ramp}. For $k\ge4$ the first two terms have nonnegative sum.
Thus $F$ is nonnegative.

In the proof of Lemma~\ref{lem:auxiliary_weight_discrepancy} the conditions for one and two long variables
follow from $b+\lambda<1$ and $3\lambda/2<1$.
Use Lemma~\ref{lem:cancel_medium} both at the crossing in Lemma~\ref{lem:rough_long} and
on the excluded subset. Before the subset restriction there are
at most nine prime factors above $N^a$. Hence the separation and
boundary estimates of Lemmas~\ref{lem:auxiliary_weight_discrepancy} and~\ref{lem:ramp_dist} apply with a fixed number
of factors. The same placement works with four marks by the two
free spaces in Lemma~\ref{lem:cancel_medium}. This proves the required
discrepancy estimate for $G$.

Since $2e+a>1$, the part with $j=2$ consists of pairs of weight two.
Use the partition of Definition~\ref{def:final_bands} and the levels of Definition~\ref{def:final_levels}.
Lemma~\ref{lem:two_prime_sieve_levels} uses only these pair intervals and the conditions on the marks.
Its proof therefore applies without change. Apply the classical estimate
on $F_0$ and subtract the opposite estimates on all parts of $F$ as in
Lemma~\ref{lem:final_transfer}. The reference terms from $F$ cancel, giving the error in Lemma~\ref{lem:final_transfer}.
\end{proof}

\begin{definition}[Mass parameters]\label{def:refined_rows}
Take odd $A$ from $111$ to $161$. Let $B$ be $293$, a multiple of five from
$300$ to $330$, or an integer from $333$ to $362$. Require $B<3A$ and $A+B\le500$.
Put $E:=\max\{430,A+B-1,\lceil(1000-A)/2\rceil\}$ and $(a,b):=(A,B)/1000$.
\end{definition}

\begin{definition}[Mass bound]\label{def:refined_mass}
For Definition~\ref{def:refined_rows} require $1000e\ge E$.
Let $U(A,B)$ be the sum of Definition~\ref{def:final_mass}
with these parameters and the correction of Definition~\ref{def:refined_parameters}.
\end{definition}

\begin{lemma}\label{lem:refined_mass}
Under Definition~\ref{def:refined_mass} one may take $\mu_0=10^{-6}U(A,B)$ in Lemma~\ref{lem:refined_transfer}.
The $754$ values $U(A,B)$ sum to $70\,686\,241$.
\end{lemma}
\begin{proof}
Let $k$ count the prime factors of $x$ and $j$ those with exponent above $e$.
Here $e>3/7$, and $2e+a>1$ follows from $2E+A\ge1000$
since $1000e_d$ is never integral. On the support of $G$
every triple has sum greater than $b$ and hence greater than $e$.
The mean triple sum $3/k$ gives $k\le6$.
For $j=1$ four remaining exponents would have a triple of sum at most
$3(1-e)/4<e$. At length six a pair of sum at least $b$ would have
sum greater than $e$, giving the same contradiction for its complement.

Take $2\le k\le6$ and $j=0,1$, omitting $j=1$ if $k\ge5$.
For $j=0$ omit $k=2$, and also $k=3,4$ if $B\le333$.
These cases are empty or have weight zero.
For the first $k-1$ coordinates use $A\le l_1\le\cdots\le l_{k-1}<B$
with $h_i:=l_i+1$. Intersect
\[
 [1000-\textstyle\sum_{i<k}h_i,1000-\sum_{i<k}l_i]
\]
with $[l_{k-1},B]$ if $j=0$ and with $[E,1000]$ if $j=1$
to obtain $[l_k,h_k]$. Omit intersections of nonpositive length.
Discard a box when a pair interval lies in $[B,E]$, when
$k\ge5$ and $h_1+h_2+h_3\le E$, or when $k=6$ and two
of the first five lower endpoints sum to at least $B$.

Starting at one, divide by $l_i m$ at the $m$th occurrence of $l_i$
for $i<k$. Multiply the result by
\[
 \frac{1000}{l_k}
 [2^{k-1}-2(k-j)+\sum_{i=1}^{k-j}d(h_i/1000)]_+ .
\]
Round up at denominator $10^{18}$ after each division and after the
last multiplication. For each $k$ sum over the boxes and $j$, multiply by
$10^6$ and round up to an integer. Addition over $k$ gives $U(A,B)$.
The ordering factorials bound the volume of the first $k-1$ coordinates,
and $d$ is nondecreasing. Thus the calculation bounds the integral as in
Lemma~\ref{lem:additional_row_mass_bound}. Summing in the ranges of Definition~\ref{def:refined_rows} gives
the stated total.
\end{proof}

\subsection{Initial signed estimate on the refined intervals}\label{subsec:refined_signed}

\begin{definition}[Choice of row]\label{def:refined_choice}
In Definition~\ref{def:cancel_marks} require $l\ge0.264$, $h\le0.3612$,
$m_+<0.497$ and $v_d>g$. Keep the $a=0.17$ trials of Lemma~\ref{lem:large_label_trials}.
For the remaining trials put $B:=\max\{293,\lfloor1000h\rfloor+1\}$.
For $294\le B\le330$ round up to a multiple of five.
Replace $331$ or $332$ by $333$.
\end{definition}

\begin{definition}[Choice of mass]\label{def:refined_trial}
For $B$ from Definition~\ref{def:refined_choice} require $2v_d+20\delta<0.8541+l$.
Minimize $U(A,B)$ in Definition~\ref{def:refined_mass} over rows satisfying
$v_d+h+A/1000+20\delta\le1$ and $1000e_d\ge E$. Omit the trial if no row is available.
\end{definition}

\begin{lemma}\label{lem:refined_errors}
For the trials of Definitions~\ref{def:refined_choice} and~\ref{def:refined_trial},
Lemma~\ref{lem:final_transfer} holds with the lower error extended across $s=2$.
\end{lemma}
\begin{proof}
The conditions in Definitions~\ref{def:refined_choice} and~\ref{def:refined_trial} imply $b>h$ and all the
inequalities in Definition~\ref{def:refined_parameters} for the new trials.
Apply Lemmas~\ref{lem:refined_transfer} and~\ref{lem:refined_mass}.
For $a=0.17$ use Lemma~\ref{lem:final_transfer} with $\mu_0=0$ under the tests of Lemma~\ref{lem:large_label_trials}.

For a lower estimate at level $v$ put $x:=v-m_+$ and $y:=v-m_-$.
On $x\le2w<y$ use the uncorrected majorant $G_-$ of
Definition~\ref{def:weight_initial_cost} and the error
\[
 \frac{1}{2w}\min\{2C,\ C+2(2w-x)/w+G_-(y/w)\}.
\]
Indeed the lower bound is zero wherever the parameter is at most two.
The linear extension $C+2(2-s)$ there majorizes its error and
preserves convexity by the slope bound at two in Lemma~\ref{lem:asymptotic_grid}.
Lemma~\ref{lem:asymptotic_fixed} therefore gives the endpoint average in Definition~\ref{def:weight_initial_cost}.
On the part with parameter above two the first residual square holds.
Use $C/w$ if $y\le2w$. These choices also apply to the opposite
lower estimates in the subtraction of the auxiliary terms.
\end{proof}

\begin{lemma}\label{lem:refined_signed}
For an ordinary list $J$ of length $k\le4$ with largest refined label in $[19,50]$, the following estimates, when available, are upper bounds at odd length and lower bounds at even length for $R_N(m_J)$ in the limit.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:weight_box_level}, \ref{def:weight_initial_cost} and~\ref{def:weight_rounding} and Lemma~\ref{lem:weight_box_recurrence} with the level choices, rounding, tolerances and stopping rules of Lemma~\ref{lem:large_label_trials}. Use the following widths in millionths for the initial subdivision and the next two subdivisions, respectively,
\[
 (25,1250,2100),\quad(80,1100,1650),\quad(350,1100,1600),\quad(820,1300,1800)
\]
for $k=1,2,3,4$ in order. Start each initial subdivision at its lower endpoint and shorten its last cell.
For the auxiliary estimates use Definitions~\ref{def:refined_choice} and~\ref{def:refined_trial} and
Lemma~\ref{lem:refined_errors}. In particular require $l\ge0.264$, $h\le0.3612$,
$m_+<0.497$ and $v_d$ greater than $g$ of Definition~\ref{def:final_levels} and both
retained endpoint levels. For a lower estimate require $v_d-m_->2w$.
Use zero corrections in these trials. Retain the least error,
including the ordinary choices. As in Lemma~\ref{lem:large_label_trials}, sum with the
reciprocal logarithmic masses, round the resulting estimates outwards
at denominator $10^{15}$. The choice of sign at each step is exactly the one in Lemma~\ref{lem:weight_signed}.
\end{proof}

\section{Cancellation and the final bound for the exponent}\label{sec:cancellation_bound}

\subsection{Cancellation on products of two and three primes}\label{subsec:cancel_weight}

\begin{definition}[Exponents for three factors]\label{def:cancel_level}
In Definition~\ref{def:refined_place} take $0.43\le e<0.5$, $a:=e-b$ and $b<0.363$.
Require $3a>b$, $2e+a\ge1$, $3\lambda+h<2$ and $4\lambda<2+l$.
\end{definition}

\begin{definition}[Support]\label{def:cancel_support}
Use $\mathcal X$ and $y_i$ of Definition~\ref{def:aux_domain} with the parameters of
Definition~\ref{def:cancel_level}. Thus $x$ is squarefree, every prime divisor is at least $N^a$,
and no subset of the exponents $y_i$ has sum in $[b,e]$.
\end{definition}

\begin{definition}[Factorizations]\label{def:cancel_weight}
Let $d_r^*(x)$ count ordered factorizations of $x$ into $r$ integers greater than one.
Set $G(x):=\mathbf1_{\mathcal X}(x)(1-d_2^*(x)/2+d_3^*(x)/3)$
and $F(x):=G(x)-\mathbf1_{\mathcal X}(x)\mathbf1_{\mathbb P}(x)$.
\end{definition}

\begin{lemma}\label{lem:cancel_values}
On $\mathcal X$ the values of $G$ at lengths $1,\ldots,6$ are $1,0,0,6,36,150$.
No larger length occurs.
\end{lemma}
\begin{proof}
For $x\in\mathcal X$ of Definition~\ref{def:cancel_support}, any triple of exponents has
sum at least $3a>b$, hence greater than $e$. The average triple sum is
$3/j$. Since $e>3/7$, this gives $j\le6$ whenever $j\ge3$.
Assign the $j$ distinct primes to labelled nonempty factors.
Inclusion and exclusion over the empty factors gives
$d_2^*(x)=2^j-2$ and $d_3^*(x)=3^j-3\cdot2^j+3$.
Substitution into Definition~\ref{def:cancel_weight} gives the six values and proves $F\ge0$.
\end{proof}

\subsection{Distribution of the weight with three factors}\label{subsec:cancel_dist}

\begin{lemma}\label{lem:cancel_three}
For the moduli in Definition~\ref{def:cancel_level}, three smooth factors admit the discrepancy
estimate of Lemma~\ref{lem:fixed_long_variables} if the complementary exponent is sufficiently small.
\end{lemma}
\begin{proof}
We need the estimate on the trimmed range of Definition~\ref{def:cancel_support}.
On a dyadic box let $X$ be the product of the length parameters,
$M$ the length of the complementary product and $X_i$ the three smooth lengths,
so $X=X_1X_2X_3M$ and $\log X/\log N=1+o(1)$.
For moduli $qr$ take $q$ equal to the first marked prime.
On dyadic intervals $q\sim Q$, $r\sim R$, set
$t':=\log_X Q$, $T:=\log_X(QR)$ and $\xi:=T-1/2$.
Up to arbitrarily small enlargements, $l\le t'\le h$ and $T\le\lambda$.
We have
\[
 \log_X(R/X^{4\xi})=2-3T-t',\qquad
 \log_X(Q^{1/2}/X^{2\xi})=(2+t'-4T)/2 .
\]
By Definition~\ref{def:cancel_level} both are bounded below by a fixed positive
number. Thus, for $M\le X^{2\eta}$ with $\eta$ sufficiently small and
any fixed $C$, we have
\[
 M(\log X)^C<\min\{R/X^{4\xi},Q^{1/2}/X^{2\xi}\}.
\]
Thus Definition~\ref{def:three_factor_size_condition} holds. Use the residue class $N$
in Lemma~\ref{lem:three_factor_distribution} with $d:=qr$ and $(d,N)=1$.
In the notation of Definition~\ref{def:three_factor_discrepancy} this gives
\[
 \sum_{\substack{q\sim Q,\ r\sim R\\ (qr,N)=1}}|S_{qr}(N)|
 \ll_A X(\log X)^{-A}.
\]
Here $A$ may exceed both the exponent in the divisor bound
for $\alpha_m$ and the exponent in the derivative bounds.

After separation, the first marked prime and the remaining modulus
have multiplicity at most a fixed divisor power by Lemma~\ref{lem:modulus_slot_normalization}. Restricting to $\tau(d)\le(\log N)^D$ therefore costs
only a logarithmic factor. On the complementary set insert
$\tau(d)^H/(\log N)^{DH}$ for a fixed positive integer $H$.
In the residue sum off $u=N$, sum over $d\mid N-u$ and apply Lemma~\ref{lem:group_divisors}.
In the mean use $\sum_{d\le N}\tau(d)^J/\varphi(d)\ll_J(\log N)^{O_J(1)}$,
which follows from $d/\varphi(d)\le\tau(d)$ and the divisor moments.
Taking $H=1$ and then $D$ large gives any prescribed logarithmic saving.
The diagonal costs $N^{\lambda+o(1)}$ before the small support enlargement.
This proves the required estimate for the weighted moduli.
\end{proof}

\begin{definition}[Rough products]\label{def:cancel_rough}
For $1\le j\le3$ let $T_j(x)$ count ordered factorizations of a squarefree
$x\in[N/(\log N)^L,N)$ into $j$ integers greater than one, each with
least prime factor at least $N^a$. Set $T_j(x):=0$ elsewhere.
\end{definition}

\begin{lemma}\label{lem:cancel_rough}
For the moduli of Definition~\ref{def:cancel_level} with at least three large prime positions,
each $T_j$ of Definition~\ref{def:cancel_rough} has discrepancy $o(H_N)$.
\end{lemma}
\begin{proof}
Fix the finite approximation of Lemma~\ref{lem:fixed_sieve_refinement}.
Each factor has size at least $N^a$. We use the expansion in
Lemma~\ref{lem:rough_long} with up to three labels.

Set $z:=(2N)^{1/(\log\log(2N))^3}$ and $r:=\lfloor(\log\log N)^2\rfloor$.
In each factor expand the exclusion of primes up to $z$ by inclusion
and exclusion through order $r$. The omitted terms are bounded using
the $r$th binomial moment, whose sum over integers up to $N$ is at most
$N(\sum_{p\le z}1/p)^r/r!$. This saves any power of $\log N$.
The retained small divisors have product at most $z^{3r}=N^{o(1)}$.
Products divisible by $p^2$ with $p>z$ have total count $O(N/z)$
before multiplicities. The divisor bounds and Cauchy's inequality
with Lemma~\ref{lem:group_divisors} absorb both errors as in Lemma~\ref{lem:rough_long}.
Indeed a product giving an error either contains such a square or has
at least $r$ distinct prime divisors up to $z$. The number of choices per product
is bounded by a fixed divisor power. We may therefore expand on products
free of squares above $z$, and then remove this restriction in each sum.
Squares of primes up to $z$ are already excluded by the untruncated sieve.

For $z<p<N^a$ expand in decreasing order, recording the factor
divided by each selected prime. Stop when their product $U$ first
reaches $N^\eta$, for fixed $\eta$ as in Lemmas~\ref{lem:cancel_medium}
and~\ref{lem:cancel_three}, with $2\eta<a$. On a branch reaching this point
we have $N^\eta\le U\le N^a$. Indeed, a first prime is below $N^a$. At a later crossing,
the previous product and the last prime are each below $N^\eta$.
On a product free of squares above $z$ the labels are unique.
The sum over extensions of this prefix is its sign times
$\prod_{z<p<P^-(U)}(1-\mathbf1_{p\mid x/U})$. This imposes the absence
of primes in $(z,P^-(U))$ on the remaining factors.

Use $U$ as the medium variable of Lemma~\ref{lem:cancel_medium}. Its
coefficient is supported on $z$-rough numbers and bounded by
$3^{\omega(U)}$, where $\omega(U)$ counts the distinct prime divisors.
For each label of the largest prime $p$, freeze the other primes,
of product $v$. If $v>1$, the crossing condition is
$pv/P^-(v)<N^\eta\le pv$. For $v=1$ the condition is $N^\eta\le p$.
Thus the restrictions on $p$ are interval restrictions after separation.
Apply Lemma~\ref{lem:prime_coefficients} at scale $P^3$ for $P\le p\le2P$ and sum over $v$
as in Lemma~\ref{lem:rough_long}. Since $\log P\gg\log N/(\log\log N)^3$, any fixed
logarithmic saving is available. The truncation in Lemma~\ref{lem:non_tiny_product_selection}
applies to this fixed divisor power, and Lemma~\ref{lem:modulus_slot_normalization} normalizes the
modulus positions. This treats the crossing branches.

On a branch without a crossing the product $m$ of all selected divisors
is at most $N^{\eta+o(1)}$. After division, the remaining variables
have lengths at least $N^{a-2\eta}$ and carry no roughness restriction.
Group the labelled divisors by $m$. Their coefficient is bounded by
a fixed divisor power, since each prime can be assigned to only a bounded
number of labels. For one or two remaining factors apply Lemma~\ref{lem:fixed_long_variables},
using $2\eta+3\lambda/2<1$ for sufficiently small $\eta$.
For three apply Lemma~\ref{lem:cancel_three}.

For these separations use intervals of relative width $(\log N)^{-D}$
for a sufficiently large fixed $D$, including the assigned products
and the least prime at a crossing. On a dyadic interval $[Y,2Y]$
scale by $Y$ and apply Lemma~\ref{lem:smooth_interval_cutoff} to the free factors
in the branches without a crossing. The boundary strips have relative
width $O((\log N)^{-2D})$.
All restrictions involving a free variable of length $Y$ have
reciprocal boundary cost $O((\log N)^{-D}+Y^{-1})$ after fixing the
other factors. There are $O((\log N)^D)$ cell endpoints per dyadic interval.
Summing the smoothing strips therefore costs
$O((\log N)^{-D}+(\log N)^D/Y)$ there.
The comparison of two primes above $z$ costs
$O((\log N)^{1-D}+z^{-1})$ in reciprocal mass as in Lemma~\ref{lem:rough_long}.
Lemma~\ref{lem:group_divisors} absorbs the multiplicities by taking $D$ large.
There are at most $(\log N)^{O_D(1)}$ boxes. Apply each distribution
estimate with a sufficiently large logarithmic saving.
This proves the assertion for each $T_j$.
\end{proof}

\begin{lemma}\label{lem:cancellation_weight_discrepancy}
For a fixed finite sieve approximation at the level of Definition~\ref{def:cancel_level},
the progression discrepancy for $G$ in Definition~\ref{def:cancel_weight} is $o(H_N)$.
\end{lemma}
\begin{proof}
For at most two large prime positions use Lemma~\ref{lem:cancel_medium}
and the classical estimate of Lemma~\ref{lem:fixed_classical_level} on the
bounded prime products of Lemma~\ref{lem:cancel_values}.
For the other moduli, before the subset exclusion of
Definition~\ref{def:cancel_support}, the weight is $T_1-T_2/2+T_3/3$.
Apply Lemma~\ref{lem:cancel_rough} to the three terms.

Finally restore the excluded subset sums. On the removed integers
there are at most $\lfloor1/a\rfloor$ prime factors. Select the
first subset in a fixed order with sum in $[b,e]$. Its product supplies
the medium variable by Lemma~\ref{lem:cancel_medium}. Freeze all but one
of its prime factors and apply Lemma~\ref{lem:prime_coefficients} as in Lemma~\ref{lem:auxiliary_weight_discrepancy}.
The endpoint errors are handled by the same reciprocal interval
estimate. This proves the discrepancy bound for $G$.
\end{proof}

\subsection{Products of four or more primes}\label{subsec:cancel_mass}

\begin{definition}[Integer parameters]\label{def:cancel_grid}
Take integers $256\le B\le362$ and $430\le E\le499$.
Put $A:=E-B$, $V:=1000-E$ and $(a,b,e):=(A,B,E)/1000$.
Require $3A>B$, $2E+A\ge1000$, $3V+B<2000$, $4V<2000+B$
and $2V<854+B$.
\end{definition}

\begin{lemma}\label{lem:cancel_shape}
For $x$ counted by $F$ let $j$ be its length and $s$ the number of exponents above $e$.
Then $s\le1$, with $s=0$ if $j\ge5$. At length six all pair sums are below $b$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cancel_values}, $4\le j\le6$ and all triple sums exceed $e$.
Two exponents above $e$ leave less than $1-2e\le a$.
With one above $e$ and at least four remaining, the average triple sum
among the remaining exponents is at most $3(1-e)/4<e$.
At length six a pair of sum at least $b$ has sum greater than $e$ by
Definition~\ref{def:cancel_support}, giving the same contradiction for the other four.
\end{proof}

\begin{definition}[Cells]\label{def:cancel_cells}
For Definition~\ref{def:cancel_grid} order the $y_i$ increasingly. For $i<j$ use unit cells
$[L_i,U_i]\subset[A,B]$ for $1000y_i$. Intersect
$[1000-\sum_{i<j}U_i,1000-\sum_{i<j}L_i]$ with $[L_{j-1},B]$ if $s=0$
and $[E,1000]$ otherwise to get $[L_j,U_j]$.
\end{definition}

\begin{definition}[Index of a cell]\label{def:cancel_index}
Start with $c:=500$. If $j=4$, set $L_I:=\sum_{i\in I}L_i$ and
$U_I:=\sum_{i\in I}U_i$ for $I\subseteq\{1,2,3\}$.
For each $I$ with $B\le L_I\le U_I\le1000-B$ replace $c$ by
$\min\{c,U_I,1000-L_I\}$. Set $d:=500-c$.
\end{definition}

\begin{lemma}\label{lem:cancel_split}
Every contributing cell has $0\le d\le69$. For $d>0$ there is a subset
of exponent $n$ with $e<n\le0.5-d/1000$.
\end{lemma}
\begin{proof}
If the minimum in Definition~\ref{def:cancel_index} is below $500$, take a
minimizing $I$ and use the smaller of its product and the complementary
product. Both sums are at least $b$, hence above $e$ by
Definition~\ref{def:cancel_support}. The smaller sum is at most $c/1000$.
Thus $c>E\ge430$, which gives both assertions.
\end{proof}

\begin{definition}[Components]\label{def:cancel_components}
Let $F_d$ be the restriction of $F$ to the cells of Definitions~\ref{def:cancel_cells}
and~\ref{def:cancel_index} with index $d$. Resolve shared endpoints by the convention
of Definition~\ref{def:weight_intervals_and_sublists}. Set $v_*:=0.499999$ and $r_d:=v_*+d/1000$.
\end{definition}

\begin{lemma}\label{lem:cancel_vol}
For the integers $M_d$ below, $\limsup (\log N/N)\sum_{x<N}F_d(x)\le10^{-6}M_d$.
The sum of the $M_d$ over all indices and rows is $111\,597\,411$.
\end{lemma}
\begin{proof}
The integer ranges in Definition~\ref{def:cancel_grid} give $5{,}884$ rows.
Use the ordered prime product integral in the proof of Lemma~\ref{lem:weight_angular}.
For each $(j,s)$ in Lemma~\ref{lem:cancel_shape}, enumerate the nondecreasing
first $j-1$ cells of Definition~\ref{def:cancel_cells}. Use $U_i=L_i+1$
for $i<j$. Discard a final interval of nonpositive length.
Boundary hyperplanes have zero limiting mass.
Discard a cell if any pair interval lies in $[B,E]$, if $j\ge5$
and $U_1+U_2+U_3\le E$, or if $j=6$ and a pair among the first
five lower endpoints has sum at least $B$. The support restriction
and Lemma~\ref{lem:cancel_shape} justify these omissions.
For $j=4$ also omit $c\le E$ by Lemma~\ref{lem:cancel_split}.

For the $i$th coordinate let $m_i$ count the occurrences of its
cell among the first $i$ positions. Starting from one, divide by
$L_i m_i$ for $i=1,\ldots,j-1$. Finally multiply by $1000w_j/L_j$,
where $(w_4,w_5,w_6):=(6,36,150)$. Round up to a multiple of
$10^{-18}$ after each operation. Indeed each of the first $j-1$
reciprocal integrals is at most $1/L_i$. Ordering equal cells gives
the factorials, and $1/y_j\le1000/L_j$ for the dependent coordinate.
Lemma~\ref{lem:cancel_values} supplies the factors $w_j$.

For each row, length and index sum these bounds over cells and $s$,
multiply by $10^6$ and round up to an integer. Sum over lengths
to obtain $M_d$ for Definition~\ref{def:cancel_components}. The respective
totals before adding the three lengths are
$110\,459\,290$, $1\,106\,011$ and $32\,110$.
Adding them proves the stated sum.
\end{proof}

\begin{lemma}\label{lem:cancel_parts}
Each $F_d$ admits both ordinary sieve estimates at $v_*$.
For $d>0$ it also admits them at $r_d$ if $r_d>g$ or $m_++2\delta<e$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:fixed_classical_level} gives the classical level $v_*$ of Definition~\ref{def:cancel_components}.
For $d>0$ fix a minimizing subset in Lemma~\ref{lem:cancel_split} and separate
the two choices of its smaller side. Apply Lemma~\ref{lem:group_discrepancy_bound} to its prime product
of exponent $n$ and the complementary product. Lemma~\ref{lem:prime_coefficients} supplies
the progression estimate upon freezing all but one prime as in
Lemma~\ref{lem:non_tiny_product_selection}. The fixed multiplicities are bounded. On refined boxes
the powers to the base $N$ and to the local scale differ by $o(1)$.

By Lemma~\ref{lem:cancel_split}, $n+r_d\le1-\delta$ and $n>e>h$.
Here $q,s,\rho$ again denote the group exponents of Definition~\ref{def:group_lengths}.
Give the first two groups capacities $n-\epsilon$ and
$r_d-n+\epsilon$ for a sufficiently small $\epsilon>0$.
If $m_++2\delta<e$, put all marks in the first group. Otherwise
put the first mark there and use $r_d>g$ for the remaining squares.
The sieve positions fit by the cube argument in Lemma~\ref{lem:two_prime_sieve_levels}.
Before adding the small primes we have $\rho=0$, $q<n$,
$s\le r_d-n+\epsilon<0.14$ and $2n+s\le n+r_d+\epsilon<1$.
With at most two large modulus primes use Lemma~\ref{lem:fixed_classical_level}.
Indeed two prescribed marks have sum at most $m_+<0.497$, and
one mark and one sieve position have sum at most $(h+r_d)/2<0.497$. In the other cases the margins absorb the
small primes and the box enlargements. Lemmas~\ref{lem:fixed_sieve_signs} and~\ref{lem:fixed_euler_means} now
give both bounds, using Lemma~\ref{lem:fixed_defect_bounds} for the short upper estimate.
\end{proof}

\subsection{The signed estimate after cancellation}\label{subsec:cancel_sums}

\begin{definition}[Ordinary error]\label{def:cancel_error}
For $\sigma=+$ above and $\sigma=-$ below let $E_\sigma(v)$ be
the fixed-cutoff error of Definition~\ref{def:weight_initial_cost} at level $v$ with zero corrections.
At $s=2$ use the extension in Lemma~\ref{lem:asymptotic_grid} as in Lemma~\ref{lem:refined_errors}.
\end{definition}

\begin{definition}[Opposite error]\label{def:cancel_opposite}
Set $L_d:=E_{-\sigma}(v_*)$. When Lemma~\ref{lem:cancel_parts} permits $r_d$
replace $L_d$ by $\min\{L_d,E_{-\sigma}(r_d)\}$.
Let $\mu_d:=10^{-6}M_d$ with $M_d$ from Lemma~\ref{lem:cancel_vol}.
\end{definition}

\begin{lemma}\label{lem:cancel_transfer}
Under Definitions~\ref{def:cancel_level} and~\ref{def:cancel_grid} the mean error for the marked prime count
is at most $E_\sigma(\lambda)+\sum_{d=0}^{69}\mu_d(E_\sigma(\lambda)+L_d)$.
\end{lemma}
\begin{proof}
Put $A_d:=(\log N/N)\sum_{x<N}F_d(x)$. The mass of $G$ in the
same units is $1+\sum_d A_d+o(1)$ by Definition~\ref{def:cancel_weight}
and the prime number theorem. To count primes use $G-\sum_d F_d$
on the trimmed range. Primes below it cost $o(H_N)$ by the bounded
multiplicity of the marks. Apply the sieve with sign $\sigma$ to $G$
and the opposite sign to each $F_d$, all nonnegative by Lemma~\ref{lem:cancel_values}.

Lemma~\ref{lem:cancellation_weight_discrepancy} gives the discrepancy estimate on $G$ and
Lemma~\ref{lem:cancel_parts} gives it on each $F_d$. For a modulus $D$,
discarding $x$ with $(x,D)>1$ in the mean costs
$O(\tau(D)N^{1-a})$ before the mean coefficient, since $x$ is
$N^a$-rough. Summation of the mean coefficients with this divisor
factor costs only logarithmic powers as in Lemma~\ref{lem:auxiliary_count_error}.
A prime dividing both $N$ and $x$ costs $O(N^{1-a}\log N)$ before
divisor weights, which is negligible by Lemma~\ref{lem:group_divisors}. Take a common finite
approximation by Lemma~\ref{lem:fixed_sieve_refinement} and let its
mean error tend to zero. The reference terms of Definition~\ref{def:asymptotic_reference}
then cancel to $C/w$ because $1+\sum_d A_d-\sum_d A_d=1$.
The remaining mean error is at most
\[
 E_\sigma(\lambda)+
 \sum_{d=0}^{69} A_d(E_\sigma(\lambda)+L_d)+o(1).
\]
The sums in parentheses are nonnegative by
Definitions~\ref{def:cancel_error} and~\ref{def:cancel_opposite}. Taking upper limits
and applying Lemma~\ref{lem:cancel_vol} proves the assertion.
\end{proof}

\begin{definition}[Selected lists]\label{def:cancel_lists}
Take ordinary lists $I$ with $1\le |I|\le4$ and largest label in $[19,50]$ in the partition of Definition~\ref{def:refined_labels}.
\end{definition}

\begin{lemma}\label{lem:cancel_sums}
For each list in Definition~\ref{def:cancel_lists}, the estimate $p'_I$ below, when available, bounds $R_N(m_I)$ in the limit from above at odd length and from below at even length.
\end{lemma}
\begin{proof}
For each list of length $k$ in Definition~\ref{def:cancel_lists} subdivide its intervals from the
left with respective widths $25,65,240,630$ in millionths for
$k=1,2,3,4$. Shorten the last cell as needed. Take an upper bound at odd length and a lower bound
at even length. Use Definition~\ref{def:cancel_marks} on the resulting boxes.
A box with $m_+\ge0.497$ uses zero below and no new estimate above.
Otherwise start with $E_\sigma(v_*)$ of Definition~\ref{def:cancel_error}.
Keep this choice alone if $E_{-\sigma}(v_*)$ is unavailable.

For the other boxes take $B:=\lfloor1000h\rfloor+1$. For every row
of Definition~\ref{def:cancel_grid} with this $B$, use $\lambda:=1-e-5\delta$
and require
\[
 g<\lambda,\qquad
 2\lambda+20\delta<0.8541+l,\qquad
 3\lambda+h+20\delta<2,\qquad
 4\lambda+20\delta<2+l .
\]
Here $b>h$ by the choice of $B$, so $a+h<e<1-\lambda$.
The tests and the row conditions imply Definition~\ref{def:cancel_level}. For the lower sign also require
$\lambda-m_->2w$. Minimize the error over the initial choice and all
available trials of Lemma~\ref{lem:cancel_transfer}. A row whose first error
already reaches the current minimum cannot improve it.

Use Lemmas~\ref{lem:asymptotic_grid} and~\ref{lem:asymptotic_fixed} with the rounding of Lemma~\ref{lem:asymptotic_gain}.
At the arguments $(v-m_\pm)/w$, take the mean of the two error
majorants divided by $w$. For the lower sign cap at $C/w$. For the upper sign omit a bound
if the smaller argument is below $3/5$. Round the errors and then
the full increment in Lemma~\ref{lem:cancel_transfer} up at denominator $10^{12}$.
Use $C:=1.122918967134$. Add the minimum error to $C/w$ above
and subtract it below, retaining zero if larger below.
Use the reciprocal masses of Definition~\ref{def:weight_box_level} and the directed
rounding of Definition~\ref{def:weight_rounding}. Round the sum for the list outwards
at denominator $10^{15}$ to obtain $p'_I$. Omit an upper estimate
if any box lacks a bound.

\end{proof}

\subsection{Upper bounds for the discarded products}\label{subsec:refined_products}

\begin{lemma}\label{lem:refined_triples}
The triple bound of Lemma~\ref{lem:finer_triple} holds on the refined intervals of Definition~\ref{def:refined_labels} for any weight $F$ on their labels.
\end{lemma}
\begin{proof}
Refine Definition~\ref{def:refined_labels} at all endpoints of Definition~\ref{def:finer_product}.
List the nondecreasing triples for which the lower endpoints sum to
less than one and the upper endpoints sum to more than one.
For each triple $T$ evaluate $F(T)$ on the labels of
Definition~\ref{def:refined_labels} and retain the positive values. Use the finer
labels for the factorials of equal intervals in the integral.
Apply Lemma~\ref{lem:finer_local} to the set of all
intervals of Definition~\ref{def:finer_product} containing a refined position.
The smallest exponent is at most $1/3$, so this set is nonempty.
Use the angular upper bounds of Lemma~\ref{lem:weight_moment} and Definition~\ref{def:angular}
as in Lemma~\ref{lem:finer_triple}. Round each angular mass up at denominator
$10^{20}$ before multiplying by the weight. Summation over the positive triples gives the bound.
\end{proof}

\begin{lemma}\label{lem:refined_long}
The bound of Lemma~\ref{lem:finer_longer} holds on the refined intervals of Definition~\ref{def:refined_labels} for any weight $F$ on their labels.
\end{lemma}
\begin{proof}
Apply Definition~\ref{def:final_long} on the intervals of Definition~\ref{def:refined_labels}.
The smallest exponent is at most $1/4$, so Lemma~\ref{lem:finer_maximum}
still gives the uniform bound $6.491020087465$. For a list $T$ with
$F(T)>0$, form the ranges in Definition~\ref{def:finer_subproduct}
from its refined endpoints. Every subproduct exponent belongs to the
range obtained both from its factors and from the complementary factors.
Split these ranges at the endpoints of Definition~\ref{def:finer_product}.
Lemmas~\ref{lem:finer_composite} and~\ref{lem:final_groups} apply on the resulting pieces
because their distribution estimates depend only on the exponent ranges.
The boundary hyperplanes have zero angular mass by Lemma~\ref{lem:weight_angular}.

Use the angular bounds of Lemma~\ref{lem:finer_longer} with $F(T)$
in the test for the preliminary bound. In particular use the cubic
upper bound at lengths at least seven and round each mass $M_T$
up to a multiple of $10^{-20}$.

Sum over all nondecreasing lists of length at least four whose lower endpoints sum to less than one and whose upper endpoints sum to more than one. The intervals have lower endpoints at least $1/25$, so only lengths up to $24$ occur.
\end{proof}

\subsection{A bilinear estimate for two of the marked counts}\label{subsec:bal_marks}

\begin{definition}[One mark]\label{def:bal_par}
Partition $[0.39151,0.42550)$ into intervals $[l,\beta)$ of width
$0.000005$. Use one mark of exponent $t\in[l,\beta)$ and cutoff $w:=0.04$.
Set $\lambda:=0.52270$, $e:=0.47728$, $a:=e-\beta$ and $h:=1-2\beta$.
\end{definition}

\begin{definition}[Subset sums]\label{def:bal_rough}
Use the trimmed range and $y_i$ of Definition~\ref{def:aux_domain}.
Let $\mathcal X$ consist of its squarefree integers with all prime
factors at least $N^a$ and no subset sum in $[\beta,1-\beta]$.
For $x\in\mathcal X$ of length $j$ let $a_k$ count the $k$-subsets
with sum below $\beta$.
\end{definition}

\begin{definition}[Factorization weight]\label{def:bal_weight}
With $d_r^*$ from Definition~\ref{def:cancel_weight} put
$c_k:=2^k-3-(-1)^k$ and
$G:=\mathbf1_{\mathcal X}(1-d_2^*/2+d_3^*/3-\sum_{1\le k<j}c_k a_k)$.
On the trimmed range set $F:=G-\mathbf1_{\mathbb P}$ and elsewhere set $F:=0$.
\end{definition}

\begin{lemma}\label{lem:bal_big}
If $F(x)\ne0$, then $x\in\mathcal X$, $j\ge4$ and all $y_i<\beta$.
\end{lemma}
\begin{proof}
Every prime in the trimmed range belongs to $\mathcal X$ and has $G=1$.
For $j\ge2$ the first three terms in parentheses give
\[
 z_j:=3^{j-1}-3\cdot2^{j-1}+3
      =\sum_{k=1}^{j-1}\binom{j-1}k c_k
\]
by counting surjections as in Lemma~\ref{lem:cancel_values} and
applying the binomial theorem. We have $c_1=c_2=z_2=z_3=0$.
If some $y_i>1-\beta$, the subsets of sum below $\beta$ are
exactly those omitting $i$. Hence the last sum cancels $z_j$.
The remaining possibility follows by Definition~\ref{def:bal_rough}.
\end{proof}

\begin{definition}[Large positions]\label{def:bal_large}
On the support in Lemma~\ref{lem:bal_big} call a position large if
$y_i>h$. Call a set of positions heavy if its sum exceeds $1-\beta$.
\end{definition}

\begin{lemma}\label{lem:bal_shape}
There are three, four or five large positions. At most two other
positions occur, and only when there are three large positions.
\end{lemma}
\begin{proof}
Removing any position of size at most $h$ from a heavy set leaves
a sum above $1-\beta-h=\beta$, hence another heavy set.
Exactly one of each two complementary sets is heavy, and no
singleton is heavy. Thus the large positions cannot be covered
by two singletons. Every triple of large positions
has sum above $3h>\beta$, so it is heavy. Six large positions
would give two disjoint heavy triples.

With three large positions every pair of them is heavy. Their sum
exceeds $3(1-\beta)/2$, so the other positions have total less
than $(3\beta-1)/2<0.13826<3a$.

With four large positions exactly one pair in each of the three
partitions into pairs is heavy. The three heavy pairs intersect
pairwise. They form a triangle or have a common position.
In a triangle the preceding sum bound leaves less than $h$
for the fourth large position. Thus there is a common position,
of size $x_0$ say. If the other three large sizes are $x_i$ and
the remaining total is $d$, then $x_0+d<\beta$. Otherwise
this set would be heavy and removal of the small positions
would leave a heavy singleton. Thus
\[
 0<\sum_{i=1}^3(x_0+x_i-1+\beta)
   =2x_0-2+3\beta-d<5\beta-2-3d .
\]
In particular $d<0.04251<a$, so $d=0$.

With five large positions, averaging over their ten heavy triples
gives total large size above $5(1-\beta)/3>0.957$. The remaining
total is less than $a$.
\end{proof}

\begin{lemma}\label{lem:bal_sign}
Both $F$ and $G$ are nonnegative. On the support of $F$ we have
$F=6$ at length four and $F\le36$ at length five.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:bal_big}, a subset omitting just one position
has sum above $1-\beta$. Hence at length four we have $F=z_4=6$.
At length five we have $F=z_5-6a_3=36-6a_3$.
The complements of the counted triples are heavy pairs.
Any two intersect, so there are at most four. Indeed two pairs
meeting at one position either force all pairs through it or,
together with the edge joining their other ends, form a triangle.
Apply Lemma~\ref{lem:bal_shape}.
\end{proof}

\begin{lemma}\label{lem:bal_pack}
In a fixed upper sieve approximation at level $\lambda$, the modulus
factors fit into groups of exponents at most $0.45455+o(1)$ and $0.06815+o(1)$.
\end{lemma}
\begin{proof}
Put the marked prime in the first group. The capacities sum to
$\lambda$, and $t<0.42550$. For each successive rough prime of
exponent $v$ the two remaining capacities have sum at least $2v$
by the sieve squares, as in Lemma~\ref{lem:weight_admit}.
One of them accepts it. Attach the small prime part to either group.
By Lemmas~\ref{lem:modulus_slot_normalization} and~\ref{lem:group_boxes}
one can work on refined boxes, with arbitrarily small fixed
enlargements in the applications below.
\end{proof}

\begin{lemma}\label{lem:bal_half}
For the moduli of Lemma~\ref{lem:bal_pack} a subset of prime exponents
with sum in $[e,1-e]$ gives discrepancy $o(H_N)$ on the rough products.
\end{lemma}
\begin{proof}
Use the subset and its complement in a bounded product of primes
as in Lemma~\ref{lem:cancellation_weight_discrepancy}. On each separated box write
$U,V$ for the longer and shorter lengths and $X:=UV=N^{1+o(1)}$.
Put $n:=\log_X U$, so $1/2\le n\le1-e+o(1)$.
For $Q,R$ from Lemma~\ref{lem:bal_pack} write
$q:=\log_X Q$, $r:=\log_X R$ and $T:=q+r$.
The limiting upper bounds give
\[
\begin{aligned}
 7q+12r&\le7\lambda+5(0.06815)=3.99965,\\
 q+2T-1&\le0.45455+2\lambda-1=0.49995,\\
 q+n&\le0.45455+1-e=0.97727 .
\end{aligned}
\]
These bounds leave the strict margins of Definition~\ref{def:bal_size}
with $\epsilon=10^{-5}$ after sufficiently small enlargements.

The coefficients are divisor bounded. In the longer product freeze
all but one prime and apply Lemma~\ref{lem:prime_coefficients} to that prime,
inverting the frozen product in the residue class when coprime
and discarding it otherwise. Its length is at least $N^{a+o(1)}$.
Summing over the frozen factors costs at most a fixed power of
$\log N$ in reciprocal mass. This gives the required progression
estimate with any prescribed logarithmic saving. Repeated prime
factors and boundary strips are removed as in Lemma~\ref{lem:cancel_rough}.

Apply Lemma~\ref{lem:bilinear_residue_estimate} with $c=N$.
The modulus multiplicities are bounded by a fixed divisor power.
Truncate at $\tau(d)\le(\log N)^D$ for $d$ the modulus.
Lemma~\ref{lem:group_divisors} bounds the discarded terms off the
diagonal as in Lemma~\ref{lem:cancel_three}, and the diagonal costs
$N^{\lambda+o(1)}$ before enlargement. Taking $D$ and then the
logarithmic saving sufficiently large proves the assertion.
\end{proof}

\begin{lemma}\label{lem:bal_place}
For $t\le\beta-\delta$ with fixed small $\delta>0$, the medium
placements apply on $[\eta,a]\cup[\beta,e]$ for sufficiently small fixed $\eta>0$.
\end{lemma}
\begin{proof}
Use the notation $q,s,\rho$ of Definition~\ref{def:group_lengths} and
choose $\epsilon>0$ sufficiently small relative to $\eta,\delta$
and $1-e-\lambda$. For $n\ge\beta$ put the mark into group one,
with capacities $n-\epsilon,\lambda-n+\epsilon$ in groups one and two.
For $n\le a$ put the mark alone in group three, with capacities
$n-\epsilon,\lambda-t-n+\epsilon$ in the first two groups.
In either case the remaining capacities accept all later factors
by the squares as in Lemma~\ref{lem:bal_pack}. Before enlargement,
$q<n$, $s<0.132$ and
\[
 2(n+\rho)+s\le n+\rho+\lambda+\epsilon
 \le e+\lambda+\epsilon<1 .
\]
Apply Lemma~\ref{lem:group_discrepancy_bound}. For at most two large positions
the second square gives total exponent at most
$(0.42550+\lambda)/2<0.475$ before enlargement.
Use Lemma~\ref{lem:fixed_classical_level} in that case.
\end{proof}

\begin{lemma}\label{lem:bal_dist}
For the marks of Lemma~\ref{lem:bal_place}, $G$ has discrepancy $o(H_N)$
at level $\lambda$ in each fixed upper sieve approximation.
\end{lemma}
\begin{proof}
For at most two large modulus positions apply Lemma~\ref{lem:fixed_classical_level}
as in Lemma~\ref{lem:bal_place}. Otherwise first omit the subset
exclusion in Definition~\ref{def:bal_rough}.
Use the expansion of Lemma~\ref{lem:cancel_rough} on the first
three terms of $G$. A crossing gives an exponent in $[\eta,a]$,
covered by Lemma~\ref{lem:bal_place}. Without a crossing the
complementary exponent is at most $2\eta$. For one or two smooth
variables we have $2\eta+3\lambda/2<1$. For three the margins
in Lemma~\ref{lem:cancel_three} follow from
\[
 2-3\lambda-0.42550=0.00640,\qquad
 2+0.39151-4\lambda=0.30071 .
\]
Thus Lemmas~\ref{lem:fixed_long_variables} and~\ref{lem:three_factor_distribution} apply.

For $a_k$ distinguish a product $u<x^\beta$ of $k$ primes,
leaving one rough integer. Expand the latter as in
Lemma~\ref{lem:cancel_rough}. At a crossing use
Lemma~\ref{lem:bal_place} with $u$ in the complementary sequence.
Otherwise the complementary product including $u$ has exponent
at most $0.42550+2\eta$. Since $0.42550+2\eta+\lambda<1$,
Lemma~\ref{lem:fixed_long_variables} applies.
To separate $u<x^\beta$ use relative intervals of width
$(\log N)^{-D}$ in $u$ and the remaining product. For fixed $u$
the boundary has reciprocal cost $O((\log N)^{-D}+N^{\beta-1+o(1)})$.
Lemma~\ref{lem:group_divisors} absorbs these strips for large $D$.

Finally remove the products having a subset sum in $[\beta,1-\beta]$.
Select the first such subset in a fixed order as in
Lemma~\ref{lem:cancellation_weight_discrepancy}. Take its complement if its sum
exceeds $1/2$. The resulting sum belongs to $[\beta,e]$ or
$[e,1/2]$. Apply Lemma~\ref{lem:bal_place} or~\ref{lem:bal_half},
respectively, using the prime coefficients as in Lemma~\ref{lem:bal_half}.
\end{proof}

\begin{definition}[Sizes of the regions]\label{def:bal_sizes}
With Definition~\ref{def:bal_par} put $r:=(1-\beta)/2$,
$z:=\beta/2$, $p:=[3\beta-1-2a]_+$, $s:=[5\beta-2]_+$,
$b_0:=1-3\beta/2$ and $p_2:=[3\beta-1-4a]_+$.
\end{definition}

\begin{definition}[Four factors]\label{def:bal_four}
For $f(y):=1/\prod_{i=0}^3y_i$ write $V$ and $E$ for its means at the
four vertices and six edge midpoints of a tetrahedron. For $u_i\ge0$ and
$S:=u_1+u_2+u_3$ take $M_j:=d^3(V+7E)/96$ on the respective images below,
with $M_j=0$ if $d=0$.
\[
\begin{array}{c|c|c|c|c}
j &d &\text{Domain}&y_0& y_i\ (1\le i\le3)\\ \hline
3&p&S\le p&(3\beta-1-S)/2&r+S/2-u_i\\
4&s&S\le s&b_0+S/2&z+u_i-S/2
\end{array}
\]
\end{definition}

\begin{lemma}\label{lem:bal_four}
At length four, $M_3+M_4$ bounds the upper limit of
$(\log N/N)\sum_x F(x)$.
\end{lemma}
\begin{proof}
Use the angular integral of Lemma~\ref{lem:cancel_vol} in three
independent coordinates with density $1/\prod_i y_i$.
By Lemma~\ref{lem:bal_shape} there is one distinguished position,
either the small position or the common position of the heavy pairs.
The factor $6$ of Lemma~\ref{lem:bal_sign} cancels the ordering
factor $1/3!$ for the three others.

With three large sizes $x_1,x_2,x_3$ put
$u_i:=\sum_{j\ne i}x_j-1+\beta$ and $S:=\sum_i u_i$.
All $u_i$ are positive. We have
\[
 x_i=r+S/2-u_i,\qquad y_{\rm small}=(3\beta-1-S)/2\ge a .
\]
Thus $S\le p$ and the absolute Jacobian from $u$ to $x$ is $1/2$.
With four large positions take the common one $x_0$ and put
$u_i:=x_0+x_i-1+\beta$ for $1\le i\le3$.
Then $u_i>0$, $x_0=b_0+S/2<\beta$ and $x_i=z+u_i-S/2$.
Hence $S\le s$, again with absolute Jacobian $1/2$.

On each tetrahedron the coordinates are positive at all four vertices.
The density $f$ is convex since $\log f$ is convex.
Cut off the four corner tetrahedra at the edge midpoints.
Each has one eighth of the volume. On each corner bound $f$ by its
affine interpolant at the vertices. By symmetry of the barycentric
coordinates, the resulting mean over all four corners is $(V+3E)/4$.

The remaining octahedron has half the volume and its vertices are the
six midpoints. Join its center to each triangular face. The eight
tetrahedra have equal volume by affine equivalence with the regular
octahedron. Their vertex means average to $(f(\text{center})+3E)/4$
since every midpoint occurs four times. The center is the mean of
the midpoints, so convexity bounds this by $E$. The full mean is at
most $(V+7E)/8$. Multiplying by $p^3/12$ and $s^3/12$, respectively,
including the Jacobian, proves the two bounds.
\end{proof}

\begin{definition}[Five factors]\label{def:bal_five}
Put
\[
 M_5:=\frac{(s/2)^4}{30h^4(1-4h)}
      +\frac{p_2^4}{64a^2(r-p_2/2)^3},\qquad M:=M_3+M_4+M_5.
\]
\end{definition}

\begin{lemma}\label{lem:bal_five}
At length five, $M_5$ bounds the upper limit of
$(\log N/N)\sum_x F(x)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:bal_shape} either five or three positions are large.
In the first case every triple is heavy. Hence every pair
has sum below $\beta$. Put $u_i:=z-y_i$, so $u_i+u_j>0$ for
$i\ne j$ and $\sum_i u_i=s/2$ on a nonempty region.
If all $u_i\ge0$ the volume in four independent coordinates
is $(s/2)^4/24$. At most one $u_i$ is negative.
If it equals $-d$, subtract $d$ from each other coordinate.
The four positive differences sum to $s/2-3d$. For each choice
of the negative coordinate the additional volume is at most
\[
 \int_0^{s/6}\frac{(s/2-3d)^3}{6}\,\d d=\frac{(s/2)^4}{72}.
\]
The changes of variables here have absolute Jacobian one.
Since $y_i\ge h$ and $\sum_i y_i=1$, expanding
$\prod_i(h+(y_i-h))$ and keeping the constant and linear terms gives
$\prod_i y_i\ge h^4(1-4h)$. Multiply the volume by
$36/(5!h^4(1-4h))$ using Lemma~\ref{lem:bal_sign}.

With three large positions use the coordinates $u_i,S$ of
Lemma~\ref{lem:bal_four}. The three pairs of large positions are heavy.
A heavy pair containing a small position would leave a heavy singleton
after its removal, contrary to Lemma~\ref{lem:bal_big}. Hence $a_3=3$
by complementation and $F=36-6a_3=18$ by Lemma~\ref{lem:bal_sign}.
The two small sizes sum to $(3\beta-1-S)/2$
and each is at least $a$. Thus $S\le p_2$ and the first small size
ranges over an interval of length at most $(p_2-S)/2$.
Each large size is at least $r-p_2/2$. The three large and the two
small positions have separate ordering factors. Their contribution is at most
\[
 \frac{18}{3!\,2!\,a^2(r-p_2/2)^3}
 \int_{\substack{u_i\ge0\\ S\le p_2}}
       \frac{p_2-S}{4}\,\d u_1\,\d u_2\,\d u_3
 =\frac{p_2^4}{64a^2(r-p_2/2)^3}.
\]
Here the factor $1/4$ includes the Jacobian $1/2$.
Adding the two contributions gives $M_5$.
\end{proof}

\begin{definition}[Densities for one mark]\label{def:bal_rates}
Let $\nu:=0.499999$, $y:=[(\lambda-t)/w-3]_+$ and
\[
 U(t):=\frac4{\lambda-t}(1+y^2/4-y^3/9),\qquad
 L(t):=\frac4{\nu-t}[\log(\frac{\nu-t}w-1)]_+.
\]
\end{definition}

\begin{lemma}\label{lem:bal_rates}
On $[l,\beta)$ the marked count in units of $H_N$ has upper limit
at most $\int_l^\beta(U(t)+M(U(t)-L(t)))\,\d t/t$.
\end{lemma}
\begin{proof}
Since $0\le y<0.28$ we have
\[
 \log(1+y)\le y-y^2/2+y^3/3\le(2+y)(y/2-y^2/3).
\]
Integration of $A_+'(3+y)=\log(1+y)/(2+y)$ from
Definition~\ref{def:ordinary_numerators} gives the upper density
$U(t)$. Here $1<(\nu-t)/w<4$. For $\nu-t>2w$ the ordinary lower
density at $\nu$ is $4\log((\nu-t)/w-1)/(\nu-t)$. For $\nu-t\le2w$
use zero. These choices give $L(t)\le U(t)$.

First take $t\le\beta-\delta$. Write $\mathbf1_{\mathbb P}=G-F$ on
the trimmed range. For $G$ apply the upper sieve by
Lemmas~\ref{lem:bal_sign} and~\ref{lem:bal_dist}.
For $F$ apply the lower sieve at $\nu$ by Lemma~\ref{lem:fixed_classical_level}
on each of the bounded product regions. As in Lemma~\ref{lem:cancel_transfer},
the normalized mass of $G$ equals one plus that of $F$ up to $o(1)$,
and common prime factors with the moduli or $N$ have negligible
cost since $a\ge0.05178$. Use Lemmas~\ref{lem:bal_four} and~\ref{lem:bal_five}
on the coefficient $U(t)-L(t)$. The discarded initial segment
costs $o(H_N)$ by bounded multiplicity.
The classical upper estimate in the proof of Lemma~\ref{lem:final_large}
costs $O(\delta)$ in normalized units on the omitted strip.
Let $\delta$ tend to zero.
\end{proof}

\begin{lemma}\label{lem:bal_price}
For the singletons $54,55$ the upper limits of the marked counts
in units of $H_N$ are at most $1755233656501730/10^{15}$ and $1372056715828171/10^{15}$, respectively.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:bal_rates} round $M$ up at denominator $10^{12}$.
For $U$ use $\beta$ in the denominator and $l$ in $y$,
since $y^2/4-y^3/9$ is increasing for $0\le y\le0.28$.
Use zero for $L$ if $\nu-\beta\le2w$. Otherwise use $l$ in
the denominator and $\beta$ in the logarithm. For the argument
$x=(\nu-\beta)/w-1>1$ put $u:=(x-1)/(x+1)$ and round
$2\sum_{j=0}^{14}u^{2j+1}/(2j+1)$ down at denominator $10^{15}$.
This is a lower bound for $\log x$ by the power series.
Round $U$ up and $L$ down at denominator $10^{12}$.
Multiply $U+M(U-L)$ by $(\beta-l)/l$ and round up at
denominator $10^{15}$. Summing the numerators gives
\[
\begin{array}{c|r}
 10^6\beta\text{ in the block}&\text{Upper numerator}\\ \hline
 391515\text{--}398500&559505053590908\\
 398505\text{--}403500&411258661997684\\
 403505\text{--}408500&426781685824998\\
 408505\text{--}412500&357688255088140\\ \hline
 412505\text{--}414500&186404565462515\\
 414505\text{--}417500&292420554018692\\
 417505\text{--}425500&893231596346964
\end{array}
\]
The first four rows give the bound for label $54$ and the last three
give the bound for label $55$.
\end{proof}

\subsection{A simultaneous choice of the signed coefficients}\label{subsec:joint_weight}

\begin{definition}[Intervals]\label{def:joint_grid}
Set $b:=0.6428$. Replace endpoints $54$, $55$ and $56$ in Definition~\ref{def:refined_labels}
by $0.39151$, $0.41250$ and $0.42550$, respectively. Keep the labels in increasing order.
Let $\pi$ discard labels at least $53$ before applying the projection of Definition~\ref{def:refined_labels}.
\end{definition}

\begin{definition}[Terms retained under subdivision]\label{def:joint_fixed}
For $I_1,I_2$ from Definition~\ref{def:weight_vector} and $U$ from Definition~\ref{def:weight_change}, put $T:=\pi(D)$ and
\[
 W'_0(D):=1+U(T)-10^{-10}(533185736m_{I_1}(T)+64558904m_{I_2}(T)).
\]
\end{definition}

\begin{definition}[Five additional lists]\label{def:five_new_lists}
For $I=(53),(0,51),(0,52),(0,53),(1,49)$ in this order, set
\[
 (a_I)_I:=(641394,531480,423009,1444,44796).
\]
\end{definition}

\begin{definition}[Signed weight]\label{def:joint_weight}
For a list $D$ put $m_{j,I}(D):=\mathbf1_{\{\min D\ge j\}}m_I(D)$ for $j=1,2$.
Use $W'_0$ from Definition~\ref{def:joint_fixed}, the counts of
Definition~\ref{def:refined_counts} and the numerators of
Definition~\ref{def:five_new_lists} and Section~\ref{sec:signed_weight_recurrence}. Put
\[
 W:=W'_0+\sum_I c_I m_I+10^{-7}\sum_{j,I}a_{j,I}m_{j,I},
 \qquad c_I:=(-1)^{|I|}a_I/10^7.
\]
\end{definition}

\begin{lemma}\label{lem:joint_comparison}
For $b,W$ in Definitions~\ref{def:joint_grid} and~\ref{def:joint_weight},
$D_b(N)/H_N\ge R_N(W)-P_N(W)-Q_N(W,b)$.
\end{lemma}
\begin{proof}
All projected terms in Definition~\ref{def:joint_fixed} use labels
below $53$. These intervals and their projections are unchanged.
For a list $D$ with $n_j$ positions of label $j$ evaluate
$m_I(D)=\prod_{j=0}^{58}\binom{n_j}{m_j(I)}$, where $m_j(I)$ is the multiplicity of $j$ in $I$.
Evaluate $U$ on $\pi(D)$ by Definition~\ref{def:weight_change}.
In particular $U_5$ uses $(1-n_0+\binom{n_0}2)m_{(8,17)}(\pi(D))$.
Include the five further lists of Definition~\ref{def:five_new_lists} with the same sign rule.
For each restricted coefficient in Section~\ref{sec:signed_weight_recurrence} add $1000a_{j,I}m_I(D)$ to the
numerator at denominator $10^{10}$ if the least label is at least $j$.
For the numerators of Lemma~\ref{lem:triangular_recovery}, the maximum of $10^{10}W$ over the $59$ singletons and the maximum
over the $1770$ pairs $(i,j)$ with $0\le i\le j\le58$ both equal $10^{10}$.

Thus every allowed product contributes at most one. Subtracting the positive
parts on the remaining lists gives the inequality as in Lemma~\ref{lem:refined_reduce}.
\end{proof}

\begin{lemma}\label{lem:joint_fixed}
We have $10^{25}\liminf R_N(W'_0)\ge280753763517568500269377074$.
\end{lemma}
\begin{proof}
For $I_1,I_2$, all original labels are at most $19$. The refined labels projecting onto them are below $53$, so discarding the larger labels does not change these multiplicities. By Lemma~\ref{lem:refined_reduce}, the contribution of each projected list is the sum over all its refinements. The two upper estimates in Definition~\ref{def:star_prices} give
\[
 10^{15}(p_{I_1},p_{I_2})=(2999287353479,12176157909855).
\]
Consequently
\[
\begin{aligned}
 10^{25}\liminf R_N(W'_0)
 &\ge 10^{25}v_0+26414394723131631751538\\
 &\quad{}-533185736\cdot2999287353479-64558904\cdot12176157909855\\
 &=280753763517568500269377074,
\end{aligned}
\]
where the inequality uses Lemma~\ref{lem:combined_signed_estimate} for the constant and the two negative terms and Lemma~\ref{lem:second_cutoff_contribution} for $U$, and the equality follows by integer arithmetic.
\end{proof}

\begin{definition}[Bounds for the marked counts]\label{def:joint_prices}
For an ordinary mark $I$ in Section~\ref{sec:signed_weight_recurrence} use an upper bound for
$\limsup R_N(m_I)$ at odd length and a lower bound for $\liminf R_N(m_I)$
at even length. Section~\ref{subsec:choosing_marked_lists} specifies which estimates to use.
\end{definition}

\begin{lemma}\label{lem:joint_large}
The estimates of types $\mathrm a$ and $\mathrm d$ in Section~\ref{subsec:choosing_marked_lists}
give bounds in the direction of Definition~\ref{def:joint_prices}.
\end{lemma}
\begin{proof}
These lists have length $k\le4$ and largest label between $19$ and $47$.
Their intervals are unchanged in Definition~\ref{def:joint_grid}.
Subdivide each marked interval from its left endpoint, shortening the last
cell when necessary. Take the following initial widths in millionths.
\[
\begin{array}{c|rrrr}
 k&1&2&3&4\\ \hline
 \mathrm a,\mathrm d&25&80&350&820\\
 \mathrm b&25&65&240&630
\end{array}
\]
For $\mathrm a$ use the individual bounds in the proof of Lemma~\ref{lem:refined_signed},
including the continuation widths, tolerances and level choices there.
For the auxiliary trial $\mathrm b$ use the construction of $p'_I$ in the proof of
Lemma~\ref{lem:cancel_sums}. In each box of Definition~\ref{def:cancel_marks} take
$B:=\lfloor1000h\rfloor+1$. For the rows of Definition~\ref{def:cancel_grid} with this $B$
set $\lambda:=1-e-5\delta$ and test
\[
 g<\lambda,\qquad 2\lambda+20\delta<0.8541+l,\qquad
 3\lambda+h+20\delta<2,\qquad 4\lambda+20\delta<2+l.
\]
For a lower estimate require also $\lambda-m_->2w$.
As in Lemma~\ref{lem:cancel_sums}, omit a trial if the opposite estimate is
unavailable. Lemma~\ref{lem:cancel_transfer} applies to every retained trial.

For $\mathrm d$ start with the choices of $\mathrm a$. On each initial box
also test the trials of $\mathrm b$ at the endpoints of this same box.
The sign and the reference term agree, so the smaller error is valid
before multiplication by the reciprocal mass. All the tests concern
the box and the sign alone. The sums are finite. Rounding
each error upwards at denominator $10^{12}$ and each list bound
outwards at denominator $10^{15}$ as in Lemmas~\ref{lem:refined_signed}
and~\ref{lem:cancel_sums} gives the required one-sided bounds.
\end{proof}

\begin{lemma}\label{lem:joint_small}
For every retained $I$ with $\max I\le18$ the estimate $p_I^\circ$ of
Section~\ref{subsec:choosing_marked_lists} satisfies
$\liminf\sigma_I R_N(m_I)\ge\sigma_I p_I^\circ$.
\end{lemma}
\begin{proof}
All intervals up to label $18$ are unchanged under refinement.
The candidate lists belong to $\mathcal I$ in Definition~\ref{def:weight_vector}.
Apply Lemma~\ref{lem:one_prime_gain} to each of them. The test in
Section~\ref{subsec:choosing_marked_lists} discards entire lists and does not
alter any of the estimates retained.
\end{proof}

\begin{lemma}\label{lem:restricted_mark_estimates}
With the signs of Definition~\ref{def:restricted_mark_rule},
$\liminf\sigma R_N(m_{j,I})\ge\sigma p_{j,I}$ for each restricted mark.
\end{lemma}
\begin{proof}
Put $w_1:=0.0608$ and $w_2:=0.0835$. Each restricted mark satisfies $\min I\ge j$.
Thus after prescribing the positions in $I$, the test $\min D\ge j$
requires exactly that the remaining prime factors be at least $N^{w_j}$.
Consequently the count is $S_I(w_j)$ with the convention of
Definition~\ref{def:weight_regions}. The same argument applies when a label
is repeated, since it holds separately for each choice of positions.

In Definition~\ref{def:weight_mark_prices} replace the reference cutoff $0.04$
by $w_j$ throughout the reference terms and the initial errors.
Use the upper formula for a negative sign and the lower formula for
a positive sign in Definition~\ref{def:restricted_mark_rule}.
Take $w_0=0.009$, $K=6.54$ and $10^6\xi_k=6$ at all lengths.
The initial and continuation widths are as follows.
\[
\begin{array}{c|r|l}
 k&10^6b_k&10^6\mathbf d_k\\ \hline
 1&45&(1250,1900)\\
 2&170&(1250,1900)\\
 3&500&(1450,2100)
\end{array}
\]
Start the cells at the left endpoint and shorten the final cell as needed.
The largest prescribed exponent is at most $0.2635$ and the cutoff
does not exceed the smallest prescribed exponent. Hence the level choices
and square tests in the proof of Lemma~\ref{lem:improved_signed_estimates} apply.
Include the trial of Lemma~\ref{lem:transfer} and use
Lemma~\ref{lem:refined_errors} for lower estimates crossing parameter two.
Use Lemma~\ref{lem:weight_box_recurrence} with the indicated widths and
the rounding in Definition~\ref{def:weight_rounding}. Summing over the
decreasing cells, with the factorials for repetitions, gives $p_{j,I}$.
\end{proof}

\begin{definition}[Nine marked lists]\label{def:nine_marks}
Use the labels of Definition~\ref{def:joint_grid} and put
\[
 \mathcal J:=\{(48),(49),(50),(51),(52),(0,48),(0,49),(0,50),(1,48)\}.
\]
Take $w=0.04$, $\lambda=0.52270$ and $R:=\lambda-\sum_i t_i$ for marked exponents $t_i$.
\end{definition}

\begin{lemma}\label{lem:nine_level}
For $I\in\mathcal J$ the ordinary upper and lower densities of
Definition~\ref{def:weight_defects} apply at level $\lambda$.
\end{lemma}
\begin{proof}
Take $\beta=0.375$ and $e=0.47728$ in Definitions~\ref{def:bal_rough}
and~\ref{def:bal_weight}. Thus $a=0.10228$ and $h=0.25$.
The proof of Lemma~\ref{lem:bal_big} is unchanged. As in
Lemma~\ref{lem:bal_shape}, removing a position of size at most $h$
from a heavy set leaves a heavy set. Hence at least three positions
are large and at most three are large since $4h=1$.
Each pair of them is heavy. Their sum exceeds $3(1-\beta)/2$,
leaving less than $0.0625<a$ for all other positions.
This contradicts the length bound in Lemma~\ref{lem:bal_big} on the
support of $F$. Thus $G=\mathbf1_{\mathbb P}$ on the trimmed range.

Write $t$ for the largest prescribed exponent, so $0.35253\le t<0.375$.
When a second mark of exponent $v$ occurs, we have
\[
 t+2v\le\max\{0.3612+2(0.0608),0.355+2(0.0835)\}
 =0.522<\lambda.
\]
Thus the second mark satisfies the square required in
Lemma~\ref{lem:bal_pack}. The residual upper squares follow from
the odd cubes, and the residual lower squares from $R>2w$
and the even cubes as in Lemma~\ref{lem:weight_admit}.
Indeed $R\ge0.52270-0.355-0.0835=0.0842$.
At most two large modulus positions give total exponent at most
$(0.375+\lambda)/2<1/2$ before enlargement.

The same two capacities as in Lemma~\ref{lem:bal_pack} accept the
modulus factors, so Lemma~\ref{lem:bal_half} applies with the same
three margins. First restrict to $t\le\beta-\delta$. In the proof of
Lemma~\ref{lem:bal_place} the second capacity is at most
$\lambda-0.35253+\epsilon<0.171$ in both placements for small $\epsilon$,
and $e+\lambda<1$ is unchanged. In Lemma~\ref{lem:bal_dist} the three
smooth factors have margins
\[
 2-3\lambda-0.375=0.05690,\qquad 2+0.35253-4\lambda=0.26173.
\]
The distinguished product has exponent below $0.375$ and
$0.375+2\eta+\lambda<1$ for small $\eta$. Thus the same expansion
gives discrepancy $o(H_N)$ for either sign. Apply
Lemmas~\ref{lem:fixed_sieve_signs} and~\ref{lem:fixed_euler_means}
to $G$. Only the singleton $(52)$ meets the omitted strip for small
$\delta$. Its classical upper bound is $O(\delta)$ in normalized
units by Lemma~\ref{lem:final_large}. Let $\delta$ tend to zero.
\end{proof}

\begin{definition}[Two series]\label{def:nine_series}
For $0<u<1$ put
\[
 P(u):=1+\sum_{k=1}^{24}\frac{u^{k+1}}{k+1}
       \sum_{\substack{1\le j\le k\\j\ {\rm odd}}}\frac2j+\frac{u^{26}}{1-u},
 \qquad Q(u):=2\sum_{j=0}^{16}\frac{u^{2j+1}}{2j+1}.
\]
\end{definition}

\begin{lemma}\label{lem:nine_density}
For $s=R/w$, $P((s-3)/(s-1))$ bounds $A_+(s)$ above on the singletons
and $Q((s-2)/s)$ bounds $A_-(s)$ below on the pairs in $\mathcal J$.
\end{lemma}
\begin{proof}
On the pairs $2<s<4$, so $A_-(s)=\log(s-1)$ by
Definition~\ref{def:ordinary_numerators}. The expansion of
$\log((1+u)/(1-u))$ at $u=(s-2)/s$ gives the lower bound.
On the singletons $3<s<5$. In the integral of
$A_+'(s)=\log(s-2)/(s-1)$ put $u=(s-3)/(s-1)$. This gives
\[
 A_+(s)=1+\int_0^u\frac{\log((1+v)/(1-v))}{1-v}\,\d v.
\]
Multiplying the series and integrating gives the coefficients of
$P$ through degree $25$. For $k\ge1$ the coefficient of $u^{k+1}$
is at most $2\lceil k/2\rceil/(k+1)\le1$, giving the stated tail.
\end{proof}

\begin{lemma}\label{lem:nine_gain}
For $I\in\mathcal J$ the numerators $10^{15}p'_I$ below give bounds
in the direction of Definition~\ref{def:joint_prices}.
\end{lemma}
\begin{proof}
Divide each marked interval into cells of width $10^{-5}$.
Put $D=10^{21}$. On a singleton cell $[x,h)$ use $s=(\lambda-x)/w$
and add the integer
\[
 \lceil\frac{h-x}{x}
 \lceil\frac{4D}{\lambda-h}P(\frac{s-3}{s-1})\rceil
 \rceil .
\]
On a pair of cells $[x,h),[y,k)$ use $s=(\lambda-h-k)/w$ and add
\[
 \lfloor\frac{4(h-x)(k-y)}{hk(\lambda-x-y)}
 \lfloor D Q(\frac{s-2}{s})\rfloor\rfloor .
\]
The numerators in Lemma~\ref{lem:nine_density} increase with $s$.
The denominator choices bound $R$ and the marked exponents
in the opposite direction. The intervals of each pair are disjoint,
so there is no ordering factor. Divide each sum by $10^6$ and round
up on singletons and down on pairs to obtain $10^{15}p'_I$.
This gives
\[
\begin{array}{c|r|r|r}
 i&10^{15}p'_{(i)}&10^{15}p'_{(0,i)}&10^{15}p'_{(1,i)}\\ \hline
 48&198535320306869&66526618879055&31622405115750\\
 49&239823611167285&77755974939023&\\
 50&254359730193545&78957398391947&\\
 51&300335947453949&&\\
 52&783889598219923&&
\end{array}
\]
\end{proof}

\begin{lemma}\label{lem:extended_level}
The lower density in Lemma~\ref{lem:nine_level} also applies to two marks
$t>v$ with $0.35253\le t\le0.390$, $v\ge w$, $t+2v<\lambda$ and $t+v+2w<\lambda$.
\end{lemma}
\begin{proof}
Use $\beta=0.3905$, so $a=0.08678$ and $h=0.219$.
In the proof of Lemma~\ref{lem:bal_shape} at most four large positions
can occur. With three, the remaining total is less than
$(3\beta-1)/2=0.08575<a$. With four, a triangle would leave
less than $h$ for the fourth, and a common position would give
$5\beta-2>0$. Thus the support of $F$ is empty by Lemma~\ref{lem:bal_big}.

The two strict tests give the second square and the first residual
square as in Lemma~\ref{lem:nine_level}. On each closed box satisfying
the tests the margins are fixed. The capacities are unchanged and
$t<\beta$. At most two large modulus positions give total exponent
at most $(0.390+\lambda)/2<1/2$. The second capacity in
Lemma~\ref{lem:bal_place} stays below $0.171$. We have
$3\lambda+0.390<2$, $4\lambda<2+0.35253$ and
$\beta+2\eta+\lambda<1$ for small $\eta$. Thus the proof of
Lemma~\ref{lem:nine_level} applies without an omitted strip.
\end{proof}

\begin{lemma}\label{lem:extended_one}
For $(53)$ an upper density is
$(40001/40000)\,4 A_+(R/w)/R$ with $R$ as in Definition~\ref{def:nine_marks}.
\end{lemma}
\begin{proof}
Use $\beta=0.39269$ on the entire interval $[0.375,0.39151)$.
Here $a=0.08459$ and $h=0.21462$. In Lemmas~\ref{lem:bal_shape}
and~\ref{lem:bal_sign} only the case of three large positions and
one small position remains, since $5h>1$, $5\beta-2<0$ and $3\beta-1<4a$.
In Definition~\ref{def:bal_sizes} we have $r=0.303655$ and
$p=0.00889$. Substitution in Definition~\ref{def:bal_four} gives
$M_3<1/40000$. By Lemma~\ref{lem:bal_four} the normalized mass of
$G$ is at most $1+1/40000+o(1)$.

As in Lemma~\ref{lem:bal_rates}, restrict first to $t\le\beta-\delta$.
The capacities of Lemma~\ref{lem:bal_pack} still apply, and the second
capacity in Lemma~\ref{lem:bal_place} is below $0.148$ for small $\epsilon$.
We have $3\lambda+\beta<2$, $4\lambda<2+0.375$ and
$\beta+2\eta+\lambda<1$. The proof of Lemma~\ref{lem:bal_dist}
therefore gives discrepancy $o(H_N)$. Use the ordinary upper sieve
on $G\ge\mathbf1_{\mathbb P}$ on the trimmed range and let
$\delta$ tend to zero as in Lemma~\ref{lem:bal_rates}.
\end{proof}

\begin{lemma}\label{lem:extended_prices}
The terms in Definition~\ref{def:five_new_lists} contribute
at least $-698489916739998449622/10^{22}$ to the signed lower bound.
\end{lemma}
\begin{proof}
Use the cells and sums of Lemma~\ref{lem:nine_gain}. For $(53)$ we
still have $3<R/w<5$, so the proof of Lemma~\ref{lem:nine_density}
applies. Multiply the rounded upper numerator at denominator $10^{15}$
by $40001/40000$ and round up by Lemma~\ref{lem:extended_one}.

For pairs take $[x,h)$ for the larger exponent and $[y,k)$ for
the smaller one. Retain only cells with
\[
 h\le0.390,\qquad h+2k<\lambda,\qquad h+k+2w<\lambda .
\]
On them $2<R/w<4$, so use Lemma~\ref{lem:extended_level} with
the lower series of Lemma~\ref{lem:nine_density}. The omitted cells
give a nonnegative contribution. Writing $p'_I$ for these bounds
yields
\[
\begin{array}{c|r|r}
 I&10^{15}p'_I&(-1)^{|I|}a_I(10^{15}p'_I)\\ \hline
 (53)&1293150990383717&-829419286326173781498\\
 (0,51)&87893197422658&46713476566194273840\\
 (0,52)&195006994920092&82489713914153196828\\
 (0,53)&159265928960616&229980001419129504\\
 (1,49)&33400283605874&1496199104408731704
\end{array}
\]
Sum the last column and divide by $10^{22}$.
\end{proof}

\begin{definition}[Subdivision at length four]\label{def:parts_subdivision}
At length four in Definitions~\ref{def:cancel_cells} and~\ref{def:cancel_index} use
$2000,1000,2A,2B,2E$ in place of $1000,500,A,B,E$ and put
$d:=\lfloor(1000-c)/2\rfloor$. Keep the other lengths unchanged.
Write $F'_d$ for the resulting components of $F$.
\end{definition}

\begin{lemma}\label{lem:parts_support}
On the support of $F'_d$ some subset has sum $n$ with $e<n\le 1/2-d/1000$.
\end{lemma}
\begin{proof}
For $d>0$ take the smaller side in the proof of Lemma~\ref{lem:cancel_split}.
It has sum at most $c/2000\le1/2-d/1000$. In particular $d\le69$.

For $d=0$ suppose no subset sum lies in $[b,1-b]$.
Call a set heavy if its sum exceeds $1-b$. The whole set is heavy.
Removing a position of size at most $1-2b$ from a heavy set leaves
a sum greater than $b$, hence another heavy set.
No singleton is heavy since its complement has at least three
positions and $3a>b$. Exactly one of two complementary sets is heavy.
If at most two positions exceeded $1-2b$, we could split the positions
into two sets each containing at most one such position.
Removing the small positions from the heavy set would give a contradiction.

Thus exactly three positions exceed $1-2b$, since $4(1-2b)>1$.
Each pair of them is heavy, since its complement contains only
one of the three. Adding the three inequalities gives a total
greater than $3(1-b)/2$ on these positions. This leaves less than
$(3b-1)/2\le0.043<a$ for the other positions, contrary to
Lemma~\ref{lem:cancel_values}. Hence a subset sum lies in $[b,1-b]$.
Both sides have sum at least $b$, so both exceed $e$ by
Definition~\ref{def:cancel_support}. Take the smaller side.
\end{proof}

\begin{definition}[Levels for the components]\label{def:parts_level}
For $0\le d\le29$ put $T_d:=(522700+227d)10^{-6}$ and
$q_d:=(454550+545d)10^{-6}$. Use these levels if
$g<T_d$ or $m_++2\delta<\min\{e,q_d\}$ in Definition~\ref{def:refined_place}.
\end{definition}

\begin{lemma}\label{lem:parts_level}
Under Definition~\ref{def:parts_level} both ordinary sieve bounds for $F'_d$ apply at level $T_d$.
\end{lemma}
\begin{proof}
Select the subset of Lemma~\ref{lem:parts_support} by taking the first eligible subset in a fixed order.
Separate the bounded prime products as in Lemma~\ref{lem:cancel_parts}.
The subset and cell restrictions have finitely many boundary hyperplanes.
We use two placements according to the smaller sum $n$.

If $n\le1-T_d-0.00002$, take capacities $n-\epsilon,T_d-n+\epsilon$
in the first two groups for $0<\epsilon<10^{-5}$. If
$m_++2\delta<\min\{e,q_d\}$ put all marks in the first group,
taking $\epsilon<\delta$. Otherwise put the first mark there and
use $g<T_d$ for the subsequent marks. The remaining squares follow
from the sieve cubes as in Lemma~\ref{lem:cancel_parts}, with the trivial
lower bound when the residual parameter is at most two. Thus every
remaining factor fits. Before enlargement $q<n$, $s<0.100$, $\rho=0$ and
$2n+s\le n+T_d+\epsilon<1$ in the notation of Definition~\ref{def:group_lengths}.
For at most two large positions the classical estimate applies since
$m_+<0.497$ and $(h+T_d)/2<0.446$. Hence Lemma~\ref{lem:group_discrepancy_bound} applies
in the remaining cases as in Lemma~\ref{lem:cancel_parts}.

Otherwise take capacities $q_d,T_d-q_d$. Place all marks in the
first group under the same test, or use $h<q_d$ and $g<T_d$.
The squares again place the remaining factors. For the longer
prime product the limiting exponent $u=1-n$ satisfies
\[
  1/2+d/1000\le u<T_d+0.00002 .
\]
The three bounds in the proof of Lemma~\ref{lem:bal_half} now follow from
\[
\begin{aligned}
 7q_d+12(T_d-q_d)&=3.999650-0.000001d,\\
 q_d+2T_d-1&=0.499950+0.000999d,\\
 q_d+u&<q_d+T_d+0.00002\le0.999658.
\end{aligned}
\]
These leave the margins of Definition~\ref{def:bal_size} with
$\epsilon=10^{-5}$ after sufficiently small enlargements.
Apply Lemma~\ref{lem:bilinear_residue_estimate} with the longer product as in
Lemma~\ref{lem:bal_half}. The progression estimate follows by freezing
all its primes but one, whose exponent is at least $a$.
The two placements give the required discrepancy bounds.
Lemmas~\ref{lem:fixed_sieve_signs} and~\ref{lem:fixed_euler_means} give the two
estimates, lowering the cutoff as in Lemma~\ref{lem:fixed_defect_bounds}
for a short upper estimate.
\end{proof}

\begin{definition}[Fractions of a cube]\label{def:parts_cube}
For integer $i$ let $P(i)$ and $Q(i)$ be the volumes in $[0,1]^3$ cut out by
$x+y+z\le i$ and $x+y+2z\le i$, respectively. Write $S:=L_1+L_2+L_3$
in a cell of length four in Definition~\ref{def:parts_subdivision}.
\end{definition}

\begin{lemma}\label{lem:parts_volume}
For $F'_d$ the mass bound of Lemma~\ref{lem:cancel_vol} holds with integers $M'_d$
whose sum over the rows and indices is $99\,162\,221$.
\end{lemma}
\begin{proof}
Keep the contributions of lengths five and six. At length four
use the same omissions as in Lemma~\ref{lem:cancel_vol}, with the scale
of Definition~\ref{def:parts_subdivision}. In particular discard $c\le2E$,
since then one side in the minimizing partition has sum in $[b,e]$.

Let $s$ count the positions above $e$. Start with
\[
 f:=\min\{Q(2000-S-L_3),
 \begin{cases}
 P(S+3+2B-2000)&s=0,\\
 P(2000-2E-S)&s=1.
 \end{cases}\}
\]
Indeed, writing the first three scaled positions as
$L_1+x,L_2+y,L_3+z$, the fourth is $2000-S-x-y-z$.
It is at least the third. It is at most $2B$ for $s=0$
and at least $2E$ for $s=1$. Reflect the three coordinates
in the first case to obtain the indicated arguments of $P$.
By integrating in the last coordinate, or by inclusion and exclusion
on a simplex, the values in twelfths are
\[
 (12P(i))_{i=0}^3=(0,2,10,12),\qquad
 (12Q(i))_{i=0}^4=(0,1,6,11,12).
\]
Extend each list by its endpoint values.

For $1\le i<j\le3$ put $v=L_i+L_j$.
For each $p\in\{v,1998-v\}$ set $f=0$ if $[p,p+2]\subset[2B,2E]$.
If $p=2B-1$ or $p=2E-1$, replace $f$ by $\min\{f,1/2\}$.
The two intervals describe a pair and its complement.
At either crossing at most half the cube remains, since the sum
of two independent unit coordinates is symmetric about one.

The admissible region before ordering equal cells is invariant
under permutations within each block of equal cells. Its volume
is at most $f$, so the factorial divisors in Lemma~\ref{lem:cancel_vol}
still apply. After dividing successively by $L_i m_i$ for $i=1,2,3$, multiply
by $2000\cdot6f/L_4$ and round upwards at denominator $10^{18}$.
Sum over cells and $s$ and round upwards in millionths for each
row and index. Over the $5884$ rows the total at length four is
$98\,024\,100$. Adding $1\,106\,011$ and $32\,110$ from
Lemma~\ref{lem:cancel_vol} proves the assertion.
\end{proof}

\begin{lemma}\label{lem:parts_gain}
For $19\le\max I\le47$ the construction below gives an estimate
$p'_I$ in the direction of Definition~\ref{def:joint_prices} whenever available.
\end{lemma}
\begin{proof}
Omit $(1,1,38)$ and $(0,1,2,19)$.
Repeat the construction of $p'_I$ in the proof of
Lemma~\ref{lem:cancel_sums} with the initial widths below in millionths.
Use $10^{-6}M'_d$ from Lemma~\ref{lem:parts_volume} and include
$E_{-\sigma}(T_d)$ in the minimum for $L_d$ in
Definition~\ref{def:cancel_opposite} whenever Definition~\ref{def:parts_level}
permits. The placements for $r_d$ still apply by
Lemma~\ref{lem:parts_support}. Lemma~\ref{lem:parts_level} gives the additional
choice, so the proof of Lemma~\ref{lem:cancel_transfer} applies with $F'_d$.

The estimate is unavailable if any box lacks a required upper estimate.
Counting the ordinary lists of Definition~\ref{def:large_mark_rule}
after the two omissions gives
\[
\begin{array}{c|r|r|r}
 k&\text{Width}&\text{Lists}&\text{Available}\\ \hline
 1&8&29&29\\
 2&30&142&142\\
 3&150&154&141\\
 4&475&33&33
\end{array}
\]
\end{proof}

\subsection{Corrections for the largest marks}\label{subsec:large_corrections}

\begin{definition}[Cells for the ordered corrections]\label{def:lift_cells}
Take the fourteen lists of Definitions~\ref{def:nine_marks} and~\ref{def:five_new_lists}.
Subdivide each interval from the left with width $10^{-4}$, shortening the last cell.
Write $[x,h)$ for the larger mark and $[y,k)$ for the smaller one, with $y=k=0$ on singletons.
Retain $h\le0.390$, $h+2k<\lambda$ and $h+k+2w<\lambda$ with $\lambda=0.52270$ and $w=0.04$.
\end{definition}

\begin{lemma}\label{lem:lift_density}
On the cells of Definition~\ref{def:lift_cells} the corrected densities of
Definition~\ref{def:weight_defects} apply with $\theta=3.50$.
\end{lemma}
\begin{proof}
Take $\beta=0.3905$ as in Lemma~\ref{lem:extended_level}.
Its proof gives $G=\mathbf1_{\mathbb P}$, including for one mark.
The proof uses the first mark in the first group of Lemma~\ref{lem:bal_pack}.
Each later exponent fits by the square test. For a second mark this is
$h+2k<\lambda$. For the first lower sieve prime it follows from
$h+k+2w<\lambda$, and the remaining squares follow from the cubes
as in Lemma~\ref{lem:weight_admit}.

For an ordinary continuation keep the first mark in this group
and keep the level. In units of the remaining level, the tests
$2u<1$ and $2v<1$, $v+2u<1$ for $u<v$ in
Lemma~\ref{lem:continuation_estimates} give the new squares.
The two capacities therefore suffice throughout. The total exponent
with at most two large modulus primes is at most $(0.390+\lambda)/2<1/2$.
The proof of Lemma~\ref{lem:extended_level} now gives the ordinary estimates
on every continuation, with the small prime part absorbed by the same margins.
For total marked exponent $m$ the ratio is at least
$(1-0.35253)/(\lambda-0.35253)>3.50$ and increases with $m$.
The switched terms have coefficient $6.535364$ by Lemma~\ref{lem:weight_switch_price}.
Apply Lemma~\ref{lem:ordered_corrections} as in Lemma~\ref{lem:final_large}.
\end{proof}

\begin{lemma}\label{lem:lift_gain}
For the fourteen lists of Definition~\ref{def:lift_cells} one may add
$(-1)^{|I|}g_I/10^{15}$ to the estimates of Lemmas~\ref{lem:nine_gain}
and~\ref{lem:extended_prices}.
\end{lemma}
\begin{proof}
For a retained cell put $R_-=\lambda-h-k$, $R_+=\lambda-x-y$.
Let $c$ be the least entry in Definition~\ref{def:fixed_correction_tables}
at $\theta=3.50$ among the closed cells meeting $[R_-/w,R_+/w]$.
Use $H_\theta$ for a singleton and $h_\theta$ for a pair.
By Lemma~\ref{lem:lift_density} the signed gain in density is at least $4c/R_+$.
Indeed the earlier bounds use the ordinary densities, with an additional
factor $40001/40000$ on the upper estimate for $(53)$.
Every retained pair cell is a union of the cells admitted in
Lemmas~\ref{lem:nine_gain} and~\ref{lem:extended_prices}.

For each list $I$ sum $\lfloor 10^{15}(4c/R_+)(h-x)/h\rfloor$
on singletons, inserting the factor $(k-y)/k$ inside the floor for pairs.
These factors bound the reciprocal masses below. The resulting integers $g_I$ are
\[
\begin{array}{c|r|r|r}
 i&g_{(i)}&g_{(0,i)}&g_{(1,i)}\\ \hline
 48&171960249067&1150474081377&2061663622104\\
 49&245543331893&1556523692632&2658070316122\\
 50&315030751646&1872240928152&\\
 51&458862866524&2532873781004&\\
 52&1791418205596&8540554925377&\\
 53&5178927023507&16841073744150&
\end{array}
\]
\end{proof}

\begin{definition}[A lower initial cutoff]\label{def:band_cut}
Use Definition~\ref{def:bal_par} on $[l,\beta)\subset[0.403,0.42550)$.
With $\nu=0.499999$ put
\[
 q:=3+10^{-3}\lfloor 62000(\beta-0.4027)\rfloor,\qquad
 d:=10^{-6}\lceil10^6(\lambda-l)/q\rceil .
\]
Write $M$ for the sum of the four bounds in Lemmas~\ref{lem:bal_four}
and~\ref{lem:bal_five}, rounded up at denominator $10^{12}$.
\end{definition}

\begin{lemma}\label{lem:band_cost}
On the interval of Definition~\ref{def:band_cut} an upper density at $d$ for one mark $t$ is
$(1+M)\mathcal U(\lambda-t,d)-M\mathcal L(\nu-t,d)$ with zero corrections.
\end{lemma}
\begin{proof}
Use the two ordinary sieves in Lemma~\ref{lem:bal_rates} with cutoff $d$
in place of $w$. We have $0.021<d<w$ and $\nu-\beta>2d$.
The first square for the lower sieve follows and the upper sieve
squares follow from the odd cubes. The factorization and its mass
do not depend on this cutoff. In $\mathbf1_{\mathbb P}=G-F$ the normalized
mass of $G$ exceeds that of $F$ by $1+o(1)$.
The ordinary lower density is at most $2e^{-\gamma}/d$ and
the ordinary upper density is at least $2e^{-\gamma}/d$ by
Definition~\ref{def:ordinary_numerators} and the monotonicity of the
linear sieve functions.
Thus the mass bound $M$ applies to the difference as in Lemma~\ref{lem:bal_rates}.
\end{proof}

\begin{lemma}\label{lem:band_lower}
For $d\le u<w$ a lower density at $d$ on marks $t,u$ is
$[(1+M)\mathcal L(\lambda-t-u,d)-4M/(\nu-t-u)]_+$ with zero corrections.
\end{lemma}
\begin{proof}
The first mark lies in $[l,\beta)$ as in Definition~\ref{def:band_cut}.
Here $t+2u<0.506<\lambda$ and $\lambda-\beta-w>2d$.
For the latter inequality substitute the formula for $d$ on each
of the $4500$ intervals. Thus the second mark and the first lower
sieve prime satisfy the squares. The even cubes supply all later squares.
As in Lemma~\ref{lem:bal_pack}, the capacities $0.45455$ and $0.06815$
accept every position after the first. At most two large modulus primes
have total exponent at most $(0.42550+\lambda)/2<1/2$.
The proof of Lemma~\ref{lem:bal_dist} therefore applies to the lower sieve
for $G$ with the second mark included. The subset exclusions and the
three smooth lengths in that proof concern the variable on the prime side
and are unchanged.

For $F$ the two marks have total exponent $t+u<0.466<\nu$.
Apply the classical upper sieve at $\nu$ by Lemma~\ref{lem:fixed_classical_level}.
Since $0<\nu-t-u<3d$, its density is $4/(\nu-t-u)$.
The ordinary lower density for $G$ is smaller since
$2<(\lambda-t-u)/d<3.5$ and $\log(2.5)<1$.
Subtract and use the mass bound $M$ as in Lemma~\ref{lem:band_cost}.
The zero lower bound gives the positive part.
\end{proof}

\begin{definition}[Cost of three further primes]\label{def:band_three}
With $K=6.535364$, $c_\omega=0.567144$ put
\[
 J(d):=\frac{c_\omega K}{2}
 (\frac{\log(w/d)-2}{d}+\frac{\log(w/d)+2}{w}).
\]
Write $B(t)$ and $L(t,u)$ for the densities in Lemmas~\ref{lem:band_cost}
and~\ref{lem:band_lower}, respectively.
\end{definition}

\begin{lemma}\label{lem:band_step}
For $t$ as in Definition~\ref{def:band_cut} an upper density at $w$ is
$B(t)-\tfrac12\int_d^w L(t,u)\,\d u/u+J(d)$.
\end{lemma}
\begin{proof}
After removing the marked prime, start with a quotient sifted at $N^d$.
Repeated primes of exponent at least $d$ cost $O(N^{1-d})$ by bounded
multiplicity. If $k$ primes lie in the band $[N^d,N^w)$, then
$\mathbf1_{k=0}\le1-k/2+(k-2)_+/2$ as in Lemma~\ref{lem:single_step_candidate}.
Use Lemmas~\ref{lem:band_cost} and~\ref{lem:band_lower} on the first two terms.

The last count selects three primes of exponents $x<y<z$ in the band,
requiring the quotient left after removal to be sifted at $N^y$.
The first two must be the two least primes in the band, giving
$(k-2)_+$ choices. Since $t+x+y+z+2y<0.626$, the proof of
Lemma~\ref{lem:weight_physical} bounds this density by $c_\omega K/y$.
Indeed the mass calculation there uses only the sum of the exponents
and the cutoff, and Lemma~\ref{lem:weight_switch_price} applies to the
resulting products even for $t>0.367$.
Integrating first in $x,z$ gives
\[
 \frac{c_\omega K}{2}\int_d^w
 \log(y/d)\log(w/y)\frac{\d y}{y^2}=J(d)
\]
by integration by parts.
\end{proof}

\begin{definition}[Rounding on an interval]\label{def:band_round}
Write $[v]^+$ and $[v]^-$ for rounding up and down to multiples of $10^{-12}$,
respectively. Use $P,Q$ of Definition~\ref{def:nine_series}.
Put $R=\lambda-l$, $R'=\nu-l$ and $\Delta=\beta-l$ on each interval of
Definition~\ref{def:band_cut}.
\end{definition}

\begin{lemma}\label{lem:band_gain}
For $(54)$ and $(55)$ the bounds of Lemma~\ref{lem:bal_price} fall by
at least $5450514168932/10^{15}$ and $93902921148955/10^{15}$, respectively.
\end{lemma}
\begin{proof}
On each interval of Definition~\ref{def:band_round} put
\[
 U=[\frac4{R-\Delta}[P(\frac{R-3d}{R-d})]^+]^+,
 \qquad
 L=[\frac4{R'}[Q(\frac{R'-\Delta-2d}{R'-\Delta})]^-]^- .
\]
Here $3\le R/d<4.5$ and $2<(R'-\Delta)/d\le R'/d<4$.
Thus the series in Lemma~\ref{lem:nine_density} apply and
$B_0:=[U+M(U-L)]^+$ bounds $B(t)$ above.

Partition $[d,w)$ from the left into intervals $[y,k)$ of width
$0.00004$, shortening the last one. With $r=R-\Delta-k$ put
\[
 L_y=[\frac4{R-y}[Q(\frac{r-2d}{r})]^-]^-,
 \qquad U_k=[\frac4{R'-\Delta-k}]^+ .
\]
By Lemma~\ref{lem:band_lower} a lower bound for the integral in
Lemma~\ref{lem:band_step} is
\[
 Z=\sum_{[y,k)}[\frac{k-y}{k}\max\{0,[L_y-M(U_k-L_y)]^-\}]^- .
\]
For $J(d)$ replace $\log(w/d)$ by $Q(v)+2v^{35}/(35(1-v^2))$,
where $v=(w-d)/(w+d)$. The geometric tail gives an upper bound.
Round the resulting $J(d)$ upwards to obtain $J_0$.
All range tests above hold by substitution of
$10^6l=403000+5j$ for $0\le j<4500$.

Compare the numerator in Lemma~\ref{lem:bal_price} on each interval with
$\lceil10^{15}(\Delta/l)(B_0+J_0-[Z/2]^-)\rceil$.
Both are positive. Summing the earlier numerators and the positive
parts of the earlier minus the new numerators gives
\[
\begin{array}{r|r|r}
10^6\beta&\text{Earlier sum}&\text{Decrease}\\ \hline
403005\text{--}406000&252785916816789&236177873164\\
406005\text{--}412500&573408745599529&5214336295768\\
412505\text{--}414500&186404565462515&4479837213136\\
414505\text{--}417500&292420554018692&11538797142413\\
417505\text{--}425500&893231596346964&77884286793406
\end{array}
\]
The first two decreases apply to $(54)$ and the last three to $(55)$.
\end{proof}

\begin{lemma}\label{lem:joint_signed}
The weight of Definition~\ref{def:joint_weight} satisfies $\liminf R_N(W)>4.269447850082$.
\end{lemma}
\begin{proof}
For the ordinary lists take $p_I^\circ$ from Section~\ref{subsec:choosing_marked_lists}.
Lemma~\ref{lem:joint_small} gives the estimates up to label $18$.
For labels $19$ through $47$ use Lemmas~\ref{lem:joint_large}
and~\ref{lem:parts_gain}. For the nine lists of
Definition~\ref{def:nine_marks} add $(-1)^{|I|}g_I/10^{15}$
to the estimates of Lemma~\ref{lem:nine_gain} by Lemma~\ref{lem:lift_gain}.
Subtract the improvements in Lemma~\ref{lem:band_gain} from the upper
bounds in Lemma~\ref{lem:bal_price} for labels $54,55$.

Multiply the estimates by the signed numerators of
Lemma~\ref{lem:triangular_recovery}. Summing by length gives
\[
\begin{array}{c|r|r}
 k&|\mathcal S_k|&\sum_{I\in\mathcal S_k}(-1)^ka_I(10^{15}p_I^\circ)\\ \hline
 1&55&-435438527129498784646886\\
 2&302&285193776745195778186888\\
 3&690&-109490953400857299113201\\
 4&819&25891248867974011848337\\
 5&677&-4305239054394486744274\\
 6&319&353872699185716321121\\
 7&96&-19312238361084141811
\end{array}
\]
Write $S$ for the sum of the last column.
By Lemma~\ref{lem:restricted_mark_estimates} the sums of $a_{j,I}(10^{15}p_{j,I})$
for $j=1,2$ are respectively
\[
 429661031193138273452,\qquad 16253354058053231298 .
\]
For the five further terms Lemma~\ref{lem:extended_prices} gives
$-698489916739998449622$ in the same units.
Multiplying the five corresponding $g_I$ in Lemma~\ref{lem:lift_gain}
by $a_I$ and summing adds $8424025503239607783$.
Each positive coefficient multiplies a lower estimate and each negative
coefficient an upper estimate. Adding the fixed contribution of
Lemma~\ref{lem:joint_fixed} gives
\[
\begin{aligned}
 10^{25}\liminf R_N(W)
 &\ge 280753763517568500269377074+1000S\\
 &\quad{}+1000(429661031193138273452+16253354058053231298)\\
 &\quad{}+1000(8424025503239607783-698489916739998449622)\\
 &=42694478500826784642462074.
\end{aligned}
\]
\end{proof}

\subsection{Two weights on the complementary summand}\label{subsec:dual_weights}

\begin{definition}[Excluded products]\label{def:dual_products}
For $m$ as in Definition~\ref{def:weight_intervals_and_sublists} use $[W(m)]_+$ from Definition~\ref{def:joint_weight}.
Let $X(m)$ be this value on $m=rq$ with primes $q^b<r<q$ and $T(m)$ this value on
products of three primes. Let $Z(m)$ be the same value on products of at least four primes.
Extend all three by zero elsewhere. Put
$X_2:=\min\{X,[1-X]_+\}$ and $X_1:=X-X_2$.
\end{definition}

\begin{definition}[Cutoffs]\label{def:dual_cutoffs}
Let $B_w(m)$ indicate that every prime factor of $m$ is at least $N^w$.
Put $z:=0.150$, $\rho:=0.2032$ and $w:=0.082$.
\end{definition}

\begin{definition}[Marked factors of $n$]\label{def:dual_marks}
For $0\le i<18$ put $I_i:=[z+0.006i,z+0.006(i+1))$.
Let $m_J(n)$ count subsets of distinct prime factors of $n$ whose exponents to base $N$
have nondecreasing interval labels $J$, where $1\le |J|\le2$.
\end{definition}

\begin{definition}[Complementary weights]\label{def:dual_weights}
With the marks of Definition~\ref{def:dual_marks} put
$A_j(n):=B_z(n)(1+\sum_J(-1)^{|J|}c_{j,J}m_J(n))$ for $j=1,2$.
Use the specified numerators $10^6c_{j,J}$, with unlisted coefficients zero.
\end{definition}

\begin{definition}[Negative parts]\label{def:dual_negative}
For $A_1,A_2$ of Definition~\ref{def:dual_weights} put
$G_0:=[-A_2/2]_+$ and $G_1:=[-A_1-G_0]_+$.
\end{definition}

\begin{definition}[Marked factors of $m$]\label{def:back_marks}
For $0\le i<17$ use $J_i':=[w+0.010i,w+0.010(i+1))$.
Let $L(m)$ be the ordered list of the labels of prime factors of $m$ in these
intervals, omitting all other factors.
\end{definition}

\begin{definition}[Weight on the product]\label{def:back_weight}
For a list $L$ put $F(L):=1+\sum_{1\le |J|\le2}(-1)^{|J|}d_J m_J(L)$,
where $m_J(L)$ counts subsets of positions with labels $J$.
Use the specified numerators $10^7d_J$, with unlisted coefficients zero.
Put $B(m):=B_w(m)F(L(m))$ on squarefree integers and zero otherwise.
\end{definition}

\begin{lemma}\label{lem:back_sign}
For $N/(\log N)^{12}\le m<N$ and $N$ sufficiently large, $B(m)\ge0$.
\end{lemma}
\begin{proof}
Suppose $m$ is squarefree and $B_w(m)=1$. Write $a(L),b(L)$ for the
sums of the lower and upper endpoints in $L=L(m)$. Then $a(L)<1$.
If a factor is omitted, its exponent is at least $0.252$, so $a(L)+0.252<1$.
Otherwise $b(L)\ge1$ for sufficiently large $N$, since $\log_N m=1+o(1)$
and the endpoints belong to a fixed finite set.

Start with the empty list and numerator $10^7$. Append labels $i$ in
nondecreasing order while $a(L)<1$ continues to hold. On appending $i$
add $10^7(-d_{(i)}+\sum_{j\in L}d_{(j,i)})$ to the numerator, with
$L$ the list before appending. This counts each pair once.
Test the sign whenever $b(L)\ge1$ or $a(L)+0.252<1$, without stopping
the recursion at a failed endpoint test. There are at most twelve positions.
The counts at lengths zero through twelve are
\[
\begin{aligned}
 &(1,17,153,969,3914,7607,16356,25562,18870,7051,1091,97,2).
\end{aligned}
\]
The minimum numerator on these $81\,690$ lists is zero. This proves the claim.
\end{proof}

\begin{definition}[Triple regions]\label{def:dual_regions}
Refine Definition~\ref{def:joint_grid} at the endpoints of Definition~\ref{def:finer_product}.
Retain the nondecreasing triples $D$ whose lower endpoints sum to less than one
and upper endpoints to more than one, with $T_D:=T(D)>0$ in Definition~\ref{def:dual_products}.
\end{definition}

\begin{definition}[Shares on triples]\label{def:dual_shares}
In Definition~\ref{def:dual_regions} put
$U:=B_{0.204}\min\{B,[2T-B]_+\}$ and $V:=\min\{T-U,(B-U)/2\}$.
Set $U=V=0$ elsewhere.
\end{definition}

\begin{definition}[Lower bound on a list]\label{def:back_min}
For a list $D$ of Definition~\ref{def:joint_grid} with least lower endpoint at least $w$,
let $f_D$ be the minimum of $F$ over the choices of one exponent in each interval
of $D$, using the labels of Definition~\ref{def:back_marks}. Otherwise put $f_D:=0$.
\end{definition}

\begin{definition}[Share on longer lists]\label{def:back_long}
On a list $D$ of length at least four with $Z_D>0$ put $V_4:=\min\{Z_D,[f_D]_+/2\}$.
Set $V_4:=0$ elsewhere. Here $Z_D$ is the value of $Z$ in Definition~\ref{def:dual_products}.
\end{definition}

\begin{table}[!t]
\centering
\begin{tabular}{|rrr|rrr|rrr|}
\hline
$J$ & $10^6 c_{1,J}$ & $10^6 c_{2,J}$ & $J$ & $10^6 c_{1,J}$ & $10^6 c_{2,J}$ & $J$ & $10^6 c_{1,J}$ & $10^6 c_{2,J}$\\
\hline
$0$ & 937500 & 875000 & $4,5$ & 453234 & 346154 & $2,10$ & 283654 & 269231\\
$1$ & 901224 & 826923 & $5,5$ & 390734 & 269231 & $3,10$ & 246941 & 250000\\
$2$ & 840909 & 769231 & $0,6$ & 604021 & 500000 & $4,10$ & 200612 & 211538\\
$3$ & 804196 & 750000 & $1,6$ & 567745 & 451923 & $5,10$ & 138112 & 134615\\
$4$ & 757867 & 711538 & $2,6$ & 507430 & 394231 & $6,10$ & 109266 & 125000\\
$5$ & 695367 & 634615 & $3,6$ & 470717 & 375000 & $7,10$ & 5682 & 38462\\
$6$ & 666521 & 625000 & $4,6$ & 424388 & 336538 & $0,11$ & 341783 & 336538\\
$7$ & 562937 & 538462 & $5,6$ & 361888 & 259615 & $1,11$ & 305507 & 288462\\
$8$ & 500000 & 500000 & $6,6$ & 333042 & 250000 & $2,11$ & 245192 & 230769\\
$9$ & 493881 & 500000 & $0,7$ & 500437 & 413462 & $3,11$ & 208479 & 211538\\
$10$ & 442745 & 500000 & $1,7$ & 464161 & 365385 & $4,11$ & 162150 & 173077\\
$11$ & 404283 & 461538 & $2,7$ & 403846 & 307692 & $5,11$ & 99650 & 96154\\
$12$ & 372378 & 461538 & $3,7$ & 367133 & 288462 & $6,11$ & 70804 & 86538\\
$13$ & 321241 & 375000 & $4,7$ & 320804 & 250000 & $0,12$ & 309878 & 336538\\
$14$ & 297203 & 365385 & $5,7$ & 258304 & 173077 & $1,12$ & 273601 & 288462\\
$15$ & 137238 & 250000 & $6,7$ & 229458 & 163462 & $2,12$ & 213287 & 230769\\
$0,0$ & 875000 & 750000 & $7,7$ & 125874 & 76923 & $3,12$ & 176573 & 211538\\
$0,1$ & 838724 & 701923 & $0,8$ & 437500 & 375000 & $4,12$ & 130245 & 173077\\
$1,1$ & 802448 & 653846 & $1,8$ & 401224 & 326923 & $5,12$ & 67745 & 96154\\
$0,2$ & 778409 & 644231 & $2,8$ & 340909 & 269231 & $6,12$ & 43269 & 86538\\
$1,2$ & 742133 & 596154 & $3,8$ & 304196 & 250000 & $0,13$ & 258741 & 250000\\
$2,2$ & 681818 & 538462 & $4,8$ & 257867 & 211538 & $1,13$ & 222465 & 201923\\
$0,3$ & 741696 & 625000 & $5,8$ & 195367 & 134615 & $2,13$ & 162150 & 144231\\
$1,3$ & 705420 & 576923 & $6,8$ & 166521 & 125000 & $3,13$ & 125437 & 125000\\
$2,3$ & 645105 & 519231 & $7,8$ & 62937 & 38462 & $4,13$ & 79108 & 86538\\
$3,3$ & 608392 & 500000 & $0,9$ & 431381 & 375000 & $5,13$ & 16608 & 9615\\
$0,4$ & 695367 & 586538 & $1,9$ & 395105 & 326923 & $0,14$ & 234703 & 240385\\
$1,4$ & 659091 & 538462 & $2,9$ & 334790 & 269231 & $1,14$ & 198427 & 192308\\
$2,4$ & 598776 & 480769 & $3,9$ & 298077 & 250000 & $2,14$ & 138112 & 134615\\
$3,4$ & 562063 & 461538 & $4,9$ & 251748 & 211538 & $3,14$ & 101399 & 115385\\
$4,4$ & 515734 & 423077 & $5,9$ & 189248 & 134615 & $4,14$ & 55070 & 76923\\
$0,5$ & 632867 & 509615 & $6,9$ & 160402 & 125000 & $0,15$ & 74738 & 125000\\
$1,5$ & 596591 & 461538 & $7,9$ & 56818 & 38462 & $1,15$ & 38462 & 76923\\
$2,5$ & 536276 & 403846 & $0,10$ & 380245 & 375000 & $2,15$ & 0 & 19231\\
$3,5$ & 499563 & 384615 & $1,10$ & 343969 & 326923 &  &  & \\
\hline
\end{tabular}
\caption{Numerators of the complementary weights of Definition~\ref{def:dual_weights}.}
\label{tab:dual_weights}
\end{table}

\begin{table}[!t]
\centering
\begin{tabular}{|rr|rr|rr|rr|}
\hline
$J$ & $10^7d_J$ & $J$ & $10^7d_J$ & $J$ & $10^7d_J$ & $J$ & $10^7d_J$\\
\hline
0 & 6940862 & 2,6 & 2913949 & 8,10 & 2469504 & 12,13 & 1456855\\
1 & 6940862 & 3,6 & 2639754 & 9,10 & 2329423 & 13,13 & 1701821\\
2 & 6940862 & 4,6 & 2639754 & 10,10 & 2154065 & 0,14 & 2345370\\
3 & 6392471 & 5,6 & 2608136 & 0,11 & 2190111 & 1,14 & 2345370\\
4 & 6392471 & 6,6 & 2220369 & 1,11 & 2190111 & 2,14 & 2345370\\
5 & 6329235 & 0,7 & 2976681 & 2,11 & 2190111 & 3,14 & 2195662\\
6 & 5553702 & 1,7 & 2976681 & 3,11 & 1965094 & 4,14 & 2117652\\
7 & 5679166 & 2,7 & 2976681 & 4,11 & 1965094 & 5,14 & 1876911\\
8 & 6118276 & 3,7 & 2702486 & 5,11 & 1933477 & 6,14 & 1707830\\
9 & 5838114 & 4,7 & 2702486 & 6,11 & 1545710 & 7,14 & 1535416\\
10 & 5487398 & 5,7 & 2670868 & 7,11 & 1686620 & 8,14 & 1463679\\
11 & 4155204 & 6,7 & 2283101 & 8,11 & 1827997 & 9,14 & 1272063\\
12 & 4853737 & 7,7 & 2345833 & 9,11 & 1687916 & 10,14 & 1046708\\
13 & 4307316 & 0,8 & 3196236 & 10,11 & 1545682 & 11,14 & 750232\\
14 & 3110154 & 1,8 & 3196236 & 11,11 & 1255680 & 12,14 & 636453\\
15 & 2569012 & 2,8 & 3196236 & 0,12 & 2539377 & 13,14 & 467372\\
16 & 224160 & 3,8 & 2922041 & 1,12 & 2539377 & 0,15 & 2229683\\
0,0 & 3881724 & 4,8 & 2922041 & 2,12 & 2539377 & 1,15 & 2229683\\
0,1 & 3881724 & 5,8 & 2890423 & 3,12 & 2314361 & 2,15 & 2229683\\
1,1 & 3881724 & 6,8 & 2502656 & 4,12 & 2314361 & 3,15 & 2166382\\
0,2 & 3881724 & 7,8 & 2565388 & 5,12 & 2282743 & 4,15 & 1925641\\
1,2 & 3881724 & 8,8 & 2784943 & 6,12 & 1894976 & 5,15 & 1766365\\
2,2 & 3881724 & 0,9 & 3056155 & 7,12 & 1996798 & 6,15 & 1593952\\
0,3 & 3333334 & 1,9 & 3056155 & 8,12 & 2177263 & 7,15 & 1408817\\
1,3 & 3333334 & 2,9 & 3056155 & 9,12 & 2037183 & 8,15 & 1135606\\
2,3 & 3333334 & 3,9 & 2781960 & 10,12 & 1894949 & 9,15 & 950471\\
3,3 & 3059138 & 4,9 & 2781960 & 11,12 & 1380799 & 10,15 & 741989\\
0,4 & 3333334 & 5,9 & 2750342 & 12,12 & 1730066 & 11,15 & 458651\\
1,4 & 3333334 & 6,9 & 2362575 & 0,13 & 2266167 & 12,15 & 273211\\
2,4 & 3333334 & 7,9 & 2425307 & 1,13 & 2266167 & 0,16 & 143920\\
3,4 & 3059138 & 8,9 & 2644862 & 2,13 & 2266167 & 1,16 & 143920\\
4,4 & 3059138 & 9,9 & 2504782 & 3,13 & 2041150 & 2,16 & 143920\\
0,5 & 3301716 & 0,10 & 2880797 & 4,13 & 2041150 & 3,16 & 119331\\
1,5 & 3301716 & 1,10 & 2880797 & 5,13 & 2009533 & 4,16 & 119331\\
2,5 & 3301716 & 2,10 & 2880797 & 6,13 & 1621766 & 5,16 & 119331\\
3,5 & 3027521 & 3,10 & 2606602 & 7,13 & 1684498 & 6,16 & 119331\\
4,5 & 3027521 & 4,10 & 2606602 & 8,13 & 1904053 & 7,16 & 80242\\
5,5 & 2995903 & 5,10 & 2574984 & 9,13 & 1763972 & 8,16 & 80242\\
0,6 & 2913949 & 6,10 & 2187217 & 10,13 & 1660753 & 9,16 & 80242\\
1,6 & 2913949 & 7,10 & 2249949 & 11,13 & 1218191 & 10,16 & 63679\\
\hline
\end{tabular}
\caption{Coefficients of the weight on $m$ in Definition~\ref{def:back_weight}.}
\label{tab:back_weight}
\end{table}

\begin{definition}[Pointwise upper bound]\label{def:dual_upper}
For $n+m=N$ set $L_X(n,m):=X_1(m)A_1(n)+X_2(m)A_2(n)$ and
\[
 L(n,m):=L_X(n,m)+UA_1(n)+(V+V_4)A_2(n)+BG_0(n)+B_\rho G_1(n),
\]
where $U,V,V_4,B,B_\rho$ are evaluated at $m$.
\end{definition}

\begin{lemma}\label{lem:dual_dom}
For $n,m\ge N/(\log N)^{12}$ and $N$ sufficiently large,
$\mathbf1_{\mathbb P}(n)(X+U+V+V_4)\le L(n,m)$.
\end{lemma}
\begin{proof}
If $X>0$, the smaller prime exceeds $m^{b/(1+b)}>N^{0.252}$
for large $N$. Hence $B=B_\rho=1$. By Lemma~\ref{lem:joint_comparison},
$X\le1$. Thus $X_1,X_2\ge0$ and $X_1+2X_2=X+X_2\le1$.

On the triple regions, $B\ge0$ by Lemma~\ref{lem:back_sign}.
If $B\le T$ then $U\le B\le T$. If $B>T$ then $[2T-B]_+\le T$.
Hence $0\le U\le\min\{T,B\}$, $0\le V\le T-U$ and $U+2V\le B$.
The maximum of $10^{10}T_D$ over the $141\,700$ lists of
Definition~\ref{def:dual_regions} is $4825250000$, by evaluating the sublist counts
of Definition~\ref{def:joint_weight}. Thus $U\le B_{0.204}\le B_\rho$.
On longer lists $0\le V_4\le Z$ and $2V_4\le B$ by
Definition~\ref{def:back_min} and Lemma~\ref{lem:back_sign}.

Put $a:=X_1+U$ and $d:=X_2+V+V_4$. The three supports are disjoint,
so $a\le B_\rho$ and $a+2d\le B$. For composite $n$,
Definition~\ref{def:dual_negative} gives
\[
 -aA_1(n)-dA_2(n)\le (a+2d)G_0(n)+aG_1(n)\le BG_0(n)+B_\rho G_1(n).
\]
For prime $n$ both weights are one, giving equality.
\end{proof}

\begin{lemma}\label{lem:dual_cutoff}
For $w\in\{0.135,0.165,0.185,\rho\}$ the sieve for $B_w(N-n)$ on a fixed
product region of angular mass $J$ has normalized upper bound $K_w J$,
where $K_w$ is given below.
\end{lemma}
\begin{proof}
Apply the expansion in the proof of Lemma~\ref{lem:weight_switch_price} to $m=N-n$.
It starts with the sifted count itself. Omitting primes dividing $N$ from
the sieve only increases the count for $B_w$ in Definition~\ref{def:dual_cutoffs}.
Stop the outer sum at $w$. Each inner prime is smaller than the first,
so the partitions, levels and continuation estimates on the retained
ranges are unchanged. The product mass is bounded as in Lemma~\ref{lem:weight_angular}.
With $C:=1.122918967134$, take $K_w:=C/w+10^{-12}e_w$. Adding the empty
error and respectively the first three, four, five and six ranges in
Lemma~\ref{lem:weight_switch_price} gives
\[
 (e_{0.135},e_{0.165},e_{0.185},e_\rho)=
 (47081897328,276178744712,586731962695,1009187732600).
\]
This gives the stated bounds. In particular $K_\rho<6.535364$.
\end{proof}

\subsection{Marked counts on the complementary summand}\label{subsec:dual_estimates}

\begin{definition}[Product regions]\label{def:dual_domains}
For pairs put $u:=\log r/\log(rq)$ and
\[
 (s_1,\ldots,s_9):=(389,423,432,440,448,455,461,467,480).
\]
Split $b/(1+b)<u<1/2$ at $s_i/1000$ for $2\le i\le9$.
Use $\alpha=s_i/1000$ on the $i$-th region.
For products of three or more primes group a distinguished exponent in $[l,\min\{l+0.004,0.335\})$,
where $l:=0.132+0.004i$ for $0\le i\le50$.
\end{definition}

\begin{definition}[Marked boxes]\label{def:dual_boxes}
Put $\tau:=0.01$. Partition $[\tau,0.258)$ into $248$ cells of width $0.001$.
For a decreasing box $D$ of one to three cells let $J(D)$ list the labels
of its cells at or above $z$ in increasing order with repetitions, using
Definition~\ref{def:dual_marks}.
\end{definition}

\begin{definition}[Errors on marked boxes]\label{def:dual_errors}
For a box $D$ of Definition~\ref{def:dual_boxes} use the errors of Definition~\ref{def:switched_costs}.
At lengths one, two and three let $e(D)$ be $e_-(D,\tau)$, $e_+(D,\tau)$ and
$E_-(D,t_3;\mathbf d)$, respectively. For each $J$, including $\emptyset$, put
$F_J:=\sum_{J(D)=J}\nu(D)e(D)$.
\end{definition}

\begin{definition}[Mass of the marks]\label{def:dual_mass}
Set $C:=1.122918967134$, $\mu_\emptyset:=1$ and $c_{j,\emptyset}:=1$.
For nonempty $J$ of multiplicities $m_i$ put
$\mu_J:=\prod_{i\in J}\log(\sup I_i/\inf I_i)/\prod_i m_i!$.
\end{definition}

\begin{definition}[Upper coefficient]\label{def:dual_cost}
With Definitions~\ref{def:dual_errors} and~\ref{def:dual_mass} set
$K_j:=420700\cdot10^{-12}+\sum_J c_{j,J}((-1)^{|J|}C\mu_J/z+F_J)$,
summing over the nonzero coefficients, including the empty list.
\end{definition}

\begin{lemma}\label{lem:dual_local}
Let the product region have fixed mass $J_0$ and admissible levels. If $K_j>0$, then
$\limsup H_N^{-1}\sum_m A_j(N-m)\le K_j J_0$.
\end{lemma}
\begin{proof}
Let $S_D(w)$ count the products $m$ in the region for which $n=N-m$
is divisible by the prescribed primes of $D$ and the quotient is sifted
at $N^w$. Sum over the prescribed primes. In subscripts $u,v,t$ denote
these primes, and in inequalities their exponents. One may omit primes
dividing $N$ from the sieve. Indeed, such a prime dividing $n$ divides $m$,
so it is at least $N^\eta$ for some fixed $\eta>0$ on the region.
Their total cost is $O(N^{1-\eta}\log N)$. Repeated factors of size at
least $N^\tau$ cost $O(N^{1-\tau})$. All prescribed multiplicities are bounded.

Expand $S_\emptyset(z)$ as in Lemma~\ref{lem:charge_rule}, with $v=z$.
For a marked prime $u\ge z$ or two marked primes $u>v\ge z$,
Lemma~\ref{lem:fixed_least_prime} gives
\[
\begin{aligned}
 -S_u(z)&=-S_u(\tau)+\sum_{\tau\le v<z}S_{uv}(\tau)
                   -\sum_{\tau\le t<v<z}S_{uvt}(t),\\
 S_{uv}(z)&=S_{uv}(\tau)-\sum_{\tau\le t<z}S_{uvt}(t).
\end{aligned}
\]
In the first line the first expansion removes the least prime $v$
below $z$, and the second removes the least prime $t$ below $v$.
In the second line only the first removal is needed.
Together with the empty term these identities give exactly the
boxes of Definition~\ref{def:dual_boxes} with at most two marks.

At ranks one and two the exponent sums are at most $0.455$ by
Definition~\ref{def:dual_weights} and $0.258+z<0.455$.
Thus Lemma~\ref{lem:fixed_classical_level} permits level $0.499999$ there.
From rank three onwards use the ordinary sieve with zero corrections.
Apply Lemmas~\ref{lem:fixed_sieve_signs} and~\ref{lem:fixed_euler_means}
with the displayed signs. The third prime is the moving cutoff of
Lemma~\ref{lem:fixed_last_cutoff}. The prescribed primes have measure
$\prod_i\d t_i/t_i$ with the ordering factorials of
Definition~\ref{def:weight_box_level}. Lemma~\ref{lem:asymptotic_recurse}
cancels the reference terms below $z$, leaving $(-1)^{|J|}C\mu_J/z$
for each marked list $J$. Lemma~\ref{lem:weight_box_recurrence}
bounds the remaining error by $F_J$, with the additional empty
error at most $420700\cdot10^{-12}$ by Lemma~\ref{lem:weight_switch_price}.
Multiplication by the nonnegative $c_{j,J}$ gives Definition~\ref{def:dual_cost}.

For smooth product weights, Lemmas~\ref{lem:medium_product_reduction}
and~\ref{lem:fixed_sieve_refinement} apply to each signed term with
the same product mass. To pass to a sharp region, use smooth inner and
outer approximations. Since $|A_j|\ll B_\tau$, the error is bounded
by a constant times the sifted count at $\tau$ on their difference.
The classical upper sieve bounds its normalized upper limit by a constant
times the mass of the boundary strips. This tends to zero by
Lemma~\ref{lem:weight_angular}. Since the coefficient is positive,
the mass bound $J_0$ gives the assertion.
\end{proof}

\begin{lemma}\label{lem:dual_pair_levels}
The pair trials in the proof of Lemma~\ref{lem:pair_sieve_constants} apply throughout
$0.389\le\alpha\le0.480$ when both prime exponents belong to $[\alpha,1-\alpha]$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:group_pairs} allow the indicated range of $\alpha$.
By Lemma~\ref{lem:group_rough} each M\"obius factor in Lemma~\ref{lem:non_tiny_product_selection}
has exponent at most $0.611/3+o(1)<1/2$.
In the first covering test of Lemma~\ref{lem:pair_decomposition_coverage} the right endpoint
$b_0$ satisfies $2b_0>1-\alpha$, so at most one factor above it
remains in each original prime and each such factor is smooth.

In Definition~\ref{def:group_two} we have $3z_0>2(1-\alpha)>1$
and $2y_0+a<\alpha$. If no available subset occurs, two exponents
in the gap have sum above $z_0$ since $2x_0>y_0$.
Three in the same original prime would have sum above
$3z_0/2>1-\alpha$. At most two gap exponents, together with the discarded
factors of total exponent at most $a+24\zeta$, cannot supply an original
prime for sufficiently small $\zeta$. Hence each supplies a smooth factor
above $z_0$. Two gap exponents would then give a total above $3z_0>1$.
The alternative $x_0+z_0>1-\alpha$ or $a+y_0<1-3F/2$ gives the
required complementary length as in Lemma~\ref{lem:pair_decomposition_coverage}.
Thus Lemma~\ref{lem:group_union} applies with the same strict tests.
The other placements in Lemma~\ref{lem:pair_sieve_constants} depend only on the
prescribed positions and the modulus level.
\end{proof}

\begin{lemma}\label{lem:dual_triple_levels}
The three placements of Lemma~\ref{lem:finer_maximum} apply on each interval
of Definition~\ref{def:dual_domains} passing their endpoint tests.
\end{lemma}
\begin{proof}
Use the specified prime as the medium variable in Lemma~\ref{lem:known_coefficient}.
The other positions enter only through the complementary product.
The tests in Definition~\ref{def:finer_levels}
and the proof of Lemma~\ref{lem:finer_maximum} use lower and upper bounds
on its exponent. A test on a union of adjacent intervals therefore
applies pointwise on each constituent interval with the same capacities.
Use the first square whenever required. In particular for an enhanced
level below $0.625$, the second prefix test gives
$t_1+t_2\le(0.258+0.625)/2<1/2$.
The fixed terms at ranks one and two already use the classical level
in Lemma~\ref{lem:dual_local}. This proves the asserted validity after subdivision.
\end{proof}

\begin{definition}[Continuation widths]\label{def:dual_widths}
In Lemma~\ref{lem:weight_box_recurrence} set $w_0:=\tau$.
For pairs take $10^6\mathbf d:=(650,955,1350,1875)$ and $10^6\xi:=8$.
For triples use $10^6\mathbf d:=(980,1410,1900)$ and $10^6\xi:=9$ if $l<0.164$.
Otherwise take $10^6\mathbf d:=(1200,1560,2110)$ and $10^6\xi:=12$.
\end{definition}

\begin{definition}[Subdivision]\label{def:eight_cells}
For a box $D$ of length three in Definition~\ref{def:dual_boxes}
divide each cell into eight intervals of width $0.000125$.
Write $\mathcal R(D)$ for the resulting subboxes in decreasing
order, allowing repeated cells.
\end{definition}

\begin{lemma}\label{lem:eight_mean}
If $r(E)$ is an admissible upper error for each $E\in\mathcal R(D)$,
then $\sum_E\nu(E)r(E)/\nu(D)$ bounds the error on $D$.
\end{lemma}
\begin{proof}
Each coordinate has measure $\d t/t$.
Ordering $a$ coordinates in the same interval gives the factor $1/a!$.
Hence $\nu(D)=\sum_E\nu(E)$. Every subbox has the same list $J$ as $D$,
since the mark endpoints are cell boundaries.
Apply the lower estimate of Lemma~\ref{lem:dual_local} on each subbox.
The reference integral is additive. Thus the error on $D$ is bounded
by the sum of the errors weighted by their masses, divided by $\nu(D)$.
\end{proof}

\begin{lemma}\label{lem:dual_rates}
On the pair regions of Definition~\ref{def:dual_domains}, $A_1$ has the upper coefficients
$k_i$ below. On the first two regions $A_2$ has upper coefficients
$k'_1:=6.352940986864$ and $k'_2:=6.352154336654$.
\end{lemma}
\begin{proof}
Apart from boundary strips of vanishing mass, the two prime exponents
lie in $[\alpha,1-\alpha]$ on each region, since $b/(1+b)>0.389$
and $\log_N(rq)=1+o(1)$ after discarding $rq<N/(\log N)^{12}$.
Apply Lemmas~\ref{lem:dual_local} and~\ref{lem:dual_pair_levels}.

Enumerate decreasing lists of one, two or three cells in
Definition~\ref{def:dual_boxes}, allowing repetitions.
Omit boxes with three marks and boxes whose coefficient is zero.
For the fixed terms use the classical level. Compute the inherited
level through the first two positions as in Definition~\ref{def:weight_box_level}.
Use the classical level and $V,V_k$ of Definition~\ref{def:weight_choices}.
Include Lemma~\ref{lem:transfer} and the additional trials through rank six
in the proof of Lemma~\ref{lem:pair_sieve_constants}. Retain the level with largest
endpoint sum, using the smaller endpoint throughout on a repeated box.
Keep the first square in the additional trials. Use zero for an unavailable
lower estimate and omit any continuation requiring an unavailable upper estimate.

Use Definition~\ref{def:dual_widths} and take
$y_*:=\max\{\tau,10^{-10}\lfloor10^{10}r_-/6\rfloor\}$.
Use the shorter upper continuation of Lemma~\ref{lem:pair_shrink}
when available. Each omitted alternative in Lemma~\ref{lem:weight_box_recurrence}
can only increase the minimum. Compute the errors of Definition~\ref{def:dual_errors}
by Definitions~\ref{def:weight_initial_cost} and~\ref{def:weight_rounding}.
Start with the upper numerator of $e(D)$ at denominator $10^{12}$.
Multiply by the upper logarithmic mass of each cell at denominator
$10^{18}$ in decreasing order, rounding up to an integer after each
multiplication. Divide by the factorials of repeated cells and round
up again. Sum these integers separately for each $J(D)$.

For a box of length three in region $i$ run the level selection also
with $\alpha=s_h/1000$ for each $h<i$. Indeed, both prime exponents
still lie in $[s_h/1000,1-s_h/1000]$ off the boundary strips.
Every such trial bounds the error of the same marked count with
the same reference term. Thus we may take the minimum on each box
before summing, since the multipliers $c_{j,J}$ are nonnegative.
At lengths one and two the classical levels are unchanged.

At length three include the trial of Lemma~\ref{lem:eight_mean}.
On each subbox use the same level selection with no continuation,
retaining zero as an alternative lower bound.
In units of $10^{-18}$ let $d_D$ bound $\nu(D)$ below and
$m_E$ bound $\nu(E)$ above. Multiply the logarithmic widths in
decreasing coordinate order, rounding outwards after each multiplication.
For $D$ divide by the factorials of repeated cells, rounding down.
For $E$ divide by $a$ on the $a$-th occurrence of a cell, rounding up.
Since each original logarithmic width exceeds $0.003$, $d_D>0$.
With $r_E$ the upper error numerator at denominator $10^{12}$,
the alternative upper numerator on $D$ is
\[
 \lceil\frac{10^{12}}{d_D}\sum_{E\in\mathcal R(D)}
  \lceil\frac{r_E m_E}{10^{12}}\rceil\rceil .
\]
Take the smaller of the two upper numerators before multiplying
by the mass of $D$. Either trial can use an earlier region as above.

On the original boxes of length three repeat the first region's
calculation with the same four widths. In the stopping rule of
Lemma~\ref{lem:pair_sieve_constants} replace the thresholds at ranks four, five
and six by $0.622$, $0.618$ and $0.617$, respectively.
This permits further changes of cutoff in Lemma~\ref{lem:weight_box_recurrence}.
Each new alternative bounds the same integral and uses the same
rules for the levels. Retain the smaller error on each box before
multiplication by its mass. The first region's estimate applies
to all nine regions since each has both prime exponents above
$0.389$ away from boundary strips of vanishing mass.

Repeat this last calculation with the additional choice
\[
 \max\{1-3F/2-16\cdot10^{-6},\,0.1665\}
\]
as the upper endpoint for $a$ and, when required, for $a+y_0$ in
Definitions~\ref{def:group_one} and~\ref{def:group_two}.
Use the modulus bound of the corresponding test for $F$.
The first choice follows from Lemma~\ref{lem:pair_decomposition_coverage}. For the second,
each prescribed position satisfies the first square and the later
positions satisfy it by Lemma~\ref{lem:group_boxes}.
Since $\lambda<0.625$, we have $0.1665<1-4\lambda/3$.
Thus Lemma~\ref{lem:average_cover} applies in both ranges of $T$.
Retain the smaller error before summation. This improves the
first region on 171\,548 boxes of length three.

Apply the same calculation with the following two choices of
$(\alpha,c)$, replacing $0.1665$ by $c$ in the maximum above.
\[
 \begin{array}{c|c|r}
 \alpha&c&\text{Strict improvements retained}\\ \hline
 0.389&0.19225&320\,381\\
 0.455&0.24995&266\,829
 \end{array}
\]
Both values of $c$ are below $1/4$, so Lemma~\ref{lem:inside_cover}
applies with the same squares. Use the first row on all nine regions.
On the last four regions, outside the boundary strips, both prime
exponents are at least $0.455$, so we may also use the second row.
In the displayed order take the smaller error on each box before
multiplying by its mass. The counts refer to the first and sixth
regions, respectively, and may overlap. A later region admits all
earlier estimates on the same box. Including further trials on boxes
of length three can only decrease the upper bounds.

For $x\ge1$ set $t:=(x-1)/(x+1)$. A lower bound for $\log x$ is
$2\sum_{i=0}^{23}t^{2i+1}/(2i+1)$.
Adding $2t^{49}/(49(1-t^2))$ gives an upper bound since all remaining
denominators are at least $49$. In the reference terms of
Definition~\ref{def:dual_cost} use lower logarithms for singletons and
upper logarithms for pairs of marks. Use the first column of coefficients
in Definition~\ref{def:dual_weights} for $A_1$ and the second for $A_2$.
The following are upper bounds in units of $10^{-12}$.
The middle column includes $420700$ for the empty list.
\[
\begin{array}{r|r|r}
 s_i&420700+10^{12}F_\emptyset&10^{12}k_i\\ \hline
 389&122968799128&6385076570137\\
 423&122956878965&6384301989372\\
 432&122955948742&6382967093463\\
 440&122955817459&6381370502881\\
 448&122955817459&6380302137179\\
 455&122937172131&6376105326863\\
 461&122937170711&6376065791330\\
 467&122937169151&6375928723122\\
 480&122935966726&6375394331092
\end{array}
\]
For $A_2$ the first two rows give upper numerators
$6352940986864$ and $6352154336654$ at the same denominator.
\end{proof}

\begin{lemma}\label{lem:dual_triple_rates}
On the distinguished intervals of Definition~\ref{def:dual_domains}, the following values $K_{j,l}$ are upper coefficients for $A_j$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:dual_local} with the cells and the directed
rounding in Lemma~\ref{lem:dual_rates}. Use the distinguished prime trials
of Lemmas~\ref{lem:known_coefficient} and~\ref{lem:dual_triple_levels}
through rank five, retaining the ordinary selections. Take the widths
and tolerances in Definition~\ref{def:dual_widths} and
$y_*:=\max\{\tau,10^{-10}\lfloor10^{10}r_-/9\rfloor\}$.
Use the same boxes for both columns of Definition~\ref{def:dual_weights}.
For $l<0.164$ only the second column is needed.
Indeed, we apply $A_1$ to a triple only when its least exponent is at least $0.204$.
Summing the terms of Definition~\ref{def:dual_cost} with the respective
coefficients and rounding upwards at denominator $10^{12}$ gives the stated $K_{j,l}$.
\end{proof}

\begin{table}[!t]
\centering
\begin{tabular}{|rrr|rrr|}
\hline
$10^3l$ & $10^{12}K_{1,l}$ & $10^{12}K_{2,l}$ & $10^3l$ & $10^{12}K_{1,l}$ & $10^{12}K_{2,l}$\\
\hline
132 & --- & 6331113917049 & 236 & 6365128696039 & 6333147263706\\
136 & --- & 6333421236276 & 240 & 6370832190202 & 6338656715271\\
140 & --- & 6334635014824 & 244 & 6374966034425 & 6342433161594\\
144 & --- & 6334523957080 & 248 & 6369391546284 & 6335718082285\\
148 & --- & 6333879195037 & 252 & 6365636610838 & 6332521684476\\
152 & --- & 6334010243179 & 256 & 6363742146597 & 6331013439422\\
156 & --- & 6333671062122 & 260 & 6362668584156 & 6330096424001\\
160 & --- & 6332687637513 & 264 & 6362675330196 & 6330204858223\\
164 & 6364157821428 & 6332121001588 & 268 & 6363111613501 & 6330650773771\\
168 & 6363666790745 & 6332126956024 & 272 & 6363659590356 & 6331195661027\\
172 & 6364396654106 & 6332982773867 & 276 & 6364123380201 & 6331685297413\\
176 & 6364648894406 & 6333167178883 & 280 & 6364583197181 & 6332159989776\\
180 & 6364106502836 & 6332603941065 & 284 & 6364744608321 & 6332242420557\\
184 & 6363636873326 & 6332206103473 & 288 & 6364979000229 & 6332356871856\\
188 & 6365874258406 & 6334456948342 & 292 & 6365981077741 & 6333226608071\\
192 & 6369282008504 & 6337962927490 & 296 & 6367008164106 & 6334155659626\\
196 & 6366569886147 & 6335168118114 & 300 & 6368051849228 & 6335120940637\\
200 & 6364342915837 & 6332781732866 & 304 & 6369073419603 & 6336003272868\\
204 & 6363385892346 & 6331927909455 & 308 & 6369126775113 & 6335899618285\\
208 & 6363388107842 & 6331994734798 & 312 & 6370887746864 & 6337575010578\\
212 & 6362872178401 & 6331510712470 & 316 & 6373148395583 & 6339694692461\\
216 & 6362069553272 & 6330567942889 & 320 & 6374579553772 & 6340989914754\\
220 & 6361432906600 & 6329829542663 & 324 & 6375175299869 & 6341477612724\\
224 & 6361182830910 & 6329479937783 & 328 & 6374528953056 & 6340862608079\\
228 & 6361534254079 & 6329597610142 & 332 & 6370211055163 & 6336828894159\\
232 & 6362588890087 & 6330631319645 &  &  & \\
\hline
\end{tabular}
\caption{Upper coefficients for $A_1$ and $A_2$ on the distinguished intervals of Definition~\ref{def:dual_domains}. A dash indicates that the share is zero.}
\label{tab:dual_rates}
\end{table}

\begin{lemma}\label{lem:back_early}
For a distinguished prime exponent in $[0.080,0.335)$, $6.35$ is an upper
coefficient for $A_2$ on its product region.
\end{lemma}
\begin{proof}
Above $0.132$ use Lemma~\ref{lem:dual_triple_rates}.
For $l=0.080+0.004i$ with $0\le i\le12$, use $[l,l+0.004)$ as
the distinguished interval. The tests of Lemma~\ref{lem:dual_triple_levels}
apply on the constituent intervals of Definition~\ref{def:finer_product},
whose left endpoints start at $0.04$.

In Definition~\ref{def:dual_boxes} use cells of width $0.002$ on
$[\tau,0.260)$, with the marks still ending at $0.258$.
The boundaries of the marks are cell endpoints. In the proof of
Lemma~\ref{lem:dual_triple_rates} take
$10^6\mathbf d=(1640,2160,3000)$ and $10^6\xi=20$.
With the same rounding, the coefficients multiplied by $10^{12}$
and rounded up are
\[
\begin{array}{r|r@{\qquad}r|r}
 10^3l&10^{12}K_{2,l}&10^3l&10^{12}K_{2,l}\\ \hline
 80&6347521870054&108&6339636623449\\
 84&6345935181493&112&6339778523859\\
 88&6344143743378&116&6340274395116\\
 92&6342746883947&120&6340343935248\\
 96&6341842605180&124&6339634535513\\
 100&6340760300133&128&6339445764042\\
 104&6339971627335&&
\end{array}
\]
The largest of these bounds is $6.347521870054<6.35$.
\end{proof}

\begin{lemma}\label{lem:back_price}
For a fixed product region on $n$ of angular mass $J_0$, we have
$\limsup H_N^{-1}\sum_n B(N-n)\le7.328520035736J_0$.
\end{lemma}
\begin{proof}
Apply the expansion in Lemma~\ref{lem:dual_local} with $n$ and $m$ interchanged.
Use $w$ in place of $z$ and the marks of Definition~\ref{def:back_marks}.
There are still at most two marks in each term of $B$. Thus the signs
at ranks one, two and three are again minus, plus and minus.
Deleting repeated prime factors of $m$ costs
$O(\sum_{d\ge N^w}N/d^2)=o(H_N)$ on the support of $B_w$.
The fixed terms at ranks one and two have total prescribed exponent at most
$0.455$ by Definition~\ref{def:back_weight} and $0.252+w<0.455$.
The sharp boundaries are handled as in Lemma~\ref{lem:dual_local}
since $|B|\ll B_\tau$.

Use the cells of Definition~\ref{def:dual_boxes} up to $0.252$, with $J(D)$ now listing the labels at or above $w$.
For the fixed terms take the classical level. At rank three and above
retain the ordinary selections $V,V_k$ of Definition~\ref{def:weight_choices}
and the transfer of Lemma~\ref{lem:transfer}, with both square tests.
These choices use the general product estimate in the proof of
Lemma~\ref{lem:weight_switch_price}. In particular no distinguished
factor is required. In the moment test take the least $7\le k\le25$
with the upper endpoint of the selected sum plus $10^{-6}$ below $u_k$
if such a $k$ exists. Otherwise take $V_\infty$ for upper endpoints
at most $0.249999$ and $V$ for larger endpoints.
Use the continuation and rounding of Lemma~\ref{lem:dual_rates} with
$10^6\mathbf d=(1250,1700,2500)$ and $10^6\xi=15$.

In Definition~\ref{def:dual_cost} put $d_\emptyset=1$ and take
$\mu_J,F_J$ on these cells and marks. The empty error including
$420700\cdot10^{-12}$ is at most $19368481\cdot10^{-12}$.
Summing over the empty list and the $160$ entries gives
\[
\begin{aligned}
 \frac{C}{w}\sum_J(-1)^{|J|}d_J\mu_J
   &\le 7.147790998673,\\
 420700\cdot10^{-12}+\sum_J d_JF_J
   &\le 0.180729037063 .
\end{aligned}
\]
The two upper bounds sum to $7.328520035736$. This coefficient is positive,
so the mass bound $J_0$ applies.
\end{proof}

\begin{lemma}\label{lem:dual_negative}
We have $\limsup H_N^{-1}\sum_{n+m=N}(BG_0(n)+B_\rho G_1(n))<0.044185674007$.
\end{lemma}
\begin{proof}
The weights in Definition~\ref{def:dual_weights} are bounded since at most
six prime factors have exponent at least $z$. Discarding either
summand below $N/(\log N)^{12}$ costs $o(H_N)$. For $B_z(n)=1$,
repeated prime factors cost $O(\sum_{d\ge N^z}N/d^2)=o(H_N)$.
On products of at most two primes at most one position is marked,
since $2\cdot0.258<1$. All singleton coefficients in Definition~\ref{def:dual_weights}
are at most one, so both negative parts vanish there.

Append $0.390,0.560,0.780,1$ to the endpoints of Definition~\ref{def:dual_marks}.
The four additional intervals have no marks. For $3\le k\le6$ retain
the nondecreasing lists $L$ of length $k$ whose lower endpoints sum
to less than one and upper endpoints to more than one. Lists meeting
only the boundary have zero limiting mass by Lemma~\ref{lem:weight_angular}.
In Lemma~\ref{lem:weight_moment} use the containing simplex bound when
its unweighted value is at most $10^{-11}$, and the polynomial majorant
otherwise. Round the mass $M_L$ upwards at denominator $10^{20}$.
Put
\[
 Z_{i,k}:=\sum_{|L|=k}(2\cdot10^6 G_i(L))(10^{20}M_L).
\]
Count each marked position and each unordered pair of marked positions
once, including pairs of equal labels. Taking the two positive parts
in Definition~\ref{def:dual_negative} in order gives
\[
\begin{array}{c|r|r|r}
 k&\#L& Z_{0,k}& Z_{1,k}\\ \hline
 3&229 &406429360848937667&636628282940541166\\
 4&1490&854743100790649826683592&340509069035530664209897\\
 5&4932&41345828757453556789480&6850617154738513260737\\
 6&509&0&0
\end{array}
\]
Apply Lemma~\ref{lem:back_price} to $B$ and Lemma~\ref{lem:dual_cutoff}
to $B_\rho$ on each such product region for $n$.
With $K_*=7.328520035736$ the two upper bounds are
\[
 \frac{K_*\sum_k Z_{0,k}}{2\cdot10^{26}}<0.032835043263,\qquad
 \frac{6.535364\sum_k Z_{1,k}}{2\cdot10^{26}}<0.011350630744 .
\]
Adding the two bounds proves the claim.
\end{proof}

\subsection{Bounds for the excluded products}\label{subsec:joint_excluded}

\begin{lemma}\label{lem:joint_pairs}
We have
$\limsup H_N^{-1}\sum_{n+m=N}L_X(n,m)<2.737772489185$.
\end{lemma}
\begin{proof}
Discard $m<N/(\log N)^{12}$ at cost $o(H_N)$.
For $u$ of Definition~\ref{def:dual_domains} we have
$0.389<6428/16428<0.39151<0.41250<0.423<0.42550<0.432$.
The larger prime has exponent above $0.42550$ and the smaller
has exponent $u+o(1)$ uniformly. The additional pairs in
Definition~\ref{def:five_new_lists} require a label at most $1$ and
the largest label of a restricted term is $19$.
Thus only the singletons $53,54,55$ can affect the constant term of $W$.
By Definition~\ref{def:five_new_lists} and Section~\ref{sec:signed_weight_recurrence}
they decrease the weight on their respective intervals by
\[
 (\delta_1,\delta_2,\delta_3):=(0.0641394,0.1062959,0.0639950).
\]
Replacing $\log_N r$ by $u$ in these tests costs $o(H_N)$ by
Lemma~\ref{lem:dual_local}.

Put $v_0:=b$, $v_i:=s_{i+1}/(1000-s_{i+1})$ for $1\le i<9$ and $v_9:=1$.
The angular measure $\d u/(u(1-u))$ of Lemma~\ref{lem:weight_master}
becomes $\d v/v$ under $v=u/(1-u)$.
Let $x_0=b$, $x_1=39151/60849$, $x_2=4125/5875$ and $x_3=4255/5745$.
On $[x_{j-1},x_j)$ we have $X_1=1-2\delta_j$ and $X_2=\delta_j$,
since $0<\delta_j<1/2$. Above $x_3$ only $X_1=1$ remains.
Put $f_i(d):=(1-2d)k_i+dk'_i$ for $i=1,2$.
Since $x_2<v_1<x_3<v_2$, Lemma~\ref{lem:dual_rates} gives the sum
\[
\begin{aligned}
 &\sum_{j=1}^2 f_1(\delta_j)\log\frac{x_j}{x_{j-1}}
 +f_1(\delta_3)\log\frac{v_1}{x_2}
 +f_2(\delta_3)\log\frac{x_3}{v_1}\\
 &\qquad{}+k_2\log\frac{v_2}{x_3}
 +\sum_{i=3}^9 k_i\log\frac{v_i}{v_{i-1}} .
\end{aligned}
\]
All multipliers are positive. Using the upper logarithms in the proof of
Lemma~\ref{lem:dual_rates} gives a rational upper bound strictly below
$2.737772489185$.
\end{proof}

\begin{definition}[Contribution of triples]\label{def:joint_triple_sum}
With $T,U,V$ from Definitions~\ref{def:dual_products} and~\ref{def:dual_shares} put
\[
 Y_N:=H_N^{-1}\sum_{n+m=N}(UA_1(n)+VA_2(n)+(T-U-V)\mathbf1_{\mathbb P}(n)).
\]
\end{definition}

\begin{lemma}\label{lem:joint_triples}
The sum in Definition~\ref{def:joint_triple_sum} satisfies $\limsup Y_N<1.285278027847$.
\end{lemma}
\begin{proof}
For each list $D$ in Definition~\ref{def:dual_regions} take the angular upper
bound $M_D$ from the proof of Lemma~\ref{lem:refined_triples}, using $W$ in the
preliminary test. Use the finer labels for the ordering factorials
and round each mass up at denominator $10^{20}$.
Let $K(D)$ denote the coefficient of Definition~\ref{def:finer_coefficient}
for all intervals of Definition~\ref{def:finer_product} containing a position of $D$.
The smallest exponent is at most $1/3$, so this set is nonempty.
Apply Lemma~\ref{lem:finer_local} to $T-U-V$.
For $U_D>0$ use $K_{1,l}$ of Lemma~\ref{lem:dual_triple_rates}
for the least prime, whose exponent is at least $0.204$.
For $V_D>0$ all exponents are at least $w$. Let $k_2(D)$ be
the minimum of $K_{2,l}$ in Lemmas~\ref{lem:dual_triple_rates}
and~\ref{lem:back_early} over positions below $0.335$.
Each position yields a bound on the same sum of $A_2(n)$ with
the same mass, so we may take this minimum. The omitted boundary
lists cost $o(H_N)$ by Lemma~\ref{lem:weight_angular}.

The endpoints in Definitions~\ref{def:back_marks} and~\ref{def:dual_domains}
and the two cutoffs $w,0.204$ occur in the refinement.
Thus both shares are constant on each retained list.
Of the $142\,799$ positive triples, $557$ have $U_D>0$,
$113\,250$ have $V_D>0$ and $32\,898$ have $T_D>U_D+V_D$.
Compute $B$ by summing the singleton and pair terms in
Definition~\ref{def:back_weight} and use Definition~\ref{def:dual_shares}.
Multiplying the numerators at denominators $10^{10},10^{20},10^{12}$
gives the following sums in units of $10^{-42}$.
\[
\begin{array}{l|r}
 \sum_D T_DM_DK(D)&1310084875941346498031067404697628494486803\\
 \sum_D (U_D+V_D)M_DK(D)&1183291337016391946052824302447996607937803\\
 \sum_{U_D>0}U_DM_DK_{1,l}&10193682810831267511792920998981208688000\\
 \sum_{V_D>0}V_DM_Dk_2(D)&1148290806111046560995188680961296180813765
\end{array}
\]
Subtracting the second row from the first applies the common upper mass
to the nonnegative residual $T_D-U_D-V_D$. Adding the last two rows gives
\[
 \limsup Y_N\le1285278027846832380485224704209909276050765\cdot10^{-42}
 <1.285278027847 .
\]
\end{proof}

\begin{definition}[Contribution of longer lists]\label{def:back_long_sum}
With $Z,V_4$ from Definitions~\ref{def:dual_products} and~\ref{def:back_long}, put
$Y_{N,4}:=H_N^{-1}\sum_{n+m=N}(V_4 A_2(n)+(Z-V_4)\mathbf1_{\mathbb P}(n))$.
\end{definition}

\begin{lemma}\label{lem:joint_long}
The sum in Definition~\ref{def:back_long_sum} satisfies $\limsup Y_{N,4}<0.205784484253$.
\end{lemma}
\begin{proof}
Append labels in nondecreasing order while the sum of lower endpoints
is below one. Retain lists of length at least four for which the sum of
upper endpoints exceeds one. This gives $1\,477\,448$ lists.
As in Lemma~\ref{lem:refined_long}, form the subproduct ranges of
Definition~\ref{def:finer_subproduct} on the intervals of Definition~\ref{def:joint_grid}.
The smallest exponent is at most $1/4$, so the uniform upper bound
in Lemma~\ref{lem:finer_maximum} still applies. The other estimates
depend only on the subproduct ranges and hold on the resulting pieces.

Use the constant weight one in the preliminary mass test and the
cubic bound of Lemma~\ref{lem:finer_longer} from length seven onwards.
Both alternatives bound the unweighted angular mass, which we then
multiply by the nonnegative weight on each list.
Round the angular mass $M_D$ upwards at denominator $10^{20}$.
For $k(D)$ of Definition~\ref{def:final_long} the $513\,971$ positive lists give
\[
\begin{array}{c|r|r}
 |D|&\text{Lists}&10^{42}\sum_D k(D)W(D)M_D\\ \hline
 4&153&2562722924477632444704566876329679206640\\
 5&11588&81611517901390174586402914394277499427976\\
 6&161569&104039124439625151488528535912610589841165\\
 7\text{--}24&340661&18429792592272653058244988144918981931445
\end{array}
\]
The last column sums to $206643157857765611577881005328136750407226$.

For $V_4(D)>0$ let $\mathcal I_D$ consist of the intervals in $D$ with
upper endpoint at most $0.335$. All lower endpoints are at least $w$.
The least interval belongs to $\mathcal I_D$, since its lower endpoint
is below $1/4$ and the next endpoint above $1/4$ is $0.2552$.
For $l=0.080+0.004i$ with $0\le i\le63$, put
$J_l:=[l,\min\{l+0.004,0.335\})$ and set
\[
 k_2(D):=\min_{I\in\mathcal I_D}\ \max_{l:\,I\cap J_l\ne\emptyset} K_{2,l}.
\]
Fix a position in $I$ and split at the endpoints of $J_l$.
By Lemmas~\ref{lem:dual_triple_rates} and~\ref{lem:back_early}, the maximum
bounds the coefficient on the entire list by additivity of the masses.
Every position bounds the same sum of $A_2(n)$, so the minimum applies.
Set $k_2(D)=0$ when $V_4(D)=0$.

For each interval in $D$ list the labels of Definition~\ref{def:back_marks}
that it meets, including an unmarked choice when it meets $[0.252,1]$.
If the least lower endpoint is below $w$, take $V_4(D)=0$.
Otherwise take the minimum of $F$ over the Cartesian product of
the choices and apply Definition~\ref{def:back_long}. The numbers
of positive shares at lengths four through eleven are
\[
 (61,5366,37588,5247,1769,1134,147,1).
\]
There are none at larger lengths. Use the same rounded upper mass $M_D$
for the nonnegative shares $Z_D-V_4(D)$ and $V_4(D)$ with respective
coefficients $k(D)$ and $k_2(D)$. Multiplying the numerators at
denominators $10^{10},10^{20},10^{12}$ gives
\[
\begin{aligned}
 10^{30}\sum_D V_4(D)M_D&=6392184744333578364706545933,\\
 10^{42}\sum_D V_4(D)M_D(k(D)-k_2(D))&=858673605368737383950823962087645092738.
\end{aligned}
\]
Subtract the second integer from $10^{42}\sum_{D:W(D)>0}k(D)W(D)M_D$ and divide by
$10^{42}$. This gives
\[
 \limsup Y_{N,4}\le 205784484252396874193930181366049105314488\cdot10^{-42}
 <0.205784484253.
\]
\end{proof}

\subsection{Two marks in different intervals}\label{subsec:band_pair}

\begin{definition}[Upper endpoints]\label{def:shift_end}
Divide label $54$ at $0.397$, $0.4015$, $0.406$ and $0.4105$.
On the five successive half-open intervals take $v(t)$ equal to
$0.054$, $0.052$, $0.050$, $0.048$ and $0.046$, respectively.
\end{definition}

\begin{definition}[Additional weight]\label{def:shift_weight}
For a prime factor of $m$ with exponent $t$ and label $54$, let $k_t$ count the
prime factors with exponents in $[w,v(t))$, where $w=0.04$.
On the domain of $W$ put
$W^*:=W+c\sum_t\min\{k_t,2\}$ with $c:=0.0423009$.
\end{definition}

\begin{definition}[Sieve cutoffs]\label{def:shift_d}
On the cells $[l,\beta)$ of width $0.000005$ in label $54$ take
$d:=10^{-6}\lceil 10^6(\lambda-l)/q\rceil$ and $v:=v(l)$,
where $q=3.89$ for $l<0.406$ and $q=3.95$ otherwise.
Use $M$ of Definition~\ref{def:band_cut} and write $J_v(d)$ for
$J(d)$ of Definition~\ref{def:band_three} with $v$ in place of $w$.
\end{definition}

\begin{lemma}\label{lem:shift_sieve}
For one mark $t$ the count at $w$ weighted by $1-\min\{k_t,2\}/2$ has upper density
$B(t)-\tfrac12\int_d^v L(t,u)\,\d u/u+J_v(d)$.
\end{lemma}
\begin{proof}
Use $B,L$ of Definition~\ref{def:band_three} at the new cutoff $d$.
Start with the quotient sifted at $N^d$ and let $j$ count its prime factors
with exponents in $[d,v)$. Then
\[
 \mathbf1_{\{j=k_t\}}(1-\min\{k_t,2\}/2)
 \le 1-j/2+(j-2)_+/2 .
\]
Indeed the right side is nonnegative and equality holds when $j=k_t$.
The indicator on the left is exactly the condition at $w$.

For $10^6l=391510+5i$ with $0\le i<4198$, substitution gives
\[
 0.027<d<w<v,\qquad \lambda-\beta-v>2d,\qquad
 \beta+2v<\lambda,\qquad \beta+v<0.460 .
\]
Thus the proof of Lemma~\ref{lem:band_cost} gives the first density.
For $d\le u<v$ the second mark and the first lower sieve prime
satisfy the square tests. The classical estimate for $F$ applies since
$t+u<0.460<\nu$ and $0<\nu-t-u<3d$. Hence the proof of
Lemma~\ref{lem:band_lower} gives the second density.
The strip at the upper endpoint of the first mark is removed as in
Lemma~\ref{lem:bal_rates}. For the last term choose the two least
primes and one more in the enlarged interval as in Lemma~\ref{lem:band_step}.
Their exponents $x<y<z$ satisfy $t+x+y+z+2y<0.670<1$.
Lemma~\ref{lem:weight_physical} and the same integration give $J_v(d)$.
\end{proof}

\begin{lemma}\label{lem:shift_signed}
We have $\liminf R_N(W^*)>4.272225116693$.
\end{lemma}
\begin{proof}
The coefficient of the singleton $54$ is $-0.1062959$.
Keep the estimate of Lemma~\ref{lem:joint_signed} on the portion
$-(0.1062959-2c)$. On the remaining portion use
\[
 -2c+c\min\{k_t,2\}=-2c(1-\min\{k_t,2\}/2).
\]
For each cell take $A$ to be the upper numerator from Lemma~\ref{lem:bal_price},
reduced as in Lemma~\ref{lem:band_gain} when $l\ge0.403$.
For $A^*$ repeat the rounding of Lemma~\ref{lem:band_gain} with
Definition~\ref{def:shift_d}, replacing $w$ by $v$ in the integral and
in $J$, and using width $0.00002$ in $[d,v)$. Here
$3<(\lambda-l)/d<4$ and $2<(\nu-\beta)/d\le(\nu-l)/d<4$.
In particular the same two series apply. Lemma~\ref{lem:shift_sieve}
gives the upper numerator $A^*$ at denominator $10^{15}$.
The sums over the five intervals are
\[
\begin{array}{r|r|r|r}
 10^6v&\sum A&\sum A^*&\sum(A-A^*)\\ \hline
 54000&438253946558731&426332602686636&11921343872095\\
 52000&366487940189462&359477329589357&7010610600105\\
 50000&376846846280844&370447219043447&6399627237397\\
 48000&389907084278183&384333310940156&5573773338027\\
 46000&178287325025578&176365168000582&1922157024996
\end{array}
\]
Thus the lower bound in the proof of Lemma~\ref{lem:joint_signed}
increases by $846018\cdot32827512072620/10^{22}>0.002777266610$.
\end{proof}

\begin{definition}[Increase of the positive part]\label{def:shift_mass}
Set $E(m):=[W^*(m)]_+-[W(m)]_+$ on the domain of $W$ and zero elsewhere.
\end{definition}

\begin{lemma}\label{lem:shift_lists}
For $m\ge N/(\log N)^{12}$ and large $N$, $E(m)$ vanishes on lists of
length at most three and on lists with two positions of label $54$.
\end{lemma}
\begin{proof}
A change requires labels $0$ and $54$. Their exponents sum to less
than $0.4733$, so they cannot be the only positions. On a triple the
third exponent exceeds $0.42550$ for large $N$. Hence
\[
 W=1-0.9360050-0.1062959=-c,\qquad W^*\le W+c=0.
\]
Three positions of label $54$ have sum above one.
With two such positions and at least one label $0$, enumerate lists
in nondecreasing order as in Lemma~\ref{lem:joint_comparison}.
Require the lower endpoints to sum to less than one and the upper
endpoints to sum to at least one. The counts at lengths four through
seven are $7,12,4,1$, with none at other lengths.
On each of these lists substitution gives
$W+2c\min\{m_0,2\}\le0$, where $m_0$ counts label $0$.
\end{proof}

\begin{lemma}\label{lem:shift_cost}
We have $\limsup H_N^{-1}\sum_{n+m=N}\mathbf1_{\mathbb P}(n)E(m)<0.000701572582$.
\end{lemma}
\begin{proof}
Discard $m<N/(\log N)^{12}$ at cost $o(H_N)$.
By Lemma~\ref{lem:shift_lists} it suffices to consider lists with
exactly one position of label $54$ and $m_0\ge1$.
Enumerate the lists of
Definition~\ref{def:joint_grid}, appending labels as long as the
lower sum stays below one. Keep a list if its upper sum exceeds one
and $W+c\min\{m_0,2\}>0$. This gives $1974$ lists.

For each interval of Definition~\ref{def:shift_end} restrict the unique
position of label $54$ to that interval. For $1\le j\le m_0$ place $j$
positions in $[w,v)$ and the other $m_0-j$ in $[v,0.0608)$.
Repeat both endpoint tests and retain
\[
 E_D:=[W+c\min\{j,2\}]_+-[W]_+>0 .
\]
Apply Lemma~\ref{lem:weight_moment} with $F(D)=E_D$ to these refined
lists $D$. The two multiplicity divisors for the split interval
are $j!$ and $(m_0-j)!$. Summing gives
\[
\begin{array}{r|r|r}
 10^6v&\#D&\sum_D(10^{10}E_D)(10^{20}M_D(E))\\ \hline
 54000&3892&35988046369679912668653566\\
 52000&3665&26102244575823969008777356\\
 50000&3485&22224261988167190819191290\\
 48000&3326&17938195878423732662066792\\
 46000&3158&5830814716668634635429296
\end{array}
\]
A factor in $[w,v)$ supplies a distinguished exponent in $[0.04,0.335]$.
Split at the endpoints of Definition~\ref{def:finer_product} to apply
Lemmas~\ref{lem:finer_local} and~\ref{lem:finer_maximum}.
The same coefficient bounds all pieces, so Lemma~\ref{lem:weight_angular}
gives the upper bound
\[
 6.491020087465\cdot108083563528763439794118300/10^{30}
 <0.000701572582 .
\]
\end{proof}

\subsection{The least factor with three large positions}\label{subsec:least_factor_three_large_positions}

\begin{definition}[Ranges of the least factor]\label{def:tier_regions}
Use the cells $[l,\beta)$, $a$, $p$ and $S$ in Definitions~\ref{def:bal_par},
\ref{def:bal_sizes} and~\ref{def:bal_four}.
On the part of $F$ with three large positions let
$n$ be the least exponent. Give $n$ index $j$ if
$a+0.00025j\le n<a+0.00025(j+1)$ for $0\le j\le89$.
Give the remainder of $F$ index $90$.
\end{definition}

\begin{definition}[Levels on the ranges]\label{def:tier_levels}
Take $(d,v)$ from Definition~\ref{def:shift_d}, or take $d$ from
Definition~\ref{def:band_cut} and $v=w=0.04$.
With $\nu=0.499999$ set
\[
 \nu_j:=\min\{\lambda-0.00025(j+1),l+4d-0.000002\}\quad(0\le j\le89),
 \qquad \nu_{90}:=\nu.
\]
\end{definition}

\begin{lemma}\label{lem:tier_place}
On index $j$ the level $\nu_j$ applies to the lower sieve for $F$ with mark $t$
and to the upper sieve for $F$ with marks $t,u$ for $d\le u<v$.
\end{lemma}
\begin{proof}
For $j=90$ use Lemma~\ref{lem:fixed_classical_level}.
On the cells of Definition~\ref{def:tier_levels}, substitution of the
endpoints gives
\[
 v<a,\qquad \nu\le\nu_j\le\lambda,\qquad
 2d<\nu_j-\beta,\qquad \nu_j-l<4d .
\]
For $j<90$ we have $n+\beta\le e+0.0225=0.49978<\nu$ and
$n+\beta+\nu_j\le e+\lambda=0.99998$.
Separate the four or five prime factors on boxes as in Lemma~\ref{lem:bal_half}.
The prime of exponent $n$ satisfies the progression estimate there,
and $n<0.1$. Indeed $n\le(3\beta-1)/2$ by Lemma~\ref{lem:bal_shape},
and $n<0.49978-\beta$. Use the first bound for $\beta<0.4$ and
the second for $\beta\ge0.4$.

Put the mark $t$ alone in group three of Lemma~\ref{lem:group_discrepancy_bound}.
Use capacities $n-\epsilon$ and $\nu_j-t-n+\epsilon$ in groups
one and two for a sufficiently small fixed $\epsilon>0$.
Both are positive. If $u$ is present place it in group one,
since $u<v<a\le n$. In the lower sieve the first square holds by
$2d<\nu_j-\beta$. The remaining squares and those of the upper
sieve follow from the cubes as in Lemma~\ref{lem:weight_admit}.
Thus the unused capacities admit all later positions.
Before the arbitrarily small enlargements of Lemma~\ref{lem:group_boxes},
we have $q<n$, $s<0.132$ and
\[
 2(n+\rho)+s\le n+t+\nu_j+\epsilon<1.
\]
Lemma~\ref{lem:group_discrepancy_bound} applies. With at most two large modulus positions
the total exponent is at most $\beta+v<0.466$ or
$(\beta+\lambda)/2<0.475$ before enlargement.
Lemma~\ref{lem:fixed_classical_level} covers these terms.
\end{proof}

\begin{definition}[Means on a tetrahedron]\label{def:micro_grid}
For the two maps of Definition~\ref{def:bal_four} with size $D'>0$,
subdivide $[0,1]^3$ into $8^3$ equal cubes. Divide each cube into
six tetrahedra by ordering the three local coordinates.
For a vertex with sorted coordinates $x\le y\le z$ put
$(u_1,u_2,u_3):=D'(x,y-x,z-y)$.
\end{definition}

\begin{definition}[Four-prime bounds]\label{def:micro_quartic}
Let $T_i(D')$ be the mean of $[f]^+$ at the four vertices of each
tetrahedron of Definition~\ref{def:micro_grid}, averaged over the
$6\cdot8^3$ tetrahedra, using map $i=3,4$.
Put $P_i(D')=[(D')^3 T_i(D')/12]^+$ and $P_i(0)=0$.
The brackets are those of Definition~\ref{def:band_round}.
\end{definition}

\begin{definition}[Cumulative mass bounds]\label{def:tier_mass}
For $0\le j\le90$ put $a_j=a+0.00025j$, $d_j=[3\beta-1-4a_j]_+$ and
\[
 C_j:=P_3([3\beta-1-2a_j]_+)+P_4(s)
 +[\frac{(s/2)^4}{30h^4(1-4h)}]^+
 +[\frac{d_j^4}{64a_j^2(r-d_j/2)^3}]^+ .
\]
Set $C_{91}:=0$ and $m_j:=C_j-C_{j+1}$.
\end{definition}

\begin{lemma}\label{lem:tier_mass}
For $0\le j\le90$, $C_j$ bounds the upper limit of the normalized mass of $F$
on indices at least $j$.
\end{lemma}
\begin{proof}
In the first tetrahedron of Lemma~\ref{lem:bal_four},
$n=(3\beta-1-S)/2\ge a_j$ gives $S\le3\beta-1-2a_j$.
The second tetrahedron has index $90$ throughout.
To bound the means, sorting the three coordinates of the unit cube
and taking the indicated differences sends uniform measure to
uniform probability measure on $u_i\ge0$, $S\le D'$.
Indeed each strict ordering has measure $1/6$ and the absolute
Jacobian on each piece is $(D')^3$.
On each small tetrahedron the order is fixed, since coordinates
from different subdivisions are already ordered and those from
the same subdivision are ordered by their local coordinates.
The two maps are therefore affine there.
By convexity of $f$ its mean is at most the mean of its vertex
values, and all the small tetrahedra have equal volume.
Including the Jacobian $1/2$ from Lemma~\ref{lem:bal_four}
gives the two terms $P_i$.

With five large positions use the first bound of Lemma~\ref{lem:bal_five}.
With three large positions and two small ones, both small sizes are at least
$a_j$. Substituting $a_j$ for $a$ in the last integral of that lemma
replaces $p_2$ by $d_j$. This gives the last term.
\end{proof}

\begin{lemma}\label{lem:tier_price}
In Lemmas~\ref{lem:band_step} and~\ref{lem:shift_sieve} we may use
\[
\begin{aligned}
 B(t)&=(1+C_0)\mathcal U(\lambda-t,d)
       -\sum_{j=0}^{90}m_j\mathcal L(\nu_j-t,d),\\
 L(t,u)&=[(1+C_0)\mathcal L(\lambda-t-u,d)
       -\sum_{j=0}^{90}\frac{4m_j}{\nu_j-t-u}]_+ .
\end{aligned}
\]
\end{lemma}
\begin{proof}
Let $\mu_j$ denote the mass on index $j$ in Lemma~\ref{lem:cancel_vol}.
Apply Lemma~\ref{lem:tier_place} to the
opposite term in the proofs of Lemmas~\ref{lem:band_cost} and~\ref{lem:band_lower}.
Here $2<(\nu_j-t)/d<4$ and $0<(\nu_j-t-u)/d<3$.
The mass of $G$ is $1+\sum_j\mu_j$ in the limit.

In the first estimate the coefficient of $\mu_j$ is
$\mathcal U(\lambda-t,d)-\mathcal L(\nu_j-t,d)$.
In the second the loss per unit mass is
$4/(\nu_j-t-u)-\mathcal L(\lambda-t-u,d)$.
Both are nonnegative by the ordinary sieve bounds and both are
nondecreasing in $j$. Indeed $\nu_j$ decreases weakly and
$\log(s-1)/s$ increases on $2<s<4$, since
$s/(s-1)>\log(s-1)$ there.
For either sequence $b_j$ of losses, put $b_{-1}=0$.
Lemma~\ref{lem:tier_mass} gives
\[
 \sum_{j=0}^{90}b_j\mu_j
 =\sum_{j=0}^{90}(b_j-b_{j-1})\sum_{i=j}^{90}\mu_i
 \le\sum_{j=0}^{90}(b_j-b_{j-1})C_j
 =\sum_{j=0}^{90}b_jm_j .
\]
This proves both choices, using zero when the second estimate is negative.
\end{proof}

\begin{definition}[An integral for a second mark]\label{def:micro_integral}
Take $R=\lambda-\beta$ and $R_j=\nu_j-\beta$ for $0\le j\le90$.
For $d\le u\le v$ put $g(u):=\log((R-d-u)/d)$.
Write $u_i=d+i(v-d)/48$ for $0\le i\le48$ and
$Z_i=(R-u_{i-1})u_i/((R-u_i)u_{i-1})$ for $1\le i\le48$.
\end{definition}

\begin{lemma}\label{lem:micro_integral}
For $L(t,u)$ of Lemma~\ref{lem:tier_price} we have
\[
 \int_d^v L(t,u)\frac{\d u}{u}
 \ge (1+C_0)\frac2R\sum_{i=1}^{48}(g(u_{i-1})+g(u_i))\log Z_i
     -\sum_{j=0}^{90}\frac{4m_j}{R_j}\log\frac{v(R_j-d)}{d(R_j-v)} .
\]
\end{lemma}
\begin{proof}
Direct substitution on the cells gives $C_j\ge C_{j+1}$,
$2d<R-v$ and $R\le\lambda-t<4.5d$. In the untruncated
expression in Lemma~\ref{lem:tier_price}, replace $t$ by $\beta$.
This decreases the positive term by the monotonicity proved there,
since $2<(\lambda-t-u)/d<3.5$, and increases each subtracted fraction.
The latter integrals follow from
$\d\log(u/(R_j-u))=R_j\,\d u/(u(R_j-u))$.

In the positive term take $x=\log(u/(R-u))$. The integrand
including the measure becomes $4g(u)\,\d x/R$.
As a function of $x$ we have
\[
 g(u)=\log(R-d-d e^x)-\log d-\log(1+e^x).
\]
The first and last terms have negative second derivatives.
Thus the graph lies above each chord. The difference of the
new endpoints on the $i$th interval is $\log Z_i$.
Integrating the chords proves the bound.
\end{proof}

\begin{lemma}\label{lem:tier_gain}
The bound in Lemma~\ref{lem:shift_signed} increases by more than $0.001963892212$.
\end{lemma}
\begin{proof}
Use the cells and cutoffs of Lemmas~\ref{lem:band_gain} and~\ref{lem:shift_signed}.
For $1\le x\le3$ write
\[
 L_0(x)=[Q(\frac{x-1}{x+1})]^-,
 \qquad U_0(x)=L_0(x)+4\cdot10^{-12}
\]
with $Q$ from Definition~\ref{def:nine_series}.
These bound $\log x$ from below and above since the omitted tail
is at most $2(1/2)^{35}/(35(1-1/4))<3\cdot10^{-12}$.
Every logarithm in Lemma~\ref{lem:micro_integral} has argument
in this range by substitution, as does $(R_j-d)/d$.

Use $U$ of Lemma~\ref{lem:band_gain} unchanged, with $\lambda-l$
in place of its $R$. Use the following upper bound for $B(t)$,
by Lemma~\ref{lem:tier_price} and the same monotonicity,
\[
 B_0=[(1+C_0)U-\sum_{j=0}^{90}m_j
 [\frac4{R_j}L_0(\frac{R_j-d}{d})]^-]^+ .
\]
Let $I_0$ be the sum with factor $2/R$ in Lemma~\ref{lem:micro_integral},
without $1+C_0$, using $L_0$ for all logarithms and rounding the sum
down after multiplication by $2/R$. Put
\[
 Z=\frac12((1+C_0)I_0-\sum_{j=0}^{90}m_j
 [\frac4{R_j}U_0(\frac{v(R_j-d)}{d(R_j-v)})]^+).
\]
For $J_v(d)$ use the logarithmic upper bound of Lemma~\ref{lem:band_gain}
and round upwards to give $J_0$. Take $c_\omega=0.5616$ here by
Lemma~\ref{lem:one_prime_buchstab}, since $\beta+7v<1$.
Hence an upper numerator at denominator $10^{15}$ is
\[
 \lceil10^{15}\frac{\beta-l}{l}
         (B_0+J_0-[Z]^-)\rceil .
\]
For $v=w$ compare with Lemma~\ref{lem:band_gain}. For $v>w$ compare
with $A^*$ of Lemma~\ref{lem:shift_signed} on the part with coefficient $-2c$.
The sums of the earlier and new numerators are
\[
\begin{array}{r|r|r|r|r}
 10^6l_{\min}&10^6\beta_{\max}&10^6v&\text{Earlier}&\text{New}\\ \hline
 391510&397000&54000&426332602686636&426126412610969\\
 397000&401500&52000&359477329589357&359109431542741\\
 401500&406000&50000&370447219043447&369557022348037\\
 406000&410500&48000&384333310940156&382415135337941\\
 410500&412500&46000&176365168000582&175024561597715\\
 403000&406000&40000&252549738943625&252023776946533\\
 406000&412500&40000&568194409303761&565425819930891\\
 412500&414500&40000&181924728249379&180360778479156\\
 414500&417500&40000&280881756876279&277560423254807\\
 417500&425500&40000&815347309553558&796905146573364\\
\end{array}
\]
Let $e_i$ be the fourth entry minus the fifth entry in row $i$.
The coefficient left on label $54$ after the split is $-0.0216941$.
Hence the gain in units of $10^{-22}$ is
\[
 846018\sum_{i=1}^5 e_i+216941\sum_{i=6}^7e_i
 +639950\sum_{i=8}^{10}e_i=19638922121711751742.
\]
This gives the stated increase.
\end{proof}

\subsection{Proof of the main theorem}\label{subsec:main_theorem_proof}

\begin{theorem}[Formal version of Theorem~\ref{thm:goldbach_main_informal}]\label{thm:goldbach_main}
Every sufficiently large even integer $N$ satisfies $D_{0.6428}(N)>H_N/4000$.
\end{theorem}
\begin{proof}
Use $b=0.6428$ and $W$ from Definitions~\ref{def:joint_grid} and~\ref{def:joint_weight}.
Use $R_N$ on the refined intervals of Definitions~\ref{def:shift_end}
and~\ref{def:shift_weight}, projecting to the original labels to evaluate $W$.
For $m$ in the trimmed range, Lemma~\ref{lem:shift_lists} shows that the
positive part on allowed products is unchanged. On excluded products it
increases by $E(m)$ of Definition~\ref{def:shift_mass}.
Thus the proof of Lemma~\ref{lem:joint_comparison} gives
\[
 \frac{D_b(N)}{H_N}
 \ge R_N(W^*)-\frac{1}{H_N}\sum_{n+m=N}\mathbf1_{\mathbb P}(n)(X+T+Z+E)+o(1).
\]
The terms $X,T,Z$ are as in Definition~\ref{def:dual_products}.
The fixed cutoffs bound the number of marks and hence all weights.
Hence $\min\{n,m\}<N/(\log N)^{12}$ costs $o(H_N)$.

Split $T$ as $U+V+(T-U-V)$ and $Z$ as $V_4+(Z-V_4)$.
Apply Lemma~\ref{lem:dual_dom} once to $X+U+V+V_4$.
By Definitions~\ref{def:dual_upper}, \ref{def:joint_triple_sum} and~\ref{def:back_long_sum}
the normalized sum for $X+T+Z$ is bounded above by
\[
 \frac{1}{H_N}\sum_{n+m=N}L_X(n,m)+Y_N+Y_{N,4}
 +\frac{1}{H_N}\sum_{n+m=N}(BG_0(n)+B_\rho G_1(n))+o(1).
\]
Adding the integer bounds in the proofs of Lemmas~\ref{lem:joint_signed}, \ref{lem:shift_signed} and~\ref{lem:tier_gain} before rounding gives
\[
 10^{25}\liminf R_N(W^*)\ge 42741890089057150221364074.
\]
Lemmas~\ref{lem:joint_pairs}, \ref{lem:joint_triples}, \ref{lem:joint_long}, \ref{lem:dual_negative} and~\ref{lem:shift_cost} now yield
\[
\begin{aligned}
 \liminf\frac{D_b(N)}{H_N}
 &>4.274189008905-2.737772489185-1.285278027847\\
 &\qquad{}-0.205784484253-0.044185674007-0.000701572582\\
 &=0.000466761031>1/4000.
\end{aligned}
\]
Thus $D_b(N)>H_N/4000$ for all sufficiently large even $N$.

By Definition~\ref{def:goldbach_count},
$C_N\ge C_2>\prod_{j\ge2}(1-j^{-2})=1/2$,
since the product telescopes and restricting to $j=\ell-1$ for primes
$\ell>2$ increases it. Thus $D_b(N)>N/(8000(\log N)^2)$, proving
Theorem~\ref{thm:goldbach_main_informal} with $1+b=1.6428$.
\end{proof}

\section{A recurrence for the signed weight}\label{sec:signed_weight_recurrence}

Increasing a signed coefficient raises the lower bound for the signed sum.
It can also raise the positive part of the weight on excluded products.
We use the same recurrence for ordinary and restricted marks, counting
a restricted mark only when the product passes its cutoff.

\subsection{Choosing the marked lists}\label{subsec:choosing_marked_lists}

Write $[l_i,h_i)$ for interval $i$ of Definition~\ref{def:joint_grid}.
All lists $I=(i_1,\ldots,i_k)$ below are nondecreasing. Write
$u:=i_1$, $v:=i_k$ and $\sigma_I:=(-1)^k$.
We first specify the ordinary lists $\mathcal S_k$ and an estimate
$p_I^\circ$ for each. The estimates used to choose the weight are
independent of its coefficients.

\begin{definition}[Small marks]\label{def:small_mark_rule}
For $v\le18$ take all singletons and the pairs with
$u+v\le25$ or with $u+v=26$ and $10\le u\le11$.
For $3\le k\le7$ first require
\[
 \sum_{i\in I}\frac{l_i+h_i}{2}\le
 \frac{86-(k-5)(k-6)}{160}.
\]
\end{definition}

For each such list use the estimate $p_I^\circ$ of
Lemma~\ref{lem:one_prime_gain} with the subdivisions in
Table~\ref{tab:moment_steps}. To compare lists with different interval
lengths put
\[
 z_i:=\frac{h_i-l_i}{h_i+l_i},\qquad
 \beta_I:=\frac{1}{\prod_i m_i(I)!}
       \prod_{i\in I}(2\sum_{r=0}^5\frac{z_i^{2r+1}}{2r+1}).
\]
For $k\ge3$ keep precisely those candidates for which
\[
 p_I^\circ\ge10^{-6},\qquad
 (8+4\cdot\mathbf1_{\{k=4\}})\beta_I\le p_I^\circ\le54 \beta_I .
\]
The sum over $r$ truncates the series for $\log(h_i/l_i)$.
Thus $\beta_I$ approximates the reciprocal mass, including the divisors
for repeated labels. Only the selection of lists uses this approximation.

\begin{definition}[Large marks]\label{def:large_mark_rule}
For $v\ge19$ take the singletons with $v\le55$, except $(53)$.
For $2\le k\le4$ write $I=(A,v)$ and require $19\le v\le b(A)$.
Use just the following prefixes, with $j$ an integer in the indicated range.
\end{definition}
\[
\begin{array}{c|c|l}
 A&j& b(A)\\ \hline
 (j)&0\le j\le6&\min\{50,52-4j-2\cdot\mathbf1_{\{j\ge4\}}\}\\
 (0,j)&0\le j\le6&46-4j-\min\{2,[j-2]_+\}-\mathbf1_{\{j=4\}}\\
 (1,j)&1\le j\le5&\max\{19,44-6j\}\\
 (2,2)&&24\\
 (0,0,j)&0\le j\le3&29-3j+4\cdot\mathbf1_{\{j=0\}}\\
 (0,1,j)&1\le j\le2&23-2j
\end{array}
\]

\begin{definition}[Marked estimates]\label{def:iteration_prices}
For $19\le v\le47$ use the estimate of Lemma~\ref{lem:parts_gain}
when available, subject to the choices below.
For $48\le v\le52$ use Lemma~\ref{lem:nine_gain} with the addition
$\sigma_I g_I/10^{15}$ of Lemma~\ref{lem:lift_gain}.
For $v\ge54$ use Lemmas~\ref{lem:bal_price} and~\ref{lem:band_gain}.
\end{definition}

For $v=19$, $k\ge2$ and $I\ne(0,19)$ use type $\mathrm a$ of
Lemma~\ref{lem:joint_large}, except that $(1,5,19)$ uses type $\mathrm d$.
Also use $\mathrm a$ for $(1,1,38)$ and $\mathrm d$ for $(2,2,20)$.
Use $\mathrm d$ in all remaining cases where the estimate of
Lemma~\ref{lem:parts_gain} is unavailable.

\begin{definition}[Restricted marks]\label{def:restricted_mark_rule}
At each cutoff $j=1,2$ take $(i,26-i)$ for $9\le i\le12$ and
$(12,13)$, all with positive sign. At $j=1$ include also
\[
 \begin{aligned}
 +&\quad (1),\ (1,19),\ (7,18),\ (9,9),\\
 -&\quad (1,i)\ (1\le i\le2),\quad (5,i,22-2i)\ (6\le i\le7).
 \end{aligned}
\]
\end{definition}

\subsection{Determining the coefficients}\label{subsec:determining_coefficients}

\begin{definition}[Marked lists]\label{def:coefficient_lists}
Put $\mathcal S:=\bigcup_{k=1}^7\mathcal S_k$, with $\mathcal S_k$ the ordinary lists
retained in Section~\ref{subsec:choosing_marked_lists}. Fix
\[
 (a_{(0)},a_{(54)},a_{(55)}):=(9360050,1062959,639950).
\]
Let $\mathcal A$ consist of $(0,I)$ for all other $I\in\mathcal S$ and
$(j,I)$ for the restricted marks of Definition~\ref{def:restricted_mark_rule}.
\end{definition}

For $A=(0,I)$ write $m_A=m_I$, $\sigma_A=\sigma_I$ and $p_A=p_I^\circ$.
For $A=(j,I)$ with $j>0$ use $m_{j,I}$ of Definition~\ref{def:joint_weight},
the indicated sign $\sigma_A$ and $p_A=p_{j,I}$ of Lemma~\ref{lem:restricted_mark_estimates}
for that sign. These estimates depend only on the marks and their signs.

\begin{definition}[Fixed terms]\label{def:fixed_ordinary}
Let $b_T$ be $10^{10}W(T)$ in Definition~\ref{def:joint_weight} with all
coefficients indexed by $\mathcal A$ set to zero. This keeps $W'_0$,
the three fixed numerators in Definition~\ref{def:coefficient_lists} and the
five terms in Definition~\ref{def:five_new_lists}.
\end{definition}

Put $R:=10^{10}$ and $\langle t\rangle:=\lfloor t+1/2\rfloor$.
Use coordinatewise rounding and positive parts. For $A=(j,I)\in\mathcal A$
define diagonal matrices $P,D$ by
\[
 P_{AA}:=\langle R p_A\rangle,\qquad D_{AA}:=1+4\cdot\mathbf1_{\{j>0\}}.
\]

\begin{definition}[Product lists]\label{def:iteration_lists}
Take the nondecreasing lists $T$ of length at least three on the intervals
of Definition~\ref{def:joint_grid} with $\sum_{i\in T}l_i<1<\sum_{i\in T}h_i$,
counting repetitions. Put $\mathbf m_T:=(m_A(T))_{A\in\mathcal A}$ as a column.
\end{definition}

For each $T$ take the upper mass $M_T(1)$ of Lemma~\ref{lem:weight_moment}
with constant weight one. From length seven use both refinements
of Lemma~\ref{lem:finer_longer}. Put
\[
 w_T:=\langle R(6.34+0.14\cdot\mathbf1_{\{\min T<2\}})M_T(1)\rangle,
 \qquad G:=2PD+\sum_T w_T\mathbf m_T\mathbf m_T^{\mathsf T}.
\]
The factors $6.48$ and $6.34$ serve only to choose the coefficients.
Lemmas~\ref{lem:joint_triples} and~\ref{lem:joint_long} bound the resulting
positive parts separately on each product region.

\begin{definition}[Update]\label{def:iteration_update}
For $e>0$ put $q_e(t):=\min\{2e,[t+e]_+\}$,
$L_A:=\min\{0,R\sigma_A\}$ and $U_A:=\max\{0,R\sigma_A\}$.
With $\mathbf1$ the vector of ones put
\[
 g_e(y):=2P(D(q_e(y-U)-q_e(L-y))-e\mathbf1)
       +\sum_T w_T q_e(b_T+\mathbf m_T^{\mathsf T}y)\mathbf m_T .
\]
\end{definition}

\begin{definition}[Numerators]\label{def:iteration_result}
Start with $x_{(0,I)}:=R\sigma_I[1-\frac65\sum_{i\in I}(l_i+h_i-0.04)]_+$
and $x_{(j,I)}:=0$ for $j>0$. For $s=0,\ldots,10$ set
$e:=\lfloor10^8/2^s\rfloor$ and $y:=x$. For $i=0,\ldots,99$ in order perform
\[
 z:=y-\langle G^{-1}g_e(y)\rangle,\qquad
 (x,y):=(z,z+\langle i(z-x)/(i+3)\rangle).
\]
\end{definition}

After the last stage set $n_A:=\min\{10^7,[\langle\sigma_A x_A/1000\rangle]_+\}$.
Take $a_I:=n_{(0,I)}$ for the ordinary variables and
$a_{j,I}:=\sigma_{(j,I)}n_{(j,I)}$ for the restricted variables.
All unspecified coefficients vanish. In particular, for every product list $T$,
Definition~\ref{def:joint_weight} gives
\[
 10^{10}W(T)=b_T+1000\sum_{A\in\mathcal A}\sigma_A n_A m_A(T).
\]

\begin{lemma}\label{lem:triangular_recovery}
The recurrence determines all numerators uniquely.
Only $a_{(1,1,1,2,2,5)}$ is zero on $\mathcal S$.
\end{lemma}
\begin{proof}
To count the candidates in Definition~\ref{def:small_mark_rule}, append labels
in nondecreasing order until the midpoint sum exceeds the bound or the
prescribed length is reached. Test $\beta_I$ by rational arithmetic. The counts
before and after the test, with the singletons and pairs included, are
\[
\begin{array}{c|rrrrrrr}
 k&1&2&3&4&5&6&7\\ \hline
 \text{Candidates}&19&156&645&959&748&347&97\\
 \text{Retained}&19&156&535&785&677&319&96
\end{array}
\]
Definition~\ref{def:large_mark_rule} adds $371$ lists. Thus
$|\mathcal A|=2958-3+13+5=2973$.
The least diagonal entry of $P$ is $12898$.
Since $w_T\ge0$, we have $G\succeq2PD\succeq2P$ and the inverse exists.

Append labels as in Lemma~\ref{lem:joint_long}, starting at length three
for the upper endpoint test. This gives $1\,479\,159$ lists, of which
$1\,149\,040$ have both $w_T>0$ and $\mathbf m_T\ne0$.
Count sublists by the binomial products of Lemma~\ref{lem:joint_comparison},
applying the cutoff before counting each restricted mark. This gives
$\operatorname{tr}G=11239332310509$.

For each update let $v$ be a rational approximation to $G^{-1}g_e(y)$
and $r:=g_e(y)-Gv$. Cauchy--Schwarz in the scalar product with matrix
$G^{-1}$ gives
\[
 |(G^{-1}r)_A|^2\le(G^{-1})_{AA}\,r^{\mathsf T}G^{-1}r
 \le\frac{1}{2P_{AA}}\sum_{B\in\mathcal A}\frac{r_B^2}{2P_{BB}} .
\]
Use $\langle v_A\rangle$ if this bound is strictly below
$(1/2-|v_A-\langle v_A\rangle|)^2$. Otherwise solve over the rationals.
At denominator $10^{16}$ the test succeeds in all $3\,270\,300$
coordinates of the $1100$ updates. The final sum of the $x_A$ is
$-94330472396$. Rounding gives
\[
\begin{array}{c|r|r|r|r}
 k&|\mathcal S_k|&\sum_{I\in\mathcal S_k}a_I&\min a_I&\max a_I\\ \hline
 1&55&207796902&639950&9360050\\
 2&302&757798217&299&8720042\\
 3&690&1340049717&79&8079949\\
 4&819&1343463055&38&7413231\\
 5&677&976270008&48&6666848\\
 6&319&471964118&0&5382869\\
 7&96&158894300&88&3471234
\end{array}
\]
The minimum at length six occurs only at $(1,1,1,2,2,5)$.
The signed restricted numerators sum to $2164288$ at cutoff one and
$2227848$ at cutoff two.
\end{proof}

\clearpage
\appendix
\section*{Acknowledgements and AI Disclosure}
The authors would like to thank Josh Alman, Eleanor M. Song, and Lichen Zhang for very helpful discussions on this problem.

The authors began using AI tools extensively on this problem in early August 2026, initially working with GPT Codex 5.6 and Claude Fable 5. The authors became aware of this particular formulation of the Goldbach conjecture in early October 2026 after reading~\cite{ll26}. The authors then started to work on this formulation. After that, the authors used AI tools such as GPT 6.0 Astra and 6.3 Astra. The result of this paper was obtained on December 24, 2026.

All of the proofs have been carefully verified by the authors and different AI models. All of the proofs have been carefully rewritten by the authors. The authors take full responsibility for the correctness of the proofs in this work.

\bibliographystyle{alpha}
\bibliography{ref}

\end{document}